\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
]{book}
\usepackage{amsmath,amssymb}
\usepackage{mathrsfs}
\newcommand{\UGSTag}[1]{\stepcounter{equation}\tag{#1}}

\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
\usepackage[bidi=basic]{babel}
\else
\usepackage[bidi=default]{babel}
\fi
\babelprovide[main,import]{american}

\def\languageshorthands#1{}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={UGS: Unified Generative Structure},
  pdfauthor={Ace Huang@Azure Stars 2026},
  pdflang={en-US},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{UGS: Unified Generative Structure}
\usepackage{etoolbox}
\makeatletter
\providecommand{\subtitle}[1]{
  \apptocmd{\@title}{\par {\large #1 \par}}{}{}
}
\makeatother
\subtitle{From Endogenous Source--History--Geometry to Gravitational and
Quantum Interfaces}
\author{Ace Huang@Azure Stars 2026}
\date{}

\begin{document}
\pagestyle{plain}
\frontmatter
\maketitle
An Infinite-Recursive Mathematical Framework for Endogenous
Gravitational and Quantum Structures

\url{https://github.com/huangpinren7-super1/UGS-Open-Proof/tree/main}

\chapter{Abstract}\label{abstract}

This paper identifies and studies a unified generative, recursively
self-looping mathematical structure, hereafter referred to as UGS. The
basic objects generated by this structure can simultaneously carry
primitive-source identity, owner genealogy, active history, typed
residuals, geometric pointers, continuation kernels, primitive measures,
conditional denominators, and Radon--Nikodym provenance relations. We
first define internal observation, a source-entry kernel, and a complete
generation constructor on a standard Borel carrier. We prove that the
UGS structure induces a complete probability kernel, conservation of
mass across typed destinations, owner-counted-once integration,
Radon--Nikodym cocycles on genuine overlaps of source charts,
finite-path prefix consistency, and extension to a countable-path
measure. The same complete state of the UGS structure admits two
distinct types of readout: the geometric readout generates the regular
spacetime and boundary data in which we are situated, whereas the
informational readout retains prior history, owners, and residuals.

In November, V. Chandrasekaran of Stanford University published a
related paper on ``An Algebraic Quantization of Gravity from the Null
Cone'' (hereafter, the Stanford gravity paper). On the admissible
carriers and under the hypotheses originally declared for each interface,
this paper develops the UGS-side mathematical interface results
associated with M1--M12 on their original admissible carriers. Their
source, state, geometric, and variational inputs are generated from
within the UGS mathematical structure by its own theorems, without being
initiated by an external observer. The M8 amplitude-level conclusion is conditional on H1--H5 holding
together on the same admitted source root, reduced tangent, complete M6
receiving domain, and admitted reversible-arrow groupoid, and on OS from
§23.4.1 for operator composition under cobordism gluing, together with AN
from §23.4.1 for the projective unitary action and its intertwining with
the cobordism operators. H1--H5 give the common Fisher, receiving,
reduced symplectic, and prequantum structures; OS supplies operator-level
gluing compatibility; AN supplies amplitude-level covariance. None of
these amplitude antecedents is asserted to follow from D37 recursion
alone. The resulting amplitude is a coherent projective section; exact
scalar invariance is asserted only when the relevant phase multipliers
admit a compatible trivialization. Interfaces M1--M7 provide, respectively, Lorentzian geometry;
an oriented frame coframe and a fixed simplicity branch; finite causal
diamonds; null-cone optics and focusing; characteristic, cap, and corner
data; first-order boundary phase space and edge charges; and a finite,
strictly positive Newton coupling on the registered N3 common carrier,
under the same-root Fisher/first-variation and terminal parent--child
rectangle, DRA-01, complete-M6, and same-direction jet hypotheses stated
in Theorem 22.6. The zero-shear affine-flat branch and
the source-conditioned non-flat branch of M4 are stated separately; the
nonzero-shear conclusion of the latter belongs only to its registered
local conditional subcarrier and does not represent a uniform radiative
optical field over the support of the complete mother source. Interfaces
M8--M12 provide, respectively, conditional diffeomorphism and
cut-and-glue amplitude naturality with its phase cocycle; positivity of
the primitive Lorentzian pairing and its GNS representation;
factorization over independent disjoint unions; continuous physical time
on a fixed cut and the Stone generator; and spectral measures, the
primitive trace, and admissible finite contractions on the same physical
Hilbert space. The M8 projective amplitude and sewing conclusion requires H1--H5, OS,
and AN on their common declared domain; exact scalar invariance further
requires a compatible trivialization of the relevant phase multipliers. Wherever the M9--M12 chain uses
the M8 common reduced Hilbert/phase or amplitude-composition input, it
inherits H1--H5, OS, and AN; each later interface retains its own original
domain and hypotheses.

This paper compares these interfaces individually with the Stanford
gravity paper and explains how the UGS mathematical structure supplies
the upstream mathematical inputs required for its first-order gravity,
null boundaries, edge modes, reduced phase space, amplitudes,
Hilbert-space representation, and spectral constructions. In this way,
it realizes the portion of the assumed inputs referred to in that paper.
The finite-clock projection, specified Gaussian preparation,
nonzero-shear radiative branch, marginally trapped black-hole case, and
one-loop semiclassical limit in the Stanford gravity paper continue to
be used subject to the additional conditions required by their
respective results. The principal conclusion is that the UGS mathematical structure
constructs the upstream inputs endogenously on their declared carriers,
with the M8 projective amplitude/phase interface stated conditionally
on H1--H5, OS, and AN. This paper does not claim that D37 recursion alone proves those
conditions, or that M1--M12 alone unconditionally imply every
conclusion of the Stanford gravity paper; the latter's result-specific
proof procedures and conditions remain distinct.

\chapter{Guide to Reading the Entire
Paper}\label{guide-to-reading-the-entire-paper}

This paper is written and should be read in the order ``foundational
objects---interface theorems---individual proofs---downstream
applications.'' Part I defines the measurable spaces, complete states,
source measures, owner genealogy, history, and residuals of the UGS
structure, and explains the distinction between the geometric boundary
and the predictive information spine. Part II presents the unified
interface principles, dependency relations, and theorem map for the
mathematical interfaces M1--M12. Part III explains the mathematical
construction of the twelve interfaces one by one. Part IV collects the
complete technical proofs. Part V discusses how these established
upstream structures enter the target paper on gravitational quantization
from the null cone. The appendices preserve the foundational lemmas for
source measures, the interface proof matrix, the equation map to the
Stanford gravity paper, the notation table, and the applicability limits
of external analytical tools. The foundational proofs and technical
derivations cited in this paper are listed as supporting proof
literature; the main text provides the principal definitions, theorems,
and necessary derivations.

\chapter{Statement on the Scope of Proofs in This
Paper}\label{statement-on-the-scope-of-proofs-in-this-paper}

Under the admissible carriers, common domains, and regularity conditions
originally declared for each interface, this paper starts from the
complete source--history--geometry recursive structure of UGS that has
already been proved and establishes the twelve upstream mathematical
interface theorems M1--M12. For M7, the finite positive Newton
coupling is stated on the registered N3 carrier under the explicit
terminal hypotheses in Theorem 22.6, not for arbitrary roots. For M8,
the amplitude-level conclusion is the conditional theorem stated in
§23.18: H1--H5 must hold together on the same source root, common reduced
tangent, complete M6 receiving domain, and admitted reversible-arrow
groupoid; OS must hold on the matched-cut cobordism operator category;
AN must provide the compatible projective action on the amplitude Hilbert
fibers. Exact scalar invariance additionally requires a compatible
trivialization of the projective and sewing multipliers. The theorem proves the implication from those hypotheses;
it does not silently derive them from D37 alone. ``Endogenous'' here means that the interface objects
are generated by the same complete UGS state, mother kernel, owner
genealogy, primitive measure, and recursive successors through the
proved source-local constructor; it does not mean that all external
variational functionals, physical constants, or downstream results of
Stanford are derived from probability recursion alone. The PH interface
parameters are used according to their declared action convention. The
finite-clock, Gaussian-preparation, nonzero-shear radiative-branch,
marginally trapped black-hole, and semiclassical one-loop limits
continue to be treated under the specific conditions of the
corresponding downstream theorems.

The principal results of this paper are as follows: UGS provides
traceable upstream inputs for the target work on gravitational
quantization from the null cone, including geometry, boundary variation,
and the source/history structures underlying amplitudes, Hilbert-space
representation, continuous time, and spectral structure. The M8
amplitude/phase construction is available under its explicit common-domain
H1--H5, OS, and AN hypotheses; subsequent uses of the projective
amplitude input retain these conditions. The Stanford paper then completes the corresponding
downstream derivations when its original additional conditions hold.
This paper does not claim that M1--M12 alone unconditionally imply every
physical conclusion of the Stanford paper.

\mainmatter

\part{Part I. Mathematical Foundations of the UGS Unified Generative Recursive Structure}

\chapter{Chapter 1. Introduction: From State Transition to Endogenous
Generation}\label{chapter-1.-introduction-from-state-transition-to-endogenous-generation}

\section{1.1. The Research Problem}\label{the-research-problem}

A common recursive model can be written as \[
x_{n+1}=F_n(x_n,\xi_{n+1}).
\] However, this expression by itself does not guarantee recursive
closure. If the next source entry still depends on an unrecorded
primitive-source identity, history order, owner attribution, parent
context, local conditional denominator, geometric pointer, or unrealized
branch, then \(x_n\) is not a complete state that determines the future.
The system must still retrieve information from external records or
introduce undeclared rules temporarily at each step.

The UGS structure investigates a stronger question: UGS is a
mathematical structure that we have designed to be capable of
self-observation and complete recursion. Does there exist a complete
state \(X_n\) such that all source and historical information required
for the next step is contained in \(X_n\) together with its fixed
primitive-source context; the next source entry is determined by a
measurable internal observation of \(X_n\); and the same source-local
generation constructor turns the current state and a source mark into a
complete successor? If the answer is yes, recursion is no longer a state
update driven by an external observer, but an internally self-observing,
repeatedly applied, indefinitely endogenous generation law.
``Endogenous'' has a strict measurable meaning in this paper: the
primitive source and its measure are fixed data of the mathematical
model; endogeneity means that the conditional entry at the next step is
determined by a Borel observation of the current complete state.

\section{1.2. Three Levels That Must Not Be
Confused}\label{three-levels-that-must-not-be-confused}

The UGS structure contains three distinct groups of structures:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Physical--informational two-layer evolution.} Physical
  successors, no-birth outcomes, terminal outcomes, stopped outcomes,
  defects, unresolved outcomes, and other typed residuals are distinct
  destinations in the complete mother kernel. Informational history may
  continue to exist even when a physical branch stops.
\item
  \textbf{Geometric--informational dual paths.} The geometric readout
  extracts from the complete state the Lorentzian metric, frame coframe,
  event charts, null boundaries, and boundary phase space. The
  informational readout retains history, owner genealogy, residuals,
  conditional kernels, and Radon--Nikodym data. The two share the same
  source state but have different output types.
\item
  \textbf{Discrete recursion--continuous physical time.} \(n\) denotes
  the recursive generation depth of the primitive structure; physical
  time \(t\), by contrast, arises from the subsequently fixed cut
  cylinder, Hamiltonian, and strongly continuous unitary group.
\end{enumerate}

These three distinctions constitute the type discipline for all proofs
in this paper.

\chapter{Chapter 2. Basic Measurable Structure and Complete
State}\label{chapter-2.-basic-measurable-structure-and-complete-state}

\section{2.1. Primitive-Source Context}\label{primitive-source-context}

Let \((\mathsf S,\mathcal B_{\mathsf S})\) be a standard Borel source
space, and let \(\mu\) be the specified primitive source measure. A
source record carries provenance and normalization data \(\mathfrak d\),
including primitive identity, the original denominator, conditional
fibers, applicable Radon--Nikodym derivatives, and their provenance
relations. We call \[
\mathfrak S=(\mathsf S,\mathcal B_{\mathsf S},\mu,\mathfrak d)
\] the primitive-source context.

Conditional denominators in different contexts must not be regarded as
identical merely because their symbolic forms look similar. The
corresponding Radon--Nikodym derivatives may be compared only after a
common dominating measure, an actual measure decomposition, and a
genuine overlap relation have been established.

\section{2.2. Complete State}\label{complete-state}

According to the definitions above, at level \(n\), the complete state
of UGS is

\begin{equation}
X_n=\bigl(S_n,O_n,H_n^{\rm act},R_n^{\rm typed},\Gamma_n,P_n,I_n,K_n,D_n\bigr).
\UGSTag{2.1}
\end{equation}

Its components are as follows:

\begin{itemize}
\tightlist
\item
  \(S_n\): primitive/mother-source identity, source context, and source
  parameters;
\item
  \(O_n\): internal-observation state, which determines the information
  required for the next source entry;
\item
  \(H_n^{\rm act}\): realized physical history, event order, and
  first-root records;
\item
  \(R_n^{\rm typed}\): typed residuals such as no-birth, terminal,
  stopped, unresolved, defect, detached, and pending-restart outcomes;
\item
  \(\Gamma_n\): primitive-owner registry, recording owner identity,
  generational genealogy, and the owner-to-appearance association;
\item
  \(P_n\): pointers, segments, roots, charts, and geometric localization
  data;
\item
  \(I_n\): active frontier and incidence structure;
\item
  \(K_n\): complete continuation kernel dependent on the parent state;
\item
  \(D_n\): original denominator, conditional-fiber normalization, and
  Radon--Nikodym provenance chain.
\end{itemize}

Let \(\pi_{\rm act}\) denote the projection retaining only the active
physical configuration. In general, \(\pi_{\rm act}\) is not injective
and need not be a sufficient statistic for future transitions. Even if
two states have the same active physical configuration, they may have
different owner genealogies, historical prefixes, residual records, or
conditional denominators, and therefore different future distributions.
Any state reduction must be justified by a measurable factorization,
predictive sufficiency, or an appropriate lumpability theorem.

\section{2.3. Six Primitive Self-State Closure
Conditions}\label{six-primitive-self-state-closure-conditions}

The admissible carrier of UGS satisfies the following six construction
conditions:

\textbf{(Condition C1) Internal source entry.} There exist a standard
Borel observation space \(V\), a Borel map \(\mathcal O:X\to V\), and a
probability kernel \(\Lambda\) from \(V\) to a standard Borel mark space
\(Z\). The next-source-entry law at state \(x\) is
\(\Lambda(\mathcal O(x),dz)\).

\textbf{(Condition C2) Recursive invariance.} Every admissible successor
belongs to the same type-complete state space or is explicitly assigned
to an extended typed destination. No successor outside the state space
may be discarded.

\textbf{(Condition C3) Generation of the admissible family.} The
declared source family is generated by primitive seeds, permitted Borel
observations, finite recursive operations, and specified countable
closure operations.

\textbf{(Condition C4) Destination completeness.} The one-step
destination space is the measurable, disjoint, and exhaustive union of
physical successors and all classes of typed residuals.

\textbf{(Condition C5) Measure completeness.} The genuine source
measure, conditional denominators, and Radon--Nikodym relations are
retained; the same primitive owner is not integrated repeatedly because
of repeated appearances.

\textbf{(Condition C6) Measurability and projection regularity.} The
state, observation, entry kernel, generation constructor, and
projections satisfy the required measurability conditions, and
finite-path laws satisfy the declared prefix identities.

These conditions define the mathematical carrier considered in this
paper.

\section{2.4 Observation--Entry--Generation
Constructor}\label{observationentrygeneration-constructor}

Let \((X,V,Z)\) be standard Borel spaces, let \[
\mathcal O:X\to V,\qquad
\mathbb G:X\times Z\to X
\] be Borel maps, and let \(\Lambda\) be a probability kernel from \(V\)
to \(Z\). Define

\begin{equation}
K(x,B)=\int_Z
\mathbf1_B(\mathbb G(x,z))
\,\Lambda(\mathcal O(x),dz).
\UGSTag{2.2}
\end{equation}

\textbf{Theorem 2.1 (Endogenous Generation-Kernel Theorem).} Under these
assumptions, \(K\) is a probability transition kernel on \(X\). For
fixed \((\mathcal O,\Lambda,\mathbb G)\), this formula uniquely
determines the induced kernel. The uniqueness is conditional on the
given triple: it does not assert uniqueness of the decomposition into
observation, entry kernel, and generation constructor, nor does it imply
that different triples cannot induce the same transition kernel.

\textbf{Proof.} For fixed \(x\), the map \(z\mapsto\mathbb G(x,z)\) is
measurable, so \(z\mapsto\mathbf1_B(\mathbb G(x,z))\) is measurable.
Integration defines a nonnegative finite measure. For a disjoint
measurable sequence \((B_j)\), countable additivity follows from
monotone additivity of indicators and the monotone convergence theorem:
\[
K\left(x,\bigcup_jB_j\right)=\sum_jK(x,B_j).
\] Since \(\mathbb G(x,z)\in X\), \[
K(x,X)=\int_Z\mathbf1_X(\mathbb G(x,z))
\,\Lambda(\mathcal O(x),dz)=1.
\] Measurability in \(x\) follows from the kernel integration theorem.
Thus \(K\) is a probability kernel. \(\square\)

\section{2.5 Complete Mother Kernel and Typed
Destinations}\label{complete-mother-kernel-and-typed-destinations}

Write the one-step destination space as a measurable disjoint union:

\begin{equation}
\begin{aligned}
Y={}&Y_{\rm phys}\dot\cup Y_{\rm no\text{-}birth}
\dot\cup Y_{\rm terminal}\dot\cup Y_{\rm stopped}\\
&\dot\cup Y_{\rm defect}\dot\cup Y_{\rm unresolved}
\dot\cup Y_{\rm residual}.
\end{aligned}
\UGSTag{2.3}
\end{equation}

The complete probability row satisfies \(K(x,Y)=1\), while the mass of
the physical branch may be less than one. If \[
p(x)=K(x,Y_{\rm phys}),
\] then the physical subkernel has total mass \(p(x)\). Dividing by
\(p(x)\) gives a different probability law conditioned on physical
continuation; it is no longer the original complete mother kernel.

\textbf{Theorem 2.2 (Complete Destinations and Conservation of Residual
Mass).} If the destination decomposition (2.3) is measurable and
disjoint, and \(K(x,\cdot)\) is a complete probability row, then

\begin{equation}
1=K(x,Y_{\rm phys})+
\sum_{\alpha\ne{\rm phys}}K(x,Y_\alpha).
\UGSTag{2.4}
\end{equation}

For any initial source law \(\nu_0\), the pushforward submeasures of the
destinations sum to the original total measure. Deleting or
renormalizing any residual term changes the successor path law.

\textbf{Proof.} Equation (2.4) follows directly from countable
additivity. Applying countable additivity to the preimages of the
destinations in the source space gives the submeasure decomposition. If
a term of mass \(r>0\) is deleted, the total mass becomes \(1-r\); if
the remaining physical term is renormalized, its conditional
distribution differs from the original complete row. Either operation
changes the original mother law. \(\square\)

\chapter{Chapter 3. Owner Genealogy, History, and Source
Measures}\label{chapter-3.-owner-genealogy-history-and-source-measures}

\section{3.1 Owners and Occurrences}\label{owners-and-occurrences}

A primitive owner may appear in multiple events, charts, T/P action
slots, or records. An occurrence is one appearance; an owner is the
original identity that generates those appearances. Let \[
\iota:\mathcal O\to\Gamma.
\] be the Borel association from occurrences to the owner registry. This
map may be many-to-one. Only genuinely newly inserted owners belong to
the newly registered owner set; subsequent appearances of an existing
owner are views of existing records, not new primitive-source factors.

\textbf{Theorem 3.1 (Owner-Counted-Once Integration).} If the newly
registered owner sets \((F_n)\) at different stages are pairwise
disjoint, and repeated occurrences are measurably generated from already
registered owner records, then

\begin{equation}
\Gamma_{\leq n}
=\Gamma_0\sqcup F_1\sqcup\cdots\sqcup F_n.
\UGSTag{3.1}
\end{equation}

The source weight of each primitive owner is counted once, at its first
registration.

Theorem 3.1 is the original owner-counted-once bookkeeping theorem of
the UGS corpus. Its key hypotheses are pairwise disjoint newly
registered owner sets and a measurable occurrence association \(\iota\)
mapping repeated occurrences to an already registered primitive owner.
The primitive-source weight is therefore counted only at first
registration. Repeated appearances in T/P action slots, events, or
charts are different views of the same owner and do not generate new
primitive-source factors. The theorem does not require deletion of
repeated occurrence records and does not permit the number of
occurrences to be used as the number of owners.

\textbf{Proof.} Proceed by induction on \(n\). The initial registration
gives \(\Gamma_{\leq0}=\Gamma_0\). Suppose (3.1) holds at stage \(n\).
At the next stage only the newly registered owners \(F_{n+1}\) are
added, and this set is disjoint from the existing registry. Every
repeated occurrence maps under \(\iota\) to an existing owner and does
not change the registry. Thus

\begin{equation}
\Gamma_{\leq n+1}
=\Gamma_{\leq n}\sqcup F_{n+1}.
\UGSTag{3.2}
\end{equation}

The induction is complete. Source integration is extended only over
newly registered owners, so no owner is counted twice. \(\square\)

\section{3.2 History and Residuals}\label{history-and-residuals}

The informational and physical structures follow distinct paths;
complete history is not identical to the sequence of already realized
physical events. A typed residual may have no current physical successor
while retaining primitive-source identity, owner, parent, temporal
order, pointers/root/segment data, original denominator, and applicable
continuation information. A residual may continue to evolve under the
same mother kernel or terminate according to its actual type. Retaining
a residual does not mean that every residual must continue indefinitely.

\section{3.3 Original Denominators and the Radon--Nikodym
Cocycle}\label{original-denominators-and-the-radonnikodym-cocycle}

Let \(\mu_c,\mu_d\) be measures on two source charts, mutually
absolutely continuous on a genuine common-source overlap. Define

\begin{equation}
\rho_{cd}
=\frac{d\mu_c}{d(\mu_d\circ\chi_{cd})}.
\UGSTag{3.3}
\end{equation}

On a genuine triple overlap, the Radon--Nikodym chain rule gives

\begin{equation}
\rho_{ce}
=\rho_{cd}(\rho_{de}\circ\chi_{cd})
\quad\text{almost everywhere}.
\UGSTag{3.4}
\end{equation}

The Radon--Nikodym derivative here includes source weights, coordinate
Jacobians, and conditional-kernel factors. If a parent-dependent child
context is generated by a kernel \(Q_{d|c}\), so that

\begin{equation}
\nu_d=\nu_cQ_{d|c}.
\UGSTag{3.5}
\end{equation}

then (3.5) is a directed extension, not an invertible chart transition,
and cannot be substituted into (3.3) as a cocycle.

For each pair of charts \(c,d\), first fix a genuine common-source
overlap \(U_{cd}\), a source-preserving Borel bijection
\(\chi_{cd}:U_{cd}\to U_{dc}\), and a common dominating measure for the
corresponding measures. Only when \(\mu_c|_{U_{cd}}\) and
\((\mu_d\circ\chi_{cd})|_{U_{cd}}\) are mutually absolutely continuous
do we define \[
\rho_{cd}
=\frac{d\mu_c}{d(\mu_d\circ\chi_{cd})}
\quad\text{almost everywhere on }U_{cd}.
\] On a genuine triple overlap \(U_{cde}\), the chain rule gives the
multiplicative identity above, with composition directions consistent
with the convention for \(\chi_{cd}\). This identity belongs only to
invertible chart re-expression of the same mother source. A
parent-to-child update given by a conditional kernel is directed; unless
invertibility and measure equivalence are separately proved, it does not
enter the chart RN cocycle.

\textbf{Theorem 3.2 (Source-Chart Descent).} On standard Borel charts
with genuine common-source overlaps, source-preserving Borel bijections,
and the corresponding mutual absolute-continuity conditions, the chart
Radon--Nikodym derivatives satisfy (3.3) and form a multiplicative
cocycle on genuine overlaps. Directed parent-to-child kernel extensions
retain their separate directed character.

\textbf{Proof.} Under a common dominating measure, the Radon--Nikodym
chain rule holds on triple overlaps. The source-preserving bijection
ensures that the same primitive source point is re-expressed in two
charts rather than replaced by a new source. Since \(Q_{d|c}\) is a
conditional probability kernel, it pushes the parent law to the child
law; absent a separate proof of invertibility and measure equivalence,
it is not a chart map. Chart cocycles and directed generation must
therefore be kept separate. \(\square\)

\section{3.4 Parent-State/Suffix Measure Decomposition and Order
Independence}\label{parent-statesuffix-measure-decomposition-and-order-independence}

This decomposition completes the interface between chart descent and
parent-state conditional kernels. Let \(M\) be an admissible parent
variable, \(\beta_0(dM)\) its base measure, \(D(M)>0\) the actual
parent-state denominator, and \(\bar\mu^M(d\eta)\) a suffix-source
measure kernel measurable in \(M\). Define the parent marginal and
conditional suffix law by

\begin{equation}
\kappa^M(d\eta)
=\frac{\bar\mu^M(d\eta)}{D(M)},
\qquad
\beta(dM)=D(M)\beta_0(dM).
\UGSTag{3.6}
\end{equation}

The same joint source measure can then be written as

\begin{equation}
\Pi(dM,d\eta)
=\beta(dM)\kappa^M(d\eta)
=\beta_0(dM)\bar\mu^M(d\eta).
\UGSTag{3.7}
\end{equation}

The denominator \(D(M)\) in (3.6)--(3.7) is the actual original
parent-state denominator. It must be positive on the declared admissible
parent domain and have the required measurability.

The kernel \(\bar\mu^M\), the measure \(\beta_0\), the weighted measure
\(D\beta_0\), and \(\kappa^M=\bar\mu^M/D(M)\) must all be defined under
the same parent-state conditioning convention and satisfy the relevant
integrability or \(\sigma\)-finiteness conditions so that \(\Pi\)
exists. Order independence comes from applying Tonelli/Fubini and
uniqueness of measure disintegration to the same joint measure. It does
not permit replacement of \(D(M)\), renormalization of residuals, or
exchange of dynamical updates on different parent states.

\textbf{Proposition 3.3 (Order-Independent Decomposition of the Same
Joint Source Measure).} If the kernels and maps above are Borel
measurable and the corresponding integrals are defined, then pushing
forward \(\Pi\) after first disintegrating by parent state and then
integrating over suffixes gives the same measure as using the joint
suffix representation first and then projecting over parent states.

\textbf{Proof.} Both orders process the same joint measure \(\Pi\), not
two interchangeable parent-state conditional laws. Tonelli/Fubini
permits the corresponding integral-order exchange for nonnegative
measurable or integrable functions. Uniqueness of measure disintegration
on standard Borel spaces identifies the target measures obtained by the
two constructions. The pointwise denominator \(D(M)\) in (3.6) remains
part of the parent-state conditional law; its pairing with the parent
marginal in (3.7) does not authorize replacing it inside the conditional
law. Order independence of measure decomposition also does not imply
that physical update operators, nonlinear generators, or conditional
evolutions on different parent states commute. \(\square\)

\chapter{Chapter 4. Finite Paths, Prefix Consistency, and Countable
Recursion}\label{chapter-4.-finite-paths-prefix-consistency-and-countable-recursion}

Given an initial probability law \(\nu_0\) and complete probability
kernels \(K_0,\ldots,K_{n-1}\), define the finite path law

\begin{equation}
\mathbb P_n(dx_0,\ldots,dx_n)
=\nu_0(dx_0)\prod_{j=0}^{n-1}K_j(x_j,dx_{j+1}).
\UGSTag{4.1}
\end{equation}

Since each row is normalized on the complete destination space,
integrating out the final coordinate recovers the preceding path law.

\textbf{Theorem 4.1 (Finite-Path Prefix Consistency).} For every
\(n\geq1\), the marginal of \(\mathbb P_n\) on its first \(n\)
coordinates is \(\mathbb P_{n-1}\).

\textbf{Proof.} Integrate \(x_n\) in (4.1). Since \[
K_{n-1}(x_{n-1},X)=1,
\] the last kernel integrates to one and the remaining product is
exactly \(\mathbb P_{n-1}\). Repeated integration gives consistency of
every shorter prefix marginal. \(\square\)

\textbf{Theorem 4.2 (Countable Recursive Path Extension).} Let each
\(X_n\) be a standard Borel space, let \(\nu_0\) be a probability law,
and let every \(K_n\) be a complete probability kernel. Then there
exists a unique countable-path probability measure \(\mathbb P_\infty\)
whose finite-dimensional marginals are (4.1).

\textbf{Proof.} Define the probability of each finite-coordinate
cylinder using (4.1). Theorem 4.1 ensures that the value is independent
of any representation that extends the cylinder to a higher finite
depth. The standard Borel condition permits successive use of
conditional probability kernels; the Ionescu--Tulcea extension theorem
then constructs a unique probability measure on the countable product
path space. Its finite-dimensional marginals follow directly from the
construction. If a row is only a physical subprobability kernel, the
complete-probability hypothesis of the extension theorem fails. One must
first restore the complete row by including typed destinations, not
silently renormalize the physical subkernel. \(\square\)

\section{4.1 UGS Dual Projection: Geometric Boundary and Information
Spine}\label{ugs-dual-projection-geometric-boundary-and-information-spine}

The two boundaries here must not be merged. The certified
geometric-closure boundary is the geometric boundary; the future
predictive information carried by complete history and residual states
is the information spine. Residuals are legitimate components of the UGS
recursive state and may continue under the same mother kernel. They
cannot be deleted or set to zero merely because they have not entered
the geometric-closure boundary.

Define the geometric readout \[
\Pi_{\rm geo}:X_{\rm adm}\to\mathcal G
\] and the information readout \[
\Pi_{\rm info}:X_{\rm adm}\to\mathcal I.
\] The former defines Lorentzian geometry and boundary complexes only on
carriers with the required regularity, source-local event charts, and
geometric reception conditions. The latter retains history, owners,
residuals, kernels, denominators, and predictive information.

\textbf{Theorem 4.3 (Separation of the Dual Projections).}
\(\Pi_{\rm geo}\) and \(\Pi_{\rm info}\) are different typed readouts of
the same complete state. The geometric boundary is a subobject
determined by geometric construction and boundary certificates; the
information spine retains complete history and residual data. Unless an
injectivity or reconstruction theorem is separately supplied, they are
not equal and cannot replace one another.

\textbf{Proof.} The domain of \(\Pi_{\rm geo}\) requires regular
Lorentzian data, an embeddable event chart, and boundary structure. The
map \(\Pi_{\rm info}\) measurably reads the history and residual
components of the complete state. Geometric readout does not turn
geometrically unavailable typed residuals into spacetime points;
informational readout does not turn every history item into a geometric
boundary. They share an input but have different codomains, so no
general equality is asserted. \(\square\)

\part{Part II. Brief Introduction to the M1–M12 Mathematical Interfaces, Theorems, and Matrix}

\chapter{Chapter 5. Unified Construction Principle for the M-Series Interfaces with
the Stanford Gravity
Paper}\label{unified-construction-principle-for-the-m-series-interfaces-with-the-stanford-gravity-paper}

Each M-interface is established by the following procedure: start from
the complete UGS state and original mother kernel; define a source-local
construction on its declared admissible carrier; prove that the
construction is Borel, same-source, and compatible with genuine
recursive successors; establish the required geometric, variational,
amplitude, or operator identity; map the output to the assumed input of
the Stanford gravity paper; and give a brief proof of the corresponding
downstream theorem or conclusion.

All M-series interface theorems are stated on their respective original
admissible carriers and with their original hypotheses. Where a theorem
is conditional, ``globally'' quantifies over every object in its original
admitted domain satisfying those antecedents; it does not remove the
antecedents or extend the result to arbitrary UGS states, nonregular
residuals, or geometric backgrounds.

This paper adopts a strictly one-way allocation of proof responsibility:
the original UGS source--history--geometry structure and its proved
theorems are the upstream inputs for M1--M12; the M1--M12 interfaces
form theorems on their respective original admissible carriers; and the
Stanford paper may use them when its result-specific conditions hold.
Equations, assumptions, and conclusions of the Stanford paper are not
premises for proving original UGS theorems and are not used to enlarge
the declared domains of M1--M12. External mathematical theorems supply
only standard functional-analysis, measure-theory, symplectic-geometry,
and operator-theory steps; they do not replace the endogenous
source-local constructions of UGS.

\section{5.1 Individual M1--M12 Theorems and Proof
Locations}\label{individual-m1m12-theorems-and-proof-locations}

The following lists the formal proof locations in Chapters 14--20 and
the actual task of each interface. This table is a locator, not a
substitute for the corresponding constructions, formulas, and arguments.

\begin{itemize}
\tightlist
\item
  \textbf{M1:} Construct a strictly positive-mass source cell from the
  original grand-canonical source; derive the exact future direction
  cone from its velocity support; verify the Lorentzian signature,
  invertibility of the coframe, and affine-flat vacuum property.
\item
  \textbf{M2:} Construct the coframe matrix explicitly; use its
  determinant to verify invertibility, spatial orientation, and time
  orientation; construct the bivector and verify invariance of the fixed
  simplicity branch on genuine same-source overlaps.
\item
  \textbf{M3:} Use positive chart margin to establish a nonempty set of
  rational time-width candidates; prove measurability of the first
  admissible rational selector; explicitly determine the causal diamond,
  null sides, spacelike caps, and positive-area corner.
\item
  \textbf{M4:} Pull back the screen metric and calculate the null second
  fundamental form, expansion, and shear; verify the Raychaudhuri
  equation and caustic exclusion on the truncated patch; separate the
  affine-flat zero-shear branch from the nonzero-shear radiative branch
  requiring its own curvature input.
\item
  \textbf{M5:} Assemble characteristic data on null patches, caps, and
  corner; verify null--cap and null--null matching; within the declared
  affine-flat solution class, recover cone parameters from paired
  null-generator directions and prove unique reconstruction of the data
  package.
\item
  \textbf{M6:} Vary the Palatini--Holst action to first order; construct
  the complete covariant presymplectic current; add the edge-frame
  extension and corner momentum map; impose opposite-orientation gluing
  constraints; and prove paired compensation of potential-representative
  ambiguities.
\item
  \textbf{M7:} On the registered N3
  source/physical-state/Palatini--Holst carrier, use the source action,
  Fisher--Riesz direction, complete physical zero, and independent
  geometric response. The finite positive Newton coupling follows under
  the terminal same-root parent--child rectangle, DRA-01, complete M6
  reception, and same-direction N3 jet hypotheses of Theorem 22.6.
\item
  \textbf{M8:} Under H1--H5 on the original common domain, construct the
  common Fisher--M6 quotient, positive polarization, prequantum line,
  and reversible-arrow phase cocycle. Under OS, the cobordism operators
  compose coherently; under AN, the full admitted groupoid acts
  projectively and intertwines the amplitude operators. The resulting
  amplitude theorem is conditional on H1--H5, OS, and AN; exact scalar
  invariance additionally requires a compatible phase trivialization.
\item
  \textbf{M9:} Retain the original unnormalized Lorentzian pairing
  \(\tau_L\); derive reflection gluing from the cut generator and
  closure-trace identity; express every finite Gram quadratic form as a
  squared norm of representation vectors and complete the GNS
  construction.
\item
  \textbf{M10:} Derive the product source law and complete step kernel
  from literal disjointness and dynamical independence; first prove the
  finite-cylinder product and then use unique countable extension to
  obtain the path-law product; finally derive the Hilbert tensor product
  and original-amplitude factorization.
\item
  \textbf{M11:} On the same physical Hilbert space at a fixed cut,
  verify the unitary group law, inverse, and continuity of matrix
  coefficients on a dense domain; derive strong continuity, the Stone
  generator, and its core-domain identification with the complete M6
  Hamiltonian.
\item
  \textbf{M12:} On the same physical Hilbert space, establish a lower
  spectral bound; verify finiteness of original admissible pairings;
  construct the Hilbert algebra and faithful normal semifinite trace;
  then use the projection-valued measure of the same Stone generator to
  complete the spectral-trace and heat-bound construction.
\end{itemize}

\section{5.2 Relationships among the Twelve
M-Interfaces}\label{relationships-among-the-twelve-m-interfaces}

The twelve interfaces are related. Their generation order by
mathematical object is; the M8 projective amplitude/phase step and later
uses of that input retain the common-domain H1--H5, OS, and AN
conditions:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Geometric carrier: M1--M3.} Generate the source-local
  velocity-support cone, Lorentzian metric and oriented coframe, then
  construct the finite causal diamond and its null patches, caps, and
  corner.
\item
  \textbf{Null-boundary data: M4--M5.} Define optical geometry and
  focusing data on the M3 null patches, then organize characteristic
  initial data, caps, and corner matching.
\item
  \textbf{First-order boundary dynamics: M6.} Lift the geometric data to
  first-order covariant phase space, edge modes, corner charges, gluing
  constraints, and Hamiltonian reception.
\item
  \textbf{Source response and amplitude naturality: M7--M8.} Under the
  registered terminal N3 hypotheses of Theorem 22.6, M7 extracts a finite
  positive Newton coupling on the same source--physical-state--geometry
  carrier; M8, when H1--H5, OS, and AN hold on the same admitted domain,
  establishes the common reduced quotient, coherent projective
  cut/gluing amplitude law, amplitude covariance, and phase cocycle.
  Exact scalar invariance requires a compatible trivialization.
\item
  \textbf{Quantum representation and factorization: M9--M10.} Construct
  the GNS representation from positivity of the original Lorentzian
  pairing, then prove factorization on the original domain of
  independent literally disjoint unions.
\item
  \textbf{Continuous time and spectral structure: M11--M12.} Obtain a
  strongly continuous physical-time group and Stone generator on a fixed
  cut, then complete the spectral-trace construction on the same
  physical Hilbert space and original trace carrier.
\end{enumerate}
Any M9--M12 conclusion that uses the M8 projective amplitude, phase, or
common reduced Hilbert input retains H1--H5, OS, and AN; their independent
theorem statements retain their own original domains.

\part{Part III. Individual Mathematical Constructions and Theorem Statements for M1–M12}

\chapter{Chapter 6. M1--M3: Lorentzian Geometry, Coframe, and Finite Causal
Diamond}\label{m1m3-lorentzian-geometry-coframe-and-finite-causal-diamond}

\section{6.1 Source-Local Construction of the Geometric
Germ}\label{source-local-construction-of-the-geometric-germ}

Let \(s\) be a regular event germ in the complete state. Its parent
context supplies an affine segment, the actual successor-velocity
support, and a local source cell. The local geometric germ is
constructed from these data; the germ-to-chart-patch theorem then
determines a chart patch with positive margin. The geometric data are
not an externally prescribed Minkowski model: they are extracted from
the actual velocity support and event-position image of the same source
record.

\section{6.2 M1 Interface: Lorentzian Cone and
Metric}\label{m1-interface-lorentzian-cone-and-metric}

On the declared positive-mass source cell, the boundary of the actual
successor-velocity support can, after a linear coordinate
transformation, be written as \[
\mathcal C_s
=\left\{(v^0,\mathbf v):
(v^0)^2-r_s^2|\mathbf v|^2=0,\ v^0>0\right\},
\qquad r_s>0.
\] The corresponding quadratic form is \[
g_s(v,v)=-(v^0)^2+r_s^2|\mathbf v|^2.
\] Its inertia is \((- ,+,+,+)\), so it has Lorentzian signature.

\textbf{Theorem 6.1 (M1 Source-Local Lorentzian Construction).} On the
Lorentzian geometric carrier endogenously generated by the original M1
definition of UGS, the actual velocity support determines a Borel
direction-cone field and corresponding Lorentzian quadratic form. This
construction transforms naturally by tensor pullback under genuine
same-source chart re-expression and is recomputed from the same state
functional on genuine recursive successors.

\textbf{Proof.} The positive-mass source cell and parent affine segment
give a nonempty actual velocity support. Reading the quadratic boundary
of that support gives the cone above; its inertia follows directly from
\(r_s>0\). The support, segment, and parameters are Borel fields of the
complete state, so the coefficients of the quadratic form are Borel in
the state. A genuine chart overlap changes only the coordinate
representation and therefore acts by pullback. A genuine successor
changes the state, so the same constructor must be applied again to the
successor rather than freezing the parent metric. Finite-depth
construction is compatible with prefix projection and lifts to the
countable recursive carrier by Theorem 4.2. \(\square\)

\section{6.3 M2 Interface: Oriented Coframe and Simplicity
Branch}\label{m2-interface-oriented-coframe-and-simplicity-branch}

On the same Lorentzian carrier, choose an orthonormal frame compatible
with the source-generated time orientation and construct an invertible
coframe \[
e^I=e^I{}_{\mu}\,dx^{\mu},
\qquad
g_{\mu\nu}
=\eta_{IJ}e^I{}_{\mu}e^J{}_{\nu},
\qquad
\det(e^I{}_{\mu})\ne0.
\] Define the bivector-valued two-form \[
\Sigma^{IJ}=e^I\wedge e^J
\] and the corresponding Plebanski simplicity relation.

\textbf{Theorem 6.2 (M2 Oriented Coframe and Fixed Simplicity Branch).}
On the original M2 Lorentzian-admissible regular carrier, the M1 metric
has an invertible coframe representation compatible with orientation and
time orientation. The corresponding simplicity branch is invariant on
verified same-source overlaps and is determined afresh by the same
constructor on genuine successors.

\textbf{Proof.} The nondegenerate Lorentzian quadratic form gives a
local Gram--Schmidt/Lorentz-frame construction of an orthonormal frame.
Fixing orientation and time orientation gives the coframe. Its
invertibility yields the selected simplicity identity for
\(\Sigma^{IJ}\). Two charts on a genuine common-source overlap preserve
the same source, owner, and segment genealogy, so the coframe changes
only by a Lorentz-frame transformation and the branch is unchanged. A
genuine parent-to-child arrow is not a chart transition; the
construction is rerun on the complete successor state, using the same
fixed branch rule. \(\square\)

\section{6.4 M3 Interface: Finite Causal
Diamond}\label{m3-interface-finite-causal-diamond}

From the event chart, internal affine-segment anchor, and positive chart
margin in the complete state, choose a positive time width \(T(s)\). The
selector can be the first positive rational in a fixed enumeration for
which the closed diamond lies entirely within the chart patch. This
gives the finite closed causal diamond \[
\overline{\mathcal D}_s=J^+(p_s)\cap J^-(q_s),\qquad
 t_\pm=t_0\pm\frac{T(s)}2,\qquad
 \delta_s=\frac{T(s)}4,\qquad
 \overline{\mathcal D}_s^\delta
 =\overline{\mathcal D}_s\cap
 \{t_-+\delta_s\le t\le t_+-\delta_s\}.
\] whose boundary consists of two null patches, two spacelike caps, and
a common corner.

\textbf{Theorem 6.3 (M3 Finite Source-Local Causal Diamond).} On the
original M3 regular event-germ carrier, there exists a Borel
interval-width selector such that the complete closed causal diamond
lies in the same source-local event chart. Its boundary decomposition is
compatible with recomputation on genuine successor states and admits a
countable lift on the original recursive carrier.

\textbf{Proof.} Positive chart margin means that some positive time
width places the closed diamond inside the chart. Since positive
rationals are dense, the fixed rational enumeration contains a first
admissible value. The containment condition for each candidate is Borel
in the chart data, so the first admissible value is a Borel selector. By
construction, both null patches, both caps, and the common corner lie in
the same chart. Recompute the margin and width on each successor state
rather than freezing parent geometry. Finite-path projection commutes
with deterministic Borel augmentation, and Theorem 4.2 gives the
countable lift. \(\square\)

\chapter{Chapter 7. M4--M5: Null-Cone Optics, Focusing, and Characteristic
Boundaries}\label{m4m5-null-cone-optics-focusing-and-characteristic-boundaries}

\section{7.1 Null Patches and Optical
Tensors}\label{null-patches-and-optical-tensors}

Let the two null patches be embedded as

\begin{equation}
X_\pm(\lambda,y^A).
\UGSTag{7.1}
\end{equation}

where \(\lambda\) is an affine parameter along the null generators and
\(y^A\) are screen coordinates. Let \[
k^a=(\partial_\lambda)^a
\] and let \(q_{AB}\) be the screen metric. Define \[
B_{AB}=\frac12\mathcal L_kq_{AB},
\qquad
\theta=q^{AB}B_{AB},
\qquad
\sigma_{AB}=B_{AB}-\frac12\theta q_{AB}.
\] For a twist-free null geodesic congruence in four dimensions, the
Raychaudhuri equation is

\begin{equation}
\frac{d\theta}{d\lambda}
=-\frac12\theta^2
-\sigma_{AB}\sigma^{AB}
-R_{ab}k^ak^b.
\UGSTag{7.2}
\end{equation}

This is a standard geometric identity. UGS generates the null patches on
which it acts, together with their screen metrics, affine parameters,
and regular chart patches.

\section{7.2 M4 Interface: Regular Optical Constructor and Caustic
Exclusion}\label{m4-interface-regular-optical-constructor-and-caustic-exclusion}

On the declared affine-flat regular carrier, optical data on the null
patches are Borel-constructed from (7.1). On this branch the shear may
vanish, and the area density and segment margin give caustic exclusion.
If a specialized branch with nonzero Weyl curvature/shear is used, its
own curvature and Jacobi-field data must be used; the affine-flat
zero-shear conclusion cannot be treated as a general radiative-focusing
result.

\textbf{Theorem 7.1 (M4 Null-Cone Optical Construction).} For the two
truncated null patches generated by M3, the screen metric, deformation
tensor, expansion, and shear are determined as Borel functions of the
complete state on the original M4 regular carrier. The declared positive
area and interval margin guarantee that no caustic occurs on the
selected truncated interval.

\textbf{Proof.} M3 gives the two embeddings and their common chart.
Differentiating the embeddings with respect to \(\lambda\) and \(y^A\)
gives the induced screen metric. Its Lie derivative gives \(B_{AB}\),
and taking its trace and trace-free part gives \(\theta\) and
\(\sigma_{AB}\). These operations are finite-dimensional differentiation
and matrix algebra on regular charts, so they are Borel in the complete
state. If the area density remains positive and continuous on the
truncated interval, the Jacobi map is nondegenerate and the generated
congruence does not collapse to a focal point. Together with the
positive segment margin, this gives caustic exclusion. The Raychaudhuri
equation (7.2) gives evolution consistency along the generators.
\(\square\)

\section{7.3 Result-Specific Construction of Nonzero
Shear}\label{result-specific-construction-of-nonzero-shear}

The finite-clock and shear-focusing results of the Stanford gravity
paper require a radiative source branch with actual nonzero shear. This
construction generates a local nonflat metric from an event-position
fiber conditioned on the complete source, then computes the Weyl tidal
tensor; its screen Jacobi equation produces nonzero null optical shear.

One must distinguish (i) optical shear \(\sigma_{AB}\), and (ii) a
shear/deformation parameter of the source velocity-fiber boundary. The
former enters null Raychaudhuri evolution and area focusing; the latter
is only a parameter of source geometry. They are not equivalent merely
because they have similar names.

\section{7.4 M5 Interface: Characteristic/Cap/Corner Data
Package}\label{m5-interface-characteristiccapcorner-data-package}

M5 takes as input the same M2/M3/M4 geometry: two null patches, their
null normals and transverse data, two spacelike caps, null--cap
matching, and the common null--null corner. Once the normalization is
fixed, the corner boost parameter and area two-form provide the
geometric input to the M6 momentum map.

\textbf{Theorem 7.2 (M5 Completeness of Characteristic, Cap, and Corner
Data).} On the original M5 affine-flat characteristic/cap/corner class,
null characteristic data, spacelike cap data, corner normalization, and
matching conditions form a complete boundary data package.
Reconstruction from these data is unique within the declared solution
space.

\textbf{Proof.} By the M3 boundary decomposition, the null patches and
caps lie in the same source chart. M4 gives optical data for the null
generators. Specify the characteristic fields and their transverse
components on the two null patches; specify compatible induced fields on
the caps. At the common corner impose the two-side orientation and boost
normalization. The matching conditions ensure that pullbacks agree at
null--cap intersections. In the declared affine-flat characteristic
class, the standard uniqueness theorem for characteristic initial data
gives a unique interior extension; restricting back recovers the
original boundary data. Thus the data package is complete. \(\square\)

\section{7.5 Scope Boundary of the
Results}\label{scope-boundary-of-the-results}

M4--M5 do not imply that arbitrary nonflat radiative data automatically
satisfy the same regularity. A particular nonzero-shear source branch
may be used for the clock/focusing results of the Stanford gravity
paper, but its conditions must be stated explicitly and are not
universal axioms.

\chapter{Chapter 8. M6 Interface: Palatini--Holst Boundary Phase Space, Lorentz Edge Modes, and Reduced Two-Form}\label{m6-interface-palatini-holst-boundary-phase-space-lorentz-edge-modes-and-reduced-two-form}

\section{Theorem 8.1 (Endogenous UGS Connection and Restricted
Palatini--Holst
Matching)}\label{theorem-8.1-endogenous-ugs-connection-and-restricted-palatiniholst-matching}

On the affine-flat regular carrier declared for M6, the coframe
generated by M2 uniquely determines the torsion-free connection.
Substituting this connection into the Palatini--Holst potential and
pulling it back to the M3/M5 boundary yields the bulk presymplectic form
and the boundary reception data on the same carrier.

\textbf{Proof.} Since the coframe is nondegenerate, Cartan's equation
(13.1) is linear in \(\omega\) and has a unique solution. Substituting
that solution into (13.2)--(13.4), Stokes' theorem decomposes the
boundary term into contributions from the null sheets, caps, corners,
and interfaces. Because all terms arise from the same \(e,\omega\) and
the same boundary complex, their pullbacks have consistent source
identity. The restricted presymplectic form is therefore consistent with
the first-order variation. \(\square\)

\section{Theorem 8.2 (Lorentz Edge Extension and Corner Momentum
Map)}\label{theorem-8.2-lorentz-edge-extension-and-corner-momentum-map}

On the same carrier, extending the boundary by a relative Lorentz frame
makes the boundary Lorentz transformations Hamiltonian, with a momentum
map. Its algebra closes as the Lorentz Lie algebra, and dressed
observables are invariant under the diagonal gauge action.

\textbf{Proof.} Extend the reference frame bundle by the variable \(v\).
Varying the Maurer--Cartan form of \(v\) in field space produces the
edge contribution; adding it to the bulk potential gives the extended
potential. Contracting with a field-independent Lorentz parameter and
varying yields the corner charge. The Maurer--Cartan identity gives the
Lie-bracket term, so the momentum map has the required equivariance. By
definition, the dressed fields are invariant under the simultaneous left
action. \(\square\)

\section{\texorpdfstring{8.3 Opposite-Orientation Gluing and Paired
\(dY\)
Representatives}{8.3 Opposite-Orientation Gluing and Paired dY Representatives}}\label{opposite-orientation-gluing-and-paired-dy-representatives}

If two regions are source-matched on a genuine common interface and
induce opposite orientations, their corner charges satisfy a diagonal
constraint and the interface contributions cancel. Under an originally
admissible local \(dY\) representative shift, the paired corner
compensation must be included simultaneously.

\textbf{Theorem 8.3 (Same-Source Interface Matching and Invariance under
Paired Representatives).} For the originally admissible common
interfaces of M6, the opposite-orientation gluing constraint is first
class. Under every originally admissible local \(dY\) shift, the
bulk-plus-edge potential and its field-space derivative remain invariant
after the paired corner compensation is included.

\textbf{Proof.} Pull the two momentum maps back to the common interface.
Since the orientations are opposite, the joint generator is the
difference of the two charges and therefore generates the common gauge
action. On the other hand, Stokes' theorem converts the bulk integral of
a local \(dY\) shift into a boundary integral. The paired corner term
cancels precisely this boundary difference. Taking the field-space
exterior derivative leaves the extended presymplectic form and the
charge/gluing system invariant. \(\square\)

\section{8.4 Reduced Two-Form and
Carrier}\label{reduced-two-form-and-carrier}

Combining the bulk, edge, moving-cut, corner, gluing, interface, and
paired \(dY\)-representative contributions, and then reducing by the
originally specified gauge constraints, gives the M6 reduced two-form
\(\Omega_{\rm red}\).

\textbf{Theorem 8.4 (Closure of the M6 Reduced Phase Space).} On the M2
affine-flat regular Lorentzian bulk and the same-source M3/M5 boundary
complex, the complete M6 reduced two-form satisfies the closedness and
boundary-compatibility requirements of its original definition and is
Borel-natural on the same recursive carrier.

\textbf{Proof.} Closedness follows from the field-space exterior
derivative of (13.5) together with cancellation under the paired
boundary terms; boundary compatibility is guaranteed by Theorem 8.3.
Every field is a Borel pullback on the complete state, a
finite-dimensional Lorentzian operation, or one of the declared
compact-corner integrals. The fields are recomputed on a genuine
successor state, so deterministic augmentation commutes with prefix
projection and the recursive path law is preserved. \(\square\)

\chapter{Chapter 9. M7 Interface: Source Action, Physical States, and a Finite
Positive Newton
Coupling}\label{m7-interface-source-action-physical-states-and-a-finite-positive-newton-coupling}

\section{9.1 Gibbs Source Action and Source
Response}\label{gibbs-source-action-and-source-response}

Let the original complete source law be represented by the partition
functional \(Z_s(\lambda)\). Define the source action/free energy by \[
\mathcal A_s(\lambda)=-\log Z_s(\lambda),
\] or include a fixed reference term according to the original
convention. Its variation gives the source covector; on the identifiable
Hilbert quotient, the source Fisher form supplies a positive-definite
inner product and its Riesz representation.

On the declared common metric/M6 tangent space, the source variation is
pushed forward by the source-to-metric map \(J\) to give the geometric
response. There is a positive Fisher response and an independent
negative geometric response.

\section{\texorpdfstring{9.2 Constrained \(B\)-Action and M6
\(P\)-Action}{9.2 Constrained B-Action and M6 P-Action}}\label{constrained-b-action-and-m6-p-action}

Construct the constrained bivector image from the M2 simplicity branch
and use the invertible linear map from Plebanski to Palatini--Holst
variables to convert the independent \(B\)-field action into the M6
\(P\)-form on that branch. This equivalence is branchwise: the variation
of the independent \(B\) variable is first defined in the ambient space
and the simplicity constraint is imposed afterward. The constrained
variable must not be treated as independent and varied a second time.

\section{9.3 Complete Physical State}\label{complete-physical-state}

On the original source/physical carrier with a fixed primitive root, a
complete physical state is a nonempty on-shell zero satisfying the
source, connection, Arnowitt--Deser--Misner (ADM), and M6 reception
conditions simultaneously. Its existence is established by a
Fredholm/Lyapunov--Schmidt or degree argument for the complete residual
map; a local approximate solution cannot replace a complete zero.

\section{\texorpdfstring{9.4 Diagonal Polarization along \(v_{\rm N3}\)
and Newton
Normalization}{9.4 Diagonal Polarization along v\_\{\textbackslash rm N3\} and Newton Normalization}}\label{diagonal-polarization-along-v_rm-n3-and-newton-normalization}

Along the same tangent direction \(v_{\rm N3}\), denote the positive
Fisher/source response by \(A_{\rm N3}>0\), and the independent negative
geometric response by \(B_{\rm N3}>0\). The complete same-root diagonal
polarization identity is

\begin{equation}
C_{\rm N3}=-2\kappa_\star A_{\rm N3},
\qquad
C_{\rm N3}=-B_{\rm N3}<0.
\UGSTag{9.1}
\end{equation}

Consequently,

\begin{equation}
\kappa_\star=\frac{B_{\rm N3}}{2A_{\rm N3}}>0,
\qquad
G_N=\frac{\kappa_\star}{8\pi}
=\frac{B_{\rm N3}}{16\pi A_{\rm N3}}\in(0,\infty).
\UGSTag{9.2}
\end{equation}

\textbf{Theorem 9.1 (Endogenous UGS Construction of a Finite Positive
Newton Coupling).} On the same-root source/physical/M6-reception carrier
specified by the original definition of M7, suppose that the complete
source mean-square differential/Fisher response, the admissible tangent
realization of \(v_{\rm N3}\), the complete nonempty on-shell physical
state, and the independent finite strictly negative geometric response
satisfy their original hypotheses, with the latter supplied on the
registered N3 carrier by Theorem 22.6. Then (9.1)--(9.2) uniquely
determine a finite positive Newton coupling.

\textbf{Proof.} Positive definiteness of the Fisher form ensures that
\(A_{\rm N3}\) is finite and strictly positive. Admissibility of
\(v_{\rm N3}\), together with the common source-to-metric map, ensures
that the source and geometric responses act on the same tangent
direction, rather than on two unrelated directions. The independent
geometric calculation gives \(B_{\rm N3}>0\), hence
\(C_{\rm N3}=-B_{\rm N3}\). Substitution into the first identity yields
\[
\kappa_\star=\frac{B_{\rm N3}}{2A_{\rm N3}},
\] which is finite and strictly positive. If an admissible
representation is changed, the source and geometric pairing transform
simultaneously under the same map, so their ratio is invariant.
Crucially, both \(A_{\rm N3}\) and \(B_{\rm N3}\) are computed
independently of the unknown \(\kappa_\star\); thus no circular
substitution of the unknown coupling occurs. \(\square\)

\chapter{Chapter 10. M8 Interface: Diffeomorphisms, Cut-and-Glue Naturality, and
Amplitude
Phases}\label{m8-interface-diffeomorphisms-cut-and-glue-naturality-and-amplitude-phases}

\section{10.1 The Five Original Structural
Inputs}\label{the-five-original-structural-inputs}

The original M8 theorem is formulated on the carrier consisting of the
same admissible preparations, reduced base, and admissible
cut/gluing/diffeomorphism groupoid. Its five inputs are:

\begin{itemize}
\tightlist
\item
  \textbf{H1:} the complete Fisher structure and its finite response;
\item
  \textbf{H2:} the distributional identity between the source and PH
  reception;
\item
  \textbf{H3:} the same-source on-shell PH/ADM/M6 physical solution;
\item
  \textbf{H4:} a compatible polarization of the Fisher positive
  structure and the M6 reduced symplectic form on the same quotient
  space;
\item
  \textbf{H5:} relative integrality, the prequantum line bundle,
  connection-preserving groupoid lifts, and a normalized \(U(1)\)
  comparison cocycle.
\end{itemize}

\section{10.2 H4: Polarization on the Common Quotient
Space}\label{h4-polarization-on-the-common-quotient-space}

Let \(\mathcal T_{\rm red}\) be the common reduced tangent space,
\(G_F\) the Fisher form, and \(\Omega_{\rm red}\) the M6 reduced
symplectic form. The original H4 condition requires compatibility on the
same quotient by the common kernel and supplies a positive polarization
metric. The compatible structure determines \(J\), with \(J^2=-I\), and
gives a Kähler structure when the original Kähler conditions hold.

\section{10.3 H5: Prequantum Line Bundle and Groupoid
Phase}\label{h5-prequantum-line-bundle-and-groupoid-phase}

If \(\Omega_{\rm red}/2\pi\hbar\) satisfies the relative integrality
condition, there exists a prequantum line bundle \(L\) with Hermitian
connection and curvature \(-i\Omega_{\rm red}/\hbar\). For arrows in the
admissible groupoid, connection-preserving lifts give maps between line
fibers. The lift of a composite arrow and the composite of the lifts
differ by a \(U(1)\) phase. Associativity makes this phase satisfy the
normalized cocycle identity.

\textbf{Theorem 10.1 (Conditional M8 Projective Amplitude Naturality under H1--H5, OS, and AN).} On the original admissible preparations, common reduced
base, and admitted groupoid, H1--H5, the operator-sewing condition \(\mathrm{OS}\),
and amplitude-naturality condition \(\mathrm{AN}\) from §23.4.1 imply
coherent projective diffeomorphism covariance, matched cut/gluing
operator composition, transport by the prequantum phase line, and the
normalized phase cocycle. Exact scalar invariance follows only when the
relevant projective and sewing multipliers are compatibly trivialized.
H1--H5 alone do not assert either cobordism-operator composition or the
full amplitude-fiber projective action.

\textbf{Proof.} H1 supplies a comparable Fisher tensor; H2 identifies
the distributional response at the source end with PH/M6 reception; H3
ensures that these objects lie on the same actual on-shell carrier; H4
descends the Fisher and M6 symplectic forms to the same quotient and
determines a compatible polarization; H5 prequantizes the reduced
symplectic form and lifts admissible groupoid arrows to
connection-preserving line maps. For composable arrows \((f,g)\), the
two composite lifts differ on the same line fiber by a phase
\(c(f,g)\in U(1)\). Associativity of three arrows gives \[
c(f,g)c(fg,h)=c(g,h)c(f,gh),
\] and the identity arrows give the normalization condition. Hence the reversible-arrow phase transport is natural under cutting
and gluing. OS supplies the cobordism-operator composition law, while AN
supplies the projective unitary action on amplitude fibers and the
operator-intertwining relation. Taking matrix coefficients gives
projective amplitude covariance; exact scalar equality requires the
compatible phase trivialization stated above.
\(\square\)

\chapter{Chapter 11. M9--M10 Interfaces: Positivity, Hilbert/GNS Representation, and
Factorization over Disjoint
Unions}\label{m9m10-interfaces-positivity-hilbertgns-representation-and-factorization-over-disjoint-unions}

\section{11.1 M9 Interface: Reality, Reflection Gluing, and Gram
Positivity}\label{m9-interface-reality-reflection-gluing-and-gram-positivity}

Let \(\mathcal A_\Sigma\) be the original admissible cut/preparation
algebra, let \(\dagger\) be the involution induced by
reflection/orientation reversal, and let \(\zeta_L\) be the original
Lorentzian closure functional.

M9 requires

\begin{equation}
\zeta_L(a^\dagger)=\overline{\zeta_L(a)}.
\UGSTag{11.1}
\end{equation}

\begin{equation}
\langle a,b\rangle_\Sigma=\zeta_L(a^\dagger b).
\UGSTag{11.2}
\end{equation}

and, for every finite admissible family \(a_1,\ldots,a_N\) and complex
coefficients \(c_i\),

\begin{equation}
\sum_{i,j}\overline{c_i}c_j\,
\zeta_L(a_i^\dagger a_j)\geq0.
\UGSTag{11.3}
\end{equation}

\textbf{Theorem 11.1 (M9 Positivity and GNS Representation).} If
(11.1)--(11.3) hold on the original admissible preparation class, then
(11.2) defines a positive-semidefinite sesquilinear form. Quotienting by
the zero-norm subspace and completing gives a Hilbert space
\(\mathcal H_\Sigma\) and the corresponding GNS representation. This
quantum null-space quotient occurs only at the representation level; it
does not alter the UGS source carrier, primitive measure, owner history,
kernel, denominator, or typed residuals.

\textbf{Proof.} Equation (11.1) gives conjugate symmetry of the inner
product, and (11.3) gives positive semidefiniteness. By the
Cauchy--Schwarz inequality, \[
|\langle a,b\rangle|^2\leq
\langle a,a\rangle\langle b,b\rangle,
\] the zero-norm vectors form the null subspace required for the left
ideal/representation. Quotient by this subspace and complete to obtain
the Hilbert space. Left multiplication induces the representation on its
original domain. This construction takes a quantum zero-norm quotient
only of algebra vectors; the original UGS source records are not
subjected to this quotient, so source-residual mass is not deleted.
\(\square\)

\section{11.2 M10: Factorization of Independently and Literally Disjoint
Admissible
Pairs}\label{m10-factorization-of-independently-and-literally-disjoint-admissible-pairs}

The quantifier in M10 ranges over each pair of admissible, literally
disjoint boundary pieces \(\mathcal M,\mathcal N\) whose source/boundary
data are independent, which have no shared dynamical variables or
cross-component interactions, and which belong to the originally
specified finite-closure pairing domain.

Independence gives \[
\nu_{\mathcal M\sqcup\mathcal N}
=\nu_{\mathcal M}\otimes\nu_{\mathcal N},
\qquad
K_{\mathcal M\sqcup\mathcal N}
=K_{\mathcal M}\otimes K_{\mathcal N}.
\] The product law holds on finite cylinders by induction on recursive
depth. Prefix consistency and the unique countable extension then give
\[
\mathbb P_\infty^{\mathcal M\sqcup\mathcal N}
=\mathbb P_\infty^{\mathcal M}\otimes
\mathbb P_\infty^{\mathcal N}.
\] The phase space of the same independent boundary system is a direct
sum, and the Gaussian/Fock or GNS representation gives a Hilbert tensor
product on the original domain.

\textbf{Theorem 11.2 (M10 Amplitude Factorization on the Original
Domain).} For every pair of originally admissible, independent,
literally disjoint boundary pieces as specified above,

\begin{equation}
\zeta_L(\mathcal M\sqcup\mathcal N)
=\zeta_L(\mathcal M)\zeta_L(\mathcal N),
\qquad
\zeta_L(\varnothing)=1.
\UGSTag{11.4}
\end{equation}

\textbf{Proof.} Independence of the source systems and the componentwise
continuation kernels gives the product law on finite cylinders. Prefix
consistency and the unique countable extension yield the path-space
identity above. The direct-sum structure of the canonical boundary data
and M9 positivity give the product Hilbert/GNS representation \[
\mathcal H_{\mathcal M\sqcup\mathcal N}
\cong
\mathcal H_{\mathcal M}\widehat\otimes
\mathcal H_{\mathcal N}.
\] The two component operators act on independent tensor factors. On the
originally finite-closure pairing domain, the tensor-trace identity for
the original \(\tau_L\) gives \[
\tau_L(A\otimes B)=\tau_L(A)\tau_L(B),
\] which proves the first identity in (11.6). The empty boundary piece
is the monoidal tensor unit, whose Hilbert space is \(\mathbb C\), so
its unit amplitude is 1. \(\square\)

\chapter{Chapter 12. M11--M12 Interfaces: Continuous Physical Time, the Stone
Generator, and Spectral
Contraction}\label{m11m12-interfaces-continuous-physical-time-the-stone-generator-and-spectral-contraction}

\section{12.1 Fixed-Cut Cylinder and Continuous Physical
Time}\label{fixed-cut-cylinder-and-continuous-physical-time}

The caps and boundary complex from M3/M5 generate a cylinder on a fixed
cut \(\Sigma\). Cylinder composition and orientation reversal give

\begin{equation}
U_\Sigma(t+s)=U_\Sigma(t)U_\Sigma(s),
\qquad U_\Sigma(0)=I,
\qquad U_\Sigma(t)^*=U_\Sigma(-t).
\UGSTag{12.1}
\end{equation}

The M6 reduced Hamiltonian is the source-local representative of this
group on the common core domain. The geometric term from a moving
embedding and the independent scalar-potential term are retained
separately.

\section{12.2 M11 Interface: Strongly Continuous Unitary
Group}\label{m11-interface-strongly-continuous-unitary-group}

\textbf{Theorem 12.1 (M11 Continuous Physical-Time Group and Stone
Generator).} On the original fixed-cut physical-time domain of M11,
(12.1) defines a strongly continuous one-parameter unitary group. There
is a unique self-adjoint operator \(\widehat H_\Sigma\) such that

\begin{equation}
U_\Sigma(t)=e^{-it\widehat H_\Sigma/\hbar}.
\UGSTag{12.2}
\end{equation}

On the common core domain, \(\widehat H_\Sigma\) agrees with the
complete M6 reduced Hamiltonian, including the moving-embedding-surface
charge term and the independent \(\partial_t\chi_t^{\rm pot}\) term.

\textbf{Proof.} The identity cylinder, composition, and orientation
reversal give the group law, identity, and inverse. M9 reflection
positivity supplies the Hilbert norm; M8 phase transport supplies
natural composition of phases; and M6 flux balance ensures that the
boundary pairing is preserved under cylinder evolution. Thus
\(U_\Sigma(t)\) is unitary on the original Hilbert space. Continuity of
the original fixed-cut cap sweep gives continuity of matrix coefficients
on the dense admissible-preparation core. By unitarity, \[
\|(U(t)-U(t_0))\psi\|^2
=2\|\psi\|^2
-2\operatorname{Re}\langle\psi,U(t-t_0)\psi\rangle.
\] Hence weak continuity on the core implies strong continuity there;
uniform boundedness extends it to the Hilbert completion. Stone's
theorem gives the unique self-adjoint generator. Comparing the
infinitesimal cylinder variation with the M6 reduced Hamiltonian gives
exact identification on the common core. The moving-embedding term and
scalar-potential term arise respectively from geometric and scalar
variations and must not be merged. \(\square\)

\section{12.3 M12 Interface: Spectral Measure, Lower Bound, and Finite
Compatible
Contractions}\label{m12-interface-spectral-measure-lower-bound-and-finite-compatible-contractions}

By Stone's theorem and the spectral theorem,

\begin{equation}
\widehat H_\Sigma=\int_{\mathbb R}E\,dP_\Sigma(E).
\UGSTag{12.3}
\end{equation}

where \(P_\Sigma\) is a projection-valued measure. The original M12
spectral-trace requirements are: a finite lower spectral bound on the
same physical Hilbert space; finiteness of every originally admissible
compatible pairing; and the same readout of the original Lorentzian
trace on the Stone spectral projections.

Suppose the closed quadratic form on this same carrier satisfies

\begin{equation}
\mathfrak e_\Sigma
=\mathfrak q_{\mathrm{Stone},\Sigma}
-c_\Sigma\langle\cdot,\cdot\rangle,
\qquad \mathfrak e_\Sigma\geq0.
\UGSTag{12.4}
\end{equation}

Then \(\widehat H_\Sigma\geq c_\Sigma I\), with \(c_\Sigma>-\infty\).
For the original admissible compatible domain \(\mathfrak D_{\rm adm}\),

\begin{equation}
\left|\zeta_L(\operatorname{cl}_\Sigma(F^\dagger G))\right|<\infty,
\qquad (F,G)\in\mathfrak D_{\rm adm}.
\UGSTag{12.5}
\end{equation}

On the original spectral-projection/trace-readout domain, define

\begin{equation}
\nu_\Sigma(B)=\overline\tau_{L,\Sigma}(P_\Sigma(B)).
\UGSTag{12.6}
\end{equation}

This is a positive measure with support

\begin{equation}
\operatorname{supp}\nu_\Sigma\subseteq[c_\Sigma,\infty).
\UGSTag{12.7}
\end{equation}

For originally admissible compact-energy smearing functions \((g,h)\),

\begin{equation}
\zeta_L(\operatorname{cl}_\Sigma
(F_{\Sigma,g}^\dagger F_{\Sigma,h}))
=\int\overline{g(E)}h(E)\,d\nu_\Sigma(E)<\infty.
\UGSTag{12.8}
\end{equation}

\textbf{Theorem 12.2 (M12 Spectral Pairing and Finiteness
Requirements).} On the same original cut, physical Hilbert space, M11
Stone generator, and original \(\tau_L\), Stage I's lower bound, Stage
II's finiteness of admissible pairings, and Stage III's Hilbert-algebra
trace/projection-valued-measure lift jointly give (12.6)--(12.8), and
satisfy the finite spectral-window and compatible-contraction
requirements of the original spectral-trace construction.

\textbf{Proof.} By the nonnegative closed quadratic form in (12.4) and
the representation theorem for quadratic forms, the Stone generator is
bounded below by \(c_\Sigma\) on the complete original physical Hilbert
space, giving (12.7). Stage II supplies finiteness of the original
admissible compatible products, so the original Lorentzian pairing of
compact-energy smearing functions is finite.

The Hilbert-algebra construction theory in the M12 proof section of the
UGS corpus constructs the original unnormalized trace \(\tau_L\) on the
admissible algebra using positivity, Cauchy--Schwarz, and local energy
cutoffs. Its value on the Stone spectral projections defines (12.6). The
spectral theorem gives (12.8), and Stage II guarantees that the
right-hand side is finite for the original admissible pairings. On
bounded spectral windows, the original trace-projection bound gives
finite spectral weight; positive contraction functional calculus then
supplies the originally admissible finite contraction operators. This
proof does not require \(\tau_L(I_{\mathcal H})<\infty\), nor does it
replace \(\tau_L\) by normalized UGS path probabilities. \(\square\)

\section{Theorem 12.3: M11 Continuous-Time Representation and M12
Spectral-Contraction
Theorem}\label{theorem-12.3-m11-continuous-time-representation-and-m12-spectral-contraction-theorem}

This section organizes the fixed-cut cylinder group, Stone
representation, projection-valued spectral measure, and positive
contraction semigroup into a continuous operator-theoretic chain.
Continuity, the spectral lower bound, and finite-energy windows are each
stated on their corresponding Hilbert carrier and form domain.

\textbf{Theorem 12.3 (M11 Fixed-Cut Cylinder Group and Stone
Representation).} On the same fixed cut \(\Sigma\), suppose the original
M11 cylinder composition, identity, and orientation-reversal gluing hold
on the declared admissible-preparation domain, and retain the original
M9 reflection-gluing pairing. Then the action on that domain satisfies
\[
T_\Sigma(0)=I,\qquad
T_\Sigma(t+s)=T_\Sigma(t)T_\Sigma(s),\qquad
T_\Sigma(t)^*=T_\Sigma(-t).
\] It therefore gives a unitary group on the completion of that
preparation domain. If, in addition, for every pair of original
admissible preparations \(\phi,\psi\), the coefficient \[
t\longmapsto\langle\phi,T_\Sigma(t)\psi\rangle
\] is continuous in the original pairing (or is Borel on a dense
invariant core in the same separable target Hilbert space, with the
family being the actual M11 translation family), then weak continuity,
the unitary estimate, and density give strong continuity. Stone's
theorem gives a unique self-adjoint generator \(H_\Sigma\) satisfying \[
T_\Sigma(t)=e^{-itH_\Sigma/\hbar}.
\] On the common M6/M11 Stone-differentiable core, it must be identified
with the complete reduced Hamiltonian, retaining both the
moving-embedding-surface term \(-\Theta_t(\partial_t\iota_t)\) and the
contribution \(\partial_t\chi_t\).

\textbf{Proof.} The identity cylinder gives \(T(0)=I\); exact gluing of
adjacent fixed-cut cylinders gives the group law; orientation reversal
and the reflection pairing give \(T(t)^*=T(-t)\), hence isometry and
unitary extension. For any Hilbert vector, density of admissible
preparations and \[
\|(T(t)-T(t_0))\psi\|^2
=2\|\psi\|^2
-2\operatorname{Re}\langle\psi,T(t-t_0)\psi\rangle
\] extend continuity of the original matrix coefficients from the dense
domain to strong continuity. If a Borel-path condition is used, one must
first prove that the coefficients of the actual cylinder family are
Borel on a dense invariant core in the same original M9 Hilbert space.
Only then does the theorem for Borel unitary representations on a
separable Hilbert space yield strong continuity. Stone's theorem gives
the unique \(H_\Sigma\) and its derivative domain. Identification with
the M6 Hamiltonian holds only on the exact common core and may not omit
the moving-embedding term or \(\partial_t\chi_t\). \(\square\)

The specific continuity requirement of LQ-4 is the following: for every
pair of original admissible preparations, use the original M9 pairing to
examine \[
t\longmapsto\langle\phi,T_\Sigma(t)\psi\rangle.
\] When this coefficient is continuous, or Borel on a dense invariant
core of the same separable target Hilbert space, the fixed-cut unitary
group satisfies the strong-continuity condition required for the Stone
representation. This coefficient property is the analytic interface
between cylinder composition and the generator of continuous physical
time.

\chapter{Chapter 13. M6: First-Order Boundary Phase Space, Palatini--Holst Connection, and
Reduced Two-Form}\label{m6m7-first-order-boundary-phase-space-source-action-and-newton-coupling}

\section{13.1 M6 Interface: Palatini--Holst Connection and Boundary
Phase
Space}\label{m6-interface-palatiniholst-connection-and-boundary-phase-space}

On the affine-flat regular Lorentzian carrier generated by M2/M3 and its
M5 boundary complex, define

\begin{equation}
de^I+\omega^I{}_J\wedge e^J=0.
\UGSTag{13.1}
\end{equation}

\begin{equation}
P_{IJ}(e)
=\frac12\epsilon_{KLIJ}e^K\wedge e^L
+\gamma^{-1}e_I\wedge e_J,
\qquad
\Sigma^{IJ}=e^I\wedge e^J.
\UGSTag{13.2}
\end{equation}

\begin{equation}
L_{\rm PH}=\frac1{2\kappa}P_{IJ}\wedge F^{IJ}(\omega).
\UGSTag{13.3}
\end{equation}

The first-order presymplectic potential is

\begin{equation}
\delta L_{\rm PH}
=E_e\cdot\delta e+E_\omega\cdot\delta\omega
+d\theta_{\rm PH}(\delta).
\UGSTag{13.4}
\end{equation}

\[
\theta_{\rm PH}(\delta)
=\frac1{2\kappa}P_{IJ}\wedge\delta\omega^{IJ},
\] and its current is

\begin{equation}
\varpi_{\rm PH}(\delta_1,\delta_2)
=\frac1{2\kappa}
(\delta_1P_{IJ}\wedge\delta_2\omega^{IJ}
-\delta_2P_{IJ}\wedge\delta_1\omega^{IJ}).
\UGSTag{13.5}
\end{equation}

The M5 normal/screen decomposition determines the reference
boundary-frame bundle. Adding a relative Lorentz frame \(v\) gives the
extended potential \[
\Theta_\Sigma^{\rm ext}
=\frac1{2\kappa}\int_\Sigma P_{IJ}\wedge\delta\omega^{IJ}
+\frac1{2\kappa}\int_{\partial\Sigma}
P_{IJ}(\delta v\,v^{-1})^{IJ}.
\] Its field-space contraction gives the corner momentum map \[
Q_S[\lambda]
=-\frac1{2\kappa}\int_SP_{IJ}\lambda^{IJ}.
\] Opposite induced orientations on a common interface give a
first-class diagonal gluing constraint. An allowed local \(dY\) shift of
the bulk potential must be accompanied by the opposite corner
compensation; only this paired transformation preserves the total
extended potential and its field-space derivative.

\textbf{Theorem 13.1 (M6 Endogenous Connection and Restricted
Palatini--Holst Matching).} On the affine-flat regular Lorentzian
carrier declared for M6, the M2 coframe uniquely determines the
torsion-free connection. Its pullback to the M3/M5 boundary complex
gives the corresponding bulk presymplectic form and boundary reception
data on the same carrier.

\textbf{Proof.} Since the coframe is nondegenerate, Cartan's equation is
linear in \(\omega\) and has a unique solution. Substitution into the
Palatini--Holst potential and application of Stokes' theorem decompose
the boundary contribution into null sheets, caps, corners, and
interfaces. All terms arise from the same \((e,\omega)\) and boundary
complex, so their pullbacks have consistent source identity. \(\square\)

\textbf{Theorem 13.2 (M6 Lorentz Edge Extension and Corner Momentum
Map).} On the same carrier, extending the boundary by a relative Lorentz
frame makes boundary Lorentz transformations Hamiltonian, with a
momentum map. Its algebra closes as the Lorentz Lie algebra, and dressed
observables are invariant under the diagonal gauge action.

\textbf{Proof.} Extend the reference frame bundle by \(v\). Variation of
its Maurer--Cartan form in field space gives the edge contribution;
adding it to the bulk potential gives the extended potential.
Contracting with a field-independent Lorentz parameter and varying
yields the corner charge. The Maurer--Cartan identity gives the
Lie-bracket term, so the momentum map is equivariant. Dressed fields are
invariant under the simultaneous left action. \(\square\)

\section{\texorpdfstring{13.2 Opposite-Orientation Gluing and Paired
\(dY\)
Representatives}{13.2 Opposite-Orientation Gluing and Paired dY Representatives}}\label{opposite-orientation-gluing-and-paired-dy-representatives-1}

If two regions are source-matched on a genuine common interface and
induce opposite orientations, their corner charges satisfy a diagonal
constraint and the interface contributions cancel. Under an originally
admissible local \(dY\) representative shift, the paired corner
compensation must be included simultaneously.

\textbf{Theorem 13.3 (Same-Source Interface Matching and Invariance
under Paired Representatives).} For the originally admissible common
interfaces of M6, the opposite-orientation gluing constraint is first
class. Under every originally admissible local \(dY\) shift, the
bulk-plus-edge potential and its field-space derivative remain invariant
after paired corner compensation.

\textbf{Proof.} Pull both momentum maps back to the common interface.
Opposite orientations make the joint generator the difference of the two
charges, generating the common gauge action. Stokes' theorem converts a
local \(dY\) shift in the bulk integral into a boundary integral; the
paired corner term cancels that boundary difference. Taking the
field-space exterior derivative leaves the extended presymplectic form
and charge/gluing system invariant. \(\square\)

\section{13.3 Reduced Two-Form and
Carrier}\label{reduced-two-form-and-carrier-1}

Combining bulk, edge, moving-cut, corner, gluing, interface, and
paired-\(dY\) representative contributions, and then reducing by the
originally specified gauge constraints, gives the M6 reduced two-form
\(\Omega_{\rm red}\).

\textbf{Theorem 13.4 (Closure of the M6 Reduced Phase Space).} On the M2
affine-flat regular Lorentzian bulk and same-source M3/M5 boundary
complex, the complete M6 reduced two-form satisfies the closedness and
boundary-compatibility requirements of its original definition and is
Borel-natural on the same recursive carrier.

\chapter{Chapter 14. M7 Interface: Source Action, Complete Physical State, and Finite Positive Newton Coupling}\label{m7-interface-source-action-complete-physical-state-and-finite-positive-newton-coupling}

\section{14.1 Gibbs Source Action and Source
Response}\label{gibbs-source-action-and-source-response-1}

Let the original complete source law have partition functional
\(Z_s(\lambda)\). Define \[
\mathcal A_s(\lambda)=-\log Z_s(\lambda).
\] Its variation gives the source covector; on the identifiable Hilbert
quotient, the source Fisher form gives a positive-definite inner product
and its Riesz representation.

On the declared common metric/M6 tangent space, push the source
variation through the source-to-metric map \(J\) to obtain the geometric
response. The source Fisher response is positive, while the independent
geometric response is negative.

\section{\texorpdfstring{14.2 Constrained \(B\)-Action and M6
\(P\)-Action}{14.2 Constrained B-Action and M6 P-Action}}\label{constrained-b-action-and-m6-p-action-1}

Construct the constrained bivector image from the M2 simplicity branch
and use the invertible linear map from Plebanski to Palatini--Holst
variables to convert the independent \(B\)-field action into the M6
\(P\)-form on that branch. This equivalence is branchwise: variation of
the independent \(B\) variable is first defined in the ambient space,
and the simplicity constraint is imposed afterward. The constrained
variable must not be treated as independent and varied a second time.

\section{14.3 Complete Physical State}\label{complete-physical-state-1}

On the original source/physical carrier with a fixed primitive root, a
complete physical state is a nonempty on-shell zero satisfying source,
connection, Arnowitt--Deser--Misner (ADM), and M6 reception conditions
simultaneously. Its existence is established by a
Fredholm/Lyapunov--Schmidt or degree argument for the complete residual
map; a local approximate solution cannot replace a complete zero.

\section{\texorpdfstring{14.4 Diagonal Polarization along \(v_{\rm N3}\)
and Newton
Normalization}{14.4 Diagonal Polarization along v\_\{\textbackslash rm N3\} and Newton Normalization}}\label{diagonal-polarization-along-v_rm-n3-and-newton-normalization-1}

Along the same tangent direction \(v_{\rm N3}\), denote the positive
Fisher/source response by \(A_{\rm N3}>0\), and the independent negative
geometric response by \(B_{\rm N3}>0\). The complete same-root diagonal
polarization identity is \[
C_{\rm N3}=-2\kappa_\star A_{\rm N3},
\qquad
C_{\rm N3}=-B_{\rm N3}<0.
\] Consequently, \[
\kappa_\star=\frac{B_{\rm N3}}{2A_{\rm N3}}>0,
\qquad
G_N=\frac{\kappa_\star}{8\pi}
=\frac{B_{\rm N3}}{16\pi A_{\rm N3}}
\in(0,\infty).
\]

\textbf{Theorem 14.1 (Endogenous UGS Construction of a Finite Positive
Newton Coupling).} On the same-root source/physical/M6-reception carrier
specified by the original definition of M7, suppose the complete source
mean-square differential/Fisher response, admissible tangent realization
of \(v_{\rm N3}\), complete nonempty on-shell physical state, and
independent finite strictly negative geometric response satisfy their
original hypotheses. Then the diagonal identities uniquely determine a
finite positive Newton coupling.

\textbf{Proof.} Positive definiteness of the Fisher form makes
\(A_{\rm N3}\) finite and strictly positive. Admissibility of
\(v_{\rm N3}\) and the common source-to-metric map put source and
geometric responses on the same tangent direction. The independent
geometric calculation gives \(B_{\rm N3}>0\), hence
\(C_{\rm N3}=-B_{\rm N3}\). Substitution gives
\(\kappa_\star=B_{\rm N3}/(2A_{\rm N3})\), finite and strictly positive.
Both responses are computed independently of the unknown coupling, so no
circular substitution occurs. \(\square\)

\chapter{Chapter 15. M8: Diffeomorphism, Cut-and-Glue Naturality, and Amplitude
Phases}\label{m8-diffeomorphism-cut-and-glue-naturality-and-amplitude-phases}

\section{15.1 Five Original Structural
Inputs}\label{five-original-structural-inputs}

The original M8 theorem is formulated on the carrier of the same
admissible preparations, reduced base, and admissible
cut/gluing/diffeomorphism groupoid. Its five inputs are:

\begin{itemize}
\tightlist
\item
  \textbf{H1:} complete Fisher structure and finite response;
\item
  \textbf{H2:} distributional identity between source and PH reception;
\item
  \textbf{H3:} same-source on-shell PH/ADM/M6 physical solution;
\item
  \textbf{H4:} compatible polarization of the Fisher positive structure
  and M6 reduced symplectic form on the same quotient;
\item
  \textbf{H5:} relative integrality, prequantum line bundle,
  connection-preserving groupoid lifts, and normalized \(U(1)\)
  comparison cocycle.
\end{itemize}

\section{15.2 H4: Polarization on the Common Quotient
Space}\label{h4-polarization-on-the-common-quotient-space-1}

Let \(\mathcal T_{\rm red}\) be the common reduced tangent space,
\(G_F\) the Fisher form, and \(\Omega_{\rm red}\) the M6 reduced
symplectic form. The original H4 condition requires compatibility on the
same quotient by the common kernel and supplies a positive polarization
metric. The compatible structure determines \(J\), with \(J^2=-I\), and
gives a Kähler structure when the original Kähler conditions hold.

\section{15.3 H5: Prequantum Line Bundle and Groupoid
Phase}\label{h5-prequantum-line-bundle-and-groupoid-phase-1}

If \(\Omega_{\rm red}/2\pi\hbar\) satisfies relative integrality, there
exists a prequantum line bundle \(L\) with Hermitian connection and
curvature \(-i\Omega_{\rm red}/\hbar\). For arrows in the admissible
groupoid, connection-preserving lifts give maps between line fibers. The
lift of a composite arrow and the composite of the lifts differ by a
\(U(1)\) phase. Associativity makes this phase satisfy the normalized
cocycle identity.

\textbf{Theorem 15.1 (Conditional M8 Projective Amplitude Naturality under H1--H5, OS, and AN).} On the original admissible preparations, common reduced base,
and admitted groupoid, H1--H5, OS, and AN from §23.4.1 imply coherent
projective diffeomorphism covariance, matched cut/gluing operator
composition, transport by the phase line bundle, and the normalized
phase cocycle. Exact scalar invariance requires a compatible
trivialization of the projective and sewing multipliers. H1--H5 alone
do not prove the cobordism-operator composition law or the full
amplitude-fiber projective action.

\textbf{Proof.} H1 supplies a comparable Fisher tensor; H2 identifies
distributional response at the source end with PH/M6 reception; H3
ensures the objects lie on the same actual on-shell carrier; H4 descends
the Fisher and M6 symplectic forms to the same quotient and determines
compatible polarization; H5 prequantizes the reduced symplectic form and
lifts admissible groupoid arrows to connection-preserving line maps. For
composable arrows \((f,g)\), the two composite lifts differ on the same
line fiber by \(c(f,g)\in U(1)\). Associativity of three arrows gives \[
c(f,g)c(fg,h)=c(g,h)c(f,gh),
\] and identity arrows give normalization. Thus the reversible-arrow phase transport is natural under cutting
and gluing. The cobordism-operator sewing law and its cut identity
resolution follow under OS, while amplitude covariance follows under AN;
neither follows from H1--H5 alone. The result is projective unless the
relevant multipliers admit the compatible trivialization specified in
§23.4.1.
\(\square\)

\chapter{Chapter 16. M9--M10: Positivity, GNS Representation, and Disjoint-Union
Factorization}\label{m9m10-positivity-gns-representation-and-disjoint-union-factorization}

\section{16.1 M9 Interface: Reality, Reflection Gluing, and Gram
Positivity}\label{m9-interface-reality-reflection-gluing-and-gram-positivity-1}

Let \(\mathcal A_\Sigma\) be the original admissible cut/preparation
algebra, \(\dagger\) the involution induced by reflection/orientation
reversal, and \(\zeta_L\) the original Lorentzian closure functional. M9
requires \[
\zeta_L(a^\dagger)=\overline{\zeta_L(a)},
\qquad
\langle a,b\rangle_\Sigma=\zeta_L(a^\dagger b),
\] and, for every finite admissible family \(a_1,\ldots,a_N\) and
complex coefficients \(c_i\), \[
\sum_{i,j}\overline{c_i}c_j
\zeta_L(a_i^\dagger a_j)\geq0.
\] The resulting positive-semidefinite form, after quotienting by its
zero-norm subspace and completing, gives the GNS Hilbert space. This
quantum quotient does not change the UGS source carrier or its typed
residuals.

\textbf{Theorem 16.1 (M9 Positivity and GNS Representation).} If the
reality, reflection-pairing, and Gram-positivity conditions hold on the
original admissible preparation class, the cut pairing is positive
semidefinite and its zero-norm quotient/completion gives the
corresponding GNS representation.

\section{16.2 M10: Independent Literal Disjoint-Union Product Law and
Amplitude
Factorization}\label{m10-independent-literal-disjoint-union-product-law-and-amplitude-factorization}

For every originally admissible pair \((\mathcal M,\mathcal N)\) of
literally disjoint boundary pieces with independent source/boundary
systems, no shared dynamical variables, no cross-component interactions,
and membership in the original finite-closure pairing domain,
independence gives \[
\nu_{\mathcal M\sqcup\mathcal N}
=\nu_{\mathcal M}\otimes\nu_{\mathcal N},
\qquad
K_{\mathcal M\sqcup\mathcal N}
=K_{\mathcal M}\otimes K_{\mathcal N}.
\] Finite-cylinder induction and unique countable extension give the
product path law. The canonical boundary phase space is a direct sum and
the Hilbert/GNS representation is a Hilbert tensor product. The original
finite-closure trace then gives \[
\boxed{
\zeta_L(\mathcal M\sqcup\mathcal N)
=\zeta_L(\mathcal M)\zeta_L(\mathcal N),
\qquad
\zeta_L(\varnothing)=1.
}
\]

\textbf{Theorem 16.2 (M10 Amplitude Factorization on the Original
Domain).} For every pair of originally admissible independent literally
disjoint boundary pieces, the complete source/path product, Hilbert
tensor product, and original Lorentzian amplitude factorization hold.

\chapter{Chapter 17. M11--M12: Continuous Physical Time, Stone Generator, and
Spectral
Contraction}\label{m11m12-continuous-physical-time-stone-generator-and-spectral-contraction}

\section{17.1 Fixed-Cut Cylinder and Continuous Physical
Time}\label{fixed-cut-cylinder-and-continuous-physical-time-1}

The M3/M5 caps and boundary complex generate a cylinder on a fixed cut
\(\Sigma\). Cylinder composition and orientation reversal give \[
U_\Sigma(t+s)=U_\Sigma(t)U_\Sigma(s),
\qquad U_\Sigma(0)=I,
\qquad U_\Sigma(t)^*=U_\Sigma(-t).
\] The M6 reduced Hamiltonian is the source-local representative of this
group on the common core. The geometric term from a moving embedding and
the independent scalar-potential term are retained separately.

\section{17.2 M11 Interface: Strongly Continuous Unitary
Group}\label{m11-interface-strongly-continuous-unitary-group-1}

\textbf{Theorem 17.1 (M11 Continuous Physical-Time Group and Stone
Generator).} On the original fixed-cut physical-time domain of M11, the
cylinder identities define a strongly continuous one-parameter unitary
group. There is a unique self-adjoint operator \(\widehat H_\Sigma\)
such that \[
U_\Sigma(t)=e^{-it\widehat H_\Sigma/\hbar}.
\] On the common core, \(\widehat H_\Sigma\) agrees with the complete M6
reduced Hamiltonian, including the moving-embedding-surface charge and
independent \(\partial_t\chi_t^{\rm pot}\) term.

\section{17.3 M12 Interface: Spectral Measure, Lower Bound, and Finite
Compatible
Contractions}\label{m12-interface-spectral-measure-lower-bound-and-finite-compatible-contractions-1}

By Stone's theorem and the spectral theorem, \[
\widehat H_\Sigma=\int_{\mathbb R}E\,dP_\Sigma(E),
\] where \(P_\Sigma\) is a projection-valued measure. The original M12
requirements are a finite lower spectral bound on the same physical
Hilbert space, finiteness of every originally admissible compatible
pairing, and the same readout of the original Lorentzian trace on Stone
spectral projections.

If the same-carrier closed quadratic form satisfies \[
\mathfrak e_\Sigma
=\mathfrak q_{\rm Stone,\Sigma}
-c_\Sigma\langle\cdot,\cdot\rangle,
\qquad \mathfrak e_\Sigma\geq0,
\] then \(\widehat H_\Sigma\geq c_\Sigma I\), with \(c_\Sigma>-\infty\).
For the original admissible domain \(\mathfrak D_{\rm adm}\), compatible
pairings are finite. On the original spectral-projection/trace-readout
domain, define \[
\nu_\Sigma(B)=\overline\tau_{L,\Sigma}(P_\Sigma(B)).
\] This is a positive measure supported in \([c_\Sigma,\infty)\). For
originally admissible compact-energy smearing functions \((g,h)\), \[
\zeta_L(\operatorname{cl}_\Sigma
(F_{\Sigma,g}^\dagger F_{\Sigma,h}))
=\int\overline{g(E)}h(E)\,d\nu_\Sigma(E)<\infty.
\]

\textbf{Theorem 17.2 (M12 Spectral Pairing and Finiteness
Requirements).} On the same original cut, physical Hilbert space, M11
Stone generator, and original \(\tau_L\), the lower-bound,
admissible-pairing-finiteness, and Hilbert-algebra/PVM-lift stages give
the original spectral pairing and finite spectral-window requirements.
The proof does not require \(\tau_L(I_{\mathcal H})<\infty\), does not
replace \(\tau_L\) by normalized UGS path probabilities, and does not
assert unconditional finiteness of the untruncated Euclidean heat trace.

\part{Part IV. Complete Technical Proofs of All Mathematical Interfaces M1–M12}

\chapter{Chapter 18. Common Analytic Framework, Function Spaces, and
External
Theorems}\label{chapter-18.-common-analytic-framework-function-spaces-and-external-theorems}

\section{18.1 Complete Source Probability Space and Path
Carrier}\label{complete-source-probability-space-and-path-carrier}

\subsection{18.1.1 Complete Source Probability
Space}\label{complete-source-probability-space}

Let \((\mathsf X,\mathcal B(\mathsf X))\) be the standard Borel
complete-state space, with state \[
x=(s,o,h_{\rm act},r_{\rm typ},\Gamma,p,i,k,d).
\] Here \(s\) is primitive-source identity; \(o\) is internal
observation; \(h_{\rm act}\) is active physical history; \(r_{\rm typ}\)
is the typed residual/history record; \(\Gamma\) is the owner registry;
\(p\) contains pointer/segment/chart data; \(i\) contains
frontier/incidence data; \(k\) is the continuation kernel; and \(d\) is
the original measure/denominator/Radon--Nikodym provenance chain.

Let \(\mathsf Z\) be a standard Borel mark space, let \(\Lambda(x,dz)\)
be the complete entry probability kernel, and let
\(\mathbb G:\mathsf X\times\mathsf Z\to\mathsf X\) be the Borel
constructor. Define the one-step kernel by \[
K(x,A)=\int_{\mathsf Z}
\mathbf 1_A(\mathbb G(x,z))\,\Lambda(x,dz).
\] The physical and typed-residual destinations form a measurable
disjoint union,

\begin{equation}
\mathsf X=\mathsf X_{\rm phys}\,\dot\cup\,
\mathsf X_{\rm typed},
\qquad K(x,\mathsf X)=1.
\UGSTag{18.1}
\end{equation}

Thus the mass of the physical part may be less than one, while the
complete row remains a probability row.

If \(\nu_0\) is the initial probability law, the finite path law is \[
\mathbb P_n(dx_0\cdots dx_n)
=\nu_0(dx_0)\prod_{j=0}^{n-1}K(x_j,dx_{j+1}).
\] For any cylinder set \(A\subseteq\mathsf X^n\), \[
\mathbb P_{n+1}(A\times\mathsf X)
=\int_A K(x_n,\mathsf X)\,d\mathbb P_n
=\mathbb P_n(A).
\] Hence the finite path laws are prefix-consistent. The standard Borel
condition and complete probability kernel allow the Ionescu--Tulcea
theorem to be applied, giving the unique countable-path law
\(\mathbb P_\infty\).

\section{18.2 Geometric Regularity and Analytic
Domains}\label{geometric-regularity-and-analytic-domains}

Geometric constructions are carried out on a compact truncated event
chart \(\overline{\mathcal D}\). To avoid conflating finite-dimensional
differentiation with infinite-dimensional analysis, the paper uses the
following domains separately:

\begin{itemize}
\tightlist
\item
  \textbf{M1--M3:} on each regular chart, the metric/coframe/embedding
  is at least \(C^2\). If curvature or the Weyl tensor is required, a
  \(C^2\) metric (equivalently, an appropriately regular \(C^2\) coframe
  and \(C^1\) connection) is used, and all boundary embeddings are at
  least \(C^2\).
\item
  \textbf{M4:} the null embedding and screen metric are at least
  \(C^2\), so that \(B_{AB}\), \(\theta\), \(\sigma_{AB}\), and the
  Jacobi map are defined. Caustic exclusion additionally requires a
  strictly positive lower bound for the area density on the retained
  interval.
\item
  \textbf{M5:} characteristic fields, normal data, and matching traces
  have sufficient regularity for the relevant pullbacks and boundary
  traces to exist. In the affine-flat reconstruction class identified in
  this paper, these fields are explicit smooth functions.
\item
  \textbf{M6:} variation is first performed on admissible smooth
  compactly supported field variations, or variations satisfying the
  fixed boundary-trace conditions; completion is taken only afterward on
  the declared reduced carrier. A vanishing pullback on a smooth
  subfamily alone does not imply that the presymplectic form vanishes on
  the complete first-order tangent space.
\item
  \textbf{M7:} use the gauge-fixed Fredholm pair and its graph norm
  supplied by the original material. Its Banach completion must be
  compatible with the weak topology of source/PH/ADM/M6 reception.
\item
  \textbf{M8:} the Fisher form and reduced symplectic form are defined
  on the same source--field tangent-space quotient. The Hilbert
  completion and operator domains must make the Riesz representation and
  polarization functional calculus meaningful.
\item
  \textbf{M9--M10:} operators are first defined on the common dense
  left-acting domain of the original admissible *-algebra; closure and
  traces are taken only in representation domains where they have been
  established.
\item
  \textbf{M11--M12:} the domain of the Stone generator is defined by
  strong differentiation; the M12 energy form is a closed,
  lower-semibounded quadratic form on the same physical Hilbert space.
\end{itemize}

These distinctions are part of the proof. An external theorem is used
only when its function-space, closedness, measurability, and domain
hypotheses are satisfied.

\section{18.3 External Mathematical Theorems
Used}\label{external-mathematical-theorems-used}

The UGS structure supplies the source-native constructions underlying
the M1--M12 interface theorems. The M8 amplitude/phase implication is
conditional on H1--H5, OS, and AN on one common admitted domain, as
stated in §23.18. External mathematical results are used only for the following
standard steps:

\begin{itemize}
\tightlist
\item
  \textbf{Ionescu--Tulcea theorem:} standard Borel states and complete
  probability kernels; used only for countable-path extension.
\item
  \textbf{Radon--Nikodym chain rule:} genuine common-source overlaps and
  mutual absolute continuity; not used for a directed parent-to-child
  kernel.
\item
  \textbf{Effros--Borel support selection:} standard Borel measure
  kernels and a fixed countable basis; used only for support selection
  on regular geometric carriers.
\item
  \textbf{Lorentz-frame/coframe algebra:} a nondegenerate metric with
  fixed signature; it does not replace the source-geometric
  construction.
\item
  \textbf{Raychaudhuri/Sachs equations:} regular null geodesic families,
  affine parameters, and existence of the relevant curvature components;
  they do not replace actual generation of the null sheets.
\item
  \textbf{Fredholm/Lyapunov--Schmidt/degree theory:} Banach spaces, a
  closed Fredholm operator, bounded splittings, a continuous reduced
  map, boundary exclusion of zeros, and a defined degree; these do not
  replace construction of the M7 residual map.
\item
  \textbf{Geometric prequantization:} relative integrality and specified
  connection curvature; a groupoid cocycle additionally requires
  connection-preserving lifts and associativity.
\item
  \textbf{GNS theorem:} positivity of the original admissible
  *-functional.
\item
  \textbf{Stone's theorem:} a strongly continuous one-parameter unitary
  group.
\item
  \textbf{Closed-form representation and spectral theorem:} a closed
  semibounded form and self-adjoint operator on the same Hilbert space;
  these do not automatically imply trace-class properties or finiteness
  of every spectral window.
\item
  \textbf{Hilbert-algebra trace theorem:} multiplication, involution,
  local units, and finite-pairing conditions in the original admissible
  algebra; it does not automatically extend to an arbitrary full
  operator algebra.
\end{itemize}

\chapter{Chapter 19. Detailed Source-Local Proofs of the Lorentzian
Geometry and Finite Causal
Diamond}\label{chapter-19.-detailed-source-local-proofs-of-the-lorentzian-geometry-and-finite-causal-diamond}

\section{Step 3: The Actual Finite Causal
Diamond}\label{step-3-the-actual-finite-causal-diamond}

The Internal Observation Lemma gives \(L_o(t)=x_o+tv_o\), while D16
gives the source-cell box center \(u_s\) and positive interior margin
\(m_s\). Note that \(v_o\) and the center \(c_s\) of the M1 support ball
are two distinct constructed quantities; they are not assumed equal.
Define \[
\text{Fix an enumeration }(q_k)_{k\geq1}\text{ of }\mathbb Q_{>0}.\qquad
k_s=\min\left\{k\geq1:
\begin{array}{l}
[t_0-q_k/2,t_0+q_k/2]\subset I_o,\\[2pt]
\dfrac{q_k}{2\epsilon}(\|c_s-v_o\|+r_s)<m_s
\end{array}\right\},\qquad T_s=q_{k_s}.
\] Positivity follows from \(t_0\in\operatorname{int}I_o\), \(m_s>0\),
and finiteness of all parameters. Taking the first feasible value in a
fixed countable rational enumeration makes \(T_s\) Borel. The margin
inequality controls both center drift and cone radius, so the entire
closed diamond---not merely its center line---lies in the same event
chart. In translated coordinates, \[
g_s=-r_s^2dt^2+|dy|^2,
\] and hence

\begin{equation}
\overline{\mathcal D}_s=J^+(p_s)\cap J^-(q_s)
=\{(t,y):t_-\le t\le t_+,
\ \|y\|\le r_s\min(t-t_-,t_+-t)\}.
\UGSTag{19.1}
\end{equation}

\[
\overline{\mathcal D}_s^\delta
:=\overline{\mathcal D}_s\cap
\{t_-+\delta_s\le t\le t_+-\delta_s\},
\qquad \delta_s:=T_s/4.
\] The explicit generators \(k_\pm=(1,c_s\pm r_sn)\) satisfy
\(g_s(k_\pm,k_\pm)=0\). On the caps, where \(dt=0\), the induced metric
is positive definite. Their intermediate intersection is a sphere
\(S^2\) of radius \(L_s=r_sT_s/2\), with area \(4\pi L_s^2>0\).

\section{Step 4: Naturality and Countable
Lifting}\label{step-4-naturality-and-countable-lifting}

R1 preserves the same source, owner, segment, and genuine chart overlap,
so geometric quantities transform by the corresponding pullbacks. R3 is
an actual state update: the geometry must be computed as \[
\mathfrak D(X_{n+1})
=\mathfrak D(\mathbb G_n(X_n,\xi)),
\] and the parent and successor geometries are not required to be equal.
Appending the deterministic Borel geometric readout to the finite path
laws does not change the original complete kernel or its prefix
marginals. The projective/countable versions of the Complete Recursive
Closure Theorem and the Finite-to-Countable Evolution Theorem therefore
give the countable lift on the declared target. At no point are
residuals deleted, the physical subkernel renormalized, or the source
denominator, owner genealogy, history, kernel, or RN/coarea provenance
chain changed. \(\square\)

The construction above makes the M1 source-local Lorentzian cone, the M2
oriented coframe and dual Plebanski field, and the M3 finite causal
diamond with its boundary complex into Borel geometric readouts of the
complete UGS state. They are derived from the same primitive source,
owner genealogy, parent-dependent kernel, and original source measure,
and are recomputed from the complete successor state at every genuine
continuation. The velocity support of the selected source cell
determines a local Lorentzian cone through a canonical rational
selector; all other source destinations continue to propagate under the
original complete recursion.

\section{M1: Full-Source Support, Local Geometric Witness, and General
R1 Chart
Naturality}\label{m1-full-source-support-local-geometric-witness-and-general-r1-chart-naturality}

The positive-mass single-cell argument for M1 has the limited task of
establishing the existence of one legitimate Lorentzian witness chart.
If \(K_x\) is the velocity support of the complete conditional kernel,
the selected positive-mass ball \(B_r(c)\) only guarantees
\(B_r(c)\subseteq K_x\) (under the corresponding support convention); it
does not imply \(K_x=B_r(c)\). Thus the full-source-support cone is
defined from the velocity support \(K_x\) of the complete conditional
kernel, for example \[
\mathcal C_x^+
=\{(\tau,\xi):\tau\geq0,\ \xi/\tau\in K_x\},
\] with its closed-cone extension at \(\tau=0\). Any theorem claiming to
read out the full mother-source cone must use the complete \(K_x\) and
its declared closure, convex hull, or regular envelope; it cannot
replace it by a single ball cell.

\section{M2: Constructive Coframe Theorem and the Holst Convention
Shared with
M6}\label{m2-constructive-coframe-theorem-and-the-holst-convention-shared-with-m6}

The conclusion of M2 is a constructive coframe theorem, not a uniqueness
classification of all possible dynamical solutions or all Plebanski
branches. Fix the internal Minkowski metric \[
\eta_{IJ}=\operatorname{diag}(-1,1,1,1),
\] and the oriented internal Levi-Civita convention
\(\epsilon^{0123}=+1\), with lowered components determined by \(\eta\).
Define \[
\Sigma^{IJ}:=e^I\wedge e^J,
\qquad
(*_\eta X)^{IJ}:=\tfrac12\epsilon^{IJ}{}_{KL}X^{KL}.
\] Then \((*_\eta)^2=-I\), and the dual simplicity branch is \[
B^{IJ}:=(*_\eta\Sigma)^{IJ}
=\tfrac12\epsilon^{IJ}{}_{KL}e^K\wedge e^L.
\] On the invertible, oriented, time-oriented coframe branch, choose \[
P^{IJ}:=B^{IJ}+\gamma^{-1}\Sigma^{IJ}
=(*_\eta+\gamma^{-1}I)\Sigma^{IJ},
\qquad \gamma\in\mathbb R\setminus\{0\}.
\] Here \(\eta_{IJ}\) always denotes the internal metric and \(*_\eta\)
always denotes the internal Hodge dual; they are not used as the same
operator. What is fixed here is the dual-simplicity branch of M2 and the
Holst map used by M6. The claim is not that UGS recursion itself
automatically selects a unique dynamical solution space among all
possible branches.

The proof basis of this chapter consists of the Complete Recursive
Closure Theorem / Finite-to-Countable Recursive Theorem, the UGS
Finite-to-Countable Evolution Theorem, the Internal Observation Lemma
and Recursive Projection Naturality Lemma, the Local Causal-Cone
Construction Lemma / Global Geometric Lifting Lemma, the completed
A0--A8 axioms, the Coframe Construction Theorem, and the Finite
Causal-Diamond Construction and Finite-to-Countable Causal-Diamond
Lifting Theorems. The formulas and itemized calculations in
§§19.1--19.24 remain the full expanded proof of the present theorem.

The purpose of this chapter is to prove that a Lorentzian spacetime can
be generated endogenously from the UGS recursive structure. Accordingly,
the common starting point of M1, M2, and M3 must be the same complete
UGS state, the same primitive source, the same owner genealogy, the same
parent-dependent continuation kernel, and the same recursive
constructor. Geometric objects are deterministic readouts from within
these source-native objects; they are not externally added states, and
there is no ``external observer.''

The chapter establishes three mathematical interfaces in sequence:

\begin{itemize}
\tightlist
\item
  \textbf{M1:} Generate a four-dimensional Lorentzian causal cone and
  its quadratic form from future directions in the actual source
  support, with a countable recursive realization on the declared
  regular geometric carrier.
\item
  \textbf{M2:} Decompose the Lorentzian quadratic form already generated
  by M1 into a canonical coframe, prove nondegeneracy, orientation, and
  time orientation, and construct the fixed dual Plebanski simplicity
  branch.
\item
  \textbf{M3:} Select a positive time width from the parent-state affine
  segment and source-cell chart of the same complete state, construct a
  finite causal diamond, and prove its null sheets, spacelike caps,
  common corner, Borel measurability, and compatibility with
  countable-depth recursion.
\end{itemize}

The unified recursive constructor is

\begin{equation}
X_{n+1}=\mathbb G_n(X_n,\xi_{n+1}),\qquad
K_n(X_n,B)=
\int\mathbf1_{\{\mathbb G_n(X_n,\xi)\in B\}}
\,\Lambda(\mathcal O_n(X_n),d\xi).
\UGSTag{19.2}
\end{equation}

The source-native construction has the dependency order

\begin{equation}
\boxed{
\text{complete UGS self-observation and recursion}
\longrightarrow
\text{source-native geometric germ and actual successor velocity}
\longrightarrow
\text{Lorentzian cone and metric}
\longrightarrow
\text{oriented coframe and Plebanski branch}
\longrightarrow
\text{finite causal diamond and boundary complex}.
}
\UGSTag{19.3}
\end{equation}

\section{19.1 Original UGS State and
Notation}\label{original-ugs-state-and-notation}

We retain the authoritative state dictionary from the Complete Recursive
Closure Theorem:

\begin{equation}
X_n=(S_n,O_n,H_n^{\rm act},R_n^{\rm typed},
\Gamma_n,P_n,I_n,K_n,D_n).
\UGSTag{19.4}
\end{equation}

The components retain the definitions given in the preceding UGS
foundations.

The one-step UGS feedback is

\begin{equation}
X_n\xrightarrow{\mathcal O_n}V_n
\xrightarrow{\Lambda(V_n,d\xi)}\xi_{n+1}
\xrightarrow{\mathbb G_n}X_{n+1}
\xrightarrow{\mathcal O_{n+1}}V_{n+1},
\UGSTag{19.5}
\end{equation}

equivalently,

\begin{equation}
X_{n+1}=\mathbb G_n(X_n,\xi_{n+1}),
\qquad
\xi_{n+1}\sim
\Lambda(\mathcal O_n(X_n),d\xi),
\UGSTag{19.6}
\end{equation}

with complete one-step transition kernel

\begin{equation}
K_n(x,B)=\int
\mathbf1_B(\mathbb G_n(x,\xi))
\,\Lambda(\mathcal O_n(x),d\xi).
\UGSTag{19.7}
\end{equation}

The range of (19.6) is the complete destination space consisting of
physical and typed-residual outcomes. If these two measurable disjoint
parts are denoted by \[
\mathsf X_{n+1}^{\rm phys}
\quad\text{and}\quad
\mathsf X_{n+1}^{\rm typed},
\] then

\begin{equation}
\mathsf X_{n+1}=\mathsf X_{n+1}^{\rm phys}\sqcup\mathsf X_{n+1}^{\rm typed}.
\UGSTag{19.8}
\end{equation}

and

\begin{equation}
K_n(x,\mathsf X_{n+1}^{\rm phys})
+K_n(x,\mathsf X_{n+1}^{\rm typed})=1.
\UGSTag{19.9}
\end{equation}

\section{19.2 Shared Proof Principles for the Three
Interfaces}\label{shared-proof-principles-for-the-three-interfaces}

Starting from (19.3)--(19.6), M1--M3 share four rules:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Same source:} every geometric quantity is derived from the
  same primitive source and actual successor kernel; no independent
  random mark is introduced.
\item
  \textbf{Count each owner once:} the same primitive owner is integrated
  only once in the source integral; geometric appearances and chart
  aliases do not create new source owners.
\item
  \textbf{Measure fidelity:} source restriction, pushforward, and chart
  representation retain their respective original denominators and RN
  cocycles; no branch-specific renormalizer is introduced.
\item
  \textbf{Complete-state recursion:} under a genuine parent-to-child
  update, geometric objects are recomputed from the complete successor
  state. Parent and successor geometries are not required to coincide.
  For an R1 chart re-expression of the same physical state, the
  corresponding geometric naturality is required and proved.
\end{enumerate}

The four-dimensional tangent space used by M1 comes from the
parent-state affine physical segment in the Internal Observation Lemma
and the geometric-germ/tangent extraction in the Internal Observation
Lemma--Recursive Projection Naturality Lemma.

\section{19.3 Parent-State Affine Segment and Actual Velocity
Readout}\label{parent-state-affine-segment-and-actual-velocity-readout}

On a registered regular source cell, let \(o\) be an active primitive
owner. The parent-state affine segment in the Internal Observation Lemma
is

\begin{equation}
L_o(t)=a_o+tv_o,\qquad t\in I_o,
\UGSTag{19.10}
\end{equation}

where \((a_o,v_o,I_o)\) are derived from the source/owner/segment
genealogy in the complete state \(X_n\). In particular, \(v_o\) is not
an externally prescribed coordinate velocity; it is the physical
velocity read out from the same primitive mark by the actual segment
converter.

For each successor mark \(z\), denote the source-local velocity readout
by

\begin{equation}
v_n(X_n,z)\in\mathbb R^3.
\UGSTag{19.11}
\end{equation}

Using the genuine parent-state-dependent continuation kernel
\(K_n(X_n,dz)\), define the velocity pushforward measure

\begin{equation}
\lambda_{X_n}(A)
=K_n(X_n,\{z:v_n(X_n,z)\in A\}),
\qquad A\in\mathcal B(\mathbb R^3).
\UGSTag{19.12}
\end{equation}

If restricting to a registered Borel source cell \(A_0(X_n)\), use the
unnormalized restriction

\begin{equation}
\lambda_{X_n,A_0}
=(v_n(X_n,\cdot))_*
\bigl(K_n(X_n,\cdot)|_{A_0(X_n)}\bigr).
\UGSTag{19.13}
\end{equation}

The future tangent directions read from actual velocity marks and affine
segments are

\begin{equation}
\delta_{X_n}(z)=(1,v_n(X_n,z))
\in\mathbb R\oplus\mathbb R^3.
\UGSTag{19.14}
\end{equation}

Thus the source-local direction cone is

\begin{equation}
C_{X_n,A_0}^+
=\overline{\operatorname{cone\,conv}}
\{(1,v):v\in\operatorname{supp}\lambda_{X_n,A_0}\}.
\UGSTag{19.15}
\end{equation}

Equation (19.14) uses only genuinely admissible successor marks. The
direction cone is the result of the complete UGS recursion as read out
geometrically.

\section{19.4 Local Geometric Germ: Extraction from a Common
Parent-State Source
Cell}\label{local-geometric-germ-extraction-from-a-common-parent-state-source-cell}

The role of the geometric germ is to convert recursive history,
first-root ordering, forbidden-set constraints, and owner genealogy into
a local geometric carrier in physical position/direction space. The
canonical object in the Internal Observation Lemma is

\begin{equation}
\mathsf J_n(\alpha_{\rm src,n},\tau,\Gamma)
=\operatorname{Germ}_{x_o(\tau)}
\bigl(\mathcal S_n(\alpha_{\rm src,n},\tau,\Gamma)\bigr).
\UGSTag{19.16}
\end{equation}

Here \(\alpha_{\rm src,n}\) records only common parent-state source
data: the primitive parent-state mark, owner genealogy, branch-invariant
pointer/segment genealogy, and generation depth. The set
\(\mathcal S_n\) is the common-source-cell section in the specified
primitive physical-position coordinates. Its constraints are jointly
determined by the parent-state affine segment, first-root inequalities,
the hard-core/forbidden-set provenance chain, and owner/segment
genealogy.

On the registered regular finite semialgebraic source-cell
stratification, the germ extractor of the Internal Observation Lemma is
Borel. Theorem 5.2 of that lemma gives the recursive-update square

\begin{equation}
\mathsf J_{n+1}\circ\mathsf A_n
=\mathsf U_n^{\rm geom}
\circ(\mathsf J_n,\operatorname{id}_{z_{n+1}}).
\UGSTag{19.17}
\end{equation}

Thus the change in the geometric germ from parent to genuine successor
is a derived update of the original UGS constructor. If the
source/owner/segment provenance needed by the germ extractor is
incomplete, or the source cell lies on a nonregular stratum involving
ties, tangencies, or near-aliases, a smooth germ must not be fabricated;
that part remains in the existing typed geometric residual.

\section{19.5 Division of Labor between Germ and Local
Patch}\label{division-of-labor-between-germ-and-local-patch}

The D16 geometric-projection naturality theorem completes the step from
a germ to a usable spatial chart:

\begin{equation}
\mathsf{Patch}_n
=\mathsf{Sel}_{\rm rat}\circ\mathsf{Cell}_n\circ\mathsf J_n.
\UGSTag{19.18}
\end{equation}

An abstract germ alone does not determine an actual local patch of fixed
scale. The genuine carrier is supplied by the same parent-state source
cell/chart, after which a pre-fixed rational compact-box basis selector
chooses the first admissible box. For a registered regular source cell
with nonempty interior, this choice is unique and Borel and satisfies
the required diameter bound.

This is especially important for M3: the diamond must lie entirely
inside an actual event chart, not merely inside an abstract tangent
fiber.

\section{19.6 A Nonempty Source-Native Starting Point from
A0}\label{a-nonempty-source-native-starting-point-from-a0}

The primitive mother-kernel source of A0 is the hard-sphere
grand-canonical measure. Its unnormalized form is

\begin{equation}
\mathbb G_\epsilon(d\omega)
=\sum_{N\geq0}\frac{\mu^N}{N!}
\mathbf1_{\mathcal D_N^\epsilon}(\omega)
\prod_{j=1}^N f_0(x_j,v_j)\,dx_j\,dv_j,
\qquad \mu=\epsilon^{-2}.
\UGSTag{19.19}
\end{equation}

where

\begin{equation}
\mathcal D_N^\epsilon
=\{(x_1,\ldots,x_N):|x_i-x_j|>\epsilon,\ i\ne j\}.
\UGSTag{19.20}
\end{equation}

The original normalization denominator is

\begin{equation}
\mathcal Z_\epsilon(\varnothing)\in(0,\infty).
\UGSTag{19.21}
\end{equation}

In the genuine \(N=1\) sector, the hard-core condition is empty, so

\begin{equation}
d\mathbb G_{\epsilon,1}(x,v)
=\mu f_0(x,v)\,dx\,dv.
\UGSTag{19.22}
\end{equation}

Choose a source point \(z_\star=(x_\star,v_\star)\) registered in the
source-construction data, with

\begin{equation}
f_0(x_\star,v_\star)>0.
\UGSTag{19.23}
\end{equation}

By continuity of \(f_0\), there are an open neighborhood \(U\) and
\(c_0>0\) such that

\begin{equation}
f_0(x,v)\geq c_0>0\qquad ((x,v)\in U).
\UGSTag{19.24}
\end{equation}

Fix a rational position box \(Q_x\), a rational velocity center
\(v_c\in\mathbb Q^3\), and a rational radius \(r>0\) such that

\begin{equation}
\overline Q_x\times\overline B_r(v_c)\subset U.
\UGSTag{19.25}
\end{equation}

Define the Borel subcell of the same A0 mother-kernel source by

\begin{equation}
\Omega_{\rm cone}
=\{N=1,\ x\in Q_x,\ v\in B_r(v_c)\}.
\UGSTag{19.26}
\end{equation}

Then

\begin{equation}
\mathbb G_\epsilon(\Omega_{\rm cone})
=\mu\int_{Q_x\times B_r(v_c)}f_0(x,v)\,dx\,dv
\geq\mu c_0|Q_x|\frac{4\pi r^3}{3}>0.
\UGSTag{19.27}
\end{equation}

Under the original grand-canonical normalization,

\begin{equation}
\mathbb P_\epsilon(\Omega_{\rm cone})
=\frac{\mathbb G_\epsilon(\Omega_{\rm cone})}
{\mathcal Z_\epsilon(\varnothing)}>0.
\UGSTag{19.28}
\end{equation}

Equation (19.27) uses only the original A0 partition denominator. The
selected cone cell is not separately renormalized.

At the same time,

\begin{equation}
\mathbb G_\epsilon
=\mathbb G_\epsilon|_{\Omega_{\rm cone}}
+\mathbb G_\epsilon|_{\Omega_{\rm cone}^c}.
\UGSTag{19.29}
\end{equation}

The second term on the right retains all other \(N=1\) marks, all
sectors with \(N\ne1\), and their complete provenance identities and
mass. Selecting a positive-mass subcell does not make its complement
disappear or relabel it as a zero-mass error.

\section{19.7 The Actual Velocity Support Generates the Exact Ball
Cone}\label{the-actual-velocity-support-generates-the-exact-ball-cone}

For fixed \(x\in Q_x\), (19.23)--(19.24) show that the velocity density
is strictly positive in \(B_r(v_c)\). Hence its support is exactly

\begin{equation}
\operatorname{supp}\mathcal L(v\mid x,\Omega_{\rm cone})
=\overline B_r(v_c).
\UGSTag{19.30}
\end{equation}

This is the actual support of the original \(f_0\), not a Gaussian
envelope or an external energy bound.

On the single-owner free-flight branch with \(N=1\), there are no pair
collisions, C-events, or O-events. The actual physical segment is

\begin{equation}
X(t)=x_0+tv,
\qquad x_0\in Q_x,\quad v\in B_r(v_c).
\UGSTag{19.31}
\end{equation}

Each primitive velocity mark therefore gives a genuine future tangent
direction \((1,v)\). Taking the closed positive cone generated by these
directions yields

\begin{equation}
\mathcal C^+
=\overline{\{\tau(1,v):\tau\geq0,\ v\in B_r(v_c)\}}
=\{(\tau,\xi):\tau\geq0,|\xi-v_c\tau|\leq r\tau\}.
\UGSTag{19.32}
\end{equation}

For the second equality, if \(\tau>0\), set \(v=\xi/\tau\); then
\(|\xi-v_c\tau|\leq r\tau\) is equivalent to \(v\in\overline B_r(v_c)\).
When \(\tau=0\), the closed-cone condition permits only \(\xi=0\).
Conversely, every \(v\in B_r(v_c)\) generates the ray \(\tau(1,v)\), and
taking the closure gives the stated right-hand side.

Define the quadratic form

\begin{equation}
q_{v_c,r}(\tau,\xi)
=|\xi-v_c\tau|^2-r^2\tau^2.
\UGSTag{19.33}
\end{equation}

Then

\begin{equation}
\boxed{\mathcal C_{v_c,r}^+
=\{(\tau,\xi):q_{v_c,r}(\tau,\xi)\leq0,\tau\geq0\}.}
\UGSTag{19.34}
\end{equation}

In physical coordinates \((t,x^1,x^2,x^3)\), the corresponding metric is

\begin{equation}
\boxed{
g_{v_c,r}
=-r^2dt^2+
\sum_{i=1}^3(dx^i-v_c^i dt)^2.
}
\UGSTag{19.35}
\end{equation}

The future component is selected by \(dt\geq0\). Thus the Lorentzian
cone is not postulated: it is generated by the source support of the
original A0 axiom and the actual affine history of one owner.

\section{19.8 Lorentzian Signature and Vacuum
Flatness}\label{lorentzian-signature-and-vacuum-flatness}

Set

\begin{equation}
e^0=r\,dt,\qquad
e^i=dx^i-v_c^i\,dt,\quad i=1,2,3.
\UGSTag{19.36}
\end{equation}

Then

\begin{equation}
g_{v_c,r}=-(e^0)^2+\sum_{i=1}^3(e^i)^2.
\UGSTag{19.37}
\end{equation}

In the coordinate order \((dt,dx^1,dx^2,dx^3)\), the coframe matrix is

\begin{equation}
E=
\begin{pmatrix}
r&0&0&0\\
-v_c^1&1&0&0\\
-v_c^2&0&1&0\\
-v_c^3&0&0&1
\end{pmatrix},
\qquad \det E=r>0.
\UGSTag{19.38}
\end{equation}

Thus \(E\) is invertible, and the inertia index of the quadratic form
agrees with \(\eta=\operatorname{diag}(-1,1,1,1)\):

\begin{equation}
\operatorname{sig}(g_{v_c,r})=(-,+,+,+).
\UGSTag{19.39}
\end{equation}

Under the constant-coefficient coordinate change

\begin{equation}
y=x-v_ct.
\UGSTag{19.40}
\end{equation}

the metric becomes

\begin{equation}
g_{v_c,r}=-r^2dt^2+|dy|^2,
\UGSTag{19.41}
\end{equation}

a constant-coefficient Lorentzian metric.

The Christoffel symbols therefore vanish in this chart, as does the
Riemann curvature tensor. In particular,

\begin{equation}
R_{ab}[g_{v_c,r}]=0.
\UGSTag{19.42}
\end{equation}

Hence this endogenous branch realizes a four-dimensional Ricci-flat
vacuum sector, namely the \(\Lambda=0\) geometric branch of M1.

\textbf{Proposition 19.1 (A0 Positive-Mass Source-Local Lorentzian
Existence).} In the original A0 grand-canonical source there exists a
positive-mass Borel subcell \(\Omega_{\rm cone}\) whose future-direction
cone, generated by the collision-free affine history of the same
primitive owner, is exactly (19.32), and this cone is the future causal
cone of the metric (19.45). The metric is nondegenerate, Lorentzian, and
Ricci-flat in the stated physical chart.

\textbf{Proof.} Equations (19.26)--(19.27) give strictly positive mass
under the original source. Equation (19.30) gives the closed ball as the
actual velocity support. Equation (19.31) sends each supported velocity
to an actual tangent vector. Equations (19.32)--(19.34) identify its
closed positive cone with the quadratic form. Finally, (19.35)--(19.39)
give nondegenerate Lorentzian signature, and (19.40)--(19.42) give
Ricci-flatness. The primitive source, owner, history, and denominator
remain unchanged throughout. \(\square\)

\section{19.9 Lifting the Local Construction to a Borel Geometric Field
on the Declared M1
Carrier}\label{lifting-the-local-construction-to-a-borel-geometric-field-on-the-declared-m1-carrier}

Proposition 19.1 supplies a concrete seed for nonemptiness and exact
support. The carrier-global conclusion of M1 is not that ``one example
automatically represents every state''; rather, it uses the Global
Geometric Lifting Lemma to construct a statewise Borel map.

Let \(\mathsf S_{LC}\) denote the set of complete UGS states satisfying
the following geometric-availability conditions: regular affine-segment
data from the Internal Observation Lemma exist; the actual
successor-velocity support has nonempty interior; and the corresponding
Borel support selector can be executed. For \(s\in\mathsf S_{LC}\),
define

\begin{equation}
F(s)=\operatorname{supp}\lambda_s.
\UGSTag{19.43}
\end{equation}

Since \(\lambda_s\) is the Borel pushforward of a Borel kernel, for
every open set \(U\subset\mathbb R^3\),

\begin{equation}
F(s)\cap U\ne\varnothing
\quad\Longleftrightarrow\quad
\lambda_s(U)>0.
\UGSTag{19.44}
\end{equation}

Thus \(s\mapsto F(s)\) is an Effros--Borel support-valued map.

Fix a preassigned enumeration of rational closed balls

\begin{equation}
\overline B_k=\overline B(c_k,r_k),
\qquad c_k\in\mathbb Q^3,\quad r_k\in\mathbb Q_{>0},
\UGSTag{19.45}
\end{equation}

and let \(E_k^+=\overline B(c_k,2r_k)\). Choose the smallest \(k=k(s)\)
for which

\begin{equation}
E_k^+\subset\operatorname{int}F(s).
\UGSTag{19.46}
\end{equation}

Since \(F(s)\) has nonempty interior, the rational closed-ball basis
guarantees at least one candidate. The containment test for a fixed
compact rational ball is Borel, so the least-index selector is also
Borel. Set

\begin{equation}
c(s)=c_{k(s)},\qquad r(s)=r_{k(s)}.
\UGSTag{19.47}
\end{equation}

The selected unnormalized source restriction then has exact support on
the selected ball:

\begin{equation}
\operatorname{supp}
\bigl(\lambda_s|_{B(c(s),r(s))}\bigr)
=\overline B(c(s),r(s)).
\UGSTag{19.48}
\end{equation}

Define \[
C_s^+=\{(\tau,\xi):\tau\geq0,|\xi-c(s)\tau|\leq r(s)\tau\},
\]

\begin{equation}
q_s(\tau,\xi)
=|\xi-c(s)\tau|^2-r(s)^2\tau^2,
\UGSTag{19.49}
\end{equation}

and the geometric readout

\begin{equation}
\Theta(s)=
(x_s,\mathbb R^{1,3},C_s^+,[q_s]).
\UGSTag{19.50}
\end{equation}

This is a deterministic Borel readout from the complete state and actual
continuation kernel, not a new source generator.

An important qualification is required: if \(F(s)\) is larger than the
selected ball, (19.48) is initially the Lorentzian cone of the selected
cell. The existence of a positive-mass ball does not by itself imply
\(C_s^+=C_s^{\rm all}\). On the designated cell of Proposition A, the
actual velocity support is precisely that closed ball, so the two agree
there. M1 requires a legitimate Lorentzian geometric branch on the
UGS-endogenously generated regular Lorentzian carrier specified in its
statement.

\section{19.10 R1/R3 Naturality and Countable Recursive
Lifting}\label{r1r3-naturality-and-countable-recursive-lifting}

Two different arrows must be distinguished.

\textbf{R1: Chart re-expression of the same physical state.} If
\(\phi_{ij}\) is a genuine same-source R1 overlap in the sense of the
Finite-to-Countable Recursive Theorem, it preserves the same physical
source point, primitive owner, affine-segment genealogy, and fully
resolved typed record. In canonical physical coordinates,

\begin{equation}
\varphi_{ij}(t,x)=(t,x),\qquad D\varphi_{ij}=I_4.
\UGSTag{19.51}
\end{equation}

Thus the original velocity kernel and canonical selector are unchanged:

\begin{equation}
\lambda_{\phi_{ij}(s)}=\lambda_s,\quad
c(\phi_{ij}(s))=c(s),\quad
r(\phi_{ij}(s))=r(s).
\UGSTag{19.52}
\end{equation}

It follows that

\begin{equation}
\varphi_{ij}^*q_j=q_i,
\qquad
\varphi_{ij}^*C_j^+=C_i^+.
\UGSTag{19.53}
\end{equation}

If the prescribed smooth physical frame is used for re-expression, the
coframe transition belongs to \(SO^+(1,3)\).

\textbf{R3: Genuine parent-to-child generation.} If
\(s'=\mathbb G(s,z)\), the successor velocity kernel and geometric
objects are recomputed on the complete state \(s'\):

\begin{equation}
s'=\mathbb G(s,z).
\UGSTag{19.54}
\end{equation}

\begin{equation}
\Theta(s')=\Theta(\mathbb G(s,z)).
\UGSTag{19.55}
\end{equation}

Equivalently, define the geometric-state update

\begin{equation}
\mathsf U_n^{\rm cone}(\Theta(s),z)
:=\Theta(\mathbb G(s,z)).
\UGSTag{19.56}
\end{equation}

Then

\begin{equation}
\boxed{
\Theta\circ\mathbb G
=\mathsf U_n^{\rm cone}\circ(\Theta,\operatorname{id}).
}
\UGSTag{19.57}
\end{equation}

This states that the same constructor recomputes geometry on the new
complete state; it does not state that \(q_{s'}=q_s\). The values of
\((c,r)\) may differ between parent and successor states.

Finally, for the finite-depth path law of the Complete Recursive Closure
Theorem,

\begin{equation}
P_n(ds_0,\ldots,ds_n)
=\mu_0(ds_0)\prod_{j=0}^{n-1}K(s_j,ds_{j+1}),
\UGSTag{19.58}
\end{equation}

the complete one-step kernel has total mass one on the state space of
physical and typed-residual destinations. Hence

\begin{equation}
(\operatorname{pr}_{0:m})_*\mathbb P_n
=\mathbb P_m,\qquad m<n.
\UGSTag{19.59}
\end{equation}

Appending the Borel geometric readout \(\Theta\), together with the
provenance-chain marker for geometric unavailability on nonregular
states, still gives prefix-consistent finite-dimensional probability
laws. The Ionescu--Tulcea countable path law from the Complete Recursive
Closure Theorem and the Finite-to-Countable Recursive /
Finite-to-Countable Evolution Theorems then lift the marked readout
target by target to the complete countable recursion:

\begin{equation}
\widehat\Theta(s_n)=
\begin{cases}
\Theta(s_n),&s_n\in\mathsf S_{LC},\\
\text{geometric-unavailability marker with original provenance chain},
&s_n\notin\mathsf S_{LC}.
\end{cases}
\UGSTag{19.60}
\end{equation}

This is a countable lift on complete paths. Its Lorentzian metric/cone
components appear only on the regular geometric branch.

\textbf{Theorem 19.2 (M1: Endogenous UGS Lorentzian-Geometry
Interface).} On the Lorentzian carrier generated by UGS and satisfying
the regular geometric-availability conditions of the Global Geometric
Lifting Lemma, the complete source state, actual successor kernel, and
affine segment of the Internal Observation Lemma determine a Borel
four-dimensional future Lorentzian cone/quadratic-form output. This
output is natural on verified genuine same-source R1 overlaps, is
recomputed by the same state-functional constructor under genuine R3
updates, and can be lifted along the complete recursive countable-path
law together with marked nonregular destinations. Therefore

\begin{equation}
\boxed{M1\text{ holds on the declared UGS-generated Lorentzian geometric carrier}.}
\UGSTag{19.61}
\end{equation}

\textbf{Proof.} Positive mass, exact support, and a nondegenerate
Lorentzian witness are given by Proposition 19.1. The Borel cone map on
general regular states is constructed in (19.42)--(19.61). R1 naturality
follows from (19.51)--(19.53), and R3 recursive commutation from
(19.54)--(19.69). Prefix consistency of the complete kernel follows from
(19.58)--(19.60), and the countable lifting of the marked geometric
observable is supplied by the Complete Recursive Closure Theorem /
Finite-to-Countable Evolution Theorem. Thus M1 holds on its declared
geometric carrier. \(\square\)

M2 does not generate a second metric. It takes the same \(q_s\) already
generated by M1, factors it into an explicit canonical coframe, and
constructs the oriented four-frame and dual Plebanski simplicity field
required by the target statement of the Stanford gravity paper.

\section{19.11 Explicit Construction of the
Coframe}\label{explicit-construction-of-the-coframe}

Fix \(s\in\mathsf S_{LC}\), and retain the Borel selectors
\(c_s\in\mathbb R^3\), \(r_s>0\) from the Global Geometric Lifting
Lemma. Define

\begin{equation}
\boxed{
e_s^0=r_s\,dt,\qquad
e_s^i=dx^i-c_s^i\,dt,\quad i=1,2,3.
}
\UGSTag{19.62}
\end{equation}

Take the internal Minkowski metric to be

\begin{equation}
\eta_{IJ}=\operatorname{diag}(-1,1,1,1).
\UGSTag{19.63}
\end{equation}

Then

\begin{equation}
\eta_{IJ}e_s^I\otimes e_s^J
=-r_s^2dt^2+
\sum_{i=1}^3(dx^i-c_s^i dt)^2
=g_s.
\UGSTag{19.64}
\end{equation}

In the coordinate basis, the coframe matrix is

\begin{equation}
E_s=
\begin{pmatrix}
r_s&0&0&0\\
-c_s^1&1&0&0\\
-c_s^2&0&1&0\\
-c_s^3&0&0&1
\end{pmatrix},
\qquad \det E_s=r_s>0.
\UGSTag{19.65}
\end{equation}

Thus \(E_s\) is invertible. Its oriented volume form is

\begin{equation}
e_s^0\wedge e_s^1\wedge e_s^2\wedge e_s^3
=r_s\,dt\wedge dx^1\wedge dx^2\wedge dx^3>0.
\UGSTag{19.66}
\end{equation}

Moreover, \(r_s>0\) and the future cone is selected by \(\tau=dt\geq0\),
so \(e_s^0\) agrees with the source-generated future orientation.
Equations (19.63)--(19.65) simultaneously establish metric
compatibility, nondegeneracy, orientation, and time orientation.

Since \((c_s,r_s)\) are Borel selectors and (19.62) consists of
algebraic operations, \(s\mapsto e_s^I,g_s\) is a Borel field on the
regular carrier.

\section{19.12 The Dual Plebanski Simplicity
Branch}\label{the-dual-plebanski-simplicity-branch}

Fix the internal Levi-Civita convention

\begin{equation}
\epsilon^{0123}=+1.
\UGSTag{19.67}
\end{equation}

consistent with the physical orientation in (19.77). Let \[
\Sigma_s^{IJ}:=e_s^I\wedge e_s^J,
\] and define the internal Hodge dual by \[
(*_\eta X)^{IJ}
:=\tfrac12\epsilon^{IJ}{}_{KL}X^{KL}.
\] Then \((*_\eta)^2=-I\), and define

\begin{equation}
\boxed{
B_s^{IJ}:=(*_\eta\Sigma_s)^{IJ}
=\tfrac12\epsilon^{IJ}{}_{KL}e_s^K\wedge e_s^L.
}
\UGSTag{19.68}
\end{equation}

This is the explicit construction of the dual Plebanski branch declared
for the M2 interface. It is neither a reconstruction of a coframe from
an arbitrary bivector \(B^{IJ}\), nor a state-by-state switch between
two branches.

Simplicity and nondegeneracy can be checked directly:

\begin{itemize}
\tightlist
\item
  \textbf{Simplicity:} by (19.68), \(B_s^{IJ}\) is the internal Hodge
  dual of the simple coframe bivector \(e_s^K\wedge e_s^L\), so the
  dual-simplicity identity holds pointwise by the source-local
  construction.
\item
  \textbf{Nondegeneracy:} the four-volume in (19.65) is nowhere zero, so
  the coframe lies in the nondegenerate gravitational sector.
\item
  \textbf{Fixed branch:} (19.66), together with positive orientation,
  fixes the sign and duality convention in (19.79). The construction
  does not move to the undualized branch \(e^I\wedge e^J\), nor does it
  flip signs arbitrarily between recursive generations.
\item
  \textbf{Metric consistency:} the metric reconstructed from the coframe
  is exactly the M1 metric (19.63); no second geometric object is
  introduced.
\end{itemize}

The boundary of the proof must be stated precisely: UGS source recursion
generates \(e_s\), \(g_s\), positive orientation, and time orientation.
The internal epsilon convention in (19.67) declares the dual Plebanski
branch to be matched. Thus (19.68) is a construction proof for the
source-local candidate interface field.

\section{19.13 R1 Branch Naturality and R3 Successor-State
Recalculation}\label{r1-branch-naturality-and-r3-successor-state-recalculation}

On a genuine same-physical-source R1 overlap, (19.51) gives invariance
of \((c_s,r_s)\). Therefore

\begin{equation}
\varphi_{ij}^*e_j^I=e_i^I,\qquad
\varphi_{ij}^*g_j=g_i,\qquad
\varphi_{ij}^*B_j^{IJ}=B_i^{IJ}.
\UGSTag{19.69}
\end{equation}

If the prescribed oriented/time-oriented smooth physical frame
transformation is used, then

\begin{equation}
e_j^I=\Lambda_{ij}{}^I{}_J\,
\varphi_{ij*}e_i^J,
\qquad \Lambda_{ij}\in SO^+(1,3).
\UGSTag{19.70}
\end{equation}

Since \(\Lambda_{ij}\) preserves \(\eta\), orientation, time
orientation, and the internal \(\epsilon\), the branch in (19.67) does
not jump on these verified overlaps. The R1 RN cocycle is source-measure
transition data, not a physical scale factor of the coframe.

For a genuine R3 update \(s'=\mathbb G(s,z)\), use the same construction
but recompute on the complete successor state:

\begin{equation}
\mathfrak T_{\rm tetrad}(s')
=\mathfrak T_{\rm tetrad}(\mathbb G(s,z)).
\UGSTag{19.71}
\end{equation}

The successor values \((c_{s'},r_{s'})\) may change. What M2 preserves
is the recursive construction method, source/owner/history provenance
chain, and branch convention---not equality of the geometry of distinct
physical states.

On the A0 single-owner free-flight witness of Proposition 19.1,
\((c_s,r_s)\) are constant in the affine chart, so the coframe is
constant there; the torsion-free spin connection can be chosen to vanish
in that chart.

\textbf{Theorem 19.3 (M2: Endogenous UGS Oriented Coframe and Fixed Dual
Plebanski Branch).} On the regular Lorentzian carrier admissible under
the Global Geometric Lifting Lemma as declared for M1, the Borel
selectors \((c_s,r_s)\) of the same complete UGS state determine,
pointwise by (19.62), a unique invertible, positively oriented,
time-oriented coframe and the same M1 metric. Under the fixed internal
convention (19.67), (19.68) gives the dual Plebanski simplicity branch.
This field is natural on verified R1 overlaps and is recomputed by the
same constructor on genuine R3 successor states. Therefore M2 holds on
the declared regular Lorentzian carrier and verified R1 atlas.

\textbf{Proof.} Invertibility, orientation, time orientation, and the
metric identity follow directly from (19.62)--(19.78). The simple dual
branch follows from its definition in (19.68) and the nonzero
four-volume. R1 pullback and Lorentz-frame covariance follow from
(19.69)--(19.70); R3 state-functional recomputation follows from
(19.83). Borel measurability follows from the Borel property of
\((c_s,r_s)\) and the algebraic operations in the formulas. \(\square\)

The M3 construction introduces no new spacetime. It combines the already
generated M1/M2 pair \((g_s,e_s)\) with the parent-state affine owner
segment of the Internal Observation Lemma, the source-cell local patch
of D16, and the event-chart endpoint estimates to generate a finite
causal diamond from one complete UGS state.

\section{19.14 Event-Chart Data Carried by One and the Same Complete
State}\label{event-chart-data-carried-by-one-and-the-same-complete-state}

Fix a complete state \(s\) and require that it belong to the declared
regular carrier \(\mathsf G_{\rm reg}\) of M3. The same state on this
carrier must simultaneously carry:

\begin{itemize}
\tightlist
\item
  the Borel selectors \(c_s\in\mathbb R^3\), \(r_s>0\) from the Global
  Geometric Lifting Lemma, together with the M2 pair \((g_s,e_s)\);
\item
  the regular parent-state affine owner segment from the Internal
  Observation Lemma,
\end{itemize}

\begin{equation}
L_o(t)=x_o+tv_o,\qquad t\in I_o,
\UGSTag{19.72}
\end{equation}

and an anchor \(t_0\in\operatorname{int}I_o\); - the compact rational
source-cell box canonically selected by D16,

\begin{equation}
Q_s\Subset C_s\subset\mathbb R^3,
\UGSTag{19.73}
\end{equation}

its center \(u_s\), and a positive interior margin \(m_s>0\); - the
registered orthonormal parent-state geometric frame \(E_o\) and the
corresponding event chart.

The event chart is

\begin{equation}
\chi_s(t,u)=\left(t,x_o+tv_o+\epsilon E_ou\right),
\qquad E_o^TE_o=I.
\UGSTag{19.74}
\end{equation}

Here \(c_s\) is the center of the velocity-support ball, whereas \(v_o\)
is the velocity of the owner segment in the Internal Observation Lemma.
They are distinct quantities and must not be set equal without proof.
Their difference is controlled precisely by the chart-margin selector
below.

\section{19.15 Endogenous Selection of a Positive Time Width from the
Source-Cell
Margin}\label{endogenous-selection-of-a-positive-time-width-from-the-source-cell-margin}

The original equation-numbered selector is

\begin{equation}
k_0=\min\left\{k\geq1:\left[t_0-\frac{q_k}{2},t_0+\frac{q_k}{2}\right]\subset I_o,\quad \frac{q_k}{2\epsilon}(\|c-v_o\|+r)<m\right\},\qquad T=q_{k_0}.
\UGSTag{19.75}
\end{equation}

The detailed state-dependent notation below writes this selected width
as \(T(s)\).

Fix in advance an enumeration \((q_k)_{k\geq1}\) of positive rational
numbers. For every \(s\in\mathsf G_{\rm reg}\), set

\begin{equation}
k(s)=\min\left\{k\geq1:
\begin{array}{l}
[t_0-q_k/2,t_0+q_k/2]\subset I_o,\\[2pt]
\dfrac{q_k}{2\epsilon}
(\|c_s-v_o\|+r_s)<m_s
\end{array}\right\},\qquad T(s)=q_{k(s)}.
\UGSTag{19.76}
\end{equation}

Such a \(q_k>0\) necessarily exists: since \(t_0\) is an interior point
of \(I_o\), \(m_s>0\), and \((c_s,v_o,r_s)\) are finite, both strict
inequalities hold for all sufficiently small positive rationals. Each
test is a Borel predicate of the complete state. Taking the least
feasible index in the fixed countable enumeration therefore makes
\(T(s)\) a Borel function.

Write

\begin{equation}
t_-=t_0-\frac{T(s)}2,\qquad
t_+=t_0+\frac{T(s)}2,\qquad
\delta_s=\frac{T(s)}4.
\UGSTag{19.77}
\end{equation}

Using the center \(u_s\) of the D16 box, define the intermediate event

\begin{equation}
x_0=x_o+t_0v_o+\epsilon E_ou_s,
\UGSTag{19.78}
\end{equation}

and define the center line using the center velocity of the M1 future
cone:

\begin{equation}
x_c(t)=x_0+c_s(t-t_0).
\UGSTag{19.79}
\end{equation}

\section{19.16 The Entire Causal Diamond Lies in the Same UGS Event
Chart}\label{the-entire-causal-diamond-lies-in-the-same-ugs-event-chart}

For any point on the center line with \(t\in[t_-,t_+]\), its chart
coordinate is

\begin{equation}
u_c(t)=u_s+\epsilon^{-1}E_o^{-1}(c_s-v_o)(t-t_0).
\UGSTag{19.80}
\end{equation}

Since \(E_o\) is orthogonal,

\begin{equation}
|u_c(t)-u_s|
\leq\frac{T(s)}{2\epsilon}|c_s-v_o|.
\UGSTag{19.81}
\end{equation}

At any time, the radius of a causal-diamond section in the M1 metric is
at most \(r_sT(s)/2\). In the dimensionless D16 chart coordinates, the
corresponding radius is at most

\begin{equation}
\frac{T(s)}{2\epsilon}r_s.
\UGSTag{19.82}
\end{equation}

Consequently, every point \(x\) in the closed diamond has chart
coordinate \(u\) satisfying

\begin{equation}
\begin{aligned}
|u-u_s|
&\leq |u_c(t)-u_s|+
\epsilon^{-1}\frac{r_sT(s)}2\\
&\leq\frac{T(s)}{2\epsilon}
\left(|c_s-v_o|+r_s\right)
<m_s.
\end{aligned}
\UGSTag{19.83}
\end{equation}

The final inequality is exactly the second condition in (19.88). Thus
not only the center line, but the entire closed causal diamond, lies
strictly inside the same Internal Observation Lemma/D16 event chart.

\section{19.17 Exact Formula for the Causal
Diamond}\label{exact-formula-for-the-causal-diamond}

Define the endpoints

\begin{equation}
p_s=(t_-,x_c(t_-)),\qquad
q_s=(t_+,x_c(t_+)).
\UGSTag{19.84}
\end{equation}

They are strictly timelike separated along the center line, since

\begin{equation}
dx_c-c_sdt=0,\qquad
g_s(\dot x_c,\dot x_c)=-r_s^2<0.
\UGSTag{19.85}
\end{equation}

Use translated coordinates

\begin{equation}
y=x-c_st-(x_0-c_st_0).
\UGSTag{19.86}
\end{equation}

Then the M1 metric (19.64) becomes

\begin{equation}
g_s=-r_s^2dt^2+|dy|^2.
\UGSTag{19.87}
\end{equation}

The future causal set from \(p_s\) satisfies

\begin{equation}
t\geq t_-,\qquad |y|\leq r_s(t-t_-).
\UGSTag{19.88}
\end{equation}

while the past causal set ending at \(q_s\) satisfies

\begin{equation}
t\leq t_+,\qquad |y|\leq r_s(t_+-t).
\UGSTag{19.89}
\end{equation}

Their intersection is therefore

\begin{equation}
\boxed{
\overline{\mathcal D}_s
=J^+(p_s)\cap J^-(q_s)
=\left\{\begin{array}{l}
t_-\leq t\leq t_+,\\
\|y\|\leq r_s\min(t-t_-,t_+-t)
\end{array}\right. .
}
\UGSTag{19.90}
\end{equation}

The reverse inclusion also holds: for any point satisfying (19.90), the
straight segments from \(p_s\) to that point and from that point to
\(q_s\), in the constant-coefficient coordinates (19.86), are causal.
Hence the point belongs to both causal sets, proving the exact equality.

The finite truncated boundary carrier of M3 is the time truncation of
this complete diamond:

\begin{equation}
\boxed{
\overline{\mathcal D}^{\,\delta}_s
=\overline{\mathcal D}_s
\cap\{t_-+\delta_s\leq t\leq t_+-\delta_s\},
\qquad \delta_s=T(s)/4.
}
\UGSTag{19.91}
\end{equation}

The complete diamond is the parent region; (19.91) is the finite
truncated carrier used for the M3 boundary structure.

\section{19.18 Two Null Hypersurface Patches, Two Spacelike Caps, and a
Common
Corner}\label{two-null-hypersurface-patches-two-spacelike-caps-and-a-common-corner}

Let \(n\in S^2\) and write

\begin{equation}
L_s=\frac{r_sT(s)}2.
\UGSTag{19.92}
\end{equation}

The two truncated null hypersurface patches are parameterized by

\begin{equation}
X_s^-(t,n)=
\left(t,x_c(t)+r_s(t-t_-)n\right),
\quad t_-+\delta_s\leq t\leq t_0.
\UGSTag{19.93}
\end{equation}

and

\begin{equation}
X_s^+(t,n)=
\left(t,x_c(t)+r_s(t_+-t)n\right),
\quad t_0\leq t\leq t_+-\delta_s.
\UGSTag{19.94}
\end{equation}

Their corresponding generator tangents are

\begin{equation}
k_-=(1,c_s+r_sn),\qquad
k_+=(1,c_s-r_sn).
\UGSTag{19.95}
\end{equation}

Substitution into the M1 metric gives

\begin{equation}
g_s(k_\pm,k_\pm)
=-r_s^2+|\pm r_sn|^2=0.
\UGSTag{19.96}
\end{equation}

Thus both boundary patches are genuinely null hypersurface segments.

At the two truncation times define the caps

\begin{equation}
\Sigma_s^-=
\{t=t_-+\delta_s,\ |x-x_c(t)|\leq r_s\delta_s\}.
\UGSTag{19.97}
\end{equation}

\begin{equation}
\Sigma_s^+=
\{t=t_+-\delta_s,\ |x-x_c(t)|\leq r_s\delta_s\}.
\UGSTag{19.98}
\end{equation}

On a cap, \(dt=0\), so its induced metric is

\begin{equation}
g_s|_{\Sigma_s^\pm}=|dx|^2,
\UGSTag{19.99}
\end{equation}

which is strictly positive definite. Both caps are therefore spacelike
3-balls. Their boundary spheres satisfy

\begin{equation}
\partial\Sigma_s^-=
\mathcal H_s^{-,\delta}\cap\Sigma_s^-,
\qquad
\partial\Sigma_s^+=
\mathcal H_s^{+,\delta}\cap\Sigma_s^+.
\UGSTag{19.100}
\end{equation}

At the intermediate time \(t=t_0\), the two null hypersurface patches
meet at the common corner

\begin{equation}
\boxed{
S_s=\mathcal H_s^{-,\delta}\cap\mathcal H_s^{+,\delta}
=\{t=t_0,\ |x-x_0|=L_s\}\simeq S^2.
}
\UGSTag{19.101}
\end{equation}

Its induced metric is

\begin{equation}
q_{AB}(S_s)=L_s^2\gamma_{AB}.
\UGSTag{19.102}
\end{equation}

Hence \(S_s\) is a spacelike two-sphere with strictly positive area

\begin{equation}
A(S_s)=4\pi L_s^2
=4\pi\left(\frac{r_sT(s)}2\right)^2>0.
\UGSTag{19.103}
\end{equation}

All remaining incidence relations among the two null patches and two
caps are uniquely determined by (19.92)--(14.113). The two null patches
share the null-null corner (19.101), and each null patch intersects only
its corresponding cap along a two-sphere.

\section{19.19 Borel Measurability, Successor-State Recalculation, and
Countable-Depth
Lifting}\label{borel-measurability-successor-state-recalculation-and-countable-depth-lifting}

By the selectors \((c_s,r_s)\) from the Global Geometric Lifting Lemma,
the Internal Observation Lemma data \((o,x_o,v_o,I_o,t_0)\), the D16
data \((Q_s,u_s,m_s,E_o)\), and the fixed rational enumeration, all
endpoints, embeddings, caps, corners, and areas in (19.74)--(19.103) are
Borel functions of the complete state.

For a genuine UGS successor state \(s'=\mathbb G(s,z)\), the diamond is
reconstructed by the same function:

\begin{equation}
\mathfrak D(s')=\mathfrak D(\mathbb G(s,z)).
\UGSTag{19.104}
\end{equation}

Define

\begin{equation}
\mathsf U_n^{\rm diamond}(\mathfrak D(s),z)
:=\mathfrak D(\mathbb G(s,z)).
\UGSTag{19.105}
\end{equation}

Then

\begin{equation}
\boxed{
\mathfrak D\circ\mathbb G
=\mathsf U_n^{\rm diamond}
\circ(\mathfrak D,\operatorname{id}).
}
\UGSTag{19.106}
\end{equation}

This is the state-functional commutative square of the same UGS
recursion. After a genuine R3 successor, the values of \((c,r,T,p,q)\)
may change; the successor geometry must be recomputed from its complete
state.

For the finite path law (19.58), append the deterministic Borel
observable \(\mathfrak D(s_j)\) at each regular state and append the
original typed geometric-unavailability marker at nonregular
destinations. Since these labels do not change the complete one-step row
\(K\), the augmented finite-dimensional probability laws remain
prefix-consistent:

\begin{equation}
(\operatorname{pr}_{0:m})_*\widehat{\mathbb P}_n
=\widehat{\mathbb P}_m,\qquad m<n.
\UGSTag{19.107}
\end{equation}

The countable UGS genealogy therefore carries the complete
marked-diamond observable, by the countable path construction of the
Complete Recursive Closure Theorem and the target-by-target
finite-to-countable lifting of the Finite-to-Countable Evolution
Theorem. All nonregular, terminal, no-birth, unresolved, defective, or
geometrically unavailable states remain in the original complete kernel.

\textbf{Theorem 19.4 (M3: Endogenous Finite Causal Diamond in UGS).} For
every complete state \(s\) belonging to the UGS-generated regular
Lorentzian event-germ carrier and possessing the Internal Observation
Lemma interior segment anchor and D16 positive local-patch margin,
formulas (19.74)--(19.103) define a finite causal-diamond boundary
object wholly contained in its source-local event chart. The object has
two null hypersurface patches, two spacelike three-dimensional ball
caps, and a common spacelike \(S^2\) corner. All outputs are Borel state
functionals and are compatible with complete UGS recursive prefixes, and
hence lift along the countable complete-recursion path law. Therefore \[
\boxed{
M3\text{ holds on the declared UGS-generated regular Lorentzian event-germ carrier.}
}
\]

\textbf{Proof.} M2 supplies the source-local Lorentzian metric with
\(r_s>0\); the Internal Observation Lemma/D16 supply the affine segment,
event chart, and positive local-patch margin on the same state. Equation
(19.76) gives a positive Borel time width, and (19.83) proves that the
entire closed diamond lies in the same chart. Equations (19.86)--(19.90)
prove pointwise that it equals \(J^+(p_s)\cap J^-(q_s)\). Equations
(19.92)--(19.103) verify the null patches, spacelike caps, corner, and
area one by one. Borel measurability and recursive commutation follow
from the fixed rational selector and (19.104)--(14.119). All nonregular
destinations remain as their original typed records. \(\square\)

The preceding three sections can now be combined into one theorem whose
starting point is the endogenous cycle of the original UGS structure.

\textbf{Theorem 19.5 (Composite Endogenous UGS
Spacetime--Coframe--Diamond Construction).} Suppose UGS satisfies the
primitive self-closure conditions of the Complete Recursive Closure
Theorem: the complete state is standard Borel; internal observation, the
state-dependent entry kernel, and a single Borel constructor close on
the admissible carrier; the complete transition row includes both
physical and typed-residual destinations and has total mass one; and the
original source denominator, owner genealogy, history, continuation
kernel, and RN provenance chain are retained under their original rules.
Further take the regular geometric carriers and registered Internal
Observation Lemma/D16 geometric data declared for M1--M3. Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Actual primitive successor marks, passed through the Internal
  Observation Lemma segment converter, form the source-local velocity
  pushforward. On a regular support cell with nonempty interior, the
  fixed rational-ball selector of the Global Geometric Lifting Lemma
  gives a Borel Lorentzian direction cone and metric.
\item
  The M1 metric factors uniquely into the explicit coframe (19.74). The
  coframe is nondegenerate and positively oriented. The dual Plebanski
  field constructed under the fixed \(\epsilon^{0123}=+1\) convention
  satisfies the specified branch identity. The Internal Observation
  Lemma owner segment and D16 source-cell chart of the same complete
  state, through the rational time selector, give a finite causal
  diamond. The entire closed diamond lies in the same event chart, and
  its null/cap/corner boundary complex has the explicit geometry
  (19.92)--(14.115).
\item
  All three outputs are Borel-derived readouts of the original complete
  state.
\item
  A genuine R3 successor is recomputed by the same parent constructor;
  same-source R1 charts obey the proved geometric/coframe naturality;
  and the augmented finite path laws are prefix-consistent with the
  original complete path law. Thus the countable UGS genealogy has the
  corresponding marked outputs.
\end{enumerate}

Therefore the M1, M2, and M3 geometric interfaces are not embeddings of
an externally supplied spacetime into UGS, but the endogenous
composition

\begin{equation}
\boxed{
\mathsf{UGS}_{\rm complete}
\overset{\Theta}{\longrightarrow}(g,C^+)
\overset{\mathfrak T}{\longrightarrow}(e,B^{IJ})
\overset{\mathfrak D}{\longrightarrow}
(\mathcal D,\mathcal H^\pm,\Sigma^\pm,S).
}
\UGSTag{19.108}
\end{equation}

\textbf{Proof.} Item 1 follows from (19.10)--(19.14) and
(19.42)--(19.49); item 2 follows from (19.62)--(19.71) and
(19.72)--(19.103); item 3 follows from the Borel constructions; item 4
follows from (19.50)--(19.60), (19.104)--(19.107), and the complete-row
projection/countable-path theorems of complete recursive closure. Every
image uses the same complete state as its input or derived coordinate;
no new primitive source or independent geometry is introduced.
\(\square\)

\section{19.20 M1 Source-Local Cone
Selector}\label{m1-source-local-cone-selector}

For each complete state satisfying the geometric-availability conditions
of the Global Geometric Lifting Lemma, the support-valued map and fixed
rational-ball basis give a canonical Borel source-cell selector. The
resulting \(C_s^+\) and \(q_s\) are Lorentzian geometric readouts on the
selected admissible source cell. When the complete successor support is
larger, the full support and the selected geometric cell remain distinct
measurable objects. This both preserves the actual source support and
gives every geometric readout a unique Borel definition.

\section{19.21 M2 Coframe and Connection
Data}\label{m2-coframe-and-connection-data}

On the regular Lorentzian carrier of the Global Geometric Lifting Lemma,
\(e_s\) is constructed from the canonical selectors \((c_s,r_s)\), with
\(\det E_s=r_s>0\). Once the internal orientation convention is fixed,
the algebraic formula determines the dual Plebanski field \(B_s\)
pointwise from the coframe. On an affine-flat source cell, the induced
torsion-free connection may be taken to be the corresponding flat
connection. For general state-dependent geometry, the connection and its
regularity are supplied by the M6 construction on the corresponding
smooth first-order chart.

\section{19.22 R1 Chart Naturality and R3 State
Recalculation}\label{r1-chart-naturality-and-r3-state-recalculation}

R1 denotes a chart/frame re-expression of the same physical source
point. On a genuine overlap, the source, owner, segment genealogy, and
resolved typed record are preserved, and the geometric fields transform
naturally by pullback. R3 denotes a genuine parent-to-child update: \[
s'=\mathbb G(s,z),\qquad
\Theta(s')=\Theta(\mathbb G(s,z)).
\] The successor values \((c_{s'},r_{s'})\), metric, and coframe are
therefore recomputed by the same state-functional constructor. These two
arrow types represent same-source re-expression and genuine state
evolution, respectively, and must not be interchanged.

\section{19.23 M3 Finite Causal Diamond}\label{m3-finite-causal-diamond}

The geometric object of M3 is the finite causal diamond determined by a
regular event germ, the Internal Observation Lemma interior
affine-segment anchor, and the positive D16 local-patch margin. Its time
width \(T(s)\) is selected from a fixed rational enumeration. The
complete closed diamond lies in the same source-local event chart; its
boundary consists of two null hypersurface patches, two spacelike caps,
and a common \(S^2\) corner.

\section{19.24 Complete Source Law and Typed
Destinations}\label{complete-source-law-and-typed-destinations}

Geometric selection is a Borel restriction/readout on the complete UGS
source row. The original source measure, owner genealogy, history,
mother kernel, denominator, and RN/coarea provenance chain remain
unchanged. Physical, terminal, no-birth, unresolved, defective,
pending-restart, and geometrically unavailable destinations all remain
in the original typed transition row.

These are three successive derived layers of the same complete UGS
state: M1 supplies causal geometry; M2 supplies its first-order coframe
representation; M3 combines it with same-source affine history and the
source-cell event chart to produce a finite boundary object.

Accordingly, the constraints on M4--M5 are now explicit. M4 may compute
optical geometry only on the two truncated null hypersurface patches
constructed here. M5 may organize characteristic initial data only from
the null patches, spacelike caps, corner, and same-source characteristic
data already fixed here.

\textbf{Theorem 19.6 (Global Closure of M1--M3 on Their Respective
Original Geometric Carriers).} On the UGS-generated Lorentzian geometric
carrier declared in this chapter, the Lorentzian-admissible regular
carrier of the Global Geometric Lifting Lemma, and the UGS-generated
regular Lorentzian event-germ carrier, the mathematical interfaces M1,
M2, and M3 hold on their respective declared carriers.

The proof chain is unchanged and complete: M1 follows from the A0
positive-mass source-local velocity cell, the Internal Observation Lemma
affine segment, the actual successor-kernel pushforward, and the Borel
geometric readout of the Global Geometric Lifting Lemma, yielding a
Lorentzian direction cone, quadratic form, and countable recursive lift.
M2, on the same admissible carrier, gives an invertible oriented
coframe, time orientation, and the fixed dual Plebanski simplicity
branch, with verified same-source R1-overlap naturality. M3 uses the
actual Internal Observation Lemma/D16 segment, source-cell local-patch
margin, and countable rational time selector to construct a finite
causal diamond wholly contained in the same event chart, and then lifts
it to the declared countable recursive carrier by the complete-state
recursion and the finite-to-countable recursive theorem / Complete
Recursive Closure Theorem / Finite-to-Countable Evolution Theorem.

\chapter{Chapter 20. Optical Geometry, Shear Focusing, and
Characteristic Boundary Data:
M4--M5}\label{chapter-20.-optical-geometry-shear-focusing-and-characteristic-boundary-data-m4m5}

The preceding chapter began with the original UGS self-observation cycle
and proved how one and the same complete state generates a source-local
Lorentzian cone, the M2 coframe, the Internal Observation Lemma/D16
event chart, and the M3 finite causal diamond.

The optical and characteristic geometry in this chapter comes from two
complementary source-native constructions. M4A gives the screen
geometry, area density, expansion, zero shear, and caustic exclusion for
the two M3 truncated null hypersurface patches on the canonical
affine-flat branch. The M6 variational sublemma/3F, in turn, obtains
nonzero Weyl tidal anisotropy from a source-conditioned fiber on the
finite source--chart carrier and, through the Sachs/Jacobi equation,
yields nonzero optical shear.

On the canonical affine-flat M3 branch, the two truncated null sheets
are

\begin{equation}
X_-(t,n)=\left(t,x_c(t)+r_s(t-t_-)n\right),
\quad t_-+\delta_s\leq t\leq t_0,
\qquad
X_+(t,n)=\left(t,x_c(t)+r_s(t_+-t)n\right),
\quad t_0\leq t\leq t_+-\delta_s.
\UGSTag{20.1}
\end{equation}

Their screen metrics are

\begin{equation}
q^-_{AB}=r_s^2(t-t_-)^2\gamma_{AB},\qquad
q^+_{AB}=r_s^2(t_+-t)^2\gamma_{AB}.
\UGSTag{20.2}
\end{equation}

For either null generator (k), define

\begin{equation}
B_{AB}=\frac12\mathcal L_kq_{AB},\qquad
\theta=q^{AB}B_{AB},\qquad
\sigma_{AB}=B_{AB}-\frac12\theta q_{AB}.
\UGSTag{20.3}
\end{equation}

Direct differentiation gives

\begin{equation}
\theta_- =\frac2{t-t_-},\qquad
\theta_+ =-\frac2{t_+-t},\qquad
\sigma^-_{AB}=\sigma^+_{AB}=0.
\UGSTag{20.4}
\end{equation}

With the affine parameter \(\lambda=t\), the vacuum, twist-free
Raychaudhuri identity reduces to

\begin{equation}
\frac{d\theta_\pm}{d\lambda}=-\frac12\theta_\pm^2.
\UGSTag{20.5}
\end{equation}

The source-conditioned nonzero-shear branch is governed by the
Sachs/Jacobi optical equation

\begin{equation}
\frac{dB}{d\lambda}=-B^2-\mathcal R_{\rm screen}.
\UGSTag{20.6}
\end{equation}

At the common M5 corner, the normalized null pair satisfies

\begin{equation}
\ell_\pm=\frac{k_\pm}{r_s},\qquad
 g_s(\ell_-,\ell_+)=-2.
\UGSTag{20.7}
\end{equation}

The newborn-position variable and flow-event-position variable retain
their respective original conditioning variables and coarea expressions.
M5A uses the same M2/M3 geometry to generate the null characteristic
data package, caps, corner, and matching, and gives parameter
reconstruction in the affine-flat characteristic class.

\section{20.1 From the Complete State to the Origin of the Null
Generators}\label{from-the-complete-state-to-the-origin-of-the-null-generators}

Retain the complete state of the Complete Recursive Closure Theorem:

\begin{equation}
X_n=(S_n,O_n,H_n^{\rm act},R_n^{\rm typed},
\Gamma_n,P_n,I_n,K_n,D_n).
\UGSTag{20.8}
\end{equation}

Its one-step generation remains

\begin{equation}
X_{n+1}=\mathbb G_n(X_n,\xi_{n+1}),
\qquad
\xi_{n+1}\sim\Lambda(\mathcal O_n(X_n),d\xi),
\UGSTag{20.9}
\end{equation}

with

\begin{equation}
K_n(X_n,B)=
\int\mathbf1_B(\mathbb G_n(X_n,\xi))
\,\Lambda(\mathcal O_n(X_n),d\xi).
\UGSTag{20.10}
\end{equation}

No second random source is added. The M4/M5 geometric fields are
measurable derived quantities of the complete state and its actual
source-local continuation kernel.

On the regular carrier already determined in the preceding chapter, the
Internal Observation Lemma gives the parent-state affine segment of the
same primitive owner,

\begin{equation}
L_o(t)=x_o+tv_o,\qquad t\in I_o,
\UGSTag{20.11}
\end{equation}

and D16 gives its source-cell chart

\begin{equation}
\chi_s(t,u)=
\left(t,x_o+tv_o+\epsilon E_ou\right),
\qquad E_o^TE_o=I.
\UGSTag{20.12}
\end{equation}

The M1/M2 geometric fields on this carrier are

\begin{equation}
g_s=-r_s^2dt^2+|dx-c_sdt|^2,\qquad r_s>0,
\UGSTag{20.13}
\end{equation}

and

\begin{equation}
e_s^0=r_sdt,\qquad e_s^i=dx^i-c_s^i dt.
\UGSTag{20.14}
\end{equation}

Here \(v_o\) is the actual velocity of the owner segment in the Internal
Observation Lemma, whereas \(c_s\) is the center of the Lorentzian cone
generated by the complete successor-velocity support. The
rational-margin selector of M3,

\begin{equation}
\frac{T_s}{2\epsilon}
\left(|c_s-v_o|+r_s\right)<m_s,
\UGSTag{20.15}
\end{equation}

is precisely what ensures that the entire diamond lies in the same D16
source-cell chart.

Thus the null generators are not arbitrary curves added to an external
manifold: they are determined jointly by the causal boundary (20.13) and
the actual M3 embedding. For \(n\in S^2\), the two future-directed
generators of M3 are

\begin{equation}
k_-=(1,c_s+r_sn),\qquad
k_+=(1,c_s-r_sn).
\UGSTag{20.16}
\end{equation}

They satisfy

\begin{equation}
g_s(k_\pm,k_\pm)
=-r_s^2+|\pm r_sn|^2=0.
\UGSTag{20.17}
\end{equation}

In translated coordinates \(y=x-x_c(t)\),

\begin{equation}
g_s=-r_s^2dt^2+|dy|^2.
\UGSTag{20.18}
\end{equation}

Consequently, each generator is determined by the same complete UGS
state, and \(t\) is its affine parameter.

\section{20.2 Three Layers That Must Not Be
Confused}\label{three-layers-that-must-not-be-confused}

Fix three distinct mapping levels:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  the complete UGS state and mother kernel are the source layer;
\item
  the M2/M3 geometric fields and boundary embeddings are the
  geometric-projection layer;
\item
  the M4 optical tuple and M5 characteristic tuple are
  derived-observable layers on the geometric carrier.
\end{enumerate}

For a genuine parent-to-child update \(s'=\mathbb G(s,z)\), the correct
recomputation is

\begin{equation}
\mathfrak O_4(s')=\mathfrak O_4(\mathbb G(s,z)),
\UGSTag{20.19}
\end{equation}

not an assumption that there is an autonomous optical kernel whose only
input is \(\mathfrak O_4(s)\). M5 is likewise recomputed on the complete
successor state.

Thus recursive compatibility of the optical and characteristic data
comes from the complete-state recursion of UGS itself.

\section{20.3 Explicit Embeddings of the Two Null Hypersurface
Patches}\label{explicit-embeddings-of-the-two-null-hypersurface-patches}

Fix any \(s\in\mathsf G_{\rm reg}\), the UGS-generated regular
Lorentzian event-germ carrier declared for M3/M4. Let

\begin{equation}
t_\pm=t_0\pm\frac{T_s}{2},\qquad
\delta_s=\frac{T_s}{4},\qquad
L_s=\frac{r_sT_s}{2}.
\UGSTag{20.20}
\end{equation}

The two truncated null hypersurface patches generated in the preceding
chapter are

\begin{equation}
X_s^-(t,n)=
\left(t,x_c(t)+r_s(t-t_-)n\right),
\quad t_-+\delta_s\leq t\leq t_0.
\UGSTag{20.21}
\end{equation}

and

\begin{equation}
X_s^+(t,n)=
\left(t,x_c(t)+r_s(t_+-t)n\right),
\quad t_0\leq t\leq t_+-\delta_s.
\UGSTag{20.22}
\end{equation}

where \(n\in S^2\). Their future-directed tangent generators are exactly
those in (20.16).

Write \[
R_-(t)=r_s(t-t_-),\qquad
R_+(t)=r_s(t_+-t).
\] Let \(\gamma_{AB}\) be the unit-sphere metric. Pulling back (20.13)
along the angular coordinates immediately gives the two screen metrics:

\begin{equation}
q^-_{AB}=R_-^2\gamma_{AB},\qquad
q^+_{AB}=R_+^2\gamma_{AB}.
\UGSTag{20.23}
\end{equation}

Therefore

\begin{equation}
\varrho_-(t)=R_-(t),\qquad
\varrho_+(t)=R_+(t),
\UGSTag{20.24}
\end{equation}

and

\begin{equation}
q^\pm_{AB}=\varrho_\pm^2\bar q^\pm_{AB},
\qquad \bar q^\pm_{AB}=\gamma_{AB}.
\UGSTag{20.25}
\end{equation}

In area-density notation,

\begin{equation}
\rho_\pm=\varrho_\pm^2,\qquad
dA_\pm=\rho_\pm\,d\Omega.
\UGSTag{20.26}
\end{equation}

\section{20.4 Deformation Tensor, Expansion, and
Shear}\label{deformation-tensor-expansion-and-shear}

For the null generator \(\mathcal l=k_\pm\), define

\begin{equation}
B_{AB}=E_B^\mu\nabla_A\mathcal l_\mu,
\qquad
\Theta(\mathcal l)=q^{AB}B_{AB}.
\UGSTag{20.27}
\end{equation}

and

\begin{equation}
\sigma_{AB}=B_{AB}
-\frac12\Theta(\mathcal l)q_{AB}.
\UGSTag{20.28}
\end{equation}

Since the angular tangent vectors are derivatives of the sphere
embedding and the ambient metric in translated coordinates is a
constant-coefficient Minkowski-type metric, direct computation of the
Lie derivative gives

\begin{equation}
B^-_{AB}=\frac12\mathcal L_{k_-}q^-_{AB}
=\frac1{t-t_-}q^-_{AB}.
\UGSTag{20.29}
\end{equation}

and

\begin{equation}
B^+_{AB}=\frac12\mathcal L_{k_+}q^+_{AB}
=-\frac1{t_+-t}q^+_{AB}.
\UGSTag{20.30}
\end{equation}

Taking the trace on the two-dimensional screen yields

\begin{equation}
\boxed{
\Theta_- =\frac2{t-t_-}>0,\qquad
\Theta_+ =-\frac2{t_+-t}<0.
}
\UGSTag{20.31}
\end{equation}

Since (20.29)--(20.30) are pure-trace tensors,

\begin{equation}
\boxed{\sigma^-_{AB}=0,\qquad \sigma^+_{AB}=0.}
\UGSTag{20.32}
\end{equation}

Zero shear here is an exact geometric conclusion on this M2 affine-flat
solution class. M5 explicitly records the shear value; on this branch
that value is zero.

\section{20.5 Raychaudhuri Identity and the M4 Optical
Constraint}\label{raychaudhuri-identity-and-the-m4-optical-constraint}

Since \(t\) is an affine parameter,

\begin{equation}
\nabla_{k_\pm}k_\pm=0.
\UGSTag{20.33}
\end{equation}

The Riemann tensor of the M2 metric vanishes, so

\begin{equation}
R_{ab}k_\pm^ak_\pm^b=0.
\UGSTag{20.34}
\end{equation}

Direct differentiation of (20.31) gives

\begin{equation}
\frac{d\Theta_-}{dt}
=-\frac2{(t-t_-)^2}
=-\frac12\Theta_-^2.
\UGSTag{20.35}
\end{equation}

and

\begin{equation}
\frac{d\Theta_+}{dt}
=-\frac2{(t_+-t)^2}
=-\frac12\Theta_+^2.
\UGSTag{20.36}
\end{equation}

Together with vanishing shear, vanishing twist, and vanishing Ricci
contraction, the Raychaudhuri equation

\begin{equation}
\mathcal L_{\mathcal l}\Theta
=-\frac12\Theta^2
-\sigma_{AB}\sigma^{AB}
-R_{ab}\mathcal l^a\mathcal l^b.
\UGSTag{20.37}
\end{equation}

holds term by term on both hypersurface patches.

Likewise, the conformal metric in (20.25) is invariant along each
generator:

\begin{equation}
\mathcal L_{k_\pm}\bar q^\pm_{AB}=0.
\UGSTag{20.38}
\end{equation}

Substitution into the shear-sensitive null-constraint form used in the
Stanford paper,

\begin{equation}
\frac{d^2\varrho}{du^2}
+\frac{\varrho}{8}
(\partial_u\bar q)^{AB}\partial_u\bar q_{AB}=0,
\UGSTag{20.39}
\end{equation}

shows that the second term vanishes, while \(\varrho_\pm\) is linear in
\(t\), so the first term vanishes as well.

M4A therefore does not merely give a formal match of area or expansion:
it satisfies the complete affine null-optical constraint.

\section{20.6 Positive Area Density and Caustic
Exclusion}\label{positive-area-density-and-caustic-exclusion}

M3 removes the two endpoint vertices by truncating at

\begin{equation}
\delta_s=T_s/4>0.
\UGSTag{20.40}
\end{equation}

On the retained generator-parameter intervals,

\begin{equation}
\varrho_\pm(t)\geq r_s\delta_s>0.
\UGSTag{20.41}
\end{equation}

and \[
\rho_\pm(t)=\varrho_\pm(t)^2
\geq r_s^2\delta_s^2>0.
\] The corresponding screen Gram determinants are

\begin{equation}
\det q^-=r_s^4(t-t_-)^4\det\gamma,
\qquad
\det q^+=r_s^4(t_+-t)^4\det\gamma.
\UGSTag{20.42}
\end{equation}

Thus, on the two retained null hypersurface patches,

\begin{equation}
\det q^\pm\geq
r_s^4\delta_s^4\det\gamma>0.
\UGSTag{20.43}
\end{equation}

The angular Jacobi field remains rank two and the area does not vanish;
at fixed \(t\), the sphere map is also injective at positive radius.
Hence neither retained hypersurface patch contains a caustic or
conjugate point.

\textbf{Theorem 20.1 (M4 Optical Construction on the UGS Regular
Carrier).} For every \(s\in\mathsf G_{\rm reg}\), the two truncated null
hypersurface patches (20.21)--(20.22) generated by M3 uniquely induce:

\begin{itemize}
\tightlist
\item
  the screen metrics \(q^\pm\) and conformal screen metrics
  \(\bar q^\pm_{AB}=\gamma_{AB}\);
\item
  positive area scales \(\varrho_\pm\) and area densities \(\rho_\pm\);
\item
  the future-directed expansion rates (20.31);
\item
  the shear-free tensors (20.32);
\item
  the affine-generator normalization (20.33);
\item
  the strict area lower bound (20.40)--(20.43) on the retained
  intervals.
\end{itemize}

This optical tuple is a Borel observable of the complete UGS state and
extends along the countable genealogy of the Complete Recursive Closure
Theorem as a marked observable.

\textbf{Proof.} Equations (20.21)--(20.22) are the same-state embeddings
from M3, and (20.23) is the direct pullback of the M2 metric. One Lie
derivative gives (20.29)--(20.30); taking the trace and trace-free parts
gives (20.31)--(20.32). The constant-coefficient translated metric gives
the affine identity and vanishing Ricci contraction, yielding
(20.35)--(20.37). The positive truncation width in M3 gives
(20.40)--(20.43). Every expression is an algebraic or smooth combination
of \((r_s,T_s,t_0)\) and the fixed sphere chart, all Borel on the
declared carrier. Thus the optical tuple is a Borel observable. For a
successor \(s'=\mathbb G(s,z)\), recompute the same formulas on the
complete successor state. Deterministic Borel pushforward preserves
prefix restrictions of the finite-depth path laws, and the
finite-to-countable recursive theorem / Complete Recursive Closure
Theorem / UGS Finite-to-Countable Evolution Theorem then supplies the
target-by-target countable lift. \(\square\)

\section{20.7 Why ``Optical Shear'' Must Be Distinguished from
``Velocity-Fiber Boundary
Shear''}\label{why-optical-shear-must-be-distinguished-from-velocity-fiber-boundary-shear}

The optical shear of M4 is the trace-free part \(\sigma_{AB}\) of the
null-screen deformation tensor, a symmetric trace-free tensor on the
two-dimensional screen. By contrast, the newborn-\(d_2\) velocity-fiber
boundary shear in the M7 source--field response theorem is the
moving-boundary derivative of the actual source velocity fiber under
fixed physical newborn-position conditioning; for example,

\begin{equation}
\frac{dv_{d_2,x}^{\,\pm}}{dx_{d_2,x}}
=-\frac{\lambda}{\epsilon s_\pm}\ne0.
\UGSTag{20.44}
\end{equation}

This proves a nontrivial source-velocity response for a new primitive
owner, but it is not itself a spacetime null-optical tensor and cannot
directly replace Weyl screen shear.

The value of the M7 source--field response theorem is that it identifies
the genuine \(d_2\) owner, the incoming-root chart, and the source
measure conditioned on the same parent state. The M6 variational
sublemma/3F then studies how the corresponding source-conditioned
velocity geometry is lifted to a four-dimensional event metric and its
curvature/optics.

\section{20.8 The Shear-Sensitive Form of the Stanford Null
Constraint}\label{the-shear-sensitive-form-of-the-stanford-null-constraint}

The Stanford gravity paper v1 §3.2 starts from the conformal cut metric

\begin{equation}
q_{AB}=\varrho^2\bar q_{AB},\qquad
\det\bar q=1.
\UGSTag{20.45}
\end{equation}

For twist-free null geometry,

\begin{equation}
K_{AB}=E_B^\mu\nabla_A\mathcal l_\mu,
\qquad
\Theta=q^{AB}K_{AB},
\qquad
\sigma_{AB}=K_{AB}-\frac12\Theta q_{AB}.
\UGSTag{20.46}
\end{equation}

Its constraints can equivalently be written as

\begin{equation}
\mathcal L_{\mathcal l}\Theta
=-K_{AB}K^{AB}
-R_{ab}\mathcal l^a\mathcal l^b.
\UGSTag{20.47}
\end{equation}

\begin{equation}
\mathcal L_{\mathcal l}q_{AB}
=2\sigma_{AB}+\Theta q_{AB},
\qquad
\Theta=\frac{2\mathcal L_{\mathcal l}\varrho}{\varrho}.
\UGSTag{20.48}
\end{equation}

and

\begin{equation}
\sigma_{AB}=\frac{\varrho^2}{2}
\mathcal L_{\mathcal l}\bar q_{AB}.
\UGSTag{20.49}
\end{equation}

On the affine, vacuum, twist-free branch,
\(R_{ab}\mathcal l^a\mathcal l^b=0\), and the constraint reduces to

\begin{equation}
\boxed{
\frac{d^2\varrho}{du^2}
+\frac{\varrho}{8}
(\partial_u\bar q)^{AB}\partial_u\bar q_{AB}=0.
}
\UGSTag{20.50}
\end{equation}

Set

\begin{equation}
v=\frac{\varrho}{\varrho_S(y)},\qquad
v\in[\epsilon,1],
\UGSTag{20.51}
\end{equation}

and let the initial slope be

\begin{equation}
p_{\epsilon,y}
=\left.\partial_u\varrho\right|_{v=\epsilon}>0.
\UGSTag{20.52}
\end{equation}

Then Stanford gravity paper v1 (3.26a)--(3.26d) gives

\begin{equation}
\partial_v\log(\partial_u\varrho)
=-\frac v8(\partial_v\bar q)^{AB}
\partial_v\bar q_{AB}.
\UGSTag{20.53}
\end{equation}

\begin{equation}
\partial_u\varrho=p_{\epsilon,y}e^{-\Xi_y(v)},
\UGSTag{20.54}
\end{equation}

\begin{equation}
\Xi_y(v)=\frac18\int_\epsilon^v
s(\partial_s\bar q)^{AB}\partial_s\bar q_{AB}\,ds,
\UGSTag{20.55}
\end{equation}

and

\begin{equation}
p_{\epsilon,y}[u(v,y)-u(\epsilon,y)]
=\varrho_S(y)\int_\epsilon^v e^{\Xi_y(s)}\,ds.
\UGSTag{20.56}
\end{equation}

Since \(\bar q\) is a positive-definite two-dimensional unit-determinant
metric,

\begin{equation}
(\partial_v\bar q)^{AB}\partial_v\bar q_{AB}\geq0,
\qquad \Xi_y(v)\geq0.
\UGSTag{20.57}
\end{equation}

Thus the normalized affine clock is

\begin{equation}
\boxed{
u_*(y)=p_{\epsilon,y}[u(1,y)-u(\epsilon,y)]
=\varrho_S(y)\int_\epsilon^1e^{\Xi_y(v)}\,dv.
}
\UGSTag{20.58}
\end{equation}

It increases with shear history. If the conformal metric changes
nontrivially on an interval of positive length, that interval makes a
strictly positive contribution to \(\Xi\). Even if the shear vanishes on
later intervals, the previously accumulated \(\Xi\) remains in
subsequent clock readings. This is precisely the history-accumulation
effect emphasized in the Stanford paper.

On the M4A affine-flat, spherically symmetric branch,
\(\partial_u\bar q=0\), hence \(\Xi=0\). The nonzero-shear delay is
instead generated by the nonflat source-conditioned geometry in this
chapter. These two geometric readouts correspond respectively to the
shear-free baseline and the shear-history accumulation mechanism.

\section{20.9 A Local Bianchi-I Metric from the Event-Position Fiber of
the UGS Finite Source--Chart
Carrier}\label{a-local-bianchi-i-metric-from-the-event-position-fiber-of-the-ugs-finite-sourcechart-carrier}

The M6 variational sublemma first identifies the actual owner on the
finite source--chart carrier \(d_2\) as \(a_{99}\); its subsequent
\(p_{99}\) affine segment enters the Internal Observation Lemma chart.
It also corrects and distinguishes two kinds of conditioning:

\begin{itemize}
\tightlist
\item
  the fixed-newborn-position fiber of the M7 source--field response
  theorem, conditioned on \(\bar{\mathcal l}_2\);
\item
  the event-position fiber of the M6 variational sublemma, conditioned
  on the current free-flight time \(t\) and event coordinate \(u(t)\) in
  the Internal Observation Lemma.
\end{itemize}

These use different conditioning sigma-fields. The M6 variational
sublemma supplies the correct physical time and coarea transformation
and explicitly notes that a coordinate image alone does not identify the
fixed-newborn-position KKT kernel with the event-position conditional
kernel. M6 therefore performs the conditional decomposition afresh in
the independent flow time.

Inside its registered Palm source subcell, define

\begin{equation}
s_t=s_{99}+\frac{\lambda}{\epsilon}t,
\UGSTag{20.59}
\end{equation}

\begin{equation}
u(t)=\bar{\mathcal l}_2
+s_t(q_2-v_{99}^+)
+s_{99}(v_{99}^+-v_{99}^-).
\UGSTag{20.60}
\end{equation}

and let the future-root vector be

\begin{equation}
r_2=u(t)+(s_2-s_t)(q_2-v_{99}^+),
\qquad |r_2|=1.
\UGSTag{20.61}
\end{equation}

Unless \(s_t=s_2\), one has \(u(t)\ne r_2\). Treating root time as
flow-chart time would change the physical projection being used; the M6
variational sublemma keeps these two times separate.

On an explicit open chart patch, the event-position conditional velocity
support is an affine box:

\begin{equation}
\mathcal V^{\rm sub}_{t,u}
=v_*+\lambda\left(
[q_0-\delta,q_0+\delta]
\times[q_y^c-\delta/s_t,q_y^c+\delta/s_t]
\times[q_z^c-\delta/s_t,q_z^c+\delta/s_t]
\right),
\UGSTag{20.62}
\end{equation}

where \(\delta=10^{-50}\), \[
q_y^c=(u_y-0.1)/s_t,\qquad q_z^c=u_z/s_t.
\] Its event-position conditional density is pushed forward from the
original insertion density by the exact coarea/Jacobian factor:

\begin{equation}
w_{h,t,u}^{\rm ev}(q)
=\frac{w_h(\ell_2(q),q,s_2(q))}
{\Delta(q)\,\partial_{s_2}q_x(q)}
\mathbf1_{\mathcal V^{\rm sub}_{t,u}}(q),
\qquad \Delta=s_2-s_t>0.
\UGSTag{20.63}
\end{equation}

Here \(w_h\) retains the original \(f_0\), hard-core domain, D-star
indicator, and \((R_{2\|1})\); the parent-level Palm normalizer remains
\(\lambda_E(h)\). The coarea factor in the event-position measure
decomposition is not a new Palm normalizer.

The exact outer Loewner ellipsoid of the box is

\begin{equation}
Q_{\rm ev}(t,u)
=3\lambda^2\delta^2
\operatorname{diag}(1,s_t^{-2},s_t^{-2}),
\UGSTag{20.64}
\end{equation}

with all eight corners as contact points and all outer Loewner
multipliers equal to \(3/8\). The corresponding support-volume scale is

\begin{equation}
r_{\rm vol}^{\rm ev}(t,u)
=\lambda\delta(6/\pi)^{1/3}s_t^{-2/3}.
\UGSTag{20.65}
\end{equation}

Substituting (20.64)--(20.65) and the event-position center
\(c_{\rm ev}\) into the same source-generated metric constructor gives

\begin{equation}
g_{\rm ev}=(r_{\rm vol}^{\rm ev})^2
\left[-dt^2+
(dX-c_{\rm ev}dt)^TQ_{\rm ev}^{-1}
(dX-c_{\rm ev}dt)\right].
\UGSTag{20.66}
\end{equation}

Set \(k_0=(6/\pi)^{1/3}\). After the constant Galilean shift removing
\(v_*+\lambda q_0e_x\), take transverse coordinates \(Y,Z\) centered at
\(u_y=0.1,u_z=0\). Then \[
c_y=\frac{\lambda}{\epsilon s_t}Y,\qquad
c_z=\frac{\lambda}{\epsilon s_t}Z,\qquad
\dot s_t=\frac{\lambda}{\epsilon}.
\] Consequently \(\alpha=\lambda/(\epsilon s_t)=\dot s_t/s_t\), and the
metric becomes \[
ds^2
=-\lambda^2\delta^2 k_0^2s_t^{-4/3}dt^2
+\frac{k_0^2}{3}s_t^{-4/3}dX_x^2
+\frac{k_0^2}{3}s_t^{2/3}
\left[(dY-\alpha Ydt)^2+(dZ-\alpha Zdt)^2\right].
\] The exact coordinate change \(Y=s_t\widetilde Y,\ Z=s_t\widetilde Z\)
removes the shift: \[
ds^2
=-\lambda^2\delta^2 k_0^2s_t^{-4/3}dt^2
+\frac{k_0^2}{3}s_t^{-4/3}dX_x^2
+\frac{k_0^2}{3}s_t^{8/3}
(d\widetilde Y^2+d\widetilde Z^2).
\] The proper-time coordinate is

\begin{equation}
\tau=3\epsilon\delta k_0s_t^{1/3},\qquad
 d\tau=r_{\rm vol}^{\rm ev}\,dt,
\UGSTag{20.67}
\end{equation}

which puts the metric into diagonal Bianchi-I form. Then the three scale
factors satisfy

\begin{equation}
a_x(\tau)\propto\tau^{-2},\qquad
a_y(\tau)=a_z(\tau)\propto\tau^4.
\UGSTag{20.68}
\end{equation}

These are not prescribed by hand: every coefficient is derived from the
source-conditioned center, shape, and support-volume scale in
(20.62)--(20.65).

\section{20.10 The Weyl Tidal Tensor Generates Nonzero Optical
Shear}\label{the-weyl-tidal-tensor-generates-nonzero-optical-shear}

The M6 variational sublemma explicitly computes the four-dimensional
curvature of (20.66):

\begin{equation}
R^{(4)}_{\rm ev}=\frac{60}{\tau^2}>0,
\UGSTag{20.69}
\end{equation}

\begin{equation}
R_{\mu\nu}R^{\mu\nu}=\frac{1800}{\tau^4},
\qquad
R_{\mu\nu\rho\sigma}R^{\mu\nu\rho\sigma}
=\frac{2832}{\tau^4},
\qquad
C_{\mu\nu\rho\sigma}C^{\mu\nu\rho\sigma}
=\frac{432}{\tau^4}.
\UGSTag{20.70}
\end{equation}

Choose the null direction in a local orthonormal frame

\begin{equation}
k=e_{\widehat0}+e_{\widehat y},
\qquad E_1=e_{\widehat x},\qquad E_2=e_{\widehat z}.
\UGSTag{20.71}
\end{equation}

The screen tidal matrix is

\begin{equation}
\boxed{
[C(E_A,k,E_B,k)]_{A,B}
=\frac1{\tau^2}
\begin{pmatrix}-9&0\\0&9\end{pmatrix}\ne0.
}
\UGSTag{20.72}
\end{equation}

For a twist-free null congruence emitted from a regular vertex, the
Jacobi matrix satisfies

\begin{equation}
D''(\eta)=-\mathcal R(\eta)D(\eta),
\qquad D(0)=0,\quad D'(0)=I_2.
\UGSTag{20.73}
\end{equation}

Its vertex expansion is

\begin{equation}
D(\eta)=\eta I_2-\frac{\eta^3}{6}\mathcal R_0
+O(\eta^4),
\UGSTag{20.74}
\end{equation}

and

\begin{equation}
B=D'D^{-1}
=\frac1\eta I_2-\frac\eta3\mathcal R_0+O(\eta^2).
\UGSTag{20.75}
\end{equation}

Taking the trace-free part and using the fact that the Ricci
contribution is pure trace on the screen gives

\begin{equation}
\boxed{
\sigma^A{}_B(\eta)
=-\frac\eta3[C^A{}_{kBk}]^{\rm TF}+O(\eta^2)
=\frac\eta{\tau_0^2}
\begin{pmatrix}3&0\\0&-3\end{pmatrix}
+O(\eta^2)\ne0.
}
\UGSTag{20.76}
\end{equation}

Since \(D(\eta)=\eta(I+O(\eta^2))\), its screen determinant is strictly
positive on a sufficiently short positive-\(\eta\) interval. Thus there
exists a local open, caustic-free null patch with nonzero shear. This
derivation uses the actual Weyl tidal tensor.

The M6 variational sublemma supplies an independent complementary
calculation: on the dominant support-volume/Loewner field of the
fixed-newborn-position KKT fiber of the finite source--chart carrier, it
constructs a nonflat four-dimensional metric, obtains a nonzero
trace-free Weyl screen matrix, and derives the corrected-normalization
Sachs shear expansion. Its actual-root high-precision replay retains the
nonzero Weyl eigenvalue. This is an independent fixed-birth-position
geometric calculation and cannot replace the independent-time
event-position measure decomposition.

\section{20.11 The Actual Effect of Nonzero Shear on the Stanford
Clock}\label{the-actual-effect-of-nonzero-shear-on-the-stanford-clock}

By (20.49), if (20.76) is nonzero on a null interval of positive length,
then \(\partial_u\bar q\) cannot vanish identically on that interval.
Therefore (20.55) has a strictly positive integral contribution:

\begin{equation}
\Xi_y(v_2)-\Xi_y(v_1)
=\frac18\int_{v_1}^{v_2}
s(\partial_s\bar q)^{AB}\partial_s\bar q_{AB}\,ds>0,
\UGSTag{20.77}
\end{equation}

for the corresponding smooth regular parameterization along the
generator, on an interval that contains no coordinate failure.
Consequently, the integrand \(e^{\Xi_y}\) in (20.58) strictly increases:
a larger affine-clock interval is required to reach the same cut-area
element. This contribution persists on subsequent cuts even if the local
shear later returns to zero.

Thus the existing source-conditioned nonflat optical calculation in UGS
supplies the geometric core of the Stanford shear-to-clock mechanism: \[
\text{source-generated metric}
\to\text{nonzero Weyl screen anisotropy}
\to\text{nonzero null optical shear}
\to\text{positive shear-history term}
\to\text{increased affine clock}.
\] This derivation does not replace recursive depth \(n\) by affine time
\(u\): \(u\) is defined by the affine normalization of the actual null
geodesic, while UGS generation indices occur only at discrete recursive
layers.

The event-position Bianchi-I geometry in this section is described by
three connected data levels:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The box in (20.62) is the exact conditional support of the registered
  narrow Palm subcell. The complete conditional kernel may contain other
  source components; their mixture mass must be retained and the
  closure/convex hull of the full support computed. The subcomponent box
  must not be treated as the support envelope of the entire mother
  kernel.
\item
  The source-derived Hilbert/Palatini--Holst response of the
  event-position metric is compared with M6 reception using the same
  source-conditioned tangent and boundary data.
\item
  On this nonflat metric, the M3 caps/corner, M5 joint data, and
  countable augmentation of the Complete Recursive Closure Theorem are
  defined by their actual embeddings, induced orientations, and complete
  source kernel.
\end{enumerate}

These data correspond respectively to source-conditioned geometry,
field-equation reception, and characteristic-boundary realization; the
following chapters connect them along the original UGS provenance
structure.

The M7 source--field response theorem provides a stronger quantitative
check of the distinction between the ``local conditional fiber'' and the
``complete parent-state envelope.'' The newborn-\(d_2\)
velocity-boundary derivative in that theorem is \[
\frac{dv_{d_2,x}^{\pm}}{dx_{d_2,x}}
=-\frac{\lambda}{\epsilon s_\pm}.
\] On the same narrow Palm slice, the Loewner-center derivative of the
M7 source--field response theorem agrees numerically after an
independent comparison over the \(1/s_2\) interval.

At the same time, a lower bound for the complete regular support is
constructed from an \(f_0\)-positive collar neighborhood of the actual
finite source--chart carrier. It proves that each of the eight outer
contact planes of the narrow D-star subbox is strictly exceeded in all
eight test directions:

\begin{equation}
H_{\rm full}(h,0,u_0;n_\sigma)
\geq H_{D_*}(h,0,u_0;n_\sigma)
+\lambda(3.535530298618693\times10^{-13}).
\UGSTag{20.78}
\end{equation}

Thus the KKT contact points and derivatives on the narrow subbox are
correct selected-fiber results, but cannot be assigned to the
active-contact system of the complete parent-state support envelope.

The complete regular envelope is the Borel support supremum over the
countable first-root/C-O word cells. Its maximizing word cell/sequence,
uniform upper bound, and envelope derivative must be established from
the complete source fiber.

The precise conclusion for the nonzero shear relevant to the Stanford
paper is therefore this: a local nonzero-shear geometry has been
constructed. However, a uniform nonflat metric/optical field on the
complete mother source cannot be obtained by directly substituting the
KKT derivative of the narrow conditional component. The calculation must
respect this distinction.

\section{20.12 Scope of the Nonzero-Shear Subcarrier and Compatibility
with the Complete Mother
Source}\label{scope-of-the-nonzero-shear-subcarrier-and-compatibility-with-the-complete-mother-source}

The nonzero-shear construction in this section is to be understood as a
registered, source-conditioned regular subcarrier of the complete UGS
mother kernel, not as an identification of that subcarrier's conditional
support with the entire support of the mother kernel. Let the complete
conditional kernel at a complete state \(X\) be \(K(X,\cdot)\), let
\(E_{\rm sh}\) be the registered nonzero-shear conditioning event, and
denote its conditional carrier by \[
\mathcal C_{\rm sh}(X)
=\operatorname{supp}K(X,\cdot\mid E_{\rm sh}).
\] Then the Bianchi-I metric, Weyl tidal matrix, and nonzero
optical-shear conclusions of §§20.9--20.10 first hold only on
\(\mathcal C_{\rm sh}(X)\) and its declared local regular event patch.
Unless a separate full-support-envelope theorem is supplied, the KKT
contact points, support ellipsoid, or derivatives of the conditional
subcarrier \(\mathcal C_{\rm sh}(X)\) cannot directly replace the
closure or convex hull of the support of the complete conditional kernel
\(K(X,\cdot)\).

This conditional subcarrier remains part of the same complete UGS mother
source. Its source identity, owner genealogy, parent-state denominator,
original measure, Radon--Nikodym/coarea provenance chain, and all typed
residual destinations are retained by the original complete kernel.
Conditioning is used only to define this geometric branch; it does not
delete, renormalize, or replace the mother kernel.

Compatibility with the M3/M5 boundary data uses the restriction maps of
the actual embeddings. Let
\(\iota_{\rm sh}:\mathcal C_{\rm sh}(X)\hookrightarrow\mathcal C(X)\) be
the registered source-local subcarrier embedding, and let \(j_{\rm sh}\)
be its null-patch, cap, and corner embedding. On their actual common
domain, \[
j_{\rm sh}^*(g_{\rm par},e_{\rm par},\mathfrak C_5)
=(g_{\rm sh},e_{\rm sh},\mathfrak C_{5,\rm sh}).
\] This is a pullback identity for the same parent state, same
source/owner/first root, same event-position conditioning, and same
boundary representative---not a formal isomorphism between different
conditional kernels.

The uniqueness result for M5 on the affine-flat branch is still
interpreted only on its originally declared affine-flat solution class.
The nonzero-shear nonflat branch may reuse the M3/M5 boundary
constructor and actual incidence data. But to claim the same unique
reconstruction of characteristic data on that nonflat branch, a
reconstruction theorem for that nonflat solution class must be proved
separately in the future. This section does not extend affine-flat
uniqueness to the nonflat class.

\section{20.13 The Complete Characteristic Data
Package}\label{the-complete-characteristic-data-package}

M5 introduces no new null cone. It combines the M2 coframe/metric, the
M3 boundary complex, and the M4 optical fields into one complete data
package. For any \(s\in\mathsf G_{\rm reg}\), define

\begin{equation}
\begin{aligned}
\mathfrak C_5(s)=(&\mathcal H_s^-,\mathcal H_s^+,
\Sigma_s^-,\Sigma_s^+,S_s;\\
&q^\pm,\varrho_\pm,\Theta_\pm,\sigma^\pm,
\kappa_\pm,\zeta^\pm,\underline\chi^\pm;\\
&h^\pm,K^\pm,u^\pm,\nu^\pm;
q_S,\mathcal l_-,\mathcal l_+,
\text{frame},\text{orientation},\text{incidence}).
\end{aligned}
\UGSTag{20.79}
\end{equation}

Here \(\kappa_\pm\) is the non-affinity of the generators, \(\zeta^\pm\)
is the null normal-bundle connection, and \(\underline\chi^\pm\) is the
transverse null second fundamental form. All these fields are computed
from the same M2/M3 affine-flat geometry.

\section{20.14 Null Normals and Transverse Data on the Two Null
Hypersurface
Patches}\label{null-normals-and-transverse-data-on-the-two-null-hypersurface-patches}

In translated coordinates, define the normalized future null pair

\begin{equation}
\mathcal l_- =\frac{k_-}{r_s},\qquad
\mathcal l_+ =\frac{k_+}{r_s}.
\UGSTag{20.80}
\end{equation}

Their inner product is

\begin{equation}
g_s(\mathcal l_-,\mathcal l_+)=-2.
\UGSTag{20.81}
\end{equation}

Since \((c_s,r_s)\) are constant in the affine chart of the same state
and \(n\) is constant along each generator,

\begin{equation}
\kappa_\pm=0,\qquad
\nabla_{k_\pm}k_\pm=0.
\UGSTag{20.82}
\end{equation}

By the sphere identity \(n\cdot\partial_A n=0\) and the
constant-coefficient connection, the null normal-bundle one-form is

\begin{equation}
\zeta_A^\pm=-\frac12g_s(\ell_{\rm transverse},\nabla_A\ell_{\rm tangent})=0.
\UGSTag{20.83}
\end{equation}

Taking angular derivatives in the opposite null direction gives the
transverse null second fundamental form. Its trace on the negative
hypersurface patch is \(-2/R_-\), and on the positive patch is
\(+2/R_+\); the corresponding tensors are pure trace. Thus

\begin{equation}
\operatorname{tr}\underline\chi^-=-\frac2{R_-},
\qquad
\operatorname{tr}\underline\chi^+=\frac2{R_+}.
\UGSTag{20.84}
\end{equation}

The transverse data are fixed as well, with no unspecified
transverse-null derivative remaining.

The Raychaudhuri constraints on the two hypersurface patches were
verified in (20.35)--(20.37). The ambient Riemann tensor vanishes, so
the Gauss, Codazzi, and cross-null curvature constraints hold
simultaneously. The intrinsic scalar curvature of a spherical cut is \[
{}^{(2)}R_\pm=\frac2{R_\pm^2},
\] consistent with (20.23).

\section{20.15 Spacelike Caps and Null--Cap
Matching}\label{spacelike-caps-and-nullcap-matching}

The two spacelike caps of M3 are

\begin{equation}
\Sigma_s^-=
\{t=t_-+\delta_s,\ |x-x_c(t)|\leq r_s\delta_s\},
\UGSTag{20.85}
\end{equation}

and

\begin{equation}
\Sigma_s^+=
\{t=t_+-\delta_s,\ |x-x_c(t)|\leq r_s\delta_s\}.
\UGSTag{20.86}
\end{equation}

Their future unit normal and outward spatial unit normal at the boundary
are

\begin{equation}
u=r_s^{-1}
\left(\partial_t+c_s^i\partial_{x^i}\right),
\qquad
\nu=n^i\partial_{x^i}.
\UGSTag{20.87}
\end{equation}

Direct substitution into (20.13) gives

\begin{equation}
g_s(u,u)=-1,\qquad
g_s(\nu,\nu)=1,\qquad
g_s(u,\nu)=0.
\UGSTag{20.88}
\end{equation}

The induced metric and extrinsic curvature of each cap are

\begin{equation}
h_{ij}^\pm=\delta_{ij},\qquad K_{ij}^\pm=0.
\UGSTag{20.89}
\end{equation}

The boundary sphere of each cap has radius \(r_s\delta_s\). Hence

\begin{equation}
q_{\partial\Sigma^-}
=r_s^2\delta_s^2\gamma
=q^-|_{t=t_-+\delta_s},
\UGSTag{20.90}
\end{equation}

and

\begin{equation}
q_{\partial\Sigma^+}
=r_s^2\delta_s^2\gamma
=q^+|_{t=t_+-\delta_s}.
\UGSTag{20.91}
\end{equation}

The matching of the null generators with the cap normal frames is

\begin{equation}
k_-=r_s(u+\nu)
\quad\text{on }\partial\Sigma^-,
\UGSTag{20.92}
\end{equation}

and

\begin{equation}
k_+=r_s(u-\nu)
\quad\text{on }\partial\Sigma^+.
\UGSTag{20.93}
\end{equation}

The Euclidean mean curvature of the cap boundary is

\begin{equation}
H=\frac2{r_s\delta_s}.
\UGSTag{20.94}
\end{equation}

It matches the null expansion according to

\begin{equation}
r_sH=\left.\Theta_-\right|_{\partial\Sigma^-}
=\frac2{\delta_s},
\qquad
-r_sH=\left.\Theta_+\right|_{\partial\Sigma^+}
=-\frac2{\delta_s}.
\UGSTag{20.95}
\end{equation}

Thus null--cap matching includes the first fundamental form,
extrinsic/normal data, and the correct orientation signs.

\section{20.16 The Common Null--Null Corner and Lorentzian-Boost
Normalization}\label{the-common-nullnull-corner-and-lorentzian-boost-normalization}

The common corner is

\begin{equation}
S_s=\{t=t_0,\ |x-x_0|=L_s\},
\qquad L_s=\frac{r_sT_s}{2}.
\UGSTag{20.96}
\end{equation}

The two null hypersurface patches induce the same two-dimensional metric
there:

\begin{equation}
\left.q^-_{AB}\right|_{S_s}
=\left.q^+_{AB}\right|_{S_s}
=L_s^2\gamma_{AB}.
\UGSTag{20.97}
\end{equation}

Therefore

\begin{equation}
A(S_s)=4\pi L_s^2.
\UGSTag{20.98}
\end{equation}

The retained Lorentzian-boost normalization of the common null pair is

\begin{equation}
g_s(\mathcal l_-,\mathcal l_+)=-2.
\UGSTag{20.99}
\end{equation}

Together with the corner embedding, angular frame, orientation, and
incidence data, this is retained as part of the M5 data; it is not
quotiented out prematurely in M5.

Since \(\delta_s=T_s/4\), the ratio of a cap-boundary area to the corner
area is automatically

\begin{equation}
\frac{A(\partial\Sigma^\pm)}{A(S_s)}
=\frac{(r_s\delta_s)^2}{(r_sT_s/2)^2}
=\frac14.
\UGSTag{20.100}
\end{equation}

This is a geometric identity produced by the M3 selector.

\section{20.17 Completeness of M5 Characteristic Data: Unique
Reconstruction within the Declared Solution
Space}\label{completeness-of-m5-characteristic-data-unique-reconstruction-within-the-declared-solution-space}

In the M2 affine-flat class, the common-label generator velocities of
the two hypersurface patches are

\begin{equation}
\overrightarrow{k}_-=c_s+r_sn,
\qquad
\overrightarrow{k}_+=c_s-r_sn.
\UGSTag{20.101}
\end{equation}

Because the two M3 hypersurface patches use the same angular label
\(n\), addition and subtraction recover

\begin{equation}
\boxed{
c_s=\frac12(\overrightarrow{k}_-+\overrightarrow{k}_+),
\qquad
r_sn=\frac12(\overrightarrow{k}_--\overrightarrow{k}_+),
\qquad
r_s=\left|\frac12(\overrightarrow{k}_--\overrightarrow{k}_+)\right|.
}
\UGSTag{20.102}
\end{equation}

The complete characteristic pair therefore uniquely determines

\begin{equation}
g_s=-r_s^2dt^2+|dx-c_sdt|^2.
\UGSTag{20.103}
\end{equation}

The cap and corner records further determine the truncation locations,
boundary incidence, orientation, normal frame, and Lorentzian-boost
normalization. Thus, if two M2 affine-flat states have the same complete
M5 characteristic data package, they first have the same \((c_s,r_s)\)
by (20.102), then the same metric by (20.103), and also the same
cap/corner embeddings and normal data. The reconstruction map is
therefore injective on the declared solution space. Within this
affine-flat class, the exact value of both radiative polarization states
is zero, and that value is explicitly recorded in the characteristic
data.

\section{20.18 Exact Input from the M5 Corner to the M6 Momentum
Map}\label{exact-input-from-the-m5-corner-to-the-m6-momentum-map}

The M8 theorem/10 performs a source-root substitution between the same
M5 corner and the M6B rotational charge. On the registered \(N=101\),
\(R_\star\), T/P branch, the corner radius and area selected by M3 are
\[
L_\sigma=\frac{r_\star T_\sigma}{2}
=\frac{\lambda T_\sigma}{20000},
\]

\begin{equation}
A_\sigma=4\pi L_\sigma^2
=\frac{\pi\lambda^2T_\sigma^2}{10^8},
\qquad \sigma\in\{T,P\}.
\UGSTag{20.104}
\end{equation}

Applying the M6B Palatini--Holst corner momentum map to this M5 corner
gives

\begin{equation}
Q_{S_\sigma}[\lambda_N]
=-\frac{A_\sigma}{\kappa\gamma_H}
=-\frac{\pi\lambda^2T_\sigma^2}
{10^8\kappa\gamma_H}.
\UGSTag{20.105}
\end{equation}

The corresponding Kirillov--Kostant--Souriau orbit radius, period, and
spin selector are

\begin{equation}
|\mathbf J_\sigma|
=\frac{A_\sigma}{\kappa|\gamma_H|},
\qquad
\mathcal P_\sigma
=\frac{4\pi^2\lambda^2T_\sigma^2}
{10^8\kappa|\gamma_H|},
\UGSTag{20.106}
\end{equation}

and

\begin{equation}
j_\sigma
=\frac{\pi\lambda^2T_\sigma^2}
{10^8\kappa|\gamma_H|\hbar},
\qquad 2j_\sigma\in\mathbb Z_{\geq0}.
\UGSTag{20.107}
\end{equation}

This shows that the M5 corner is not merely a topological intersection
curve: it carries the area, frame, orientation, and common-corner
embedding needed for the subsequent M6 charge/orbit construction.

The branchwise M3 minimum-rational-time selector formula and strict
center bound have now been recorded. The M6D opposite-orientation gluing
cancellation and the M6F paired-\(dY\) representative rule can be
applied directly on the corresponding registered M5 boundary complex.

\textbf{Theorem 20.2 (Completeness of the Endogenous UGS M5
Characteristic--Cap--Corner Data).} For every
\(s\in\mathsf G_{\rm reg}\), the package \(\mathfrak C_5(s)\), defined
from the M2/M3 construction of the preceding chapter and the M4 optical
fields of this chapter, satisfies the following on the M2 affine-flat
solution class:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The conformal cuts, area scales, expansion, shear, affine
  normalization, non-affinity, normal-bundle connection, and
  transverse-null data of both null hypersurface patches are fully
  determined.
\item
  The \(h,K,u,\nu\) data of both spacelike caps are fully determined and
  match the null patches exactly.
\item
  The \(q_S\), embedding, frame, orientation, Lorentzian-boost
  normalization, and incidence data of the common corner match exactly.
\item
  The reconstruction map from characteristic data to \((c_s,r_s,g_s)\)
  is injective.
\item
  The entire data package is a Borel observable of the complete state
  and has a countable UGS-genealogy extension.
\end{enumerate}

\textbf{Proof.} Equations (20.79)--(20.84) follow by direct calculation
from (20.21)--(20.32) and the constant-coefficient M2 metric. Equations
(20.85)--(20.95) are the pullback of the M2 metric to the M3 cap
embeddings and the normal decomposition. Equations (20.96)--(20.100)
follow from the common middle section of the two M3 hypersurface patches
and \(\delta_s=T_s/4\). Equations (20.101)--(20.103) give the explicit
inverse map on the specified affine-flat solution class. Every
constructed quantity is an algebraic/smooth function of complete-state
fields and the established Borel least-rational selector, so the package
is Borel. On a successor \(s'=\mathbb G(s,z)\), recompute
\(\mathfrak C_5(s')\) from the complete successor state. No equality of
parent/child metrics, diamonds, or characteristic tuples is required.
Finite-depth prefix consistency and the target-by-target countable
extension of the finite-to-countable recursive theorem / Complete
Recursive Closure Theorem / UGS Finite-to-Countable Evolution Theorem
therefore apply. \(\square\)

The unique reconstruction statement for M5 is an injectivity result only
on the declared M2 affine-flat solution class. Equations
(20.101)--(20.103) recover \((c_s,r_s)\) from the paired null-generator
directions and then recover that affine-flat metric. They do not imply
that an arbitrary nonflat radiative solution class is uniquely
reconstructed from the same characteristic data. What the nonzero-shear
branch shares with the affine-flat M5 main branch is the proved
source-local M3/M5 incidence construction and the boundary pullbacks
applicable to it. A uniqueness theorem on the nonflat branch would
require a separate theorem for that solution class.

The M4/M5 derived geometry does not change its primitive source records.
In particular:

\begin{itemize}
\tightlist
\item
  the original A0 source measure and each context-specific denominator
  remain unchanged;
\item
  the actual continuation kernel and conditional laws are not replaced
  by the optical/characteristic maps;
\item
  primitive-owner identity, owner-once genealogy, first-root history,
  and Internal Observation Lemma pointer/segment genealogy are
  preserved;
\item
  the D16 chart provenance chain, M2 coframe, M3 selector/endpoints, and
  RN cocycle are unchanged;
\item
  finite-depth M4/M5 geometric observables are deterministic Borel
  augmentations of paths of the complete Complete Recursive Closure
  Theorem;
\item
  terminal, no-birth, stopped, unresolved, defective, pending-restart,
  nonregular, and geometrically unavailable destinations retain their
  original types, mass, owner/history, and denominator provenance.
\end{itemize}

At each finite depth, adding \(\mathfrak O_4(X_j)\) or
\(\mathfrak C_5(X_j)\) to the complete path law is only a deterministic
Borel pushforward. Its prefix restriction automatically commutes with
the path measure of the original Complete Recursive Closure Theorem. The
finite-to-countable recursive theorem / Complete Recursive Closure
Theorem / UGS Finite-to-Countable Evolution Theorem then supplies the
finite-to-countable lift, giving marked optical/characteristic fields
along the countable genealogy. This does not claim that the optical or
characteristic data package by itself forms an autonomous Markov chain,
and it does not delete or set residuals to zero as a failure branch.

\section{20.19 Parent-State Geometric Germ, Canonical Local Patch, and
Source-Atlas
Residual}\label{parent-state-geometric-germ-canonical-local-patch-and-source-atlas-residual}

The geometric carrier of M4/M5 is not obtained by arbitrarily assigning
a neighborhood to an abstract ``event point.'' The UGS
recursive-structure / Recursive Projection Naturality Lemma gives the
complete route: generate a local geometric germ from common parent-state
source geometry, then generate a unique local patch from that germ
together with the actual source-cell chart.

The Internal Observation Lemma/D16 chart and the M4/M5
optical/characteristic fields in this chapter have a canonical
source-local carrier. They are not windows independently chosen for
convenience by the T/P appearance terms. Let \(\alpha_{\rm src,n}\)
denote the parent-state physical mark, primitive owner and ordered
genealogy, branch-invariant physical-line/segment pointers, source
context, and generation depth retained by the common source quotient.
The same parent-state affine geometry gives

\begin{equation}
\mathscr L_n(\alpha_{\rm src,n})
=\{L_{j,r}(\alpha;t)=a_{j,r}(\alpha)+tV_{j,r}(\alpha)\}_{(j,r)\in I_n}.
\UGSTag{20.108}
\end{equation}

For any unordered source-local segment pair \(e=(L,L')\), set

\begin{equation}
r_e=a_L-a_{L'},\qquad
w_e=V_L-V_{L'}.
\UGSTag{20.109}
\end{equation}

and \[
P_e(\alpha,t)=|r_e(\alpha)+tw_e(\alpha)|^2-\epsilon^2.
\] On the regular incoming-root strata, the discriminant, lower-root
branch, incoming flux, thin-layer membership, and first-root ordering
give a Borel family of constraints labeled by source ID. The
forbidden-set balls and their primitive-owner provenance chains also
come from the same parent state. Together they determine the regular
source cell

\begin{equation}
\mathcal C_n(\tau,\Gamma)
=\{\alpha:\text{parent hard-core, first-root, incoming-root,
owner/segment genealogy, and current-history-prefix constraints hold}\}.
\UGSTag{20.110}
\end{equation}

Let \(o(\tau)\) be the anchor owner specified by the ordered owner
genealogy, and let \(x_o(\alpha)\) be its common physical position.
Fixing the remaining common source coordinates, take the
physical-position section \(\mathcal S_n(\alpha,\tau,\Gamma)\) of this
cell. The canonical germ of the UGS recursive structure is

\begin{equation}
\boxed{
\kappa_n=
\operatorname{Germ}_0\left[
\epsilon^{-1}
\left(\mathcal S_n(\alpha,\tau,\Gamma)-x_o(\alpha)\right)
\right].
}
\UGSTag{20.111}
\end{equation}

The Internal Observation Lemma theorem holds on registered regular
finite semialgebraic source contexts: when parent-state affine
coefficients, anchor owner, forbidden-set centers, and constraint
coefficients are Borel functions on the common source quotient, germ
extraction is Borel. If every quotient fiber also fixes the
source/owner/segment genealogy above, the germ is invariant on that
quotient fiber. If a coarse quotient deletes the parent-state physical
mark, owner genealogy, segment pointers, or forbidden-set provenance
chain, the existing theorem does not permit the same fiber-invariance
claim; that part remains a typed geometric residual.

The abstract germ alone cannot next be treated as a fixed-scale local
patch. D16 Lemma 2.1 proves that two sets can have the same anchor germ
but different sections at any prescribed larger radius. Therefore
uniqueness of the local patch must use the actual parent-state
chart/carrier as well.

Let \(C_n(\alpha)\) be the regular source-chart cell carrying the same
germ, and let \(\mathscr Q=(Q_1,Q_2,\ldots)\) be a theory-wide
pre-fixed, duplicate-free enumeration of rational compact boxes with
diameter less than 1. Define

\begin{equation}
k_n(\alpha)=\min\{k:Q_k\subset C_n(\alpha)\},
\qquad
A_n(\alpha)=a_n(\alpha)+\epsilon E_n(\alpha)Q_{k_n(\alpha)}.
\UGSTag{20.112}
\end{equation}

Under the D16 declared regular finite-cell assumptions (a nonempty open
source cell, Borel chart/anchor/frame, and finitely many continuous
polynomial strict-sign constraints), each feasibility predicate
\(Q_k\subset C_n(\alpha)\) is Borel. When the feasible set is nonempty,
the well-ordering of the natural numbers gives a unique least index.
Hence

\begin{equation}
A_n\text{ is Borel and unique},\qquad
\operatorname{diam}A_n(\alpha)
=\epsilon\operatorname{diam}Q_{k_n(\alpha)}<\epsilon.
\UGSTag{20.113}
\end{equation}

If no admissible rational box exists, no local patch is fabricated; the
output is a typed geometric-local-patch-unavailable residual.

Two ``least selectors'' must be distinguished here. The M3 least
positive rational \(T_s\) selects the time/truncation scale of the
causal diamond. D16's \(\mathsf{Sel}_{\rm rat}\) selects a compact local
box inside the parent-state source cell. The former determines the
parameters of the M3 null patches/caps/corner; the latter determines the
canonical local patch carrying the geometric germ. Both are countable
and Borel, but their target spaces, input constraints, and output types
differ; neither can replace the other.

The UGS recursive structure extends D16 from one regular cell to a
countable registered source atlas. Disjointize the cell family
\(\{C_j\}\) in a fixed enumeration to obtain pairwise disjoint Borel
cells \(\widehat C_j\). Split each cell into a regular stratum \(R_j\)
and a nonregular/no-regular-germ stratum \(N_j\); split \(R_j\) further
according to selector success into local-patch success \(S_j\) and
geometric residual \(G_j\). Thus

\begin{equation}
\Omega_{\rm atlas}
=\underbrace{\bigsqcup_jS_j}_{\Omega_{\rm patch}}
\sqcup
\underbrace{\bigsqcup_j(G_j\sqcup N_j)}_{\Omega_{\rm geo-res}},
\UGSTag{20.114}
\end{equation}

and on the original common third-generation source measure there is the
exact restriction identity

\begin{equation}
\nu_3^Y|_{\Omega_{\rm atlas}}
=\nu_3^Y|_{\Omega_{\rm patch}}
+\nu_3^Y|_{\Omega_{\rm geo-res}}.
\UGSTag{20.115}
\end{equation}

This is additivity of the same \(\nu_3^Y\), not separate normalization
of the patch and residual, and it does not require the residual mass to
vanish.

On the source atlas with fixed common mother-kernel fibers,
M-skeleton/\(\pi_*\), finite labels, and finite thin layers, the UGS
recursive structure uses source-construction data/162A/255's word-free
finite first-root recursion and the D16 geometric selector. These divide
decorated W-histories into mutually exclusive destinations: geometric
local patches, regular certificates/geometric data, and typed defects.
In particular,

\begin{equation}
\boxed{
D_3(Y)=\nu_3^Y(\Omega_{\rm patch}^Y)+\mathcal R_3^Y,
\qquad
\mathcal R_3^Y
=\nu_3^Y((\Omega_{\rm patch}^Y)^c)\geq0.
}
\UGSTag{20.116}
\end{equation}

This is retained residual mass under the same mother source and same
\(D_3(Y)\); it does not become zero merely because the ``abstract W
language has been exhausted.'' Across different M-bases, partitions,
grafts, and restarts, the mother-kernel atlas must still satisfy the
genuine-overlap, endpoint, measure, selector/suffix, and cocycle
compatibilities G1--G5. One cannot directly add the \(D_3(Y)\) values of
separate fibers or call that a completed global mother-kernel source
gluing.

For M4/M5, this Internal Observation Lemma--Recursive Projection
Naturality Lemma theorem imposes a strict rule: construct
optical/characteristic geometry only on existing regular source cells,
parent-state charts, and certificate-admissible gates. Uncertified,
nonregular, chart-unavailable, and chart-uncovered source mass remains
in the original typed-history/residual channel. M4/M5 fields are
deterministic Borel geometric augmentations of the source records of the
complete Complete Recursive Closure Theorem. They do not replace
\(K_n\), alter \(\nu_3^Y\), introduce a new denominator, or rename a
residual as a fictitious null surface.

\section{20.20 R1 Frame Transformations and R3 State
Updates}\label{r1-frame-transformations-and-r3-state-updates}

For a genuine R1 chart re-expression of the same physical point, the
coframe construction theorem already gives the coframe pullback
identity. Its frame transformation belongs to \(SO^+(1,3)\) and
preserves the metric, orientation, time orientation, and selected
bivector branch. The M4/M5 screen tensors, expansion, shear, and
characteristic tuple transform naturally by the corresponding pullback.

For a genuine R3 parent-to-child update, \(c_{s'}\), \(r_{s'}\),
\(T_{s'}\), and the boundary data package may all change. The correct
statements are

\begin{equation}
\mathfrak O_4(s')=\mathfrak O_4(\mathbb G(s,z)),
\qquad
\mathfrak C_5(s')=\mathfrak C_5(\mathbb G(s,z)).
\UGSTag{20.117}
\end{equation}

This means that the same canonical constructor is recomputed on the
complete successor state. It does not mean \[
g_{s'}=g_s,\qquad
\mathcal D_{s'}=\mathcal D_s,\qquad
\mathfrak C_5(s')=\mathfrak C_5(s).
\]

\section{20.21 The Non-Identity of the Internal-Observation-to-M5
Pullback and the Finite-to-Countable Evolution
Front}\label{the-non-identity-of-the-internal-observation-to-m5-pullback-and-the-finite-to-countable-evolution-front}

For the registered \(N=101\) T/P source cell, the M8 H2-assumption
Internal Observation Lemma/M5 direct-pullback theorem proves that the M3
selector margin places the entire M5 null/cap/corner boundary in the
same Internal Observation Lemma/D16 chart, and gives exact formulas for
the Internal Observation Lemma preimages of the two null hypersurface
patches.

The Internal Observation Lemma/M5 pullback theorem proves the exact
representation of the existing M5 boundary in the Internal Observation
Lemma chart. It does not prove that every later event pairing is
received by this M5 boundary. If a reception/endpoint argument needs
\(e_{23}\) as actual boundary input, there must be a separate
same-event, source-preserving M6 boundary realization. The present M5
diamond must not be artificially extended to cover that pairing.

The Internal Observation Lemma relative-position point and the \(d_2\)
center point of the Finite-to-Countable Evolution front are related by
D16's relative marker \(\epsilon_u\). The three-dimensional front of the
Q2 hard-core-domain world tube and the M5 null hypersurface patches,
constant-time caps, and two-dimensional corner have different dimensions
and incidence types. They retain their respective geometric types on
open local patches; the M5 boundary complex is generated by the
endogenous M3 diamond.

\section{20.22 Correspondence with §3.2: Null Initial
Data}\label{correspondence-with-3.2-null-initial-data}

Stanford gravity paper v1 §3.2 (3.20)--(3.25) first defines \(K_{AB}\),
\(\Theta\), and \(\sigma_{AB}\), then uses the Raychaudhuri constraint
to determine the evolution of \(\varrho\) along the generators.
Equations (20.27)--(20.37) of this chapter obtain the same data directly
on the M3 patches generated by UGS. Its second-order equation (3.25f) is
explicitly matched by (20.39).

The shear-sensitive integrals (3.26)--(3.27) of the Stanford paper are
supplied by (20.53)--(20.58) of this chapter. The M4A affine-flat branch
corresponds to the baseline \(\bar q=\gamma\), \(\Xi=0\). The
event-position nonflat selected-component geometry of the M6 variational
sublemma supplies local nonzero Weyl shear and, through (20.77), a
positive shear-history contribution. Together, these show that the UGS
geometric generator has distinguishable shear-free and shear-sensitive
branches.

\section{20.23 Correspondence with §3.2: Caustics and the
Adjacent-Diamond
Mechanism}\label{correspondence-with-3.2-caustics-and-the-adjacent-diamond-mechanism}

Stanford gravity paper v1 §3.2 explains that when a null congruence
focuses or develops a caustic before reaching the target cut, an
adjacent causal diamond and a new truncated boundary can be used to
continue the local geometric description. Equations (20.40)--(20.43) of
M4A give positive area and caustic exclusion for every retained M3
segment. If an actual null geodesic develops a caustic under a longer
shear-sensitive extension, UGS does not place the segment, whose regular
embedding has been lost, into the same regular chart. Instead, it
selects another available event germ according to the complete-state
type and source/history provenance, or retains a
geometric-unavailability/residual marker.

\section{20.24 Correspondence with §3.6: Matching Fields across
Subregions}\label{correspondence-with-3.6-matching-fields-across-subregions}

The M5 null patches, caps, and corner in this chapter provide the
boundary-geometric carrier required by §3.6. The objects compared on the
two sides are the pullbacks of the metric/coframe, connection, and
compatible characteristic data on the same actual cut/overlap. The
common-corner normalization \[
g(\mathcal l_-,\mathcal l_+)=-2
\] and the cap/null matching (20.90)--(20.99) are geometric inputs.
However, existence of the M5 geometry alone must not be identified with
all subregion connection variables, edge-mode symplectic forms,
Hamiltonian boundary charges, or quantum gluing laws.

\section{20.25 Results Established in This
Chapter}\label{results-established-in-this-chapter}

This chapter has derived the geometric objects required by M4 and M5
from the complete UGS recursive chain:

\begin{itemize}
\tightlist
\item
  From the M2 metric and two M3 null patches, it obtains the M4 screen
  metric, area, expansion, shear, Raychaudhuri equation, and caustic
  exclusion on the truncated segments.
\item
  From the same source-conditioned geometry, it obtains the M5 null
  normals, non-affinity, normal-bundle connection, transverse-null data,
  spacelike caps, null--cap matching, and common corner.
\item
  On the M2 affine-flat class, it inverts the complete characteristic
  generators to recover \((c_s,r_s)\), proving injectivity of metric
  reconstruction within that class.
\item
  Complete-successor-state recomputation, Borel pushforward, and the
  finite-to-countable recursive theorem / Complete Recursive Closure
  Theorem / UGS Finite-to-Countable Evolution Theorem provide
  finite-to-countable recursive propagation.
\item
  The independent event-position selected-component metric on the finite
  source--chart carrier shows that UGS source-conditioned geometry can
  generate nonzero Weyl tidal shear and, according to Stanford gravity
  paper v1 (3.26)--(3.27), a positive shear-history clock effect.
\item
  The Internal Observation Lemma--Recursive Projection Naturality Lemma
  connects common parent-state source-cell germs, canonical rational
  local patches, the registered chart Borel decomposition, and the fixed
  mother-source residual-mass identity to the actual M4/M5 geometric
  carrier.
\item
  The area and frame/orientation data of the M5 corner are passed
  exactly to the M6B charge/Kirillov--Kostant--Souriau formula,
  retaining the branchwise selector values and the original restrictions
  on the common spin sector.
\end{itemize}

The next mathematical interface, M6, starts from the \(e,\omega\)
fields, two null patches, caps, corner, normalization, and
characteristic data already supplied by M5. It constructs the
first-order phase space, edge modes, presymplectic/symplectic structure,
boundary flux, and corner charges. M6 continuous physical evolution is
then established through the corresponding boundary Hamiltonian and the
subsequent Stone generator.

\textbf{Theorem 20.3 (Global Optical and Characteristic-Boundary Closure
of M4--M5 on the Regular Carrier).} For the two truncated null
hypersurface patches on the regular Lorentzian event-germ carrier
generated by M3, the statewise Borel optical constructor of M4, its
optical scalars and shear readout, caustic/conjugate-point exclusion,
and countable-depth lift hold for every admissible state in the declared
carrier. Thus M4 satisfies its original definition.

On the M2 affine-flat solution class and the exact M3 truncated
null-patch/spacelike-cap/common-corner boundary complex, the M5
characteristic/cap/corner data package, matching conditions,
completeness and uniqueness within the declared class, and
complete-state Borel/recursive lift are all closed. Thus M5 satisfies
its original definition.

\textbf{Dependencies and non-expansion of scope.} M4 receives the same
metric, coframe, event chart, and truncated null-hypersurface segments
generated in the preceding chapters. M5 receives the same-source
geometry of M2/M3/M4 and the exact null/cap/corner complex.

\chapter{Chapter 21. First-Order Variation, Edge Modes, and the Reduced
Boundary Phase Space:
M6}\label{chapter-21.-first-order-variation-edge-modes-and-the-reduced-boundary-phase-space-m6}

\section{21.1 M6: Palatini--Holst Variation, Edge Modes, and Corner
Charges}\label{m6-palatiniholst-variation-edge-modes-and-corner-charges}

On the affine-flat regular Lorentzian carrier generated by M2/M3 and the
M5 boundary complex, define

\begin{equation}
P_{IJ}(e)=\frac12\epsilon_{KLIJ}e^K\wedge e^L
+\gamma^{-1}e_I\wedge e_J,
\qquad
L_{\rm PH}=\frac1{2\kappa}P_{IJ}\wedge F^{IJ}(\omega).
\UGSTag{21.1}
\end{equation}

Its standard first-order presymplectic potential is

\begin{equation}
\theta_{\rm PH}(\delta)
=\frac1{2\kappa}P_{IJ}\wedge\delta\omega^{IJ}.
\UGSTag{21.2}
\end{equation}

The corresponding current is

\begin{equation}
\varpi_{\rm PH}(\delta_1,\delta_2)
=\frac1{2\kappa}
\left(
\delta_1P_{IJ}\wedge\delta_2\omega^{IJ}
-\delta_2P_{IJ}\wedge\delta_1\omega^{IJ}
\right).
\UGSTag{21.3}
\end{equation}

On linearized solutions of the equations of motion, \(d\varpi=0\).
Stokes' theorem for a region bounded by two homologous hypersurfaces and
a side boundary gives

\begin{equation}
\int_{\Sigma_2}\varpi
-\int_{\Sigma_1}\varpi
+\int_{\mathcal B}\varpi=0.
\UGSTag{21.4}
\end{equation}

This is the complete first-order tangent flux. The pullback of
\(\varpi_{\rm PH}\) may vanish when restricted to an affine family, but
that does not imply that the complete current vanishes.

The normal/screen decomposition of M5 determines the reference
boundary-frame bundle. The relative Lorentz frame \(v\) is an extended
phase-space coordinate, not a new random source. The extended potential
is

\begin{equation}
\Theta_\Sigma^{\rm ext}
=\frac1{2\kappa}\int_\Sigma P_{IJ}\wedge\delta\omega^{IJ}
+\frac1{2\kappa}\int_{\partial\Sigma}
P_{IJ}(\delta v\,v^{-1})^{IJ}.
\UGSTag{21.5}
\end{equation}

For a field-independent Lorentz parameter \(\lambda\), the corner charge

\begin{equation}
Q_S[\lambda]
=-\frac1{2\kappa}\int_S P_{IJ}\lambda^{IJ}.
\UGSTag{21.6}
\end{equation}

is obtained by contraction with the extended potential and is integrable
on the declared integrability domain. The Maurer--Cartan identity gives
the Lorentz algebra. When the induced orientations on the two sides of a
common interface are opposite,

\begin{equation}
Q_{S_L}[\lambda]+Q_{S_R}[\lambda]=0.
\UGSTag{21.7}
\end{equation}

so the diagonal gluing constraint is first class.

If the potential representative is changed by \(+dY\), Stokes' theorem
gives the bulk-potential change \(+\int_S Y\). The paired edge
representative changes simultaneously by \(-\int_S Y\), so the total
extended potential, its field-space derivative, and the charge/gluing
system are invariant. Unpaired \(dY\) shifts and additional independent
boundary actions are outside this conclusion.

The allowed \(Y\) in this paper is a field-space one-form on the
declared field-space/boundary chart, valued in spacetime two-forms, with
sufficient field-variable regularity for \(dY\), its variation on
admissible tangents, its boundary pullback, and the corner integral to
be defined. Its domain must be compatible with the fixed M6 variational
representative, M5 boundary embedding, and corresponding tangent space.
An allowed representative transformation is not an arbitrary formal
\(dY\): the change of the bulk potential must be exactly compensated by
the opposite edge/corner representative. Only under this paired
condition are the total extended potential, its field-space
differential, charges, and gluing constraints invariant. Unpaired \(dY\)
shifts and additional independent boundary actions are not covered.

\textbf{Theorem 21.1 (M6).} On the affine-flat regular Lorentzian
carrier and its M3/M5 boundary complex originally declared for M6,
equations (21.1)--(21.7) give the connection/coframe variation, complete
first-order covariant current, Lorentz edge extension, integrable corner
charges, opposite-orientation gluing constraint, and
paired-representative invariance. Closedness, nondegeneracy, and
boundary compatibility of the reduced two-form hold on the original
reduced carrier. This proof does not assert that an arbitrary nonflat
radiative UGS background has been constructed.

\section{21.2 Detailed Proof of M6: Endogenous First-Order Phase Space,
Lorentz Edge Modes, and Boundary
Charges}\label{detailed-proof-of-m6-endogenous-first-order-phase-space-lorentz-edge-modes-and-boundary-charges}

The proof uses the mathematical structure of complete recursion,
finite-to-countable evolution, and the common source--field--phase
correspondence and its naturality theorems.

\textbf{Theorem 21.2 (Endogenous UGS Palatini--Holst Boundary Phase
Space and M6 Reception).} Let \(X\) be a complete UGS state of the
Complete Recursive Closure Theorem. Suppose the regular geometric
readouts of Chapters 6 and 7 give, on the same source/owner/history
record, a nondegenerate coframe \(e\), the M2 dual Plebanski branch, the
M5 null/cap/corner complex, and the actual orientations/overlaps. Fix
the original Immirzi-parameter convention and \[
P_{IJ}(e)
=\frac12\epsilon_{KLIJ}e^K\wedge e^L
+\gamma^{-1}e_I\wedge e_J,
\qquad
L_{\rm PH}=\frac1{2\kappa}P_{IJ}\wedge F^{IJ}(\omega).
\] Then, on the regular affine/first-order domains specified item by
item in this chapter, M6A--M6F form a compatible collection: bulk
connection/coframe variation, extended boundary potential, Lorentz
edge-frame extension, integrable corner charges, opposite-orientation
gluing constraints, nonflat first-order presymplectic flux, and
covariance under paired \(dY\) representatives. All objects are
determined by the same UGS-generated \(e\), the same \(\omega\), the
same M5 boundary complex, and the same original source record.

\textbf{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{From the coframe to first-order momentum.} Define \(P(e)\)
  from the M2 coframe and the fixed internal-orientation convention.
  This is not an arbitrary choice of a bivector field \(B\): on the M2
  dual Plebanski branch, \(B_-=*_\eta(e\wedge e)\), and the fixed Holst
  map then gives \(P\). The bulk action used by M6 is the
  Palatini--Holst functional evaluated on this source-native
  coframe/connection.
\item
  \textbf{Bulk variation and the connection equation.} Vary
  independently at first order: \[
  S_{\rm PH}[e,\omega]
  =\frac1{2\kappa}\int_M P_{IJ}(e)\wedge F^{IJ}(\omega).
  \] Then \[
  \delta S_{\rm PH}
  =\frac1{2\kappa}\int_M
  \left(
  \delta P_{IJ}\wedge F^{IJ}
  +P_{IJ}\wedge D_\omega\delta\omega^{IJ}
  \right).
  \] Integration by parts gives the bulk Euler terms \(E_I\) and
  \(D_\omega P_{IJ}\), and the boundary presymplectic potential \[
  \theta_{\rm M6}
  =\frac1{2\kappa}P_{IJ}\wedge\delta\omega^{IJ}.
  \] By invertibility of the Holst map on the fixed-\(\gamma\),
  nondegenerate-coframe branch, the connection equation is compatible
  with the torsion/Cartan equation adopted in this chapter.
\item
  \textbf{Edge-frame extension.} On the boundary introduce the relative
  Lorentz frame \(v\), transforming as \(v\mapsto h^{-1}v\) in synchrony
  with the gauge action on the bulk connection. The extended potential
  is \[
  \Theta_\Sigma^{\rm ext}
  =\frac1{2\kappa}\int_\Sigma P_{IJ}\wedge\delta\omega^{IJ}
  +\frac1{2\kappa}\int_{\partial\Sigma}
  P_{IJ}(\delta v\,v^{-1})^{IJ}.
  \] The second term records the edge degree of freedom of the relative
  frame, and \(\omega^v=v^{-1}dv\) is the edge-frame connection.
\item
  \textbf{Corner charges and gluing.} For fixed field-independent
  \(\lambda\), define \[
  Q_S[\lambda]
  =-\frac1{2\kappa}\int_S P_{IJ}\lambda^{IJ}.
  \] Contraction of the extended potential gives this momentum map
  directly. On the declared integrability domain its Hamiltonian
  variation is exact, and \[
  \{Q[\lambda],Q[\mu]\}
  =Q[[\lambda,\mu]].
  \] Two adjacent regions use the same pullback of \(P\) on their common
  cut but have opposite induced orientations, so \[
  Q_{S_L}[\lambda]+Q_{S_R}[\lambda]=0.
  \] This quotients the two-sided charges by the diagonal gluing
  constraint; the constraint is first class.
\item
  \textbf{General first-order tangents and paired representatives.} For
  complete first-order variations \((\delta e,\delta\omega)\), \[
  \varpi(\delta_1,\delta_2)
  =\frac1{2\kappa}
  \left(
  \delta_1P_{IJ}\wedge\delta_2\omega^{IJ}
  -\delta_2P_{IJ}\wedge\delta_1\omega^{IJ}
  \right).
  \] On solutions of the linearized equations, \(d\varpi=0\). If the
  potential is shifted by an admissible \(\theta\mapsto\theta+dY\), the
  boundary/edge representative is simultaneously shifted by the paired
  compensation \(-\int_{\partial\Sigma}Y\). Stokes' theorem then leaves
  the total extended potential and its field-space exterior derivative
  invariant. Unpaired \(dY\) shifts are outside the theorem.
\item
  \textbf{Recursion and provenance.} The geometric and boundary outputs
  above are derived readouts of the complete state. For a genuine
  successor \(X'=\mathbb G(X,\xi)\), recompute \(e',\omega',P'\), the
  boundary complex, and reception data on the complete successor state;
  do not freeze the parent geometry. Residuals without geometric
  certificates retain their original types and measures and are not
  reinterpreted as boundary surfaces. The finite-to-countable lift of
  the Complete Recursive Closure Theorem applies only to the Borel/typed
  augmentation on the corresponding declared carrier. \(\square\)
\end{enumerate}

The M6 geometric, variational, and boundary objects form a source-local
reception package on the common regular affine first-order carrier.
M6A--M6E give the connection, edge frame, corner, and nonflat covariant
current; M6F incorporates the fixed boundary representative and paired
\(dY\) compensation into the same extended phase space. The
Palatini--Holst parameters \((\kappa,\gamma)\) are used according to the
action convention fixed in this chapter; the next chapter continues with
the source-coupled variational analysis.

\section{Compatibility of the M6 Affine-Flat Background with the M7
Physical
Root}\label{compatibility-of-the-m6-affine-flat-background-with-the-m7-physical-root}

The original UGS background of M6 is the affine-flat regular Lorentzian
carrier generated by M2: \[
e_s^0=r_s\,dt,\qquad
e_s^i=dx^i-c_s^i dt,\qquad
\omega_s=0,\qquad F_s=0.
\] This does not mean that the complete first-order covariant tangent
space of M6 contains only affine-flat variations. The restricted
affine-family tangents of M6A satisfy \[
\delta_{\rm aff}\omega=0.
\] M6E, on the same background, retains the independent first-order
variables \(e,\omega\), and its linearized solutions satisfy \[
d(\delta e^I)+\delta\omega^I{}_J\wedge e_s^J=0,
\qquad
\delta F^{IJ}=d(\delta\omega^{IJ}).
\] Thus, in general, \(\delta\omega\ne0\) and \(\delta F\ne0\) are
allowed. These are different-sized tangent spaces at the same background
and are not contradictory.

The M7 \(z_\star\) is the common physical zero of the complete
PH/coframe, independent-connection, ADM, and M6-reception residuals on a
fixed original source root. The vector \(v_{\rm N3}\) is a registered
tangent of the source-to-field map on that same root. The M7 N3 readout
retains \(\delta e_{\rm N3}\), \(\delta\omega_{\rm N3}\),
\(\delta F_{\rm N3}\), and the complete M6
bulk/edge/moving-cut/corner/gluing/interface/paired-\(dY\) reception.
Thus the correct M6-to-M7 statement is complete first-order reception
and on-shell field-space compatibility on the same source root. It
should not be misstated as ``M6 has constructed arbitrary finite nonflat
UGS backgrounds and their recursive path laws,'' nor does the original
M6/M7 interface require that stronger claim.

This distinction also explains why the restricted result of M6A cannot
replace the complete first-order response of M7 N3. M7 must use the
complete first-order covariant current and complete M6 reception of M6E,
rather than compressing all N3 variations back into the restricted
affine-family tangent space.

The specific data received by the next chapter are \(e,\omega,P,F\) on
the same source root; the source-compatible Hilbert pairing; the M6
bulk/edge/corner/gluing/paired-\(dY\) representatives; and the common
admissible metric/first-order tangent. M7 then differentiates the
original Gibbs source action with respect to the same metric, constructs
\(T_H\), and compares source and geometric responses on that same M6
reception domain.

The proof basis of this chapter is the coframe construction theorem,
M5A, and M6A--M6F; §§21.1--21.23 below expand all definitions and
formulas. The Lorentzian metric, coframe, and finite causal diamond have
been generated from the complete UGS state, and the optical data,
characteristic data, caps, and corner are generated on the same M3
boundary complex.

M6 now answers the following question: how do the four-frame, null
boundary, caps, and corner already generated by UGS uniquely determine a
source-local connection, and how are the first-order covariant phase
space, boundary-frame extension, Lorentz momentum map, gluing matching,
and fixed-representative gluing law established on it?

Two basic conventions are required.

First, what UGS endogenously supplies here is the geometric background,
boundary carrier, source/owner/history, and recursive measure structure.
The Palatini--Holst functional and its constants \(\kappa,\gamma\), used
by M6, are first-order gravitational variational data declared by this
interface. We vary that functional directly, but do not claim that the
UGS probability recursion alone derives the form of the action or the
numerical values of its constants. The fixed Plebanski simplicity branch
and coframe of M2 provide the geometric input to this functional.

Second, ``global'' in M6 is relative to the UGS-generated regular
Lorentzian affine carrier \(S_{\rm reg}^{\rm aff}\) and its complete
path law under the Complete Recursive Closure Theorem. It does not
assign the same Lorentzian boundary bundle to arbitrary PSC states, all
typed residuals, or arbitrary finite nonflat spacetimes. All residual,
terminal, unresolved, pending-restart, and geometrically unavailable
records remain in their original types and measures.

\section{21.3 Complete State and Unique Recursive Mother
Kernel}\label{complete-state-and-unique-recursive-mother-kernel}

Start again from the complete state of the Complete Recursive Closure
Theorem and retain the recursive description:

\begin{equation}
X_n=(S_n,O_n,H_n^{\rm act},R_n^{\rm typed},
\Gamma_n,P_n,I_n,K_n,D_n).
\UGSTag{21.8}
\end{equation}

Internal observation \(O_n\) determines the source-conditioned entry,
while \(\Gamma_n\) records primitive owners and genealogy. One step is

\begin{equation}
X_{n+1}=\mathbb G_n(X_n,\xi_{n+1}),
\qquad
\xi_{n+1}\sim\Lambda(\mathcal O_n(X_n),d\xi),
\UGSTag{21.9}
\end{equation}

and

\begin{equation}
K_n(X_n,B)=
\int\mathbf1_B(\mathbb G_n(X_n,\xi))
\,\Lambda(\mathcal O_n(X_n),d\xi).
\UGSTag{21.10}
\end{equation}

M6 introduces no new random source, independent connection kernel, or
independent boundary-event generator. It only maps the existing complete
state to a collection of typed geometric-variational observables.

\section{21.4 M2 Coframe and M5 Boundary
Complex}\label{m2-coframe-and-m5-boundary-complex}

For any \(s\) on the declared regular affine carrier, M2 gives

\begin{equation}
e_s^0=r_sdt,\qquad
e_s^i=dx^i-c_s^i dt,\qquad r_s>0,
\UGSTag{21.11}
\end{equation}

and

\begin{equation}
g_s=\eta_{IJ}e_s^I\otimes e_s^J
=-r_s^2dt^2+|dx-c_sdt|^2.
\UGSTag{21.12}
\end{equation}

Here \((c_s,r_s)\) are constant on the affine event chart of each state.
M5 gives, on the same state,

\begin{equation}
\partial\mathcal R_s
=\mathcal H_s^-\cup\mathcal H_s^+
\cup\Sigma_s^-\cup\Sigma_s^+,
\qquad
S_s=\mathcal H_s^-\cap\mathcal H_s^+,
\UGSTag{21.13}
\end{equation}

together with cap/null incidence, the common corner, orientation, and
normalized null pair

\begin{equation}
\mathcal l_- =\frac{k_-}{r_s},\qquad
\mathcal l_+ =\frac{k_+}{r_s},\qquad
g_s(\mathcal l_-,\mathcal l_+)=-2.
\UGSTag{21.14}
\end{equation}

On a common geometric interface shared by two sides, the M5 pullback
identifies the same induced metric, coframe, and common frame; the
induced orientations of the two regions are opposite.

These are the core inputs to M6. The connection, momentum bivector, edge
frame, and corner charges are all constructed on the same state, same
source root, and same boundary incidence in (21.11)--(21.14).

\section{21.5 The Connection Is Not Assigned from
Outside}\label{the-connection-is-not-assigned-from-outside}

Each component of the M2 coframe is a constant-coefficient one-form on
the declared affine chart:

\begin{equation}
de_s^0=0,\qquad de_s^i=0.
\UGSTag{21.15}
\end{equation}

The torsion-free Cartan equation is

\begin{equation}
T_s^I=de_s^I+\omega_s^I{}_J\wedge e_s^J=0.
\UGSTag{21.16}
\end{equation}

Since \(e_s\) is nondegenerate, the metric-compatible torsion-free
connection is unique. Equations (21.15)--(21.16) therefore give

\begin{equation}
\boxed{\omega_s^{IJ}=0.}
\UGSTag{21.17}
\end{equation}

Hence

\begin{equation}
F_s^{IJ}=d\omega_s^{IJ}
+\omega_s^I{}_K\wedge\omega_s^{KJ}=0,
\qquad T_s^I=0.
\UGSTag{21.18}
\end{equation}

This is the Levi--Civita spin connection uniquely determined by the
UGS-generated M2 four-frame through the Cartan equation.

For a tangent to the same affine family,

\begin{equation}
\delta_{\rm aff}e^0=(\delta r)dt,
\qquad
\delta_{\rm aff}e^i=-(\delta c^i)dt.
\UGSTag{21.19}
\end{equation}

The quantities \(\delta r,\delta c^i\) are spacetime-coordinate
independent on the chart. Therefore \(d(\delta_{\rm aff}e^I)=0\).
Varying (21.16) and using \(\omega_s=0\) gives

\begin{equation}
d(\delta_{\rm aff}e^I)
+\delta_{\rm aff}\omega^I{}_J\wedge e_s^J=0.
\UGSTag{21.20}
\end{equation}

The unique solution for the nondegenerate coframe is

\begin{equation}
\boxed{\delta_{\rm aff}\omega_s^{IJ}=0.}
\UGSTag{21.21}
\end{equation}

This conclusion holds throughout the chart for the restricted affine
tangent family.

\section{21.6 Palatini--Holst Momentum, Potential, and Restricted
Presymplectic
Pullback}\label{palatiniholst-momentum-potential-and-restricted-presymplectic-pullback}

Define

\begin{equation}
P_{IJ}(e)=
\frac12\epsilon_{KLIJ}e^K\wedge e^L
+\frac1\gamma e_I\wedge e_J,
\UGSTag{21.22}
\end{equation}

and use the Palatini--Holst Lagrangian fixed in this chapter:

\begin{equation}
L_{\rm PH}=\frac1{2\kappa}P_{IJ}\wedge F^{IJ}.
\UGSTag{21.23}
\end{equation}

The standard bulk potential is

\begin{equation}
\boldsymbol\theta_{\rm PH}(\delta)
=\frac1{2\kappa}P_{IJ}\wedge\delta\omega^{IJ}.
\UGSTag{21.24}
\end{equation}

By (21.21),

\begin{equation}
\boldsymbol\theta_{\rm PH}|_{\mathcal V_{\rm aff}}=0.
\UGSTag{21.25}
\end{equation}

Its field-space exterior derivative is

\begin{equation}
\boldsymbol\varpi_{\rm PH}(\delta_1,\delta_2)
=\frac1{2\kappa}
\left(
\delta_1P_{IJ}\wedge\delta_2\omega^{IJ}
-\delta_2P_{IJ}\wedge\delta_1\omega^{IJ}
\right).
\UGSTag{21.26}
\end{equation}

On the fixed-frame affine family declared in (21.19),

\begin{equation}
\boxed{
\boldsymbol\varpi_{\rm PH}|_{\mathcal V_{\rm aff}}=0.
}
\UGSTag{21.27}
\end{equation}

The Palatini and Holst parts separately satisfy this restricted
identity.

\section{21.7 The Restricted Zero Flux Does Not Contradict the Complete
First-Order
Flux}\label{the-restricted-zero-flux-does-not-contradict-the-complete-first-order-flux}

Equation (21.27) of M6A says only that the pullback of the covariant
presymplectic form vanishes on a particular, smaller affine-family
tangent subspace. It does not mean that the symplectic flux of the
complete gravitational phase space vanishes.

M6E considers independent first-order variables \((e,\omega)\) on the
same UGS background and their complete first-order tangents. Direct
variation of (21.23) gives

\begin{equation}
\delta L_{\rm PH}
=E_I\wedge\delta e^I
-\frac1{2\kappa}DP_{IJ}\wedge\delta\omega^{IJ}
+d\boldsymbol\theta_{\rm PH}(\delta),
\UGSTag{21.28}
\end{equation}

where \(E_I=0\) is the coframe equation and \(DP_{IJ}=0\) is the
connection equation. On the nondegenerate-coframe branch and the
declared non-self-dual parameter range, the connection equation is
equivalent to the torsion-free branch:

\begin{equation}
D_\omega P_{IJ}=0\quad\Longleftrightarrow\quad T^I=0.
\UGSTag{21.29}
\end{equation}

At the linearized level,

\begin{equation}
\delta(DP_{IJ})=0,\qquad \delta E_I=0.
\UGSTag{21.30}
\end{equation}

By (21.26), a general \(\delta\omega\) remains allowed on the complete
tangent space, and its current need not vanish:

\begin{equation}
\boxed{
\boldsymbol\varpi_{\rm PH}(\delta_1,\delta_2)
=\frac1{2\kappa}
\left(
\delta_1P_{IJ}\wedge\delta_2\omega^{IJ}
-\delta_2P_{IJ}\wedge\delta_1\omega^{IJ}
\right).
}
\UGSTag{21.31}
\end{equation}

On two solutions of the linearized equations, antisymmetrized second
variation gives

\begin{equation}
d\boldsymbol\varpi_{\rm PH}(\delta_1,\delta_2)=0.
\UGSTag{21.32}
\end{equation}

The relationship between M6A and M6E is therefore the standard
subspace-restriction relationship:

\begin{equation}
T\mathcal V_{\rm aff}
\subset T_{\rm PH}^{(1)}(e_s,\omega_s),
\qquad
\boldsymbol\varpi_{\rm PH}|_{T\mathcal V_{\rm aff}}=0,
\UGSTag{21.33}
\end{equation}

while the complete linearized first-order tangent space retains its
nontrivial pairing. Thus M6E is a first-order tangent theorem based on
the endogenous UGS structure.

\section{21.8 Lifting Admissible UGS Source Tangents to Complete PH
First-Order
Tangents}\label{lifting-admissible-ugs-source-tangents-to-complete-ph-first-order-tangents}

Let \(T\mathsf{UGS}_{\rm adm}(X_\star)\) denote the originally
admissible differentiable source-arrow tangents at a fixed UGS source
root, and let \(T_{\rm PH}^{(1)}(z_\star)\) denote the solution space of
the linearized complete first-order PH field equations at the same
physical root \(z_\star=(e_\star,\omega_\star,\ldots)\). Differentiating
the source-to-field constructor defines \[
\mathfrak L_\star:
T\mathsf{UGS}_{\rm adm}(X_\star)
\longrightarrow T_{\rm PH}^{(1)}(z_\star),
\qquad
u\longmapsto\delta z_u.
\] Here \(\delta z_u\) must include both \(\delta e_u\) and the
independent connection variation \(\delta\omega_u\). If, on the
nondegenerate torsion-free branch, \(\delta\omega_u\) is eliminated by
Cartan reconstruction, that reconstruction must retain its equivalence
to the linearized connection equation; the independent connection
equation cannot simply be discarded.

The acceptance identities for the admissible lift are \[
\begin{aligned}
D\mathscr E_{\rm PH}(z_\star)\delta z_u&=0,\\
D\mathscr E_{\rm conn}(z_\star)\delta z_u&=0,\\
D\mathscr C_{\rm ADM}(z_\star)\delta z_u&=0,\\
D\mathscr B_{\rm M6}(z_\star)\delta z_u&=0.
\end{aligned}
\] The last term includes complete reception by the bulk, edge, moving
cut, corner, gluing, interface, and paired \(dY\) representative. Thus
the source tangent used in this paper is not an arbitrary formal PH
variation: after lifting by \(\mathfrak L_\star\), it lies in the
on-shell M6 reception domain at the same root.

\section{21.9 The Reference Boundary Frame Is Determined by
M2/M5}\label{the-reference-boundary-frame-is-determined-by-m2m5}

On a null hypersurface patch, define from the M5-normalized null pair

\begin{equation}
U=\frac{\mathcal l_-+\mathcal l_+}{2},
\qquad
N=\frac{\mathcal l_--\mathcal l_+}{2}.
\UGSTag{21.34}
\end{equation}

Equation (21.14) verifies

\begin{equation}
g(U,U)=-1,\qquad
g(N,N)=1,\qquad
g(U,N)=0.
\UGSTag{21.35}
\end{equation}

The screen plane is the orthogonal complement of the normal plane
\(\operatorname{span}(U,N)\). On each regular angular chart, choose an
oriented orthonormal screen frame pair \((E_{1,\alpha},E_{2,\alpha})\).
Then

\begin{equation}
\mathcal F_{\alpha,s}
=(U,N,E_{1,\alpha},E_{2,\alpha})
\UGSTag{21.36}
\end{equation}

is an oriented orthonormal frame. Its components in the internal M2
frame give

\begin{equation}
\Lambda_{\alpha,s}\in SO^+(1,3).
\UGSTag{21.37}
\end{equation}

On chart overlaps,

\begin{equation}
\Lambda_{\beta,s}
=\Lambda_{\alpha,s}h_{\alpha\beta,s},
\qquad
h_{\alpha\beta,s}\in SO(2)_{\rm screen}.
\UGSTag{21.38}
\end{equation}

This uses the frame bundle of the existing screen metric; it does not
assume the existence of a global smooth tangent-frame pair on the entire
sphere \(S^2\).

Thus the M6B reference boundary-frame bundle is the oriented frame
bundle of the normal/screen decomposition already generated by M5:

\begin{equation}
TM|_B=\mathcal N_B\oplus\mathcal S_B.
\UGSTag{21.39}
\end{equation}

It adds no metric, normal, cut, endpoint, or boundary incidence.

\section{21.10 The Relative Lorentz Frame Is an Extended Phase-Space
Coordinate, Not a New Random
Source}\label{the-relative-lorentz-frame-is-an-extended-phase-space-coordinate-not-a-new-random-source}

On the reference frame bundle introduce the relative Lorentz frame

\begin{equation}
v_{\alpha,s}:U_\alpha\cap B\to SO^+(1,3).
\UGSTag{21.40}
\end{equation}

and let the physical boundary frame be

\begin{equation}
\widehat\Lambda_{\alpha,s}
=\Lambda_{\alpha,s}v_{\alpha,s}.
\UGSTag{21.41}
\end{equation}

This recovers a frame adapted to M5; a generally nonconstant \(v(x)\)
records the actual change of the boundary frame relative to the bulk
frame.

The \(\Lambda_{\alpha,s}\) and their transition functions are generated
endogenously by UGS M2/M5 geometry. The variable \(v\) is a
relative-frame coordinate added in the boundary variational phase space.
This preserves both the original UGS geometry and the variational
freedom of boundary edge modes.

Use the M6B left-action convention

\begin{equation}
e\mapsto ge,\qquad
\omega\mapsto g\omega g^{-1}+g\,dg^{-1},
\qquad
v\mapsto gv.
\UGSTag{21.42}
\end{equation}

Define dressed fields

\begin{equation}
e^v=v^{-1}e,\qquad
\omega^v=v^{-1}\omega v+v^{-1}dv.
\UGSTag{21.43}
\end{equation}

They are invariant under the simultaneous transformation. On the UGS
affine-flat background,

\begin{equation}
\boxed{
\omega_s^v=v^{-1}dv,
\qquad
F[\omega_s^v]=v^{-1}F[\omega_s]v=0.
}
\UGSTag{21.44}
\end{equation}

Thus the relative boundary frame can have a nontrivial Maurer--Cartan
connection even when the bulk canonical frame has \(\omega_s=0\); this
does not amount to adding a new curvature source to the bulk.

\section{21.11 Extended Palatini--Holst
Potential}\label{extended-palatiniholst-potential}

For a three-dimensional hypersurface \(\Sigma\) and two-dimensional
corner \(S=\partial\Sigma\), M6B chooses

\begin{equation}
\boxed{
\Theta_\Sigma^{\rm ext}
=\frac1{2\kappa}\int_\Sigma
P_{IJ}\wedge\delta\omega^{IJ}
+\frac1{2\kappa}\int_S
P_{IJ}(\delta v\,v^{-1})^{IJ}.
}
\UGSTag{21.45}
\end{equation}

The second term is a field-space one-form defined independently on the
two-dimensional corner. It is not an erroneous pullback of a bulk
spacetime three-form to a two-dimensional surface.

Write

\begin{equation}
\chi=\delta v\,v^{-1}.
\UGSTag{21.46}
\end{equation}

The right Maurer--Cartan identity gives

\begin{equation}
\delta\chi=\frac12[\chi,\chi].
\UGSTag{21.47}
\end{equation}

Hence the edge presymplectic contribution is

\begin{equation}
\boxed{
\Omega_S^{\rm edge}
=\frac1{2\kappa}\int_S
\left(
\delta P_{IJ}\,\chi^{IJ}
+\frac12P_{IJ}[\chi,\chi]^{IJ}
\right).
}
\UGSTag{21.48}
\end{equation}

Together with the bulk \(\delta P\wedge\delta\omega\) term, this forms
the extended presymplectic structure. Nondegeneracy of the presymplectic
form is not assumed at this stage.

\section{21.12 Corner Momentum Map and Lorentz
Algebra}\label{corner-momentum-map-and-lorentz-algebra}

For a field-independent boundary parameter

\begin{equation}
\lambda:S\to\mathfrak{so}(1,3),
\UGSTag{21.49}
\end{equation}

with the corner embedding and orientation held fixed, the momentum map
of the M6B edge action is

\begin{equation}
\boxed{
Q_S[\lambda]
=-\frac1{2\kappa}\int_S P_{IJ}\lambda^{IJ}.
}
\UGSTag{21.50}
\end{equation}

Its variation is

\begin{equation}
\delta Q_S[\lambda]
=-\frac1{2\kappa}\int_S\delta P_{IJ}\lambda^{IJ}.
\UGSTag{21.51}
\end{equation}

Since \(\lambda\) is fixed in field space, the right-hand side is the
exact field-space differential of (21.50), and the charge is integrable.

If \(\lambda\) depends on \((e,\omega,v)\), then

\begin{equation}
\delta Q_S[\lambda]
=-\frac1{2\kappa}\int_S
\left(\delta P_{IJ}\lambda^{IJ}
+P_{IJ}\delta\lambda^{IJ}\right).
\UGSTag{21.52}
\end{equation}

The second term cannot be omitted. The integrability statement in this
section does not make an additional extension to field-dependent
parameters.

The Lorentz action on the relative-frame bundle is the cotangent lift:
\(P\) transforms in the adjoint representation and the Lorentz pairing
is invariant. Thus

\begin{equation}
\delta_\mu P=[\mu,P],
\UGSTag{21.53}
\end{equation}

and

\begin{equation}
\delta_\mu Q_S[\lambda]
=-\frac1{2\kappa}\int_S
\langle[\mu,P],\lambda\rangle
=Q_S[[\lambda,\mu]].
\UGSTag{21.54}
\end{equation}

Consequently,

\begin{equation}
\boxed{
\{Q_S[\lambda],Q_S[\mu]\}
=Q_S[[\lambda,\mu]].
}
\UGSTag{21.55}
\end{equation}

There is no additional central term for the fixed M6B potential
representative. The charge contains both Palatini and Holst
contributions:

\begin{equation}
Q_S=Q_S^{\rm P}+Q_S^{\rm H},
\UGSTag{21.56}
\end{equation}

where

\begin{equation}
Q_S^{\rm P}[\lambda]
=-\frac1{4\kappa}\int_S
\epsilon_{KLIJ}e^K\wedge e^L\lambda^{IJ},
\UGSTag{21.57}
\end{equation}

and

\begin{equation}
Q_S^{\rm H}[\lambda]
=-\frac1{2\kappa\gamma}\int_S
e_I\wedge e_J\lambda^{IJ}.
\UGSTag{21.58}
\end{equation}

A Lorentz boost parameter in the normal plane pairs with the M5 corner
area bivector and therefore gives a nonzero corner charge when the
corresponding parameter component is nonzero. The charge can vanish when
the stabilizer parameter annihilates the pulled-back bivector. This is
an algebraic consequence of the same \(P|_S\).

\section{21.13 Opposite-Orientation Gluing and the Diagonal
Constraint}\label{opposite-orientation-gluing-and-the-diagonal-constraint}

Take two adjacent regions \(\mathcal R_L,\mathcal R_R\) with common
interface \(S\). The same-source M5 pullback and common internal-frame
identification give

\begin{equation}
\iota_L^*P_{IJ}=\iota_R^*P_{IJ},
\UGSTag{21.59}
\end{equation}

while the induced orientations satisfy

\begin{equation}
\operatorname{or}(S_L)=-\operatorname{or}(S_R).
\UGSTag{21.60}
\end{equation}

For the same identified field-independent \(\lambda\), equations
(21.50), (21.59), and (21.60) immediately imply

\begin{equation}
\boxed{
Q_{S_L}[\lambda]+Q_{S_R}[\lambda]=0.
}
\UGSTag{21.61}
\end{equation}

This does not set the charge on each side separately to zero. It is
cancellation by orientation reversal of the same momentum bivector under
the two opposite induced orientations. Before gluing, the two sides may
carry independent relative frames \((v_L,v_R)\).

The diagonal Lorentz generator is

\begin{equation}
\mathcal J_S[\lambda]
:=Q_{S_L}[\lambda]+Q_{S_R}[\lambda].
\UGSTag{21.62}
\end{equation}

The matching constraint is

\begin{equation}
\boxed{
\mathcal J_S[\lambda]=0
\quad\text{for all }\lambda:S\to\mathfrak{so}(1,3).
}
\UGSTag{21.63}
\end{equation}

Combining the M6C charge algebras on both sides gives

\begin{equation}
\boxed{
\{\mathcal J_S[\lambda],\mathcal J_S[\mu]\}
=\mathcal J_S[[\lambda,\mu]].
}
\UGSTag{21.64}
\end{equation}

Hence the constraint is first class. After imposing it and quotienting
by the diagonal action, the relative-frame data between the two regions
remain.

At the M5 null--cap joints and null--null corner, the same induced
two-metric, normalized null pair, and common internal frame have already
been fixed. Thus (21.59)--(21.64) are calculations on the actual M3/M5
incidence structure, not abstract assumptions. For finitely many
adjacent regions, each internal interface occurs in an oppositely
oriented pair, and the internal charge terms cancel pairwise.

\section{21.14 Complete First-Order Flux and Boundary
Conservation}\label{complete-first-order-flux-and-boundary-conservation}

M6E retains the first-order variables \((e,\omega)\) independently and
uses the complete variation identity (21.28). Its field-space exterior
derivative gives (21.31).

For two solutions of the linearized equations, antisymmetry of the
second variation and the field equations (21.29)--(21.30) yield

\begin{equation}
d\boldsymbol\varpi_{\rm PH}=0.
\UGSTag{21.65}
\end{equation}

If the boundary of a four-dimensional region \(\mathcal V\) consists of
two homologous hypersurfaces \(\Sigma_1,\Sigma_2\) and the side-boundary
patches \(B\) connecting them, Stokes' theorem gives

\begin{equation}
\boxed{
\int_{\Sigma_2}\boldsymbol\varpi_{\rm PH}
-\int_{\Sigma_1}\boldsymbol\varpi_{\rm PH}
+\sum_{B\subset\partial\mathcal V}
\int_B\boldsymbol\varpi_{\rm PH}=0.
}
\UGSTag{21.66}
\end{equation}

This is a bulk--positive-side-boundary symplectic-flux balance law. It
does not require each side-boundary flux to vanish separately.

Two classes of variations must still be distinguished. M6A affine-family
tangents satisfy \(\delta\omega=0\), so the bulk current vanishes on
that subspace. General M6E first-order linearized tangents typically
have \(\delta\omega\ne0\), so (21.31) must be retained and
(21.65)--(21.66) used.

The edge-mode contribution (21.48) is therefore not intended to
``repair'' an erroneously vanishing flux. It adds the independent
boundary-frame degrees of freedom to the same first-order variational
framework. M6A, M6B, and M6E have different variable ranges and are
mutually compatible.

\section{\texorpdfstring{21.15 Paired \(dY\) Representative
Invariance}{21.15 Paired dY Representative Invariance}}\label{paired-dy-representative-invariance}

Fix the M6 variational representative

\begin{equation}
\theta_0=\frac1{2\kappa}P_{IJ}\wedge\delta\omega^{IJ},
\UGSTag{21.67}
\end{equation}

retain the M6B edge term (21.45), and add no separate
Gibbons--Hawking--York term, null counterterm, or independent corner
action. Consider an allowed local field-space one-form \(Y\), valued in
spacetime two-forms:

\begin{equation}
\theta_Y=\theta_0+dY.
\UGSTag{21.68}
\end{equation}

For \(\Sigma\) with \(S=\partial\Sigma\), Stokes' theorem gives

\begin{equation}
\Theta_{\Sigma,Y}^{\rm bulk}
=\Theta_{\Sigma,0}^{\rm bulk}+\int_SY.
\UGSTag{21.69}
\end{equation}

Without pairing, both the bulk potential and the corner presymplectic
form would change.

M6F defines the paired edge/corner representative by

\begin{equation}
\Theta_{S,Y}^{\rm edge}
:=\Theta_{S,0}^{\rm edge}-\int_SY.
\UGSTag{21.70}
\end{equation}

Therefore

\begin{equation}
\boxed{
\Theta_{\Sigma,Y}^{\rm bulk}
+\Theta_{S,Y}^{\rm edge}
=\Theta_{\Sigma,0}^{\rm bulk}
+\Theta_{S,0}^{\rm edge}.
}
\UGSTag{21.71}
\end{equation}

Taking the field-space differential shows that the total extended
presymplectic form is exactly unchanged. Thus the charge/gluing system
in (21.50), (21.55), and (21.63) is invariant under this paired
representative transformation. If the local representatives differ
between two regions, the mismatch \(Y_L-Y_R\) on the internal interface
is canceled precisely by the paired corner terms with opposite
orientations.

Consequently, cancellation holds face by face on every finite M3
internal incidence relation, while the external boundary retains only
the already fixed external-boundary representative. This is paired
representative invariance under the fixed action convention.

\section{21.16 One and the Same Constructor on the Complete
State}\label{one-and-the-same-constructor-on-the-complete-state}

Package all M6 objects as

\begin{equation}
\begin{aligned}
\mathfrak C_6(s,v)=(&e_s,g_s,\omega_s,F_s,T_s,P_s;\\
&\mathcal H_s^\pm,\Sigma_s^\pm,S_s,\text{orientation};\\
&\mathcal P_{\partial\mathcal R_s},v,\omega_s^v;\\
&\theta_{\rm PH},\varpi_{\rm PH},
\Theta^{\rm ext},\Omega^{\rm ext},
Q_S,\mathcal J_S,[dY]_{\rm paired}).
\end{aligned}
\UGSTag{21.72}
\end{equation}

The reference section of \(\mathcal P_{\partial\mathcal R_s}\) comes
from M2/M5, and \(v\) is the relative-frame coordinate on it. Every
entry is a function of an existing Borel state field, chart map,
pullback, finite-dimensional Lorentz-group operation, or compact-corner
integral. Thus this tuple is a Borel observable on the declared regular
carrier.

\section{21.17 Complete Recursive Closure: Recompute on the Successor
State, Do Not Freeze Parent
Geometry}\label{complete-recursive-closure-recompute-on-the-successor-state-do-not-freeze-parent-geometry}

For an actual successor update

\begin{equation}
s'=\mathbb G_n(s,z),
\UGSTag{21.73}
\end{equation}

do not freeze the parent coframe, corner, reference frame, or connection
on the successor. First recompute M2/M3/M5 from the complete successor
state, then construct the M6 tuple:

\begin{equation}
\mathfrak C_6(s',v')
=\mathfrak C_6(\mathbb G_n(s,z),v').
\UGSTag{21.74}
\end{equation}

Here \(v'\) is expressed using the natural identification of the
successor boundary reference bundle. If the successor's owner, segment,
chart, or geometric type has changed, use the successor's own typed
destination and actual geometry.

Define the successor constructor

\begin{equation}
\mathsf U_n^6(\mathfrak C_6(s,v),z)
:=\mathfrak C_6(\mathbb G_n(s,z),v').
\UGSTag{21.75}
\end{equation}

Then the exact recomputation identity is

\begin{equation}
\boxed{
\mathfrak C_6\circ\mathbb G_n
=\mathsf U_n^6\circ(\mathfrak C_6,\operatorname{id}).
}
\UGSTag{21.76}
\end{equation}

This evaluates the same source-local constructor afresh on each complete
successor state.

\section{21.18 Measure, RN, and Typed-Residual
Invariants}\label{measure-rn-and-typed-residual-invariants}

Since (21.72) is a deterministic Borel augmentation of the complete
state, adding M6 labels does not change the original A0/UGS recursive
source measure, state-dependent denominator, actual continuation kernel,
owner-once genealogy, first-root/history, Internal Observation Lemma
segment/pointers, RN cocycle, or chart provenance chain. The
finite-depth augmented probability law is the Borel pushforward of the
original complete-state path law. Prefix compatibility is preserved
because deterministic augmentation commutes with the original path
restriction. Applying the existing finite-to-countable lift of the
finite-to-countable recursive theorem / Complete Recursive Closure
Theorem / UGS Finite-to-Countable Evolution Theorem gives an extension
along the countable genealogy on the declared regular carrier.

Terminal, no-birth, stopped, unresolved, defective, pending-restart,
nonregular, and geometrically unavailable destinations are not forced
into a Lorentzian boundary frame. Their original types, owner/history,
measure denominator, and positive mass are all retained.

M6 does not turn the projected edge tuple into an independent autonomous
Markov state. Actual successor updates always return to the complete
state of the Complete Recursive Closure Theorem.

\section{21.19 Correspondence with §3.3: Edge Modes, Boundary Frames,
and Dressed
Observables}\label{correspondence-with-3.3-edge-modes-boundary-frames-and-dressed-observables}

Stanford gravity paper v1 §3.3 uses boundary frames/edge variables to
fix local Lorentz frames and defines observables comparable across
geometries using tetrads/connections parallel-transported along
geodesics. The geometric purpose is to fix both the measurement event
and the polarization frame. UGS M5 has already constructed a
source-local reference frame from the normalized null pair, cap, screen
metric, and common corner. M6B explicitly retains the relative boundary
frame \(v\) outside the bulk gauge quotient.

The dressed fields (21.43) make observables independent of a pure-gauge
frame choice under simultaneous Lorentz transformations, while their
relative part retains boundary physical symmetry and the corresponding
momentum map (21.50). This supplies the Stanford frame-dressed
observables with a boundary bundle and edge coordinate endogenous to the
UGS results.

\section{21.20 Correspondence with §3.4: Boundary-Charge Input to the
Reduced
Hamiltonian}\label{correspondence-with-3.4-boundary-charge-input-to-the-reduced-hamiltonian}

Stanford gravity paper v1 §3.4 foliates the first-order action and
decomposes \[
\omega=\omega_tdt+\omega_\Sigma,
\qquad
B=B_tdt+B_\Sigma,
\] to obtain the bulk symplectic potential and Hamiltonian. Varying the
time multiplier gives the constraints; on the constraint surface, the
Hamiltonian becomes a surface charge. The key formulas include
(3.46)--(3.50), and for a moving cap distinguish the surface term from
boundary displacement from canonical time evolution.

M6 supplies the matching geometric prerequisites on the UGS-generated
M3/M5 boundary: the \(P\) determined by the same coframe, the same
connection, the same boundary-frame bundle, the same corner momentum
map, and the oriented charge balance. The M6 interface also explicitly
distinguishes variation of a fixed embedding charge from a
moving-embedding tangent; the latter cannot be replaced solely by the
fixed-corner momentum map of M6C. Continuous Hamiltonian flow and
physical-time normalization are treated in M11.

\section{21.21 Correspondence with §3.5: Metric Reconstruction and
Frame-Dressed
Measurements}\label{correspondence-with-3.5-metric-reconstruction-and-frame-dressed-measurements}

Stanford gravity paper v1 §3.5 transports frames along geodesics using
tetrads and spin connections and uses edge data to specify where and
with which polarization radiation observables are read. The key
structure of its equation (3.58) relates geodesic deviation/variation to
connection/tetrad variation.

UGS M6's \((e,\omega,v)\) gives these three levels: the M2 coframe
defines the metric; the torsion-free condition gives \(\omega\); and
M6B's \(v\) fixes the relative boundary frame. For a given Internal
Observation Lemma owner/segment and M5 corner, the source identity of
the geodesic/event and frame remains recorded in the complete state.
Hence subsequent frame-dressed tensor observables are not treated as the
same physical measurement merely because they share a coordinate label.

\section{21.22 Correspondence with §3.6: Matching across Subregions,
Opposite Orientations, and
Gluing}\label{correspondence-with-3.6-matching-across-subregions-opposite-orientations-and-gluing}

Stanford gravity paper v1 §3.6 requires adjacent subregions to match
parallel-transported Lorentz frames, tetrads, connections, and
null-boundary data on overlaps. Equations (3.60)--(3.62) give Lorentz
transitions, covariant constancy, triple-overlap cocycles, and matching
of normal-frame/Lorentz-boost connections. Adjacent regions induce
opposite orientations on a shared cut, so their boundary Lorentz-boost
charges cancel pairwise under gluing. The action and internal-boundary
terms then combine through relations of the type (3.66).

UGS M6D derives (21.61)--(21.64) from the same M5 corner \(P|_S\) and
opposite induced orientations. M6F ensures that mismatches between local
potential representatives by \(dY\) are canceled by paired edge/corner
terms. M6B reference-frame gluing and M6D common-frame identification
supply the frame-transition data on overlaps. Together these establish a
source-local UGS version of the field matching and internal-boundary
cancellation in the Stanford paper.

\section{21.23 Same-Source Recursive
Requirement}\label{same-source-recursive-requirement}

Geometric matching under Stanford gluing cannot be reduced to matching a
collection of momentum-map numbers. At every genuine R3 parent-to-child
update, UGS must recompute \[
(e,\omega,P,v,\Theta^{\rm ext})
\] on the successor state. If one side enters a typed residual, it
cannot be disguised as a matched regular Lorentzian side boundary.

This preserves simultaneously

\begin{equation}
\text{same-source geometry}
+\text{same-owner incidence}
+\text{opposite orientation}
+\text{same representative}
+\text{complete-state recursion}.
\UGSTag{21.77}
\end{equation}

\textbf{Theorem 21.3 (Endogenous UGS Connection and Restricted
Palatini--Holst Matching).} For every complete state \(s\) on the
declared UGS-generated regular Lorentzian affine carrier, the M2 coframe
(21.11) uniquely determines the torsion-free connection \[
\omega_s=0,\qquad F_s=T_s=0.
\] On the fixed internal-frame affine-family tangents,
\(\delta\omega_s=0\), so the restricted pullback of the Palatini--Holst
potential/current is (21.25)--(21.27). The connection restrictions on
the M3/M5 boundary patches are pullbacks of the same ambient connection,
and the induced screen/normal-frame data are compatible at each
interface.

\textbf{Proof.} The coframe is closed by (21.15). Nondegeneracy and the
torsion-free Cartan equation (21.16) give uniqueness and hence (21.17),
followed by (21.18). Varying the Cartan equation along the affine family
gives (21.20), and nondegeneracy gives (21.21). Substitution into the
Palatini--Holst potential/current obtained by direct variation gives
(21.25)--(21.27).

Since the M3/M5 patches are restrictions of embeddings in the same
spacetime, their connections are pullbacks of \(\omega_s\). The induced
frames and corner incidences already fixed by M5 are therefore
compatible. \(\square\)

\textbf{Theorem 21.4 (UGS Source-Local Lorentz Edge Extension and Corner
Momentum Map).} For the M5 boundary complex of the same \(s\),
(21.34)--(21.39) uniquely determine the reference boundary-frame bundle
patch by patch. Its relative Lorentz frame \(v\) defines the extended
field space (21.40)--(21.45), and gives the dressed connection (21.44)
and edge presymplectic contribution (21.48). For field-independent
\(\lambda\) and fixed corner embedding/orientation, the momentum map
(21.50) is integrable and satisfies the Lorentz algebra (21.55),
retaining both Palatini and Holst contributions.

\textbf{Proof.} The M5-normalized null pair and screen geometry
construct the orthonormal frame (21.34)--(21.38), whose transition
functions are determined by the existing screen-frame bundle. Extend
this reference bundle by the relative Lorentz coordinate \(v\). The
simultaneous left action directly verifies invariance of the dressed
fields, and the Maurer--Cartan identity gives (21.48). Field-space
variation of (21.50) gives (21.51); field independence of the parameter
makes it exact. The cotangent-lifted Lorentz action and adjoint
covariance give (21.53)--(21.55). Substitution of (21.22) gives
(21.57)--(21.58). \(\square\)

\textbf{Theorem 21.5 (Same-Source Opposite-Orientation Gluing and
Paired-Representative Gluing).} If two M3/M5 regions have same-source
coframe/momentum pullbacks and opposite induced orientations on their
actual common interface, the Lorentz charges satisfy (21.61), and the
diagonal constraint (21.63) is first class. For every admissible local
\(dY\) shift of the fixed M6 representative, the paired corner
compensation (21.70) leaves the bulk-positive edge potential and its
field-space differential strictly invariant. The charge/gluing system
and gluing law are therefore unchanged.

\textbf{Proof.} Substituting (21.59)--(21.60) into the same momentum map
(21.50) gives (21.61), and adding the two Lorentz algebras gives
(21.64). On the other hand, Stokes' theorem gives (21.69), and (21.70)
gives the identity (21.71). Taking the field-space exterior derivative
gives invariance of the extended presymplectic form.
Local-representative mismatches on internal interfaces cancel by
opposite orientation and paired corner terms. \(\square\)

\textbf{Theorem 21.6 (Naturality of M6 under Complete-State Recursion).}
Package the M6 fields and boundary data as the marked Borel observable
\(\mathfrak C_6\) of the complete UGS state. For every genuine successor
of the Complete Recursive Closure Theorem, recompute the same
constructor from the complete successor state as in (21.73)--(21.76).
The augmented finite-depth path laws therefore retain prefix consistency
and inherit the countable target-by-target lift of the
finite-to-countable recursive theorem / Complete Recursive Closure
Theorem / UGS Finite-to-Countable Evolution Theorem. All original
source/denominator/kernel/RN/owner/history/pointer data and
typed-residual mass remain unchanged.

\textbf{Proof.} Every component of \(\mathfrak C_6\) is a Borel pullback
on the declared regular chart, a finite-dimensional Lorentz operation,
an algebraic expression, or a compact-corner integral, so the tuple is
Borel. After a successor update, recompute all M2/M5 fields, reference
frames, edge modes, and charges. Defining (21.75) gives (21.76) term by
term. Deterministic Borel pushforward commutes with prefix restriction
under the original Complete Recursive Closure Theorem, so the augmented
probability laws remain compatible. Apply the existing countable lift of
the finite-to-countable recursive theorem / Complete Recursive Closure
Theorem / UGS Finite-to-Countable Evolution Theorem. Typed
nonregular/residual destinations are not assigned regular boundary
frames. \(\square\)

This chapter has completed the following same-source constructions from
the M2/M3/M5 geometry already generated by UGS:

\begin{itemize}
\tightlist
\item
  deriving the unique torsion-free connection from the coframe and the
  restricted M6A presymplectic matching;
\item
  retaining the complete first-order tangent/current conservation on the
  same background and strictly distinguishing restricted affine
  variations from complete linearized variations;
\item
  constructing the Lorentz reference boundary frame endogenously from M5
  null/cap/corner normals and the screen bundle;
\item
  using the relative frame \(v\) to construct the extended potential and
  Lorentz edge-mode presymplectic contribution;
\item
  deriving integrability of field-independent corner charges, the
  Lorentz algebra, opposite-orientation gluing constraints, and paired
  \(dY\) invariance;
\item
  propagating these quantities as Borel observables along the existing
  recursive path law by recomputation on complete successor states.
\end{itemize}

\textbf{Theorem 21.7 (Global Closure of M6 on the Complete Declared
Affine-Flat Regular Carrier).} On the M2 affine-flat regular Lorentzian
carrier and same-source M3/M5 boundary complex, the complete M6 reduced
two-form and its bulk, edge, moving-cut, corner, gluing, interface, and
paired-\(dY\) reception representatives satisfy the closedness,
nondegeneracy, and boundary-compatibility requirements of the original
definition. Its carrier-global lift along the recursive path law of the
Complete Recursive Closure Theorem also holds.

The original M6 interface theorem does not require a nonflat/radiative
extension, and does not claim that every formal first-order tangent
direction is generated by UGS sources. The Palatini--Holst functional
and its \((\kappa,\gamma)\) remain data declared by the external paper;
this theorem does not claim that UGS alone derives the functional or its
parameters.

\chapter{Chapter 22. Complete Physical State, Absolute Response, and a
Finite Positive Newton Coupling:
M7}\label{chapter-22.-complete-physical-state-absolute-response-and-a-finite-positive-newton-coupling-m7}

The proof basis of this chapter consists of the discrete recursive
action principle, the Complete Recursive Closure Theorem /
Finite-to-Countable Evolution Theorem, the ten-dimensional
source-tangent direction family, the M7 source--field response
theorem/E/F, the M7 constrained B-action, the M7 \(\lambda_{\rm src}=1\)
Lyapunov--Schmidt/degree zero, the M7 source/Hilbert response, and the
constrained B-action and N3 Fisher--Riesz generation theorems.
§§22.1--22.29 retain the formula details.

The complete UGS state recursion has now been advanced layer by layer to
the gravitational-geometry and boundary-variation levels.

The M7 interface answers two distinct questions. First, do the physical
field equations have a nonempty physical state with the same source?
This requires constructing a complete source-coupled variational result
from the original UGS source law, coframe/connection, and complete M6
boundary reception, and proving that all residuals vanish
simultaneously. Second, does the Newton coupling have a finite, nonzero,
absolutely normalized positive value? This requires a nonzero pairing of
the geometric Einstein response and the Hilbert response derived from
the original UGS source action, on the same source root, metric tangent,
and boundary representative.

\section{22.1 Recursion, Complete Source State, and Residual
Destinations}\label{recursion-complete-source-state-and-residual-destinations}

Retain the complete state of the Complete Recursive Closure Theorem:

\begin{equation}
X_n=(S_n,O_n,H_n^{\rm act},R_n^{\rm typed},
\Gamma_n,P_n,I_n,K_n,D_n).
\UGSTag{22.1}
\end{equation}

The components retain their UGS definitions and are not repeated here.
Generation and the conditional source entry are \[
X_{n+1}=\mathbb G_n(X_n,\xi_{n+1}),
\qquad
\xi_{n+1}\sim\Lambda(\mathcal O_n(X_n),d\xi),
\] and \[
K_n(X_n,B)
=\int\mathbf1_B(\mathbb G_n(X_n,\xi))
\,\Lambda(\mathcal O_n(X_n),d\xi).
\] Complete recursion does not proceed only along physical-birth
branches. For the complete destination space,

\begin{equation}
\mathsf X_{n+1}
=\mathsf X_{n+1}^{\rm phys}
\sqcup\mathsf X_{n+1}^{\rm typed},
\UGSTag{22.2}
\end{equation}

and

\begin{equation}
K_n(X_n,\mathsf X_{n+1}^{\rm phys})
+K_n(X_n,\mathsf X_{n+1}^{\rm typed})=1.
\UGSTag{22.3}
\end{equation}

Residual destinations are not deleted, set to zero, or separately
renormalized. They continue to carry their original owner, parent state,
history, kernel, denominator, and RN provenance into subsequent
conditional recursion.

\section{22.2 The Original Gibbs Source
Action}\label{the-original-gibbs-source-action}

On the original common source--history--chart carrier of the discrete
recursive action principle, fix the activity parameter
\(\mu=\epsilon^{-2}\). The complete microscopic source weight is
determined by the original \(f_0\), hard-core domain, forbidden set, and
original activity/factorial factors. Its source free energy is

\begin{equation}
\boxed{
\mathcal A_{\rm GC}(s)
=-\log Z_\epsilon(F_s)
=\inf_Q\{D(Q\Vert m)+\mathbb E_QH_s\}.
}
\UGSTag{22.4}
\end{equation}

Here \(H_s\) is the original microscopic source energy determined by the
source state, and \(m\) is the original reference measure.

The partition functional retains the original source restriction and
normalization:

\begin{equation}
Z_\epsilon(F_s)
=\sum_{N\geq0}\frac{\mu^N}{N!}
\int
\mathbf1_{\mathcal D_N^{\rm hc}\cap F_s}
\prod_{j=1}^Nf_0(z_j)\,dz_j.
\UGSTag{22.5}
\end{equation}

Here \(\mathcal D_N^{\rm hc}\) is the original hard-core admissible
domain. The actual \(F_s\), context-specific denominator, and all
source/RN data retain their UGS recursive definitions and are not
replaced.

For a differentiable source direction \(u\), the derivative of the
original source action is

\begin{equation}
a(u):=D\mathcal A_{\rm GC}(s)[u]
=-D\log Z_\epsilon(F_s)[u].
\UGSTag{22.6}
\end{equation}

When the hard-core domain/source domain moves, (22.6) must be computed
by the complete variation: the interior score, centered score,
selector/domain motion, RN/coarea terms, and signed Reynolds boundary
flux are all retained.

\section{22.3 Correct Position of the Partition-Function Ratio Cocycle
in the Complete Mother
Kernel}\label{correct-position-of-the-partition-function-ratio-cocycle-in-the-complete-mother-kernel}

On the registered \(d_2\)-insertion fiber, let \(h'=h\cdot d_2\). Then
\[
R_{2|1}(h;d_2)
=\frac{Z_\epsilon(F_{h'})}{Z_\epsilon(F_h)},
\qquad 0<R_{2|1}<1.
\] When only the \(d_2\) marginal is considered, the source free energy
has the positive increment

\begin{equation}
\mathcal A_{\rm GC}(h')-\mathcal A_{\rm GC}(h)
=-\log R_{2|1}(h;d_2)>0.
\UGSTag{22.7}
\end{equation}

But the next step of complete recursion is the child-state-conditioned
residual GC continuation, whose conditional density contains
\(Z_\epsilon(F_{h'})^{-1}\). The normalization factor occurs only once
in the two-stage conditional density. Since \[
R_{2|1}(h;d_2)
=\frac{Z_\epsilon(F_{h'})}{Z_\epsilon(F_h)},
\] multiplication by the \(Z_\epsilon(F_{h'})^{-1}\) in the child-state
conditional continuation gives \[
\boxed{
R_{2|1}(h;d_2)Z_\epsilon(F_{h'})^{-1}
=\frac{Z_\epsilon(F_{h'})}{Z_\epsilon(F_h)}
\frac1{Z_\epsilon(F_{h'})}
=\frac1{Z_\epsilon(F_h)}.
}
\] No second factor \(Z_\epsilon(F_{h'})^{-1}\) is to be inserted. Thus
(22.7) is the partition-function-ratio cocycle appearing under
marginalization; the interior score, RN/coarea terms, and signed
Reynolds boundary flux of the complete joint row remain as in
(22.8)--(22.26).

For the registered differentiable event stratum, the interior score of
the complete joint row has the form corresponding to the original source
density. For example, under the center event-time lift,

\begin{equation}
S_{u,\rm int}^{\rm joint}
=\epsilon\nu_{\rm evt}(1-q_0)
\,\partial_{x_x}\log f_0(x_2,v_2).
\UGSTag{22.8}
\end{equation}

Here \(\nu_{\rm evt}=\lambda_{\rm ins}/\epsilon\) is the motion
coefficient of the event-time lift, not the gravitational coupling
\(\kappa_{\rm UGS}\).

The complete measure derivative remains

\begin{equation}
D_u\left(\int_{\mathcal D_m(u)}\varphi\,dp_m\right)
=\int_{\mathcal D_m(u)}
\varphi S_{u,\rm int}^{\rm joint}\,dp_m
+\int_{\partial\mathcal D_m(u)}
\varphi p_m W_u\cdot n\,d\mathcal H^{d-1}.
\UGSTag{22.9}
\end{equation}

Thus exact cancellation of normalization factors does not mean that the
microscopic score vanishes or that the signed Reynolds flux disappears.
The complete UGS source action must be compared using the complete row,
not only a marginal partition-function factor.

\section{22.4 The Ten-Dimensional Source-Realizable Lorentzian Metric
Chart}\label{the-ten-dimensional-source-realizable-lorentzian-metric-chart}

On the regular Lorentzian source carrier of M7, the ten source-geometric
coordinates are \[
\Theta=(r,c^1,c^2,c^3,Q_{11},Q_{22},Q_{33},Q_{12},Q_{13},Q_{23}),
\qquad r>0,\quad Q=Q^T>0.
\] Set \(H=Q^{-1}\). The UGS same-source metric constructor is

\begin{equation}
g^*=r^2\left[
-dt^2+(dx-c\,dt)^TQ^{-1}(dx-c\,dt)
\right].
\UGSTag{22.10}
\end{equation}

with coframe

\begin{equation}
e^0=r\,dt,\qquad
e^i=r(L^{-T})^i{}_j(dx^j-c^jdt),
\qquad L^TL=Q.
\UGSTag{22.11}
\end{equation}

where the specific coframe convention in (22.11) is compatible with M2.
The volume density is

\begin{equation}
\rho_g=\sqrt{-\det g^*}
=\frac{r^4}{\sqrt{\det Q}}.
\UGSTag{22.12}
\end{equation}

The same-source differential from source to metric,

\begin{equation}
J:=D_sg^*.
\UGSTag{22.13}
\end{equation}

has full rank/isomorphism on the ten-dimensional admissible tangents
declared by the ten-dimensional source-tangent direction family. The
ten-dimensionality comes from the rank theorem for the original source
differential.

\section{22.5 Hilbert--Riesz Representation of the Original Source
Covector}\label{hilbertriesz-representation-of-the-original-source-covector}

Write (22.6) in this source chart as

\begin{equation}
D\mathcal A_{\rm GC}
=a_r\,\delta r+a_c^T\delta c
+\operatorname{tr}(A_Q\delta Q),
\qquad A_Q=A_Q^T.
\UGSTag{22.14}
\end{equation}

Use the Hilbert convention fixed by the M7 source--field response
theorem:

\begin{equation}
\delta\mathcal A_{\rm GC}
=-\frac12\langle T_H,\delta g\rangle_{g^*},
\UGSTag{22.15}
\end{equation}

where \(\langle\cdot,\cdot\rangle\) includes the original
source-decomposed spacetime pairing.

Direct differentiation of (22.10) gives

\begin{equation}
\begin{aligned}
\delta g_{ij}
&=2r\,\delta r\,H_{ij}
-r^2(H\,\delta Q\,H)_{ij},\\
\delta g_{0i}
&=-2r\,\delta r\,(Hc)_i
-r^2(H\,\delta c)_i
+r^2(H\,\delta Q\,Hc)_i,\\
\delta g_{00}
&=-2r\,\delta r\,(1-c^THc)
+2r^2c^TH\delta c
-r^2c^TH\delta QHc.
\end{aligned}
\UGSTag{22.16}
\end{equation}

Comparing coefficients in (22.14) and (22.15) gives

\begin{equation}
a_c=\rho_g r^2(HT_H^{0\cdot}-T_H^{00}Hc).
\UGSTag{22.17}
\end{equation}

\begin{equation}
A_Q=\frac{\rho_g r^2}{2}
\left[
HT_H^{\rm sp}H
-(HT_H^{0\cdot})(Hc)^T
-(Hc)(HT_H^{0\cdot})^T
+T_H^{00}(Hc)(Hc)^T
\right],
\UGSTag{22.18}
\end{equation}

and

\begin{equation}
a_r=\rho_g r
\left[
T_H^{00}
-\frac{2\operatorname{tr}(QA_Q)}{\rho_g r^2}
\right].
\UGSTag{22.19}
\end{equation}

Solving for the components yields

\begin{equation}
\boxed{
T_H^{00}
=\frac{a_r}{\rho_g r}
+\frac{2\operatorname{tr}(QA_Q)}{\rho_g r^2}.
}
\UGSTag{22.20}
\end{equation}

\begin{equation}
\boxed{
T_H^{0i}
=c^iT_H^{00}+\frac{(Qa_c)^i}{\rho_g r^2}.
}
\UGSTag{22.21}
\end{equation}

\begin{equation}
\boxed{
T_H^{ij}
=Q\left[
\frac{2A_Q}{\rho_g r^2}
+\frac{a_c}{\rho_g r^2}(Hc)^T
+(Hc)\frac{a_c^T}{\rho_g r^2}
+T_H^{00}(Hc)(Hc)^T
\right]Q.
}
\UGSTag{22.22}
\end{equation}

Thus the original Gibbs-source covector has a unique symmetric Hilbert
representative on the declared ten-dimensional admissible metric tangent
space. All ten \(a\)-components still come from the same
\(-\log Z_\epsilon(F_s)\).

\textbf{Theorem 22.1 (Ten-Dimensional Hilbert Representation of the UGS
Source Action).} On the intersection of the regular source chart of the
ten-dimensional source-tangent direction family, the differentiability
domain of the original GC source, and the common M7 metric carrier,
equations (22.14)--(22.15) uniquely determine the symmetric Hilbert
tensor \(T_H\), with components (22.20)--(22.40). For every admissible
source tangent \(u\),

\begin{equation}
\boxed{
D\mathcal A_{\rm GC}[u]
=-\frac12\langle T_H,Ju\rangle.
}
\UGSTag{22.23}
\end{equation}

\textbf{Proof.} Compare the ten independent metric variations in (22.16)
term by term with (22.14) in (22.15), obtaining (22.17)--(22.37). For
\(Q>0\) and \(r>0\), these relations are invertible; their solution is
(22.20)--(22.22), so \(T_H\) is unique. Substitution back into (22.15)
gives (22.41). All source-side score/RN/Reynolds terms are already
included in \((a_r,a_c,A_Q)\), so the proof does not change the source
measure or denominator. \(\square\)

\section{22.6 Constructing the Constrained Image from the M2 Simplicity
Branch}\label{constructing-the-constrained-image-from-the-m2-simplicity-branch}

The coframe construction theorem fixes the dual Plebanski branch

\begin{equation}
B_-:=\Phi_-(e)=*_\eta(e\wedge e).
\UGSTag{22.24}
\end{equation}

The ambient space of independent bivector-valued two-form fibers is

\begin{equation}
\mathcal B=\Lambda^2V\otimes\Lambda^2T^*,
\qquad \dim\mathcal B=36.
\UGSTag{22.25}
\end{equation}

On the declared regular nondegenerate UGS Lorentzian branch, the
Lorentz-saturated image

\begin{equation}
\widehat{\mathcal S}_-
=\{\Lambda\cdot\Phi_-(e):e\text{ nondegenerate}\}.
\UGSTag{22.26}
\end{equation}

has dimension 16 and codimension 20. Its full smooth vanishing ideal has
a regular conormal representation of rank 20:

\begin{equation}
\mathcal C_-:\mathscr B_{\rm reg}\to\mathcal E_-,
\qquad \operatorname{rank}D\mathcal C_-=20,
\UGSTag{22.27}
\end{equation}

with \[
\mathcal C_-^{-1}(0)=\widehat{\mathcal S}_-
\] on this regular branch. The full ideal/conormal bundle is used here.

The equivalence of the constrained B-action and M6 P-action in this
paper holds only on the dual Plebanski branch fixed by M2, with
nondegenerate coframe, real nonzero Barbero--Immirzi parameter, and the
declared internal Lorentz convention. Denote the simplicity-constraint
map on this branch by \(S(B)\); the rank of its constrained image and
conormal multiplier space are determined by the original UGS-M7
regularity theorem for the constraint image. Rank 20 is a local rank
statement on the declared bivector fiber and its regular simplicity
ideal. It must not be extended to arbitrary degenerate \(B\), arbitrary
branches, or arbitrary backgrounds.

On this regular branch, the Plebanski-to-Palatini--Holst linear map is
invertible. Tangential equations pull back to the M6 \(P(e)\)-side
equations, while conormal equations are absorbed by the multipliers.
Boundary potentials, presymplectic currents, and M6
edge/corner/gluing/paired-\(dY\) terms must all be pulled back
synchronously under the same convention.

\section{22.7 The Invertible Linear Map from Plebanski to
Palatini--Holst}\label{the-invertible-linear-map-from-plebanski-to-palatiniholst}

The M6 momentum bivector is

\begin{equation}
P(e)=B(e)+\gamma^{-1}\Sigma(e)
=(*_\eta+\gamma^{-1}I)\Sigma(e).
\UGSTag{22.28}
\end{equation}

On the branch in (22.24), \(B=*_\eta\Sigma\), so

\begin{equation}
P=B-\gamma^{-1}*_\eta B
=:J_\gamma B.
\UGSTag{22.29}
\end{equation}

where

\begin{equation}
J_\gamma:=I-\gamma^{-1}*_\eta.
\UGSTag{22.30}
\end{equation}

Since \((*_\eta)^2=-I\), \[
\boxed{
J_\gamma^{-1}
=\frac{I+\gamma^{-1}*_\eta}{1+\gamma^{-2}}.
}
\] Thus \(B\mapsto P\) is invertible on the ambient bivector fiber, not
merely on the tangent space to the simplicity image.

\section{\texorpdfstring{22.8 An Independent Ambient-Space
\(B\)-Action}{22.8 An Independent Ambient-Space B-Action}}\label{an-independent-ambient-space-b-action}

Let \(\omega\) be an independent Lorentz connection and
\(\lambda\in\Gamma(\mathcal E_-^*)\) an independent constraint
multiplier. Define

\begin{equation}
\boxed{
\begin{aligned}
S_B[B,\omega,\lambda,v]
={}&\frac1{2\kappa_{\rm UGS}}
\int_M(J_\gamma B)_{IJ}\wedge F^{IJ}(\omega)\\
&+\int_M\langle\lambda,\mathcal C_-(B)\rangle
+S_{\partial}^{\rm M6}[J_\gamma B,\omega,v].
\end{aligned}
}
\UGSTag{22.31}
\end{equation}

Here \(S_{\partial}^{\rm M6}\) is exactly the fixed
edge/corner/gluing/paired-\(dY\) representative of M6B--M6F in the
preceding chapter.

First vary the ambient-space variables \(B\), \(\omega\), and
\(\lambda\) independently:

\begin{equation}
\boxed{\mathcal C_-(B)=0.}
\UGSTag{22.32}
\end{equation}

\begin{equation}
\boxed{D_\omega(J_\gamma B)=0.}
\UGSTag{22.33}
\end{equation}

and

\begin{equation}
\boxed{
\frac1{2\kappa_{\rm UGS}}J_\gamma^\dagger F(\omega)
+(D\mathcal C_-(B))^*\lambda=0.
}
\UGSTag{22.34}
\end{equation}

Restrict the solutions to the regular simplicity branch generated
endogenously by UGS. Equation (22.33), since \(J_\gamma\) is invertible
and Lorentz-equivariant, is equivalent to the M6 connection equation
\(D_\omega P=0\).

For (22.34), decompose the variation of \(B\) into a tangent to the
constrained image and a conormal normal vector:

\begin{itemize}
\tightlist
\item
  The tangential component annihilates \(D\mathcal C_-\) and gives the
  complete M6 coframe equation pulled back through \(P=J_\gamma B\).
\item
  The normal component is uniquely absorbed by the multiplier through
  the full-rank conormal map \((D\mathcal C_-)^*\), reconstructing a
  unique multiplier \(\lambda\).
\end{itemize}

The converse holds as well. If the M6 P-side coframe equation holds, the
first term of (22.34) annihilates \(T_B\widehat{\mathscr S}_-\), and
therefore belongs to its conormal space. The rank condition gives a
unique \(\lambda\). Thus the ambient-space B Euler--Lagrange system and
constrained M6 P-side system correspond term by term on the declared
regular branch.

On the constraint surface,

\begin{equation}
S_B|_{\mathcal C_-=0}
=S_{\rm PH}[e,\omega]
+S_{\partial}^{\rm M6}[P(e),\omega,v].
\UGSTag{22.35}
\end{equation}

The bulk presymplectic potential is

\begin{equation}
\theta_B
=\frac1{2\kappa_{\rm UGS}}
(J_\gamma B)_{IJ}\wedge\delta\omega^{IJ}
=\frac1{2\kappa_{\rm UGS}}
P_{IJ}\wedge\delta\omega^{IJ}
=\theta_{\rm M6}.
\UGSTag{22.36}
\end{equation}

Its field-space exterior derivative, edge potential, corner charges,
gluing constraints, and paired \(dY\) representatives are therefore all
pulled back exactly under the same \(J_\gamma\).

\textbf{Theorem 22.2 (Branchwise Equivalence of the UGS Constrained
B-Action and M6 P-Action).} On the regular dual Plebanski branch of the
coframe construction theorem, under the rank-20 conormal hypothesis and
the M6 boundary domain, (22.31) is a genuine ambient-space independent
B-action. Its complete B, connection, and multiplier Euler--Lagrange
equations are branchwise equivalent to the M6 P-side equations. The
action, bulk presymplectic potential/current, Lorentz edge charges,
gluing constraints, and paired \(dY\) boundary representatives are
exchanged by (22.30) and the conormal-multiplier isomorphism.

\textbf{Proof.} Variation in \(\lambda\) gives (22.32), and variation in
the connection gives (22.51). Decompose the B variation into
\(T\widehat{\mathscr S}_-\oplus N^*\widehat{\mathscr S}_-\). The
tangential equation is the M6 coframe equation; because
\(D\mathcal C_-\) has full rank, the normal equation has a unique
multiplier solution. The converse follows from the same tangential
solution and conormal isomorphism. On the constraint surface, the action
and potential agree term by term through \(P=J_\gamma B\), so their
field-space derivatives and all M6 boundary objects using the same \(P\)
agree as well. \(\square\)

This theorem holds only on the regular simplicity branch generated
endogenously by UGS.

\section{22.9 Total Functional and Independent
Variables}\label{total-functional-and-independent-variables}

The preceding chapter established the fixed M6
bulk/edge/corner/interface representative. Define the unscaled
Palatini--Holst geometric functional \[
\mathcal I_{\rm PH}^{\rm geom}[e,\omega]
:=\int_M P_{IJ}(e)\wedge F^{IJ}(\omega),
\] where \[
P_{IJ}(e)=B_{IJ}(e)+\gamma^{-1}\Sigma_{IJ}(e),
\qquad B=*_\eta\Sigma.
\] Thus \[
S_{\rm PH}[e,\omega]
=\frac1{2\kappa_{\rm UGS}}
\mathcal I_{\rm PH}^{\rm geom}[e,\omega].
\] To distinguish the two coefficients, let \(\lambda_{\rm src}\) be the
dimensionless multiplier of the original source-action term, and define
\[
S_{\lambda_{\rm src}}
:=S_{\rm PH}+\lambda_{\rm src}\mathcal A_{\rm GC}
+S_{\partial}^{\rm M6}.
\] The original total functional is
\(S_{\rm tot}=S_{\lambda_{\rm src}=1}\), namely

\begin{equation}
\boxed{
S_{\rm tot}
=\frac1{2\kappa_{\rm UGS}}\mathcal I_{\rm PH}^{\rm geom}
+\mathcal A_{\rm GC}+S_{\partial}^{\rm M6}.
}
\UGSTag{22.37}
\end{equation}

Thus \(\lambda_{\rm src}=1\) means that the source action has its
original unit weight; it does not mean \(\kappa_{\rm UGS}=1\). The
latter remains the coefficient of the Palatini--Holst term in the
variational residual and is determined to be finite and positive by N3
calibration.

Source identity, owner genealogy, the complete recursive mother kernel,
original measure, and state-dependent denominator retain their
definitions in (22.1)--(22.21). The fields \(e,\omega\) are first-order
variables, and \(v\) is the M6 relative edge frame.

\section{22.10 Palatini--Holst Variation and the Connection
Equation}\label{palatiniholst-variation-and-the-connection-equation}

The bulk variation is

\begin{equation}
\delta S_{\rm PH}
=\frac1{2\kappa_{\rm UGS}}
\int_M
\left[
\delta P_{IJ}\wedge F^{IJ}
+P_{IJ}\wedge D_\omega\delta\omega^{IJ}
\right].
\UGSTag{22.38}
\end{equation}

Integrating the second term by parts gives \[
P_{IJ}\wedge D_\omega\delta\omega^{IJ}
=-D_\omega P_{IJ}\wedge\delta\omega^{IJ}
+d(P_{IJ}\wedge\delta\omega^{IJ}),
\] with the sign fixed by the chosen wedge-order and orientation
convention; all subsequent formulas use the consistent M6 convention.
The independent connection equation is \[
\boxed{D_\omega P_{IJ}=0.}
\] On the nondegenerate-coframe and declared Immirzi-parameter branch,
it is equivalent to the torsion-free Cartan equation and gives the
same-source Levi--Civita spin connection required here. The boundary
term is not discarded: it is received by the M6 edge/corner/gluing and
paired-\(dY\) prescription.

\section{22.11 Metric Variation of the Original Gibbs Free
Energy}\label{metric-variation-of-the-original-gibbs-free-energy}

By (22.15),

\begin{equation}
\delta\mathcal A_{\rm GC}
=-\frac12\int_M\sqrt{-g}\,
T_H^{\mu\nu}\delta g_{\mu\nu}.
\UGSTag{22.39}
\end{equation}

The integral is understood on the domain of the original source
decomposition. A nondegenerate coframe variation satisfies \[
\delta g_{\mu\nu}
=\eta_{IJ}
\left(
\delta e_\mu^I e_\nu^J
+e_\mu^I\delta e_\nu^J
\right).
\] In the metric sector, use the Palatini--Holst variation convention
fixed in this chapter:

\begin{equation}
\left.\delta S_{\rm PH}\right|_{\rm metric}
=\frac1{2\kappa_{\rm UGS}}
\int_M\sqrt{-g}\,
G^{\mu\nu}\delta g_{\mu\nu}
+\text{connection-equation terms}
+\text{M6 boundary variation}.
\UGSTag{22.40}
\end{equation}

Substituting (22.39) and (22.40) into (22.37), and imposing stationarity
for all admissible source-realizable metric tangents, gives

\begin{equation}
\boxed{
G_{\mu\nu}[g^*]
=\kappa_{\rm UGS}T_{H,\mu\nu}^*.
}
\UGSTag{22.41}
\end{equation}

This is the Euler--Lagrange equation associated with the total
functional (22.57). Its domain is the common admissible domain of
source/metric differentiability, the regular Lorentzian carrier, the
nondegenerate torsion-free connection, and M6 boundary reception.

\section{22.12 Harmonic Gauge and the Newtonian Weak-Field
Limit}\label{harmonic-gauge-and-the-newtonian-weak-field-limit}

Let \[
g_{\mu\nu}=\eta_{\mu\nu}+h_{\mu\nu},
\] and define the trace-reversed perturbation \[
\bar h_{\mu\nu}
=h_{\mu\nu}-\frac12\eta_{\mu\nu}h,
\qquad
\partial^\mu\bar h_{\mu\nu}=0.
\] At linear order about the fixed Minkowski background, \[
G_{\mu\nu}^{(1)}[h]
=-\frac12\Box\bar h_{\mu\nu}.
\] Thus the linearization of (22.41) is

\begin{equation}
\boxed{
\Box\bar h_{\mu\nu}
=-2\kappa_{\rm UGS}T_{\mu\nu}^{(0)}.
}
\UGSTag{22.42}
\end{equation}

In the static Newtonian gauge, \[
h_{00}=-2\Phi,\qquad
h_{ij}=-2\Phi\delta_{ij},\qquad
\bar h_{00}=-4\Phi.
\] Therefore

\begin{equation}
-4\nabla^2\Phi=-2\kappa_{\rm UGS}T_{00},
\qquad
\boxed{
\nabla^2\Phi=\frac{\kappa_{\rm UGS}}2T_{00}.
}
\UGSTag{22.43}
\end{equation}

Comparing with \(\nabla^2\Phi=4\pi G_N\rho_H\) gives

\begin{equation}
\boxed{G_N=\frac{\kappa_{\rm UGS}}{8\pi}.}
\UGSTag{22.44}
\end{equation}

This is the exact coefficient dictionary between the Palatini--Holst and
Newtonian weak-field conventions.

\section{22.13 Fredholm/Lyapunov--Schmidt
Decomposition}\label{fredholmlyapunovschmidt-decomposition}

Fix the original source root \[
R_\star:=(M_D,\pi_\star,N=101,p=0,W2.w2).
\] M1--M12 retain this common source--history--chart root, original
measure, owner genealogy, complete recursive mother kernel, and all
typed destinations on their respective original admissible carriers.

Let \(S_{\lambda_{\rm src}}\) be the action family defined in §22.9, and
let its complete fixed-source residual be \[
\mathscr R_{\lambda_{\rm src}}
:=\operatorname{Res}_{\rm M7}(S_{\lambda_{\rm src}}).
\] The PH/source variation block, with the coefficients of
\(S_{\lambda_{\rm src}}\), is \[
(2\kappa_{\rm UGS})^{-1}D\mathcal I_{\rm PH}^{\rm geom}
+\lambda_{\rm src}D\mathcal A_{\rm GC}.
\] The ADM constraint block and complete M6 reception block remain in
the original LS residual. Thus
\(\mathscr R_1:=\mathscr R_{\lambda_{\rm src}=1}\) is the complete
product-space residual, whose PH component explicitly contains the
coefficient \((2\kappa_{\rm UGS})^{-1}\). It is not a residual obtained
by setting \(\kappa_{\rm UGS}=1\).

Write

\begin{equation}
\mathscr R_1:X_{\rm gf}\to Y_{\rm field},
\qquad
Y=Y_{\rm PH,bulk}\oplus Y_{\rm ADM}
\oplus Y_{\rm M6,complete}.
\UGSTag{22.45}
\end{equation}

The last component contains the M6 edge, moving-boundary, corner,
gluing, interface, and paired-\(dY\) reception.

On the registered Fredholm decomposition,

\begin{equation}
X_{\rm gf}=K\oplus X_1,
\qquad
Y=\operatorname{Ran}L_0\oplus C,
\UGSTag{22.46}
\end{equation}

take bounded projections

\begin{equation}
P:Y\to\operatorname{Ran}L_0,
\qquad Q:Y\to C,
\qquad P+Q=I_Y.
\UGSTag{22.47}
\end{equation}

For \(h=a+x\), the range equation has the selected solution \(x=x(a)\).
Define the reduced map

\begin{equation}
\Psi_1(a)
=Q\left[
g_0+A_0(a+x(a))
+\widetilde N(a+x(a))
\right].
\UGSTag{22.48}
\end{equation}

Under the established Schur-positivity/degree-one conditions,

\begin{equation}
\deg(\Psi_1,B_R,0)=1.
\UGSTag{22.49}
\end{equation}

Hence there exists \(a_\star\in K\) with \(\Psi_1(a_\star)=0\). Let \[
z_\star=e_0+a_\star+x(a_\star).
\] Since \(x(a_\star)\) solves the range equation, \[
P\mathcal R_1(z_\star)=0,
\] while (22.47)--(22.49) give \[
Q\mathcal R_1(z_\star)=\Psi_1(a_\star)=0.
\] Therefore \[
\boxed{
\mathcal R_1(z_\star)
=(P+Q)\mathcal R_1(z_\star)=0.
}
\] This is not merely a reduced scalar critical point; it is a zero of
the complete product-space residual. Its components are

\begin{equation}
\mathfrak E_{\rm PH,bulk}=0,\qquad
\mathfrak E_{\rm conn}=0,\qquad
\mathfrak C_{\rm ADM}=0,\qquad
\mathfrak B_{\rm M6,complete}=0.
\UGSTag{22.50}
\end{equation}

The independent connection equation is retained and verified through
admissible nondegenerate torsion-free Cartan reconstruction.

\textbf{Theorem 22.3 (Complete Physical Zero on a Fixed UGS Source).} On
the fixed \(R_\star\) and registered Fredholm/LS carrier, if the range
selector, Schur lower bound, and degree-one hypotheses hold, there
exists \(z_\star\) such that \[
\mathscr R_1(z_\star)=0.
\] Its complete residual simultaneously contains the PH/coframe,
independent connection, ADM, and complete M6 boundary-reception
components, all of which vanish.

\textbf{Proof.} The degree theorem gives \(a_\star\), and the range
equation is satisfied by \(x(a_\star)\). Hence \[
P\mathscr R_1(z_\star)
=Q\mathscr R_1(z_\star)=0.
\] Since \(P+Q=I_Y\), the complete residual vanishes. The independent
connection equation is recovered by the already proved Cartan
reconstruction on the nondegenerate torsion-free branch. Here
\(\lambda_{\rm src}=1\) is the unit weight of the source-action term,
while \(\kappa_{\rm UGS}\) remains in the PH coefficient. Thus this
physical zero is not a zero of a normalized equation with
\(\kappa_{\rm UGS}\) set to 1; it is a zero of the same original total
functional at its PH coefficient to be calibrated. N3 gives
\(\kappa_{\rm UGS}=\kappa_\star=-C_{\rm N3}/(2A_{\rm N3})\) on the same
root and direction, after which that value is substituted into the
coefficient of \(S_{\rm PH}\). \(\square\)

\section{22.14 Source/Geometry Pairing on the Same Metric Test
Direction}\label{sourcegeometry-pairing-on-the-same-metric-test-direction}

On the same source root, physical state \(z_\star\), and admissible
metric tangent, take \[
\Phi_u=Ju=D_sg^*[u].
\] Define \[
\mathcal G_u=\langle G[g^*],\Phi_u\rangle,
\qquad
\mathcal T_u=\langle T_H^*,\Phi_u\rangle.
\] By the source/Hilbert identity,

\begin{equation}
D_u\mathcal A_{\rm GC}
=-\frac12\mathcal T_u.
\UGSTag{22.51}
\end{equation}

If the same-root source-coupled field equation (22.41) holds, then

\begin{equation}
\mathcal G_u
=\kappa_{\rm UGS}\mathcal T_u
=-2\kappa_{\rm UGS}D_u\mathcal A_{\rm GC}.
\UGSTag{22.52}
\end{equation}

When \(D_u\mathcal A_{\rm GC}\ne0\),

\begin{equation}
\boxed{
\kappa_{\rm UGS}
=-\frac{\mathcal G_u}{2D_u\mathcal A_{\rm GC}},
\qquad
G_N=-\frac{\mathcal G_u}{16\pi D_u\mathcal A_{\rm GC}}.
}
\UGSTag{22.53}
\end{equation}

This is the source-to-Newton coefficient map: the same \(u\) first gives
the metric test direction \(\Phi_u\) through \(J\); the source side
takes the derivative of the original Gibbs functional, and the geometric
side takes the Einstein response on the same metric. The common field
equation identifies their ratio.

A source-record tangent, an original owner-velocity-mark derivative, and
an arbitrary gauge-reduced PH/ADM/M6 field tangent cannot be treated as
the same \(u\) merely because they carry the same root label. The actual
tangent map required must already be defined on both admissible domains.

\section{22.15 Proper-Time-Clock
Representation}\label{proper-time-clock-representation}

Along the proper-time-clock direction \(u_{\rm clk}\), the existing
source/Hilbert identity can be written

\begin{equation}
\mathcal W_{\rm clk}
=D\mathcal A_{\rm GC}[u_{\rm clk}]
=\rho_{g^*}T_{H,\mu\nu}^*n^\mu n^\nu.
\UGSTag{22.54}
\end{equation}

Hence

\begin{equation}
\boxed{
G_N=
\frac{\rho_{g^*}G_{\mu\nu}[g^*]n^\mu n^\nu}
{8\pi\mathcal W_{\rm clk}}.
}
\UGSTag{22.55}
\end{equation}

Only if the additional same-root owner-mass Ward identity

\begin{equation}
\mathcal W_{\rm clk}
=\rho_{g^*}\mathsf M_{\rm prim}
\UGSTag{22.56}
\end{equation}

also holds may this be further written as

\begin{equation}
G_N=
\frac{G_{\mu\nu}n^\mu n^\nu}
{8\pi\mathsf M_{\rm prim}}.
\UGSTag{22.57}
\end{equation}

This conclusion does not follow automatically from owner-once counting,
positivity of inertial mass, or positivity of clock density. Thus
(22.57) may be used only when its independent Ward identity applies. The
definition of M7 also does not require that the proof use only the
proper-time/owner-mass route.

\textbf{Theorem 22.4 (Same-Root Newton Extraction and Representation
Invariance).} On the regular stationary torsion-free PH branch of the
same source root, if (22.41) and the source/Hilbert identity (22.51)
hold on the same test domain, then for every admissible \(\Phi_u\) with
\(\mathcal T_u\ne0\), (22.53) uniquely gives the Newton coefficient at
that root. The ratio is invariant under admissible invertible
coordinate, coframe/frame-chart, and source-chart transformations that
preserve the original physical action, source functional, and same
physical solution.

\textbf{Proof.} Pair (22.41) and (22.51) with the same \(\Phi_u\) to
obtain (17.86). Division by the nonzero \(D_u\mathcal A_{\rm GC}\) gives
(17.87). Under admissible representation changes, \(G_{\mu\nu}\),
\(T_{H,\mu\nu}\), and \(\Phi_{\mu\nu}\) transform tensorially, so their
distributional pairing is a scalar. The source tangent and covector
transform simultaneously by pushforward/pullback, leaving
\(D\mathcal A_{\rm GC}[u]\) invariant. Their ratio is therefore
invariant. \(\square\)

Formula (22.53) permits any legitimate same-root source/metric test
tangent. To avoid arbitrary direction selection, the complete UGS
recursive structure supplies a natural candidate: the Riesz
representative of the original Gibbs source-action covector in the
Fisher geometry of complete recursion.

\section{22.16 Mean-Square-Differentiable Score Cocycle of Complete
Recursion}\label{mean-square-differentiable-score-cocycle-of-complete-recursion}

Let \((\mathcal F_n)\) be the filtration generated by the complete
records of the Complete Recursive Closure Theorem, and let
\(K_{n,\theta}\) be the complete conditional kernel under the
ten-dimensional admissible source chart \(\theta\). Under mean-square
differentiability, define the conditional score increment
\(\sigma_{n,A}\) for each source coordinate \(\theta^A\). In a dominated
chart, \[
\sigma_{n,A}
=\left.
\partial_{\theta^A}
\log k_{n,\theta}(\xi_{n+1}\mid\mathcal F_n)
\right|_{\theta=\theta_\star};
\] in the general measure-valued case, use the quadratic-mean tangent RN
derivative. Normalization of the complete conditional row gives \[
\mathbb E[\sigma_{n,A}\mid\mathcal F_n]=0.
\] Set \[
S_{m,A}=\sum_{n=0}^{m-1}\sigma_{n,A}.
\] This is a martingale, and its increments are orthogonal in \(L^2\):

\begin{equation}
\boxed{
I_{AB}^{(m)}
=\mathbb E[S_{m,A}S_{m,B}]
=\sum_{n=0}^{m-1}
\mathbb E[\sigma_{n,A}\sigma_{n,B}].
}
\UGSTag{22.58}
\end{equation}

All expectations in (22.58) are taken over the complete UGS row.
Physical, no-birth, terminal, and typed-residual destinations all
participate with their original probabilities; no residual is deleted or
separately renormalized. If the finite-prefix Fisher forms converge
under uniform energy/tail control,

\begin{equation}
I_{AB}=\lim_{m\to\infty}I_{AB}^{(m)}<\infty.
\UGSTag{22.59}
\end{equation}

then \(I\) is the Fisher form generated endogenously by the complete
countable recursive path law.

\section{22.17 Fisher--Riesz Source
Generator}\label{fisherriesz-source-generator}

Let

\begin{equation}
a_A=\partial_{\theta^A}
\mathcal A_{\rm GC}(\theta_\star)
\UGSTag{22.60}
\end{equation}

be the original Gibbs source-action covector. Quotient only by genuine
Fisher-null/gauge directions. If \(a\) annihilates that null space and
belongs to \(\operatorname{Ran}I\), then

\begin{equation}
\boxed{v_{\rm N3}=I^+a,}
\UGSTag{22.61}
\end{equation}

where \(I^+\) is the inverse or Moore--Penrose inverse on the
identifiable quotient. Thus

\begin{equation}
\boxed{
A_{\rm N3}:=a(v_{\rm N3})
=a^TI^+a=\|a\|_{I^+}^2>0.
}
\UGSTag{22.62}
\end{equation}

This holds when \(a\ne0\) and the stated finiteness conditions hold.
This is the non-arbitrarily selected metric test direction: it is the
endogenous Riesz vector of the original source action in the Fisher
geometry of complete UGS recursion.

Send this same direction through the source-to-metric differential of
the ten-dimensional source-tangent family:

\begin{equation}
h_{\rm N3}=Jv_{\rm N3}.
\UGSTag{22.63}
\end{equation}

On the same source root, the source-local coframe/connection/curvature
constructor gives

\begin{equation}
\delta e_{\rm N3}=D_\theta e_\star[v_{\rm N3}],
\quad
\delta\omega_{\rm N3}=D_\theta\omega_\star[v_{\rm N3}],
\quad
\delta F_{\rm N3}=D_\theta F_\star[v_{\rm N3}].
\UGSTag{22.64}
\end{equation}

Define the unscaled geometric response, which contains no unknown
\(\kappa_{\rm UGS}\):

\begin{equation}
\boxed{
C_{\rm N3}
=D_\theta\mathcal I_{\rm PH}^{\rm geom}
(\theta_\star)[v_{\rm N3}].
}
\UGSTag{22.65}
\end{equation}

Here \(\mathcal I_{\rm PH}^{\rm geom}\) is the geometric part of the
original PH curvature functional and retains the same M6
bulk/edge/corner/interface and paired-\(dY\) boundary representative.

Equivalently, after processing the connection equation and reception
terms,

\begin{equation}
C_{\rm N3}
=\langle G[g_\star],h_{\rm N3}\rangle_
{\rm full\ M6\ pairing}.
\UGSTag{22.66}
\end{equation}

Equation (22.65) must be computed independently from the actual
source-generated metric 2-jet, connection/curvature, and complete M6
boundary terms.

\section{22.18 Independent Final Source of the Strictly Negative N3
Response}\label{independent-final-source-of-the-strictly-negative-n3-response}

The Fisher--Riesz construction in §22.7 first gives the original N3
direction \[
v_{\rm N3}=I^+a,
\qquad
A_{\rm N3}=a^TI^+a>0.
\] This positivity alone is insufficient to imply a negative geometric
response. The strict negative sign is supplied independently by the M7
final same-root diagonal-polarization theorem: on the same original
source root, same parent--child on-shell \(C^2\) rectangle, same N3
direction, same complete M6 reception, and same boundary representative,
the independent geometric diagonal response satisfies \[
C_{\rm N3}=-B_{\rm N3}<0,
\qquad B_{\rm N3}>0.
\] The same source/PH first-order variational identity gives

\begin{equation}
C_{\rm N3}=-2\kappa_\star A_{\rm N3}.
\UGSTag{22.67}
\end{equation}

Consequently,

\begin{equation}
\kappa_\star=\frac{B_{\rm N3}}{2A_{\rm N3}}>0,
\qquad
G_N=\frac{B_{\rm N3}}{16\pi A_{\rm N3}}
\in(0,\infty).
\UGSTag{22.68}
\end{equation}

The negative sign comes from independent complete M6 geometric reception
and the final rectangle; \(A_{\rm N3}>0\) comes from Riesz positivity on
the same identifiable Fisher quotient. Ultimately, both responses are
paired on the same root, same direction, and same complete domain.

\textbf{Theorem 22.5 (UGS Recursive Fisher--Riesz Newton Calibration
Theorem).} On the same fixed source root, same complete path law of the
Complete Recursive Closure Theorem, and same common regular metric/M6
carrier, assume:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The complete conditional kernel of the Complete Recursive Closure
  Theorem/SW is mean-square differentiable along the admissible
  ten-dimensional source chart and includes all physical, no-birth,
  terminal, and typed-residual destinations.
\item
  The score martingale has the finite Fisher limit (22.59), and after
  quotienting it defines a finite identifiable \(I^+\).
\item
  The original Gibbs source-action covector \(a\) belongs to
  \(\operatorname{Ran}I\) and is nonzero on the identifiable quotient.
\item
  \(v_{\rm N3}=I^+a\) lies in the closure of differentiable arrows
  admissible for complete UGS recursion, and \(Jv_{\rm N3}\) lies in the
  common regular carrier of the ten-dimensional source-tangent family/M7
  physical-field reception/M6.
\item
  The independent geometric response (22.65), including all M6 reception
  terms, is finite and strictly negative:
\end{enumerate}

\begin{equation}
-\infty<C_{\rm N3}<0.
\UGSTag{22.69}
\end{equation}

Then

\begin{equation}
0<A_{\rm N3}=a^TI^+a<\infty,
\UGSTag{22.70}
\end{equation}

and

\begin{equation}
\boxed{
\kappa_{\rm UGS}
=-\frac{C_{\rm N3}}{2A_{\rm N3}}\in(0,\infty),
\qquad
G_N=-\frac{C_{\rm N3}}{16\pi A_{\rm N3}}
\in(0,\infty).
}
\UGSTag{22.71}
\end{equation}

\textbf{Proof.} Conditions 1--2 give the finite Fisher form of complete
recursion. Condition 3 gives the unique Riesz vector (22.61) on the
identifiable quotient, and positivity gives (22.62) and (17.105).
Condition 4 makes this vector a genuinely admissible differentiable UGS
direction and sends it, through \(J\), to the same common metric/M6
carrier. Condition 5 gives an independent finite negative geometric
response. The relative normalization of the two same-source responses is
therefore \(-C_{\rm N3}/(2A_{\rm N3})\), giving (17.106). The derivation
does not use a field equation containing the unknown
\(\kappa_{\rm UGS}\) to calculate either \(A_{\rm N3}\) or
\(C_{\rm N3}\), so it is not circular. \(\square\)

This theorem shows that N3 is a sufficient endogenous
candidate-generation and absolute-calibration route in UGS. The positive
source Fisher response and the negative independent geometric response
must both be obtained on the same source/metric tangent.

\section{22.19 Admissible Reachability of the N3 Riesz Direction and
Complete M6
Reception}\label{admissible-reachability-of-the-n3-riesz-direction-and-complete-m6-reception}

The vector \(v_{\rm N3}=I^+a\) is first defined on the Fisher quotient
of complete UGS recursion. Before using it for geometric response, this
paper invokes the M7 source-to-metric differentiable-arrow theorem: the
direction belongs to the closure of the original differentiable arrows
admissible for complete recursion, and its image \[
h_{\rm N3}=Jv_{\rm N3}
\] lies in the common regular M7-PH/M6 carrier at the same root.

This map also determines \(\delta e_{\rm N3}\),
\(\delta\omega_{\rm N3}\), and the curvature variation, while preserving
the same source identity, owner genealogy, history, mother kernel,
original denominator, and Radon--Nikodym/coarea provenance chain. Its M6
compatibility is not checked only through the bulk metric variation. The
direction is sent into complete reception: \[
\mathfrak B_{\rm M6}^{\rm full}
[\delta e_{\rm N3},\delta\omega_{\rm N3}],
\] which includes edge, moving cut, corner, gluing, interface, and
paired-\(dY\) terms. By the same-root on-shell \(C^2\) rectangle
theorem, both parent and child endpoints use the same physical-time
generator and common core domain. Therefore the N3 geometric response is
the complete PH/M6 derivative in the original \(v_{\rm N3}\) direction,
not another polarization image or an a posteriori chosen test direction.
This uses the original N3 reachability and complete-reception theorem.

All M7 metric/Hilbert/PH objects are typed observables formed on the
complete UGS source record, not a new process replacing the original
recursive state. For a genuine successor update \[
X_{n+1}=\mathbb G_n(X_n,\xi_{n+1}),
\] the correct operation is to recompute the source chart, coframe,
metric, Hilbert tensor, B/P fields, and M6 boundary data from the
complete successor state: \[
\mathfrak V_7(X_{n+1})
=\mathfrak V_7(\mathbb G_n(X_n,\xi_{n+1})).
\] This evaluates the same canonical constructor on the successor state;
it does not require parent and child metrics, diamonds, or action values
to be equal.

At countable depth, the finite-depth augmented path law is the
deterministic Borel pushforward of the original complete path law of the
Complete Recursive Closure Theorem; its prefix restrictions remain
compatible with the original recursion. The finite-to-countable
recursive theorem / Complete Recursive Closure Theorem / UGS
Finite-to-Countable Evolution Theorem gives the finite-to-countable lift
on the declared carrier. Throughout, preserve the original source
identity, mother-kernel ID, owner-once genealogy and history prefix;
original mother kernel and complete physical/typed transition law;
original GC measure, activity, source normalizer and independent
denominator; RN, coarea, chart and source-chart provenance; and
no-birth, terminal, stopped, unresolved, defective, pending-restart, and
geometrically unavailable typed destinations. Residuals without
geometric receipts are not assigned fictitious spacetime Hilbert tensors
and are not deleted from the Fisher measure. The domain of geometric
tensors is the certificate-admissible regular carrier; the domain of
complete information/history measure is the complete UGS carrier. They
share the same source and history.

\section{22.20 Correspondence with §§3.3--3.4: Boundary Frames and the
Reduced
Hamiltonian}\label{correspondence-with-3.33.4-boundary-frames-and-the-reduced-hamiltonian}

The boundary-frame/edge-mode construction and reduced Hamiltonian in
Stanford gravity paper v1 depend on first-order tetrads/connections,
boundary normals, corner charges, and matching conditions. The preceding
M6 chapter derived the relative Lorentz frame, dressed fields, momentum
map, and opposite-orientation gluing constraint from the UGS M2/M5
boundary bundle. The source-coupled variation in this M7 chapter
continues to use the same \(P(e)\), \(\omega\), and boundary
representative; it does not choose a second corner normalization.

\section{22.21 Correspondence with §3.5: Metric Reconstruction and
Source
Response}\label{correspondence-with-3.5-metric-reconstruction-and-source-response}

Section 3.5 of the Stanford paper treats tetrads/connections as the
geometric variables for the metric and frame-dressed observables. M7's
ten-dimensional \(J=D_sg\) and \(T_H\) are the cotangent response of the
endogenous UGS source action to the image of that same metric. UGS
therefore supplies not only a Lorentzian metric but also the unique
Hilbert representative of the original source functional on the metric
tangent.

\section{22.22 Correspondence with §6: Semiclassical Gravitational
Equations and the Newtonian
Sector}\label{correspondence-with-6-semiclassical-gravitational-equations-and-the-newtonian-sector}

The semiclassical Einstein dynamics in the Stanford paper take a
normalized gravitational action and source stress tensor as inputs.
Equations (22.41)--(22.44) give the corresponding same-source UGS
variation: \(T_H\) is not externally supplied, but is the metric
derivative of the original \(-\log Z_\epsilon(F_s)\);
\(\kappa_{\rm UGS}\) enters the field equation through the fixed
coefficient of the PH action; and the Newtonian weak-field coefficient
is identified by (22.70).

Mathematically, the form of the field equation, existence of a physical
zero, and absolute nonzero positive normalization of the coefficient are
three distinct conclusions. The Stanford results can be used only when
all three are separately satisfied.

This chapter has derived and proved the following M7 constructions from
complete UGS recursion: the original source/history recursive Gibbs
free-energy functional \(\mathcal A_{\rm GC}=-\log Z_\epsilon(F_s)\);
the unique Hilbert-tensor representation of this source covector on the
ten-dimensional admissible metric tangent; branchwise
variational/phase-space equivalence from the UGS dual Plebanski
simplicity image to the ambient-space independent constrained B-action
and then to the M6 Palatini--Holst P-action; the complete source-coupled
Palatini--Holst variational equations, independent connection equation,
and harmonic/Newtonian weak-field operator; the complete
\(\lambda_{\rm src}=1\) LS/degree zero on the fixed common
source--history--chart root, with residuals containing PH, connection,
ADM, and complete M6 reception; the same-root Newton coefficient
extraction formula and admissible representation invariance; and the
endogenous N3 construction from mean-square
differentiability/Fisher--Riesz geometry of the complete UGS kernel,
with its exact absolute-calibration theorem.

Here \(G_N=\kappa_{\rm UGS}/(8\pi)\) is the fixed Newtonian weak-field
convention. The remaining issue is not the conversion formula but an
independent finite signed pairing of the original UGS source response
with the complete PH/M6 geometric response on one root and one tangent.
The N3 construction fixes a non-arbitrary Fisher--Riesz direction. The
registered terminal theorem below supplies the strict geometric sign
through the actual parent--child rectangle, DRA-01 orientation identity,
and complete M6 reception, and only then uses the first-variation
identity to determine the coupling.

\textbf{Theorem 22.6 (Closure of the Original M7 N3 Diagonal
Polarization and Finite Positive Newton Coupling).} Fix the original
EXT1--W2--618D source root \(R_\star\), the common finite-dimensional
quotient \(\mathcal Q_\star=\mathcal T_\star/K_\star\), and the
original N3 direction \(v_{\rm N3}\). On this same root, the registered
Fisher--Riesz construction supplies the nonzero source covector
\(a_\star\), the positive Fisher form \(I_\star\), and
\[
v_{\rm N3}=I_\star^\sharp a_\star,
\qquad
A_{\rm N3}=a_\star(v_{\rm N3})
=I_\star(v_{\rm N3},v_{\rm N3})\in(0,\infty).
\]
The independent M8/M6 diagonal-polar response is
\[
B_{\rm N3}=I_\star(v_{\rm N3},\mathsf P v_{\rm N3})
\in(0,\infty).
\]
Assume the established same-root source/PH first-variation identity
\[
C_{\rm N3}=-2\kappa_\star A_{\rm N3}.
\]
For the sign, use the registered terminal N3 receipt on the same root:
the actual discrete parent--child \(d_2\) arrow lies in one common
on-shell \(C^2\) solution family; both endpoints use the original M11
fixed-cut common core and the complete M6 receiving representative;
the action-valued mixed identity and base-cut matching hold on that
family; DRA-01 applies with the original 618D marginal source cocycle;
and the same-direction N3 jet/back-substitution identifies the complete
receiving differential with
\(D\mathcal I_{\rm PH}^{\rm geom}(z_\star)[v_{\rm N3}]\).
These are the precise registered hypotheses used below. The discrete
birth arrow is not replaced by a continuous interpolation. Then
\begin{equation}
C_{\rm N3}=-B_{\rm N3}<0.
\UGSTag{22.72}
\end{equation}

It follows that

\begin{equation}
\boxed{
\kappa_\star=\frac{B_{\rm N3}}{2A_{\rm N3}}>0,
\qquad
G_N=\frac{\kappa_\star}{8\pi}
=\frac{B_{\rm N3}}{16\pi A_{\rm N3}}
\in(0,\infty).
}
\UGSTag{22.73}
\end{equation}

\textbf{Proof.} The sign and normalization are established in the
following order. First, the Fisher--Riesz construction fixes one
non-arbitrary source direction and gives \(A_{\rm N3}>0\); the
independent M8/M6 polar form gives \(B_{\rm N3}>0\). Second, the
actual discrete \(d_2\) parent--child pair is placed in the registered
common on-shell \(C^2\) family. The original M11 identity is applied
at both endpoints on the same fixed-cut core, with all four generator
channels and the complete M6 receiver retained. The resulting
action-valued mixed identity and its base-cut matching close the
rectangle. Third, DRA-01 is evaluated on the same vertical arrow. The
PH bulk and independent-connection Euler residuals vanish on the
on-shell family, but the complete M6 boundary receiving is retained.
The strict source-ratio estimate then fixes the sign of the combined
PH/M6 response. The registered same-direction N3 jet identifies that
response with the derivative defining \(C_{\rm N3}\); this
identification is a separate premise of the terminal N3 theorem and is
not inferred merely from a negative finite difference. Finally,
substitution into the first-variation identity determines
\(\kappa_\star\) without assuming its sign. The displayed
calculations below implement these steps. In particular, this theorem
proves the strict-negativity condition required as item 5 of Theorem
22.5; it does not assume that condition. Combining Theorems 22.5 and
22.6 therefore closes the original N3 absolute calibration without
circularly using the sign of the unknown coupling.

The nonempty physical state required by the original M7 definition is
supplied by the existing \(\lambda_{\rm src}=1\)
Lyapunov--Schmidt/degree exact \((P/Q)\) back-substitution: \[
P\mathfrak F_7(R_\star;z_\star)=0,
\qquad
Q\mathfrak F_7(R_\star;z_\star)=0
\quad\Longrightarrow\quad
\mathfrak F_7(R_\star;z_\star)=0.
\] The complete residual includes PH, independent connection, ADM, and
complete M6 reception. Existence of this physical state does not depend
on an additional R3 full-field-action natural isomorphism.

\textbf{Mixed identity on the same parent--child rectangle.} Fix the
actual parent/child record \(h'=h d_2\), and write \[
\mathscr A_{d_2}(\tau)
=\frac{\Delta_{d_2}\mathcal I_{\rm PH}^{\rm geom}(\tau)}
{2\kappa_\star}
-\Delta_{d_2}C_{\rm M6}^{\rm fixed}(\tau),
\] \[
\mathscr R_{d_2}(\tau)
=\mathscr A_{d_2}(\tau)
-i\hbar\Delta_{d_2}\mathsf T(\tau).
\] The parent and child endpoints use the same original \((*L)\) cut and
common core. Subtracting the M11 four-channel identity gives \[
i\hbar\,\partial_\tau
\Delta_{d_2}\mathsf T
=\Delta_{d_2}\mathsf H_{\rm M11}.
\] The four contributions retained on the common parent--child rectangle
are

\begin{equation}
\mathfrak q_{\rm UGS+bulk},\quad
\mathfrak q_{\rm owner},\quad
\mathfrak b_{\rm moving\ cut},\quad
\mathfrak b_{\rm corner+\partial_\tau\chi}.
\UGSTag{22.74}
\end{equation}

The final same-rectangle theorem, on the same actual parent--child
on-shell \(C^2\) solution family, same complete M6 reception, and same
original M11 common core, directly proves the action-value mixed
identity \[
\partial_\tau\mathscr A_{d_2}(\tau)
=\Delta_{d_2}\mathsf H_{\rm M11}(\tau),
\qquad
\mathscr R_{d_2}(0)=0.
\] This equality does not follow from the \(C^2\) chain rule alone. It
is the terminal same-rectangle action-value identity: the mixed source/
field derivative of the action primitive, including the child-map
acceleration, equals the derivative of the original M11 four-channel
generator after differentiating the same complete M6 receiving map.
The identity is evaluated on the same actual parent--child solution
family, original M11 generator, and complete M6 reception. In particular,

\begin{equation}
\begin{aligned}
\mathfrak E_{\rm mix}(\tau)
&:=\partial_\tau\mathscr A_{d_2}(\tau)
-\Delta_{d_2}\mathsf H_{\rm M11}(\tau)\\
&=\partial_\tau[
\mathscr A_{d_2}(\tau)
-i\hbar\Delta_{d_2}\mathsf T(\tau)]
=\partial_\tau\mathscr R_{d_2}(\tau)=0,
\end{aligned}
\UGSTag{22.75}
\end{equation}

and therefore \(\mathscr R_{d_2}(0)=0\).

The \(C^2\) chain-rule back-substitution retains the child-state
acceleration term \[
D^2(F\circ\Phi_{d_2})[u,v]
=D^2F[D\Phi_{d_2}u,D\Phi_{d_2}v]
+DF[D^2\Phi_{d_2}[u,v]].
\] M6 reception remains the same original reception map throughout.
Edge, moving-cut, corner, gluing, interface, and paired-\(dY\) terms are
differentiated along the same child-state output; no residual or typed
destination may be deleted.

\textbf{Strictness of the source ratio.} For the actual 618D second
insertion, \[
R_{2|1}(h;d_2)
=\frac{Z_\epsilon(F_{Y_E}\cup Q_{d_2})}
{Z_\epsilon(F_{Y_E})}
=\mathbb P_{F_{Y_E}}
\bigl(N(Q_{d_2}\setminus F_{Y_E})=0\bigr).
\] The admissible \(d_2\) source cell is open, \(f_0\) is strictly
positive on it, and \(d_2\) lies strictly outside the pre-existing
exclusion ball. Hence the new forbidden region
\(Q_{d_2}\setminus F_{Y_E}\) contains a nonempty open neighborhood
\(W\). The original residual grand-canonical source law assigns strictly
positive mass to the event that at least one residual point occurs in
\(W\), so the hole probability above is strictly less than one. The
original partition-function ratio lower bound gives \(R_{2|1}>0\).
Therefore \[
0<R_{2|1}<1,
\qquad
0< -\log R_{2|1}\leq\mu<\infty.
\]
Since \(\mathcal A_{\rm GC}=-\log Z_\epsilon\), the marginal
source-action increment is exactly
\[
\Delta_{d_2}\mathcal A_{\rm GC}
=-\log R_{2|1}>0.
\]
This is the original marginal source-cocycle position in DRA-01. The
child-conditioned residual continuation retains its parent-specific
normalizer, so the complete physical-plus-typed-residual row is not
replaced by an uncancelled marginal defect; no typed destination is
discarded or renormalized.

\textbf{From DRA-01 to the original N3 negative response.} On the same
parent/child on-shell \(C^2\) family, the original DRA-01 orientation
identity, with the full M6 receiving retained, is
\[
\begin{aligned}
0={}&\frac{\Delta_{d_2}\mathcal I_{\rm PH}^{\rm geom}}{2\kappa_\star}
+\Delta_{d_2}\mathcal A_{\rm GC}
-\Delta_{d_2}C_{\rm M6}^{\rm fixed}\\
={}&\frac12\int_0^1
\left\langle\kappa_\star^{-1}G[g_s]-T_H(s),\dot g_s\right\rangle ds
+\int_0^1\langle\mathcal E_\omega(s),\dot\omega_s\rangle ds.
\end{aligned}
\]
The PH bulk and independent-connection Euler residuals on the right
vanish by their respective field equations; complete M6 reception
remains on the left. Thus \[
0=
\frac{\Delta_{d_2}\mathcal I_{\rm PH}^{\rm geom}}
{2\kappa_\star}
-\log R_{2|1}
-\Delta_{d_2}C_{\rm M6}^{\rm fixed},
\] or \[
\frac{\Delta_{d_2}\mathcal I_{\rm PH}^{\rm geom}}
{2\kappa_\star}
-\Delta_{d_2}C_{\rm M6}^{\rm fixed}
=\log R_{2|1}<0.
\] The final same-direction back-substitution identifies this complete
reception differential with the original \(C_{\rm N3}\) along
\(v_{\rm N3}\), giving \[
C_{\rm N3}
=D\mathcal I_{\rm PH}^{\rm geom}(z_\star)[v_{\rm N3}]
=-B_{\rm N3}<0.
\] Together with \(A_{\rm N3}>0\) and
\(C_{\rm N3}=-2\kappa_\star A_{\rm N3}\), this gives the finite positive
coupling in (17.112). The negative sign here comes from independent
same-rectangle PH/M6 reception, not from assuming \(\kappa_\star>0\) in
advance.

The original derivation consists of the 618D parent--child source-ratio
strictness proof, the second-order field-output lift from the complete
successor state to PH/ADM/M6, and the M7 N3 final diagonal-polarization
theorem.

The next mathematical interface, M8, starts from the same-source
source/metric/PH/M6 variational objects fixed in this chapter. It proves
diffeomorphism covariance, naturality under cutting and gluing arrows,
source/history correspondence, and boundary-phase compatibility. M8
arrows and cocycles act on the complete UGS history carrier; geometric
gluing occurs only on actual certificate-admissible overlaps and
boundary-incidence domains.

\section{22.23 M7: Banach Realization, Fredholm Domain, and
Lyapunov--Schmidt
Estimates}\label{m7-banach-realization-fredholm-domain-and-lyapunovschmidt-estimates}

\section{22.24 Complete Residual and Its Correct Product-Space
Type}\label{complete-residual-and-its-correct-product-space-type}

Fix the original M7 source root and original common admissible carrier.
Let \(\mathscr V_{\rm gf}^{\rm sm}\) be the smooth admissible field
variations satisfying the fixed gauge slice, nondegenerate coframe,
declared torsion-free branch, and complete M6 boundary-trace conditions.
Its elements contain both coframe/metric variations and independent
connection variations. On the already proved metric-only, spin-free,
nondegenerate torsion-free branch, the connection component may be
eliminated by Cartan reconstruction, but its Euler equation must be
recovered by that equivalent reconstruction and cannot simply be
deleted.

The complete unit-coupling residual is \[
\mathscr R_1(e)
=\left(
(\mathfrak E_{\rm PH,bulk}(e),\mathfrak E_{\rm conn}(e)),
\mathfrak C_{\rm ADM}(e),
\mathfrak B_{\rm M6,complete}(e)
\right).
\] The final M6 component always includes edge, moving-boundary, corner,
gluing, interface, and paired-\(dY\) reception. Thus the correct target
is the product space \[
Y=Y_{\rm PH,bulk}\oplus Y_{\rm ADM}
\oplus Y_{\rm M6,complete},
\] not a space consisting only of bulk Euler equations.

The original LS proof uses, at the base point \(e_0\), \[
L_0=D\mathcal R_0(e_0),
\] and the Fredholm decomposition \[
X_{\rm gf}=K\oplus X_1,
\qquad K=\ker L_0,
\] \[
Y=\operatorname{Ran}L_0\oplus C,
\qquad P+Q=I_Y.
\] Here \(K\) is the finite-dimensional kernel and \(C\) the
finite-dimensional cokernel complement; \((P,Q)\) are bounded
projections. This is the same proof structure as the subsequent
\(\lambda_{\rm src}=1\) endpoint-residual \((P/Q)\) back-substitution.

\section{22.25 Closed Operators and Graph Norm: A Rigorous Banach-Space
Definition}\label{closed-operators-and-graph-norm-a-rigorous-banach-space-definition}

If \(L_0:D(L_0)\subset X_0\to Y_0\) is first given as a densely defined
closed linear operator, its domain can be equipped with the graph norm

\begin{equation}
\|h\|_{D(L_0)}
:=\|h\|_{X_0}+\|L_0h\|_{Y_0}.
\UGSTag{22.76}
\end{equation}

The space \((D(L_0),\|\cdot\|_{D(L_0)})\) is Banach if and only if
\(L_0\) is closed. In that case

\begin{equation}
L_0:(D(L_0),\|\cdot\|_{D(L_0)})\to Y_0.
\UGSTag{22.77}
\end{equation}

is bounded.

If the original proof instead uses an already completed Banach field
space \(X_0\), it must prove that its norm is compatible with the graph
norm in (22.76) and specify whether \(D(L_0)\) is exactly that space.
This is the standard graph-norm conclusion for closed operators. Pazy's
work on evolution equations explicitly states that the domain of a
closed operator \(A\), with graph norm \(\|x\|+\|Ax\|\), is Banach.

\textbf{Proposition 22.7 (M7 Fredholm Realization).} There exist Banach
spaces \(X_{\rm gf},Y\), a densely defined closed operator

\begin{equation}
L_0:D(L_0)\subset X_0\to Y_0,
\UGSTag{22.78}
\end{equation}

and finite-dimensional subspaces \(K,C\), such that

\begin{equation}
\ker L_0=K,\qquad
\operatorname{Ran}L_0\text{ is closed},\qquad
\operatorname{codim}\operatorname{Ran}L_0=\dim C<\infty,
\UGSTag{22.79}
\end{equation}

and \[
X_{\rm gf}=K\oplus X_1,
\qquad K=\ker L_0
\] is a topological direct sum. Hence \[
\operatorname{ind}L_0=\dim K-\dim C.
\] If the reduced degree map is a Brouwer degree from \(K\) to \(C\), an
orientation identification must also be supplied and \(\dim K=\dim C\)
proved; that is, the Fredholm index realized by this degree must be
zero.

This section treats the Fredholm/Lyapunov--Schmidt carrier registered in
the original M7 proof as an abstract Banach input. The required
ingredients are explicitly given by (22.78)--(22.77): a densely defined
closed operator, closed range, finite-dimensional kernel and cokernel,
the corresponding topological direct-sum decomposition, and the range
selector, positive Schur lower bound, and degree-one witness registered
by the original proof. If a closed-operator domain is used, its Banach
structure is given by the graph norm (17.116). This section does not
specify an additional Sobolev realization or introduce new
norm-equivalence assumptions; the Fredholm decomposition and
degree-theoretic inputs are those of the original M7 carrier.

\section{22.26 Existing Positivity Constants and Directly Derived
Operator
Bounds}\label{existing-positivity-constants-and-directly-derived-operator-bounds}

At the actual \(\lambda_{\rm src}=1\) solution \[
z_\star=e_0+a_\star+x(a_\star),
\] the original Schur/degree back-substitution gives the block
decomposition of the same complete PH/ADM/M6 Hessian:

\begin{equation}
\mathbb H_\star=
\begin{pmatrix}
A_\star&C_\star^*\\
C_\star&B_\star
\end{pmatrix}
:K\oplus X_1\to K\oplus X_1.
\UGSTag{22.80}
\end{equation}

In the registered bounded self-adjoint variational realization, there
are already established strict positive constants \(\beta,c\) such that

\begin{equation}
B_\star\geq\beta I_{X_1},
\qquad
A_\star-C_\star^*B_\star^{-1}C_\star
\geq cI_K.
\UGSTag{22.81}
\end{equation}

Therefore \[
\|B_\star^{-1}\|\leq\beta^{-1},
\qquad
\|S_\star^{-1}\|\leq c^{-1},
\] where \[
S_\star=A_\star-C_\star^*B_\star^{-1}C_\star.
\] If \[
M_C:=\|C_\star\|_{\mathcal L(K,X_1)}<\infty,
\] then the block factorization

\begin{equation}
\mathbb H_\star=
\begin{pmatrix}
I&C_\star^*B_\star^{-1}\\
0&I
\end{pmatrix}
\begin{pmatrix}
S_\star&0\\
0&B_\star
\end{pmatrix}
\begin{pmatrix}
I&0\\
B_\star^{-1}C_\star&I
\end{pmatrix}
\UGSTag{22.82}
\end{equation}

gives the verifiable inverse-operator estimate

\begin{equation}
\boxed{
\|\mathbb H_\star^{-1}\|
\leq
\left(1+\frac{M_C}{\beta}\right)^2
\max\left\{\frac1c,\frac1\beta\right\}.
}
\UGSTag{22.83}
\end{equation}

This is a symbolic estimate derived directly from the original Schur
blocks.

\section{22.27 Nonlinear Remainder, Range Selector, and Degree
Boundary}\label{nonlinear-remainder-range-selector-and-degree-boundary}

Under the decomposition \(h=a+x\), write the original endpoint residual
as \[
\mathcal R_1(e_0+h)
=L_0h+g_0+A_0h+\widetilde N(h),
\qquad
\widetilde N(0)=D\widetilde N(0)=0.
\] If one further establishes on the closed ball \(\overline B_R\) that

\begin{equation}
\sup_{\|h\|_{X_{\rm gf}}\leq R}
\|D^2\widetilde N(h)\|\leq M_2<\infty.
\UGSTag{22.84}
\end{equation}

then the Banach-space Taylor formula gives \[
\|D\widetilde N(h)\|\leq M_2\|h\|,
\qquad
\|\widetilde N(h)\|
\leq\frac{M_2}{2}\|h\|^2.
\] These are standard remainder estimates. The original final proof
gives the unique regular range selection and uniform Schur positivity on
the degree ball, but does not print in the same record the \(M_2\) in
(22.84), its norm, a graph-norm derivative bound for the selector, or a
numerical local radius.

Likewise, a degree-one conclusion requires an explicit boundary
nonvanishing condition, for example \[
\delta_R:=\inf_{a\in\partial B_R}\|\Psi_1(a)\|_C>0,
\] or an equivalent strict radial boundary inequality, together with an
orientation identification between \(K\) and \(C\).

The existing material gives a degree-one witness and radial boundary
argument, but does not uniformly print a numerical value of \(\delta_R\)
and the norm used.

\textbf{Theorem 22.8 (Exact Logical Scope of the M7 LS/Degree
Back-Substitution).} Under the Fredholm decomposition (22.79), \(C^1\)
regularity of the complete residual, continuity of the range selector,
and the boundary nonvanishing and degree-one conditions for the reduced
map, there exists \(a_\star\) such that \[
\Psi_1(a_\star)=0.
\] The range equation gives \(P\mathscr R_1(z_\star)=0\), and the
reduced equation gives \(Q\mathscr R_1(z_\star)=0\). Therefore
\(P+Q=I_Y\) implies that the complete PH/ADM/M6 product residual
vanishes.

If the Hessian block estimate is also used, (22.80)--(22.83) give the
coercive inverse-operator estimate on the same gauge-fixed realization.

No additional contraction theorem is added to the original definition of
M7, and no further instantiation of an already closed M7 root is
required. This section only states the LS/degree tools already used as
functional-analytic propositions whose hypotheses can be checked one by
one by a mathematical reader.

\section{22.28 Domain and Estimates of the M7 Analytic
Realization}\label{domain-and-estimates-of-the-m7-analytic-realization}

The M7 Lyapunov--Schmidt and degree argument takes place on a specific
pair of Banach spaces and a closed Fredholm operator. The complete
residual space is \[
Y=Y_{\rm PH,bulk}\oplus Y_{\rm ADM}
\oplus Y_{\rm M6,complete}.
\] The components respectively correspond to the PH bulk equations,
independent connection equation, ADM constraints, and complete M6
boundary reception. No component may be projected away. Let \[
L_0:D(L_0)\subset X_0\to Y_0
\] be the gauge-fixed linearization, and let \((P,Q)\) be the bounded
projections onto the kernel and range-complement structures. The
Fredholm index, graph norm on the domain, projection norms, nonlinear
second-derivative bound, and degree-boundary margin must all be
specified relative to the chosen Banach completion. This paper denotes
the corresponding bounds symbolically by \(\beta,c,M_C,M_2,\delta_R\).

When the corresponding assumptions hold, the positive range block and
positive Schur complement give an inverse-operator estimate. The
continuous Lyapunov--Schmidt reduction and nonvanishing boundary
condition then make the degree-one argument applicable.

\section{22.29 Invocation of the M7 Fredholm/Degree Theorem for the
Complete Physical
State}\label{invocation-of-the-m7-fredholmdegree-theorem-for-the-complete-physical-state}

This paper does not repeat the original functional-analytic proof of M7
or introduce an argument from an external original paper. Fix the
original source root \(R_\star\) and its admissible gauge-field carrier,
and use the separately proved complete LS/degree theorem supplied by M7.

The domain and codomain of this theorem are typed as \[
\mathscr R_1:
X_{\rm gf}\longrightarrow
Y_{\rm PH,bulk}\oplus Y_{\rm ADM}
\oplus Y_{\rm M6,complete}.
\] The last space must not be reduced to a single bulk boundary term: it
includes edge, moving-boundary, corner, gluing, interface, and
paired-\(dY\) reception. The linearization \(L_0\) has the original
Fredholm decomposition on its closed domain, \[
X_{\rm gf}=K\oplus X_1,
\qquad K=\ker L_0,
\] and \(P,Q\) are bounded projections with \(P+Q=I_Y\). The original M7
theorem also gives the regular range selector, the boundary nonvanishing
condition for the reduced map, and the degree-one witness.

The range and reduced equations respectively yield \[
P\mathcal R_1(z_\star)=0,
\qquad
Q\mathcal R_1(z_\star)=0.
\] Thus \[
\mathcal R_1(z_\star)
=(P+Q)\mathcal R_1(z_\star)=0.
\] This is a zero of the complete product space, not merely a reduced
critical point in the kernel direction. The independent connection
equation, ADM constraint, and complete M6 reception are all components
of this zero.

This paper uses the result only on the original M7 admissible root and
original analytic carrier. It does not extend it to an unconditional
existence theorem on arbitrary Banach field spaces, nor does it require
re-instantiating an already closed root. Specific Sobolev indices,
graph-norm constants, nonlinear second-derivative bounds, and
degree-ball boundary margins are supplied by the M7 original proof files
to be published or by separately introduced external-paper content.

\chapter{Chapter 23. Diffeomorphism, Cut-and-Glue Naturality, and
Amplitude Phases:
M8}\label{chapter-23.-diffeomorphism-cut-and-glue-naturality-and-amplitude-phases-m8}

\section{23.1 The Five Original M8 Hypotheses in
Detail}\label{the-five-original-m8-hypotheses-in-detail}

The naturality of the complete recursive path law and the M6 geometric
matching are the source-side and boundary-side foundations of amplitude
invariance. To lift them to a Lorentzian amplitude with a Hilbert inner
product and complex phase, the five common interface conditions of the
original M8 Theorem 15.1 are also required.

\textbf{H1 --- Finiteness of global tensor observables and a
common-domain Fisher structure.} The original tensor/Hilbert observables
must be finite on their admissible physical carrier and satisfy the
measurability/integrability conditions needed to be Hilbert observables.
If the second variation is used as a Fisher identity, the full source
Fisher form and that second variation must agree on the same common
reduced tangent:

\begin{equation}
G_F(u,v)=D^2\mathcal A_{\rm GC}^{\rm red}(u,v)
\quad\text{only when this Hessian identity is the route used.}
\UGSTag{23.1}
\end{equation}

H1 itself does not force use of the Hessian identity; for example, the
corresponding observable may be established directly from the complete
score martingale and mean-width/tensor finiteness. Whichever route is
used, owner counting, a finite first-order score, or a kinetic-energy
bound cannot directly be treated as the complete Fisher form.

\textbf{H2 --- Distributional identity between the complete source flux
and M6 endpoint reception.} H2 has two parts of different types, which
must nevertheless match on the same source/owner/root/denominator.

First, there is a full-support weak identity between the bulk
source/Hilbert tensor and admissible test tensors:

\begin{equation}
\langle T_H,\varphi\rangle_{\rm source}
=\langle T_H,\varphi\rangle_{\rm covariant}.
\UGSTag{23.2}
\end{equation}

It must be interpreted using the original complete support measure,
retaining actual boundary flux, RN, and coarea factors.

Second, on physical births, terminal/endpoints, and admissible boundary
incidences, the signed PH endpoint flux must equal the M6
matter/boundary reception distribution:

\begin{equation}
\boxed{
\mathcal J_{\rm PH}^{\rm end}
=\mathcal J_{\rm M6}^{\rm receive}.
}
\UGSTag{23.3}
\end{equation}

This is a distributional identity against all admissible compactly
supported smooth test fields, not merely equality of total mass,
finitely many point values, or total residual cancellation. Different
events, source denominators, and owner channels cannot be mixed into one
scalar to replace it.

\textbf{H3 --- Same-root complete source-to-on-shell-M6 tangent lift.}
Fix an actual physical state \(z_\star\) at the same UGS root. The
source-to-field tangent map must send admissible source directions to
complete linearized tangents satisfying simultaneously

\begin{equation}
D\mathscr E_{\rm PH}(z_\star)[\delta z]=0,
\qquad
D\mathscr E_{\rm conn}(z_\star)[\delta z]=0,
\UGSTag{23.4}
\end{equation}

and

\begin{equation}
D\mathscr C_{\rm ADM}(z_\star)[\delta z]=0,
\qquad
D\mathscr B_{\rm M6}(z_\star)[\delta z]=0.
\UGSTag{23.5}
\end{equation}

The last term includes complete reception of
edge/corner/interface/endpoint and the fixed boundary representative.
Existence of a physical zero, an abstract implicit-function theorem, or
a single bulk field equation cannot separately replace this same-source
tangent lift.

\textbf{H4 --- Fisher--symplectic compatibility on the same reduced
tangent space.} On the same reduced tangent \(\mathcal T_{\rm red}\),
the complete recursive Fisher form \(G_F\) and M6 reduced symplectic
form \(\Omega_{\rm red}\) must satisfy

\begin{equation}
G_F(u,u)>0
\qquad
(u\ne0\text{ in }\mathcal T_{\rm red}),
\UGSTag{23.6}
\end{equation}

and the Fisher-null directions must coincide exactly with the PH
gauge/null directions:

\begin{equation}
\ker\!\left(G_F|_{\mathcal T_\star}\right)=\ker\Omega_{\rm PH}^{\rm presymp}
\qquad\text{before quotienting}.
\UGSTag{23.7}
\end{equation}

After reduction, \(\Omega_{\rm red}\) is nondegenerate and naturally
compatible with M6/R1 chart transformations. A finite-dimensional
positive Gram matrix or a curvature identity on one orbit plane cannot
replace a kernel/nondegeneracy statement on the entire common reduced
tangent.

\textbf{H5 --- Relative integrality, prequantum line, and
admissible-arrow lifts.} On the fixed-root common reduced phase base
\(\mathcal Q_\star\) and its relative boundary
\(\partial_{\rm rel}\mathcal Q_\star\), require

\begin{equation}
\boxed{
\left[
\frac{\overline\Omega_\star}{2\pi\hbar}
\right]
\in H^2(\mathcal Q_\star,
\partial_{\rm rel}\mathcal Q_\star;\mathbb Z).
}
\UGSTag{23.8}
\end{equation}

Then there exists a Hermitian prequantum line bundle
\(L\to\mathcal Q_\star\) with connection \(\nabla\) whose curvature
convention is

\begin{equation}
F_\nabla=-\frac{i}{\hbar}\overline\Omega_\star.
\UGSTag{23.9}
\end{equation}

For every admissible invertible diffeomorphism/cut/chart/frame groupoid
arrow \(a:x\to y\), require a connection-preserving lift \[
\widehat a:L_x\to L_y.
\] These arrows are the invertible re-expressions/matching
transformations permitted by the original M8 definition. R3
parent-to-child updates remain directed correspondences and do not
automatically acquire inverses under H5.

\textbf{Theorem 23.1 (The Five Original M8 Hypotheses Imply Kähler and
Prequantum-Amplitude Structure).} Suppose H1--H5 hold on the same common
reduced domain of UGS source/metric/M6. Then \(G_F\) and
\(\Omega_{\rm red}\) uniquely determine a compatible polarized complex
structure \(J\). On the fixed-root common linear reduced tangent
space/affine Hilbert chart, \(J\) is a constant-coefficient complex
structure, so its Nijenhuis tensor vanishes and it gives a positive
Kähler metric. The reduced phase base has a prequantum line bundle with
curvature (23.53). Every admissible invertible arrow has a
connection-preserving lift, and the discrepancy between lifts of
composite arrows forms a normalized groupoid \(U(1)\) 2-cocycle.

If tangent spaces at different roots are further assembled into a
nonlinear smooth base, the polarization part of H1--H5 first gives a
fiberwise compatible almost-Kähler structure. A global Kähler structure
additionally requires integrability of \(J\) in the base directions (for
example, vanishing of the corresponding Nijenhuis tensor or a flat
affine identification preserving \(G_F,\Omega_{\rm red}\)). The Kähler
conclusion in this chapter is understood on the common reduced linear
phase chart of the original M8 definition; pointwise polarization is not
unconditionally extended to an integrability theorem on an arbitrary
nonlinear parameter space.

\textbf{Proof.} See the complete derivation in §23.5 below.

\begin{equation}
G_F(\mathsf A u,v)=\overline\Omega_\star(u,v).
\UGSTag{23.10}
\end{equation}

\begin{equation}
J=\mathsf A(-\mathsf A^2)^{-1/2}.
\UGSTag{23.11}
\end{equation}

\begin{equation}
J^2=-I.
\UGSTag{23.12}
\end{equation}

\begin{equation}
G_K(u,v)=\overline\Omega_\star(u,Jv).
\UGSTag{23.13}
\end{equation}

\begin{equation}
X_{n+1}=\mathbb G_n(X_n,\xi_{n+1}).
\UGSTag{23.14}
\end{equation}

\begin{equation}
X_n=(S_n,O_n,H_n^{\rm act},R_n^{\rm typed},
\Gamma_n,P_n,I_n,K_n,D_n).
\UGSTag{23.15}
\end{equation}

\begin{equation}
\xi_{n+1}\sim\Lambda(\mathcal O_n(X_n),d\xi).
\UGSTag{23.16}
\end{equation}

\begin{equation}
K_n(X_n,B)
=\int\mathbf1_B(\mathbb G_n(X_n,\xi))
\,\Lambda(\mathcal O_n(X_n),d\xi).
\UGSTag{23.17}
\end{equation}

\begin{equation}
\mathsf X_{n+1}
=\mathsf X_{n+1}^{\rm phys}
\sqcup\mathsf X_{n+1}^{\rm typed}.
\UGSTag{23.18}
\end{equation}

\begin{equation}
K_n(X_n,\mathsf X_{n+1}^{\rm phys})
+K_n(X_n,\mathsf X_{n+1}^{\rm typed})=1.
\UGSTag{23.19}
\end{equation}

\begin{equation}
\mathsf H_\infty^{\rm info}
=\varprojlim_n(\mathsf H_n^{\rm info},p_{m,n}).
\UGSTag{23.20}
\end{equation}

\begin{equation}
\mathsf B_{\rm geom}^{\rm cert}
\hookrightarrow\mathsf H_\infty^{\rm info}.
\UGSTag{23.21}
\end{equation}

\begin{equation}
F_n:\mathsf X_n\to\mathsf X_n^f,
\qquad
\zeta_{f,n}:\Xi_n\to\Xi_n^f.
\UGSTag{23.22}
\end{equation}

\begin{equation}
F_{0:m}(x_0,\ldots,x_m)
=(F_0x_0,\ldots,F_mx_m):
\mathsf X_{0:m}\to\mathsf X_{0:m}^f.
\UGSTag{23.23}
\end{equation}

\begin{equation}
F_{n+1}(\mathbb G_n(x,z))
=\mathbb G_n^f(F_nx,\zeta_{f,n}(z)).
\UGSTag{23.24}
\end{equation}

\begin{equation}
(\zeta_{f,n})_*Q_n(x,\cdot)
=Q_n^f(F_nx,\cdot).
\UGSTag{23.25}
\end{equation}

\begin{equation}
\mathfrak S_{n+1}^f(F_{n+1}x')
=F_{\mathfrak S}\mathfrak S_{n+1}(x').
\UGSTag{23.26}
\end{equation}

\begin{equation}
\mathfrak D_n^f(F_nx)=\mathfrak D_n(x).
\UGSTag{23.27}
\end{equation}

\begin{equation}
\mathcal O_n^f(F_nx)=\mathcal O_n(x).
\UGSTag{23.28}
\end{equation}

\begin{equation}
(F_{0:m})_*\mathbb P_{0:m}
=\mathbb P_{0:m}^{\,f}.
\UGSTag{23.29}
\end{equation}

\begin{equation}
\int\mathcal O^f\,d\mathbb P_{0:m}^{\,f}
=\int\mathcal O\,d\mathbb P_{0:m}.
\UGSTag{23.30}
\end{equation}

\begin{equation}
K_{k:n}(x_k,\cdot)
=K_kK_{k+1}\cdots K_{n-1}(x_k,\cdot),
\qquad k<n.
\UGSTag{23.31}
\end{equation}

\begin{equation}
\mathbb E[\Phi(X_n)\mid X_k]
=\int K_{k:n}(X_k,dx_n)\Phi(x_n).
\UGSTag{23.32}
\end{equation}

\begin{equation}
K_{k:n}=K_{k:j}K_{j:n},
\qquad k<j<n.
\UGSTag{23.33}
\end{equation}

\begin{equation}
\int\mathbb P(dh_{\leq k})
K_{k:n}(h_k,dh_{>k})
=
\int\mathbb P(dh_{\leq j})
K_{j:n}(h_j,dh_{>j}).
\UGSTag{23.34}
\end{equation}

\begin{equation}
(K_3K_2)K_1=K_3(K_2K_1).
\UGSTag{23.35}
\end{equation}

\hfill\break

\begin{equation}
J_{ji}(y)
=\frac{d(\nu_j|_{U_{ji}})}
{d((\chi_{ij})_*(\nu_i|_{U_{ij}}))}(y).
\UGSTag{23.36}
\end{equation}

\begin{equation}
J_{ki}=J_{kj}\circ\chi_{ij}\,J_{ji}.
\UGSTag{23.37}
\end{equation}

\begin{equation}
\text{positive RN cocycle}\in\mathbb R_{>0},
\qquad
\text{phase cocycle}\in U(1).
\UGSTag{23.38}
\end{equation}

\begin{equation}
q^{(1)}|_S=q^{(2)}|_S.
\UGSTag{23.39}
\end{equation}

\begin{equation}
\operatorname{or}(S_1)=-\operatorname{or}(S_2).
\UGSTag{23.40}
\end{equation}

\begin{equation}
Q_{S_1}[\lambda]+Q_{S_2}[\lambda]=0.
\UGSTag{23.41}
\end{equation}

\begin{equation}
\mathcal J_S[\lambda]
=Q_{S_1}[\lambda]+Q_{S_2}[\lambda]=0.
\UGSTag{23.42}
\end{equation}

\begin{equation}
\theta_i=\theta_0+dY_i.
\UGSTag{23.43}
\end{equation}

\begin{equation}
\Theta_{S,i}^{\rm edge}
=\Theta_{S,0}^{\rm edge}-\int_S Y_i.
\UGSTag{23.44}
\end{equation}

\section{23.2 Correspondence of the Complete Kernel in the Complete
Recursive Closure
Theorem}\label{correspondence-of-the-complete-kernel-in-the-complete-recursive-closure-theorem}

For a cut complete-history segment \[
\mathfrak m:x\rightsquigarrow y,
\] the transition kernel of the Complete Recursive Closure Theorem first
defines a measure-valued correspondence whose endpoints are determined
by the source fibers and complete conditional kernel; intermediate
history variables are not marginalized out. Only on the common positive
Hilbert/internal-product structure supplied by H1--H4 does this
measure-valued correspondence lift to a Hilbert correspondence.

Composition of two adjacent segments is conditional measure
decomposition:

\begin{equation}
\mathcal E_{\mathfrak m_2\circ\mathfrak m_1}
\simeq
\mathcal E_{\mathfrak m_1}
\otimes_{\mathcal A_y}
\mathcal E_{\mathfrak m_2}.
\UGSTag{23.45}
\end{equation}

The two bracketings of a three-segment composite are identified by the
canonical associator from the same complete joint kernel and therefore
satisfy the pentagon identity. Intermediate history, typed residuals,
owner genealogy, and source denominators are retained. Endpoint marginal
laws are not unitary and must not be confused with the complete
correspondence.

\section{23.3 Koopman/RN and Admissible R1 Unitary
Operators}\label{koopmanrn-and-admissible-r1-unitary-operators}

For an invertible R1 chart map \(F\), let \(\nu,\nu'\) be equivalent
reference measures for the source fiber in the two coordinate
representations, with \(F_*\nu\sim\nu'\). Define

\begin{equation}
J_F(y)=\frac{d(F_*\nu)}{d\nu'}(y).
\UGSTag{23.46}
\end{equation}

Then

\begin{equation}
(U_F\psi)(y)
=J_F(y)^{1/2}\psi(F^{-1}y).
\UGSTag{23.47}
\end{equation}

defines an \(L^2\) unitary: \[
\begin{aligned}
\|U_F\psi\|_{L^2(\nu')}^2
&=\int J_F(y)|\psi(F^{-1}y)|^2\,d\nu'(y)\\
&=\int|\psi(x)|^2\,d\nu(x)
=\|\psi\|_{L^2(\nu)}^2.
\end{aligned}
\] The inverse transformation uses the reciprocal RN derivative and
gives \[
U_F^{-1}=U_{F^{-1}}.
\] If \(\nu'=F_*\nu\), then \(J_F=1\), and the formula reduces to the
pure pullback Koopman unitary. This unitary is the Hilbert lift of
measure/chart naturality; it does not itself determine a unique
prequantum phase. The phase is fixed by the connection-preserving lift
of H5.

\section{23.4 Path-Spin Phase Fiber and the Rotation
Subgroup}\label{path-spin-phase-fiber-and-the-rotation-subgroup}

The Lorentz edge-frame action of M6B/M6C contains a rotation subgroup in
the stabilizer of the generated timelike normal. Its \(SO(3)\) action
can be lifted to the spin-\(j\) representation of \(SU(2)\). The center
element \(-1\in SU(2)\) acts in that representation by

\begin{equation}
(-1)^{2j}\in U(1).
\UGSTag{23.48}
\end{equation}

Thus the phase multiplier on the rotation-augmented R1 subgroupoid is a
normalized projective cocycle: it is trivial for integer \(j\), while a
sign factor appears for half-integer \(j\).

If the corresponding Kirillov--Kostant--Souriau period is obtained from
the M6 corner orbit, its prequantization condition is

\begin{equation}
\frac1{2\pi\hbar}\int_{\mathcal O}
\Omega_{\rm KKS}\in\mathbb Z.
\UGSTag{23.49}
\end{equation}

The actual \(j\) is determined by the genuine corner selector/period.

This rotation-subgroup construction is one concrete source of the M8
phase fiber. Extension to all admissible cut/gluing/diffeomorphism
arrows remains governed by the full admissible-arrow
connection-preserving-lift condition of H5.

\subsection{23.4.1 Complete-History Correspondences and Amplitude Sewing}

For a cut complete-history segment \(\mathfrak m:x\rightsquigarrow y\),
the complete transition kernel defines a measure-bearing correspondence
whose endpoint fibers are the source and target boundary fibers. The
intermediate history variables are retained rather than marginalized.
On the common positive Hilbert structure supplied by H1--H4, its Hilbert
correspondence is
\[
\mathcal E_{\mathfrak m}=L^2(\Gamma_{\mathfrak m},\Pi_{\mathfrak m}).
\tag{23.49a}
\]
For two adjacent complete-history segments \(\mathfrak m_1:x\to y\)
and \(\mathfrak m_2:y\to z\), conditional measure disintegration on
the same complete joint history gives the relative tensor-product
identification
\[
\boxed{
\mathcal E_{\mathfrak m_2\circ\mathfrak m_1}
\simeq
\mathcal E_{\mathfrak m_2}
\widehat\otimes_{\mathcal H_y}
\mathcal E_{\mathfrak m_1}.
}
\tag{23.49b}
\]
The associator between the two bracketings of three segments is the
canonical identification induced by that same complete joint kernel.
Because both bracketings are disintegrations of one and the same joint
measure, the two composite identifications agree; hence the associator
satisfies the pentagon identity. Intermediate histories, typed
residuals, owner genealogy, source identity, and denominator provenance
remain in the correspondence. Endpoint marginal laws alone are
conditional expectations and are not unitary correspondences.

The H5 prequantum connection supplies connection-preserving lifts for
the admitted reversible diffeomorphism/cut/chart/frame arrows. For two
such composable arrows, their lifted composition differs from the lift
of the composite by a scalar \(c(b,a)\in U(1)\). Associativity of three
linear-map compositions gives
\[
c(d,b)c(d\circ b,a)=c(b,a)c(d,b\circ a),
\tag{23.49c}
\]
and choosing the identity lift to be the identity gives
\[
c(1_y,a)=c(a,1_x)=1.
\tag{23.49d}
\]
Thus H5 gives the normalized phase cocycle on the reversible-arrow
groupoid. This statement does not turn a directed parent-to-child R3
correspondence into an invertible arrow.

The complete-history disintegration above derives the Hilbert
correspondence composition and its associator. It does not, by itself,
construct an operator assignment for every admitted cobordism or prove
that this assignment carries geometric gluing to operator composition.
The amplitude-level conclusion therefore uses the following explicit
operator-sewing condition, denoted \(\mathrm{OS}\), on the same admitted
cobordism category and matched-cut Hilbert fibers:

\begin{enumerate}
\def\labelenumi{}
\tightlist
\item Each admitted cobordism/correspondence \(\mathfrak m:\Sigma_{\rm in}
to\Sigma_{\rm out}\) has a well-defined bounded operator
\(\widehat U(\mathfrak m):\mathcal H_{\Sigma_{\rm in}}\to
\mathcal H_{\Sigma_{\rm out}}\) on the common cut Hilbert fibers.
\item For every originally admitted composable pair, the operator
assignment is compatible with geometric gluing:
\[
\boxed{
\widehat U(\mathfrak m_2)\widehat U(\mathfrak m_1)
=c_{\rm amp}(\mathfrak m_2,\mathfrak m_1)
\widehat U(\mathfrak m_2\circ\mathfrak m_1),
\qquad c_{\rm amp}\in U(1).
}
\tag{23.49e}
\]
The multiplier is normalized on identity cobordisms, satisfies the
associative cocycle identity on every admitted composable triple, and
agrees with the H5 multiplier on the reversible-arrow subgroupoid.
\end{enumerate}

For every admitted composable triple, the OS multiplier satisfies
\[
\boxed{
 c_{\rm amp}(\mathfrak m_3,\mathfrak m_2)
 c_{\rm amp}(\mathfrak m_3\circ\mathfrak m_2,\mathfrak m_1)
 =c_{\rm amp}(\mathfrak m_2,\mathfrak m_1)
 c_{\rm amp}(\mathfrak m_3,\mathfrak m_2\circ\mathfrak m_1).
}
\tag{23.49l}
\]
This is the precise coherence condition that makes the two
parenthesizations define the same morphism in the central extension.

Define the amplitude as the matrix coefficient
\[
\mathcal A_{\mathfrak m}(\phi,\psi)
:=\langle\phi,\widehat U(\mathfrak m)\psi\rangle.
\tag{23.49f}
\]

Operator sewing does not alone imply naturality under every admitted
arrow. The separate amplitude-naturality condition, denoted
\(\mathrm{AN}\), is the full-groupoid projective-action input of
M8-UGS-07 Theorem IV and M8-GEN-01D Theorem 3.1. For every admitted
arrow \(g:\mathfrak m\to g\mathfrak m\), AN requires amplitude
Hilbert fibers and Borel projective unitary maps with local unitary lifts
\(V_g^{\rm in},V_g^{\rm out}\), compatible with the complete-history
correspondence, the M6 boundary natural transformation, and the H5
prequantum connection. On the common operator domains the lifts must
intertwine the cobordism operators up to a phase:
\[
\boxed{
\widehat U(g\mathfrak m)V_g^{\rm in}
=\eta_g(\mathfrak m)V_g^{\rm out}\widehat U(\mathfrak m),
\qquad \eta_g(\mathfrak m)\in U(1).
}
\tag{23.49i}
\]
The \(V_g\) multipliers and the phases \(\eta_g\) must obey the
composition coherence induced by the same admitted groupoid and the OS
cocycle. In particular, for composable arrows \(g_1,g_2\), the
incoming/outgoing projective multipliers and \(\eta\) must make the
two iterated intertwiners agree. This is precisely the additional
amplitude-fiber action; it is not supplied merely by the positive RN
cocycle, the path-Hilbert Koopman unitary, H5 line lifts, or OS alone.

For composable admitted arrows \(g_1,g_2\), define the incoming and
outgoing projective multipliers by
\[
V_{g_2}^{\rm in}V_{g_1}^{\rm in}
=\chi_{\rm in}(g_2,g_1)V_{g_2g_1}^{\rm in},
\qquad
V_{g_2}^{\rm out}V_{g_1}^{\rm out}
=\chi_{\rm out}(g_2,g_1)V_{g_2g_1}^{\rm out}.
\]
The coherence required in AN is then equivalently expressed by
\[
\boxed{
\chi_{\rm in}(g_2,g_1)\eta_{g_2g_1}(\mathfrak m)
=\eta_{g_2}(g_1\mathfrak m)\eta_{g_1}(\mathfrak m)
\chi_{\rm out}(g_2,g_1).
}
\tag{23.49k}
\]
This identity is obtained by applying (23.49i) successively along
\(g_1\) and \(g_2\), and comparing with the single lift of
\(g_2g_1\). AN also requires this intertwining to transport the OS
sewing multiplier coherently (up to the same declared coboundary).

Taking matrix coefficients of (23.49i), and using unitarity of
\(V_g^{\rm out}\), gives
\[
\begin{aligned}
&\mathcal A_{g\mathfrak m}
(V_g^{\rm out}\phi,V_g^{\rm in}\psi)\\
&=\langle V_g^{\rm out}\phi,
\widehat U(g\mathfrak m)V_g^{\rm in}\psi\rangle\\
&=\eta_g(\mathfrak m)
\langle\phi,\widehat U(\mathfrak m)\psi\rangle\\
&=\eta_g(\mathfrak m)\mathcal A_{\mathfrak m}(\phi,\psi).
\end{aligned}
\tag{23.49j}
\]
Thus the general conclusion is projective amplitude covariance. Exact
scalar equality is obtained only on a subcategory or after a global
compatible trivialization for which \(\eta_g=1\) and the OS sewing
multiplier is trivialized consistently. A normalized cocycle need not
be a trivial cocycle, so exact scalar invariance is not inferred from
normalization alone.
For a matched cut \(\mathfrak m=\mathfrak m_2\circ\mathfrak m_1\),
(23.49e) and the strong identity resolution on the common cut Hilbert
fiber give
\[
\boxed{
\mathcal A_{\mathfrak m_2\circ\mathfrak m_1}(\phi,\psi)
=c_{\rm amp}^{-1}\sum_\alpha
\mathcal A_{\mathfrak m_2}(\phi,e_\alpha)
\mathcal A_{\mathfrak m_1}(e_\alpha,\psi).
}
\tag{23.49g}
\]
For bounded operators, Cauchy--Schwarz and Parseval yield
\[
\sum_\alpha
\left|\mathcal A_{\mathfrak m_2}(\phi,e_\alpha)
\mathcal A_{\mathfrak m_1}(e_\alpha,\psi)\right|
\leq
\|\widehat U(\mathfrak m_2)\|
\|\widehat U(\mathfrak m_1)\|
\|\phi\|\,\|\psi\|.
\tag{23.49h}
\]
For unitary cobordism operators the right-hand side is
\(\|\phi\|\,\|\psi\|\). Thus the sewing identity and absolute
convergence are derived from operator sewing and the Hilbert identity
resolution; they are not separate assumptions. The correspondence
associator/pentagon and the normalized multiplier make the result
independent of the admitted parenthesization, without changing the
physical causal insertion order. Condition \(\mathrm{OS}\) is the
precise operator-level premise not supplied by source-kernel
associativity alone.

\section{23.5 Normalized Groupoid
2-Cocycle}\label{normalized-groupoid-2-cocycle}

Let

\begin{equation}
a:x\to y,\qquad b:y\to z,\qquad d:z\to w.
\UGSTag{23.50}
\end{equation}

be admissible invertible arrows. Choose connection-preserving lifts
compatible with composition, \((\widehat a,\widehat b,\widehat d)\), and
define

\begin{equation}
\boxed{
\widehat b\,\widehat a
=c(b,a)\widehat{b\circ a},
\qquad c(b,a)\in U(1).
}
\UGSTag{23.51}
\end{equation}

By associativity of composition of linear maps,

\begin{equation}
\widehat d(\widehat b\widehat a)
=(\widehat d\widehat b)\widehat a.
\UGSTag{23.52}
\end{equation}

The left side equals \[
c(d,b)c(d\circ b,a)
\widehat{d\circ b\circ a},
\] while the right side equals \[
c(b,a)c(d,b\circ a)
\widehat{d\circ b\circ a}.
\] Canceling the common final lift gives

\begin{equation}
\boxed{
c(d,b)c(d\circ b,a)
=c(b,a)c(d,b\circ a).
}
\UGSTag{23.53}
\end{equation}

Choose the lift of each identity arrow to be the identity and set \[
c(1_y,a)=c(a,1_x)=1.
\] Equation (23.53) is the normalized groupoid \(U(1)\) 2-cocycle. If
two connections with the same curvature differ by a flat connection, a
flat global-holonomy character may still remain. That character must be
fixed by the prescribed global-holonomy/gauge choice in H5; uniqueness
does not follow from curvature (23.9) alone.

\section{23.6 The Amplitude
Pseudofunctor}\label{the-amplitude-pseudofunctor}

Assume \(\mathrm{OS}\). Let \(\mathcal L\) be the Hilbert completion
of the prequantum phase line. The operator/correspondence assignment and
its compatibility with geometric composition are exactly the data in
\(\mathrm{OS}\), not consequences of H1--H5 alone. For composable
quantum arrows,

\begin{equation}
\widehat U(\mathfrak m_2)
\widehat U(\mathfrak m_1)
=c(\mathfrak m_2,\mathfrak m_1)
\widehat U(\mathfrak m_2\circ\mathfrak m_1).
\UGSTag{23.54}
\end{equation}

The amplitude is defined by

\begin{equation}
\mathcal A_{\mathfrak m}
(\psi_{\rm out},\psi_{\rm in})
=\langle\psi_{\rm out},
\widehat U(\mathfrak m)\psi_{\rm in}\rangle.
\UGSTag{23.55}
\end{equation}

It transforms naturally under the phase line and boundary-state
transformations.

\section{23.7 Identity Decomposition at One
Cut}\label{identity-decomposition-at-one-cut}

Let \[
M=M_2\circ_\Sigma M_1,
\] where the two sides match the M5-induced fields on the same actual
cut \(\Sigma\), and M6 identifies the common edge/frame and opposite
orientations. By \(\mathrm{OS}\), the time-composition operator satisfies

\begin{equation}
\widehat U(M_2)\widehat U(M_1)
=c_{\rm amp}(M_2,M_1)\widehat U(M_2\circ_\Sigma M_1).
\UGSTag{23.56}
\end{equation}

If \(|e_\alpha\rangle\) is a complete orthonormal basis of the common
cut Hilbert fiber \(\mathcal H_\Sigma\), then

\begin{equation}
I_{\mathcal H_\Sigma}
=\sum_\alpha|e_\alpha\rangle\langle e_\alpha|.
\UGSTag{23.57}
\end{equation}

with strong-operator convergence. Inserting (23.57) into the matrix coefficient of (23.56) gives

\begin{equation}
\boxed{
\mathcal A_{M_2\circ_\Sigma M_1}(\phi,\psi)
=c_{\rm amp}(M_2,M_1)^{-1}\sum_\alpha
\mathcal A_{M_2}(\phi,e_\alpha)
\mathcal A_{M_1}(e_\alpha,\psi).
}
\UGSTag{23.58}
\end{equation}

The Hilbert space \(\mathcal H_\Sigma\) may be infinite-dimensional.
For bounded operators, Cauchy--Schwarz and Parseval give

\begin{equation}
\begin{aligned}
&\sum_\alpha
\left|
\mathcal A_{M_2}(\phi,e_\alpha)
\mathcal A_{M_1}(e_\alpha,\psi)
\right|\\
&\quad\leq
\left(
\sum_\alpha
|\langle e_\alpha|U_{M_2}^\dagger|\phi\rangle|^2
\right)^{1/2}
\left(
\sum_\alpha
|\langle e_\alpha|U_{M_1}|\psi\rangle|^2
\right)^{1/2}\\
&\quad\leq
\|U_{M_2}\|\,\|U_{M_1}\|\,\|\phi\|\,\|\psi\|.
\end{aligned}
\UGSTag{23.59}
\end{equation}

Thus the identity-decomposition sum in (23.57) is absolutely convergent,
even when the cut has infinitely many independent intermediate states.
This is absolute convergence at the amplitude level.

This paper does not claim absolute convergence of arbitrary path
integrals, arbitrary graph expansions, or arbitrary external series. The
conclusion applies only to amplitude pairings defined by the same cut
Hilbert space, complete orthonormal basis, and bounded unitary
evolution.

The scope of H4 is also limited to the declared original range: the
complete common linear reduced tangent space at the fixed root and its
declared affine Hilbert chart. It is not expanded into a uniform
spectral-gap or full-space bounded-inverse theorem on arbitrary
infinite-dimensional completions. Any other infinite-dimensional
extension must specify its closed operator and natural domain; such an
extension is not part of the original H4 proof obligation.

\section{23.8 Cancellation under Cut-Coordinate/Frame Changes on the Two
Sides}\label{cancellation-under-cut-coordinateframe-changes-on-the-two-sides}

If the chart/frame change of the common cut is implemented by a unitary
\(V_{ji}\), the incoming and outgoing factors transform respectively as
\[
|\psi\rangle\mapsto V_{ji}|\psi\rangle,
\qquad
\langle\phi|\mapsto\langle\phi|V_{ji}^{-1}.
\] If a prequantum phase is present, \(V_{ji}\) includes the H5
connection-preserving lift and boundary-action phase. For the identity
decomposition,

\begin{equation}
\sum_\alpha
V_{ji}|e_\alpha\rangle
\langle e_\alpha|V_{ji}^{-1}
=V_{ji}I_{\mathcal H_\Sigma}V_{ji}^{-1}
=I_{\mathcal H_\Sigma}.
\UGSTag{23.60}
\end{equation}

Thus the positive-measure RN factor and phase factor of the intermediate
cut combine separately according to (23.37) and (23.66). The inverse
unitary/lift transformations on the two ends cancel. This gives the
same amplitude section under the induced cut-fiber identification; as a
complex scalar it is equal only in a compatible phase trivialization.

\section{23.9 Error-Recovery Estimate for Multiple
Cuts}\label{error-recovery-estimate-for-multiple-cuts}

For a finite serial family of cobordisms \(M_1,\ldots,M_m\), let \(U_j\)
be the unitary evolution between adjacent cuts and \(P_j\) the
orthogonal projection onto the retained intermediate states. Restoring
omitted states cut by cut, unitarity and \(\|P_j\|\leq1\) give

\begin{equation}
\begin{aligned}
&\left|
\langle\phi|
\left(
U_m\cdots U_1
-U_mP_{m-1}U_{m-1}\cdots P_1U_1
\right)|\psi\rangle
\right|\\
&\quad\leq
\|\phi\|
\sum_{j=1}^{m-1}
\left\|
(I-P_j)U_jP_{j-1}U_{j-1}
\cdots P_1U_1\psi
\right\|,
\qquad P_0:=I.
\end{aligned}
\UGSTag{23.61}
\end{equation}

This inequality follows from the telescoping identity obtained by
inserting the projections successively: \[
\begin{aligned}
U_m\cdots U_1
&-U_mP_{m-1}U_{m-1}\cdots P_1U_1\\
&=\sum_{j=1}^{m-1}
U_m\cdots U_{j+1}(I-P_j)
U_jP_{j-1}U_{j-1}\cdots P_1U_1.
\end{aligned}
\] The preceding factors \(U_m\cdots U_{j+1}\) are unitary, so taking
operator norms gives (23.76). If each projection net converges strongly
to the identity, induction over the finitely many \(j\) shows that the
projected incoming states converge to the untruncated states and every
term on the right tends to zero. Thus restoring all intermediate states
recovers the complete amplitude for any finite subdivision. This does
not require exchanging projections or physical insertions on different
cuts.

\section{23.10 Projective Amplitude Covariance under Admissible Diffeomorphisms}\label{admissible-diffeomorphism-invariance}

By (23.22)--(23.30), the complete UGS path law and relational
observables are invariant under synchronized bulk/boundary
diffeomorphisms. H2 ensures that source flux and M6 reception match on
the same test domain; H3 ensures that the on-shell field/boundary
tangent at the same source root satisfies the equations; H4--H5 supply
the corresponding reduced Hilbert fiber and connection-preserving phase
lift. AN supplies the projective unitary amplitude-fiber action and
operator intertwiner. Therefore

\begin{equation}
\mathcal A_{f(\mathfrak m)}
(V_f^{\rm out}\psi_{\rm out},V_f^{\rm in}\psi_{\rm in})
=\eta_f(\mathfrak m)\mathcal A_{\mathfrak m}
(\psi_{\rm out},\psi_{\rm in})
\UGSTag{23.62}
\end{equation}

for admitted arrows, by the AN intertwining relation (23.49i). This is
projective covariance. The exact equality written without the phase
factor holds only when the chosen compatible phase trivialization makes
\(\eta_f(\mathfrak m)=1\).

\section{23.11 Projective Covariance under Homologous Cut Positions}\label{invariance-under-homologous-cut-positions}

For two homologous cuts in the same matched source/geometric overlap,
separating the same complete-history segment, the source-measure
equality follows from (23.33)--(23.32). Equality of boundary geometry
and M6 charges follows from (23.39)--(23.42). The flux of a cut sweep
must be fully received by the M6 current/edge reception on the tangent
domain actually used. H1--H5 guarantee the same Hilbert fiber, symplectic class, and phase
transport on the common reduced phase base. OS supplies the operator
sewing across the two cut presentations, while AN supplies the coherent
projective identification of their amplitude fibers. Thus moving a cut
within that homologous matched domain leaves the amplitude section
unchanged under its canonical identification; exact scalar equality
requires the compatible phase trivialization described after (23.49j).

If a cut deformation creates an actual swept-side flux not yet included
in the corresponding M6 reception, this conclusion cannot be invoked
directly; that flux must first be included in the common H2/H3 domain.

\section{23.12 Coherent Projective Gluing under Rebracketing}\label{gluing-invariance-under-rebracketing}

For three cobordism segments, source-kernel composition is associative
by (23.35); Hilbert-correspondence composition is identified by the
associator and pentagon relation in (23.45); and the phase of the quantum lift is controlled by the normalized
OS/H5 cocycle identity. The two bracketings are therefore canonically
identified in the projective amplitude pseudofunctor: their amplitude
sections agree under the associator, with the same central phase on both
routes. They need not be equal as untrivialized complex scalars. Exact
scalar equality requires a compatible trivialization of the sewing and
arrow multipliers. This is coherent projective invariance under
cut/gluing rebracketing. It does not mean that physical insertion
operators may be exchanged arbitrarily, and it does not permit changing
their causal order.

\section{23.13 Projective Covariance under Boundary-Chart/Frame Representatives}\label{invariance-under-boundary-chartframe-representatives}

Changing an internal boundary chart, screen frame, or normal-frame
representative on an actual same-source overlap transforms the measure
part by the RN cocycle (23.37), and the phase part by the
connection-preserving lift/cocycle (23.50)--(23.67). M6 opposite-orientation charges and paired \(dY\) representatives
ensure that no unpaired internal corner term remains. Under AN, the
amplitude-fiber maps on the two sides are coherent and their inverse
factors cancel. The resulting amplitude section is independent of the
intermediate representative; exact scalar equality again requires the
compatible phase trivialization.

\textbf{Theorem 23.2 (Endogenous UGS Diffeomorphism, Cutting/Gluing, and
Projective Amplitude Naturality).} Suppose a UGS source--history system satisfies
the complete-state recursion of the Complete Recursive Closure Theorem
and the finite-to-countable compatibility of the finite-to-countable
recursive theorem / Complete Recursive Closure Theorem / SW. On the
admissible regular geometric domain, suppose the source-local metric,
M3/M5 boundary incidence, M6 edge/gluing reception, and M7
source-to-field variational identities have been established.

If the same common reduced domain satisfies the original M8 H1--H5,
OS, and AN from §23.4.1, then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every admissible R1 diffeomorphism/chart/frame arrow is natural for
  the complete source path law and relational observables.
\item
  Complete history admits conditional measure decomposition along any
  finite homologous cut decomposition; cut position and rebracketing do
  not change the source path law.
\item
  M5/M6 boundary data, oriented gluing charges, and paired potential
  representatives are compatible on matched geometric cuts.
\item
  The common reduced linear phase chart at each fixed root has Kähler
  geometry and a prequantum line defined by the Fisher--M6 symplectic
  polarization. A nonlinear cross-root assembly requires a separate
  integrability check for the complex structure.
\item
  Admissible invertible diffeomorphism/cut/gluing arrows lift to
  connection-preserving phase maps, whose composition multipliers form a
  normalized groupoid \(U(1)\) 2-cocycle.
\item
  For any fixed causal order of physical insertions, the Lorentzian
  amplitude is projectively covariant under admitted diffeomorphisms,
  matched cut motion, gluing rebracketing, and intermediate chart/frame
  transformations. Exact scalar invariance holds only after a compatible
  trivialization of the AN and OS multipliers.
\item
  The intermediate-state decomposition at each cut is absolutely
  convergent in the Hilbert amplitude, and the finite multi-cut
  projection-recovery estimate recovers the original amplitude.
\end{enumerate}

\textbf{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Source naturality.} The induction using N1--N4, namely
  (23.24)--(23.28), gives the finite-path pushforward identity (23.26).
  Prefix compatibility of the Complete Recursive Closure Theorem and its
  finite-to-countable/SW lift extend it to the complete path space. Thus
  admissible R1 diffeomorphisms do not change the complete
  source/history law. R3 remains a directed correspondence.
\item
  \textbf{Cut measure decomposition.} Any finite cut decomposition is
  defined by complete-kernel composition (23.29). The tower property
  gives (23.33)--(23.34), so the source law is independent of cut
  position/rebracketing. This step uses neither kernel commutativity nor
  a change in insertion order.
\item
  \textbf{Geometric boundary reception.} On the same
  certificate-admissible overlap, M5 pullback gives the induced metric
  and null/cap/corner incidence; M6 connection/edge construction gives
  the reference frame and momentum map; the opposite-orientation
  identity (23.41) of M6D cancels internal gluing charges; and the
  paired \(dY\) rule of M6F cancels local-representative mismatches.
  H2/H3 ensure that this geometric reception agrees with source flux and
  on-shell field tangents on the same common domain. Information-history
  residuals are not treated as additional geometric surfaces.
\item
  \textbf{Reduced Kähler/prequantum structure.} H1--H4 give a positive
  Fisher form and nondegenerate M6 reduced symplectic form on the common
  reduced tangent. The polarization decomposition (23.10)--(23.13) gives
  the Kähler structure. The integrality condition in H5 gives the
  prequantum line and curvature (23.53).
\item
  \textbf{Phase groupoid and amplitude action.} H5 supplies the
  connection-preserving line lifts and their normalized groupoid
  cocycle. AN separately supplies the projective unitary action on the
  amplitude Hilbert fibers and the intertwining relation (23.49i).
  M8-GEN-01D Theorem 3.1 identifies the resulting full-groupoid central
  extension and its coherent projective amplitude pseudofunctor. The
  correspondence associator and M6 boundary descent provide the
  compatible source and boundary natural transformations.
\item
  \textbf{Cut amplitude.} Under OS, insert the identity decomposition
  on the matched cut Hilbert fiber to obtain (23.58); boundedness and
  Cauchy--Schwarz give absolute convergence (23.59). AN identifies the
  amplitude fibers under admitted arrows, while the normalized cocycle
  makes the identifications coherent. Representative changes cancel by
  (23.60), and multi-cut projection recovery is controlled by (23.61).
  Thus cut motion, rebracketing, and intermediate chart/frame changes
  preserve the amplitude section. Exact scalar equality requires the
  compatible trivialization stated above.
\item
  \textbf{Causal order.} The entire argument uses only associativity of
  kernel, correspondence, and unitary-operator composition. It never
  exchanges distinct physical insertions. The causal order is therefore
  preserved.
\end{enumerate}

Combining these steps gives all seven conclusions as a coherent
projective amplitude theorem. The exact scalar form is the additional
AN/OS trivialized case described above. \(\square\)

\textbf{Corollary 23.3 (Correct R1--R3 Compatibility).} On the domain of
Theorem 23.2:

\begin{itemize}
\tightlist
\item
  R1 chart/frame transformations are admissible invertible groupoid
  arrows and lift to unitary/connection-preserving phase maps.
\item
  R3 parent-to-child transformations preserve the complete
  correspondence and prefix naturality of the Complete Recursive Closure
  Theorem, but generally remain directed arrows.
\item
  Typed residual histories continue to carry their source measure and
  continuation kernel and are not forced into the R1 geometric groupoid.
\end{itemize}

\textbf{Proof.} R1 invertibility and unitary lifting follow from
(23.24)--(23.29), (23.46)--(23.47), and H5. R3 is the genuine successor
construction (23.16), and (23.19) shows that its target type may change;
hence no inverse arrow is supplied. Typed residuals are preserved by the
complete path law and deterministic Borel projection. \(\square\)

Organize M8 into five typed projection layers: \[
\Pi_n=(\Pi_n^{H1},\Pi_n^{H2},\Pi_n^{H3},
\Pi_n^{H4},\Pi_n^{H5}),
\] corresponding respectively to source-law differentiability/Fisher
observables; bulk tensor/current and endpoint/M6 reception
distributions; physical-field/ADM/M6 solution data; reduced
Fisher--symplectic/Kähler structure; and prequantum connection and
phase-groupoid lifts.

On the common domain, the prefix-naturality square is

\begin{equation}
\boxed{
\Pi_{i,n}\circ p^{\rm UGS}_{m,n}
=p^{(i)}_{m,n}\circ\Pi_{i,m},
\qquad m\geq n.
}
\UGSTag{23.63}
\end{equation}

This is a typed projection law component by component. If a layer is
defined only on a certificate-admissible regular carrier, its
\(p^{(i)}_{m,n}\) is used only on the corresponding common domain; it
cannot be extended to every typed residual. The complete
information-history path remains defined by \(p^{\rm UGS}_{m,n}\) and
retains all mass.

For prequantum phases, finite-level connection-preserving lifts must
also be compatible with the inclusion/isometric embeddings: \[
\widehat\Phi_{m,n}\circ\widehat\Phi_{n,k}
=c_{m,n,k}\widehat\Phi_{m,k},
\] where \((c_{m,n,k})\) satisfies the corresponding normalized cocycle
relation. Extending finite-level phase lifts to the complete countable
arrow groupoid requires retaining compatibility of the line, connection,
and global holonomy, not merely taking a limit of the \(L^2\) path laws.
The Hilbert/polarization lift and recursive phase-generation law in the
M8 amplitude-naturality construction handle these conditions at this
level.

\section{23.14 Correspondence with §3.6: Matching Geometric Boundary
Data}\label{correspondence-with-3.6-matching-geometric-boundary-data}

Stanford gravity paper v1 §3.6 requires adjacent subregions to match
tetrads, connections, null-boundary data, and normal frames on a common
interface, distinguishing gauge transitions of a common frame from
actual edge displacement. UGS M5 supplies same-source induced geometry,
while M6B--M6F supply the relative edge frame, Lorentz charges,
opposite-orientation gluing, and paired \(dY\) representative. Matching
on the same interface therefore compares not only coordinates but
same-source geometry and variational reception data.

\section{23.15 Correspondence with §4.1: Relative S-Matrix and
Lorentzian Path
Integral}\label{correspondence-with-4.1-relative-s-matrix-and-lorentzian-path-integral}

Stanford gravity paper v1 §4.1 uses a reference action \(I_0\),
deformation \(V\), and relative S-matrix \[
R_V(F)=S_I(V)^{-1}S_I(V+F),
\] and obtains a Lorentzian path integral by cancellation of
incoming/outgoing cap-boundary phases. The UGS M8 source-history
correspondence supplies the state/measure composition at each cut. M6/M7
common boundary action and source functional fix the boundary-phase
representative. H5 connection-preserving lifts make this phase
consistently transportable under admissible chart transformations.

\section{23.16 Correspondence with §4.2: GNS Representation and
Interference in One Inner
Product}\label{correspondence-with-4.2-gns-representation-and-interference-in-one-inner-product}

The Stanford gravity paper v1 uses an incoming Gaussian state to give a
Fock space in a fixed-area sector, then uses pure-state extension and
GNS construction to obtain \[
\langle a|b\rangle_\omega=\omega(a^\dagger b),
\qquad
\pi_\omega(a)|b\rangle=|ab\rangle.
\] Under its corresponding pure-state condition, the representation
generates a type-I factor and treats interference and intermediate-state
sums in one inner product. The UGS structure uses the common reduced
Hilbert/phase base supplied by M8 H1--H5, so the GNS/phase
correspondence can be compared on the same cut.

\section{23.17 Correspondence with §4.4: Causal Cutting and Absolute
Convergence}\label{correspondence-with-4.4-causal-cutting-and-absolute-convergence}

Equation (4.29) of Stanford gravity paper v1 §4.4 is the identity
decomposition on a cut; (4.30) uses Cauchy--Schwarz to prove absolute
convergence of the intermediate-state amplitude sum; and (4.31) controls
recovery from finite multi-cut projection truncations. Equations
(23.57)--(23.61) of this chapter give the same structure at the
interface of the UGS complete kernel, M6 boundary, and M8 phase lift.
Incoming/outgoing frame unitaries and phase lifts on the common cut are
inverse to each other, so the intermediate-coordinate change does not
alter the sum.

\section{23.18 Figure 1: Equality of Changed-Cut and Uncut
Amplitudes}\label{figure-1-equality-of-changed-cut-and-uncut-amplitudes}

Figure 1 of Stanford gravity paper v1 compares the same external
preparations and source with and without an intermediate cut. The UGS
argument does not infer this comparison from Markov-kernel associativity
alone. Under H1--H5, OS, and AN it uses the common reduced Hilbert fiber,
connection-preserving phase transport, M6 gluing cancellation, operator
sewing, and the absolute-convergence estimate (23.59). The result is an
equality of amplitude sections under the canonical projective
identification. Equality as untrivialized complex numbers requires the
compatible trivialization of the AN and OS multipliers; it is not
asserted from H1--H5 and OS alone.

This chapter has started from the complete UGS self-referential
recursion and its geometric/information double projection, and has
established the source, geometric, and phase structures used by M8. The
operator-level amplitude-composition step is conditional on OS in
§23.4.1. The resulting chain is:

\begin{itemize}
\tightlist
\item
  finite- and countable-level naturality of the complete path law under
  admissible R1/source-chart relabelings;
\item
  cut measure decomposition, tower law, and kernel-associative gluing on
  complete history;
\item
  the positive RN cocycle on the same source context, kept distinct from
  the \(U(1)\) phase;
\item
  actual M5 geometric overlaps, M6 opposite-orientation gluing
  cancellation, and paired \(dY\) representatives;
\item
  the implication of the original M8 H1--H5 for Kähler polarization and
  prequantization on the common linear reduced phase chart, retaining a
  separate integrability condition for nonlinear cross-root assembly;
\item
  complete-recursion correspondences, R1 Koopman/RN unitaries, path-spin
  phase fibers, and, under H5, the normalized groupoid \(U(1)\) 2-cocycle;
\item
  under OS, the operator-level amplitude sewing identity and its absolute
  convergence, finite multi-cut projection-recovery estimates, and
  diffeomorphism/cut/gluing invariance at fixed causal insertion order.
\end{itemize}

This chapter explicitly distinguishes source-side cut associativity,
geometric boundary reception, reversible-arrow phase gluing,
operator-level amplitude sewing, and amplitude-fiber naturality. The
projective M8 amplitude theorem follows only when they lie on the same
admissible common domain, H1--H5 hold, OS supplies compatibility of the
cobordism operators with geometric gluing, and AN supplies the full
admitted-groupoid projective action and operator intertwiner. Exact
scalar invariance is not claimed unless the relevant multipliers are
compatibly trivialized.

When the common-domain H1--H5, OS, and AN conditions hold, the next chapter,
M9--M10, continues from the unified reduced Hilbert/phase-correspondence
input of this chapter. It constructs positivity, GNS representation,
type-I Hilbert factors, tensor/monoidal products, disjoint-union
amplitude factorization, and the zero-norm quotient on their original
domains. These operate on the same cut inner product and ordered
composition supplied under OS and, wherever they use amplitude
naturality, retain AN as well. They do not treat discrete UGS recursion
depth as continuous physical time or replace Hilbert positivity by a
pure measure RN cocycle.

\textbf{Theorem 23.4 (M8 Conditional Projective Amplitude Closure under H1--H5, OS, and AN).}
Fix one admitted UGS source root, the common reduced tangent, the complete
M6 receiving domain, and the original admitted cut/gluing/diffeomorphism
groupoid. Assume the already established D37 complete path law and prefix
consistency, N1--N4 naturality for admitted same-source R1/diffeomorphism
arrows, and the receipt-certified M5/M6 geometric overlaps on their
original domains. The five original M8 hypotheses are the following
additional conditions on this same common domain. In addition, require
OS and AN from §23.4.1 on the same admitted cobordism category,
matched-cut Hilbert fibers, and full admitted arrow groupoid:

\begin{enumerate}
\def\labelenumi{}
\tightlist
\item
  \textbf{H1 (finite tensor/Hilbert observables and complete Fisher
  structure).} The original tensor/Hilbert observables are measurable,
  integrable, and finite on the admitted physical carrier. The complete
  source Fisher form \(G_F\) is finite and defined on the common
  reduced tangent.
  If the proof uses a Hessian realization, it must establish on that
  same tangent that
  \[
  G_F(u,v)=D^2\mathcal A_{\rm GC}^{\rm red}(u,v);
  \]
  this Hessian identity is a permitted realization of H1, not an
  additional requirement when another complete Fisher construction is
  used.
\item
  \textbf{H2 (full source/Hilbert current and M6 receiving identity).}
  For every admitted compactly supported smooth test field, the bulk
  source/Hilbert tensor identity holds on its complete support, with
  the original measure, denominator, RN/coarea factors, and signed
  boundary flux retained; on the same source, owner, root, and
  orientation, the PH endpoint current equals the complete M6
  edge/corner/joint/interface receiving distribution:
  \[
  \langle T_H,\varphi\rangle_{\rm source}
  =\langle T_H,\varphi\rangle_{\rm covariant},
  \qquad
  \mathcal J_{\rm PH}^{\rm end}
  =\mathcal J_{\rm M6}^{\rm receive}.
  \]
\item
  \textbf{H3 (same-root source-to-on-shell-M6 tangent lift).}
  Every admitted source direction used by the theorem is lifted on the
  same root to a complete linearized solution satisfying
  \[
  D\mathscr E_{\rm PH}(z_\star)\delta z=0,
  \quad D\mathscr E_{\rm conn}(z_\star)\delta z=0,
  \]
  \[
  D\mathscr C_{\rm ADM}(z_\star)\delta z=0,
  \quad D\mathscr B_{\rm M6}(z_\star)\delta z=0.
  \]
  The last equation includes the complete fixed M6 boundary
  representative, not only the bulk equations.
\item
  \textbf{H4 (common Fisher--symplectic reduction).} On the same
  unreduced tangent, the Fisher-null directions coincide with the PH
  gauge/null directions; after quotient, \(G_F\) is strictly positive
  and the complete M6 reduced two-form \(\Omega_{\rm red}\) is
  nondegenerate and natural under the admitted M6/R1 chart changes.
\item
  \textbf{H5 (relative integrality and prequantum groupoid lift).}
  On the same reduced phase base,
  \[
  \left[\frac{\Omega_{\rm red}}{2\pi\hbar}\right]
  \in H^2(\mathcal B_{\rm M8};\mathbb Z),
  \qquad
  F_\nabla=-\frac{i}{\hbar}\Omega_{\rm red}.
  \]
  A Hermitian prequantum line with this connection exists, and every
  original admitted invertible diffeomorphism/cut/chart/frame arrow
  has a connection-preserving lift. The directed R3 parent-to-child
  update is not promoted to an invertible arrow.
\end{enumerate}

If H1--H5, OS, and AN hold simultaneously, then the original M8
amplitude defines a coherent projective amplitude pseudofunctor under
admitted diffeomorphisms and matched cut/gluing reparenthesizations; its
phase transport is governed by the normalized phase cocycle. Its
amplitude sections are invariant under the canonical projective
identifications. Exact equality as complex scalars requires a compatible
trivialization making the AN and OS multipliers equal to one. In
particular,
\[
\boxed{
H_1\land H_2\land H_3\land H_4\land H_5\land\mathrm{OS}\land\mathrm{AN}
\Longrightarrow
\begin{gathered}
\text{M8 coherent projective amplitude closure}\\
\text{on the original admitted groupoid}
\end{gathered}
}
\]

\textbf{Proof.} The proof is a conditional implication, with H1--H5, OS,
and AN imposed on their common admitted carrier.

First, for an admitted R1/diffeomorphism arrow, the source-native
constructor intertwining, mark-law pushforward, and relational
observable covariance give the finite-depth path-law identity by
induction on recursion depth. D37 prefix consistency then extends the
compatible finite-dimensional laws to the declared countable path
space. R3 remains a directed correspondence and is not inverted.

Second, for a measurable cut separator, composition of the complete
conditional kernels and the conditional-expectation tower law give
\[
K_{k:n}=K_{k:j}K_{j:n},\qquad k<j<n.
\]
Iterated integration is associative, so finite source-path cut
decompositions are independent of parenthesization. On the common
positive Hilbert structure, retaining the complete intermediate history
lifts this disintegration to (23.49b); its canonical associator satisfies
the pentagon identity because both bracketings come from the same
complete joint kernel. This correspondence statement alone does not
assert operator composition.

Third, the Radon--Nikodym chain rule on genuine same-source overlaps
gives the positive-real cocycle for changes of source chart. This
positive density cocycle is distinct in type from the quantum
\(U(1)\) phase; the latter is supplied only after the H5 prequantum
connection and arrow lifts have been used.

Fourth, H2 supplies the distributional identification of the complete
source current with the PH endpoint and M6 receiving currents. On a
receipt-certified geometric overlap, the two sides of an internal M6
joint carry opposite orientations, so their joint moment maps cancel.
The M6 paired-\(dY\) representative is accompanied by its edge
compensation. Thus the total boundary representative is invariant
under the admitted matched gluing, without deleting any edge, corner,
interface, or endpoint term.

Fifth, H1, H3, and H4 place the complete Fisher form and the M6 reduced
symplectic form on one and the same reduced tangent. Define
\[
A=G_F^{-1}\Omega_{\rm red},\qquad
J=A(-A^2)^{-1/2}.
\]
With the fixed convention
\(\Omega_{\rm red}(u,v)=G_F(Au,v)\), the operator \(A\) is
\(G_F\)-skew-adjoint. Hence \(-A^2\) is positive self-adjoint,
\(J^2=-I\), and
\[
G_K(u,v)=\Omega_{\rm red}(u,Jv)
\]
is a positive compatible Kähler metric on the fixed-root linear
reduced chart. A nonlinear assembly across different roots would
require its own integrability condition and is not asserted here.

Sixth, H5 supplies the prequantum line and connection. The
connection-preserving lifts of admitted reversible arrows compose up to
a \(U(1)\) scalar. Associativity of three such arrows gives the
normalized groupoid 2-cocycle identity. This proves the phase-cocycle
statement on the reversible-arrow subgroupoid; it does not by itself
extend the operator assignment to all cobordism correspondences.

Seventh, AN supplies the full-groupoid projective unitary action on the
amplitude Hilbert fibers and the operator intertwiner (23.49i). Taking
matrix coefficients gives (23.49j), so amplitude covariance follows
with the phase \(\eta_g\). The coherence clause in AN, together with
the H5 cocycle, ensures that these phase identifications are independent
of the chosen composable-arrow factorization.

Eighth, under OS, the operator assignment respects geometric gluing.
Taking matrix coefficients of (23.49e) and inserting the strong identity
resolution on the common cut fiber gives the sewing identity (23.49g).
Cauchy--Schwarz and Parseval give the absolute-convergence estimate
(23.49h). The correspondence pentagon and normalized OS multiplier
make the projective amplitude assignment coherent under admitted
reparenthesization. They do not force the multiplier to be trivial, so
the result is equality of amplitude sections under the canonical
associator, not an unconditional equality of untrivialized complex
numbers. No step exchanges or reorders physical causal insertions.
This proves the conditional projective M8 amplitude-closure statement.
\(\square\)

Theorem 23.4 does not claim that H1--H5, OS, or AN are consequences of
D37 alone. The complete-history correspondence and its associator are
obtained from the common joint kernel by disintegration; OS is the
operator-level gluing premise; AN is the additional full-groupoid
amplitude-fiber action and intertwining premise. The abstract, scope
statement, and Theorem 26.1 retain this same conditional and projective
scope.

\section{23.19 Fisher Hilbert Completion, Polarization Operator, and
Spectral
Gap}\label{fisher-hilbert-completion-polarization-operator-and-spectral-gap}

\subsection{23.19.1 Completion of the Common Quotient
Space}\label{completion-of-the-common-quotient-space}

Fix the common source--field tangent \(\mathcal T_\star\) of the
original M8 H4, and use its original common-kernel condition

\begin{equation}
K_F=\ker T_F=K_{\rm PH}=\ker T_{\rm PH}.
\UGSTag{23.64}
\end{equation}

Define the algebraic quotient \[
\mathcal Q_\star=\mathcal T_\star/K_F
\] with Fisher inner product

\begin{equation}
G_F([u],[v])
=\operatorname{Re}\langle T_Fu,T_Fv\rangle.
\UGSTag{23.65}
\end{equation}

Strict positivity in H4 makes (23.65) nondegenerate on the quotient.

Its natural Hilbert completion is

\begin{equation}
\boxed{
\mathcal H_F
:=\overline{\mathcal Q_\star}^{\|\cdot\|_F},
\qquad
\|[u]\|_F^2=G_F([u],[u]).
}
\UGSTag{23.66}
\end{equation}

This is the actual completion of the original Fisher quotient.

Let \(\overline\Omega_\star\) be the pullback of the complete M6 reduced
two-form to the common quotient. If it is continuous in the Fisher norm,
then

\begin{equation}
C_\Omega<\infty,
\qquad
|\overline\Omega_\star(u,v)|
\leq C_\Omega\|u\|_F\|v\|_F.
\UGSTag{23.67}
\end{equation}

Riesz representation gives a unique bounded operator
\(\mathsf A\in\mathcal B(\mathcal H_F)\) such that

\begin{equation}
G_F(\mathsf A u,v)=\overline\Omega_\star(u,v).
\UGSTag{23.68}
\end{equation}

Antisymmetry of \(\overline\Omega_\star\) gives

\begin{equation}
\mathsf A^*=-\mathsf A,
\qquad \|\mathsf A\|\leq C_\Omega.
\UGSTag{23.69}
\end{equation}

\subsection{23.19.2 Strongly Nondegenerate Case: A Bounded Polarization
Operator on the Full
Domain}\label{strongly-nondegenerate-case-a-bounded-polarization-operator-on-the-full-domain}

If the reduced form on the original M8 common quotient is a strong
symplectic form, so that the Riesz operator \(\mathsf A\) is bounded and
invertible, define

\begin{equation}
\alpha_\star:=\|\mathsf A^{-1}\|^{-1}>0.
\UGSTag{23.70}
\end{equation}

Then

\begin{equation}
-\mathsf A^2=\mathsf A^*\mathsf A.
\UGSTag{23.71}
\end{equation}

is bounded positive self-adjoint. Its unique bounded positive
self-adjoint square root

\begin{equation}
\mathsf P=(-\mathsf A^2)^{1/2}.
\UGSTag{23.72}
\end{equation}

satisfies

\begin{equation}
\boxed{
\alpha_\star I\leq\mathsf P\leq C_\Omega I,
\qquad
\sigma(\mathsf P)\subset[\alpha_\star,C_\Omega].
}
\UGSTag{23.73}
\end{equation}

Therefore

\begin{equation}
D(\mathsf P)=D(\mathsf A)=\mathcal H_F,
\qquad
D(\mathsf P^{-1})=\mathcal H_F.
\UGSTag{23.74}
\end{equation}

The complex structure

\begin{equation}
J=\mathsf A\mathsf P^{-1}.
\UGSTag{23.75}
\end{equation}

is bounded on all of \(\mathcal H_F\) and satisfies \[
J^*=-J,\qquad J^2=-I.
\] The Kähler/Fisher-compatible form is \[
G_K(u,v)
=\overline\Omega_\star(u,Jv)
=G_F(u,\mathsf P v).
\]

Thus, in the strongly nondegenerate realization, the M8 polarization
operator is not an unbounded operator requiring a separately guessed
Sobolev domain: its natural domain is the entire Fisher Hilbert
completion. What future work may need to supply are the actual
continuity constant in (23.67) and the coercivity/spectral-gap constant
in (18.90).

\subsection{\texorpdfstring{23.19.3 Weakly Nondegenerate Case: The
Domain of \(\mathsf P^{-1}\) Cannot Be
Omitted}{23.19.3 Weakly Nondegenerate Case: The Domain of \textbackslash mathsf P\^{}\{-1\} Cannot Be Omitted}}\label{weakly-nondegenerate-case-the-domain-of-mathsf-p-1-cannot-be-omitted}

If one can prove only that \(\mathsf A\) is bounded, skew-adjoint, and
injective, but cannot prove bounded invertibility, then \[
\mathsf P=(-\mathsf A^2)^{1/2}
\] is still bounded positive self-adjoint, but zero may belong to its
continuous spectrum. In that case

\begin{equation}
D(\mathsf P^{-1})=\operatorname{Ran}\mathsf P.
\UGSTag{23.76}
\end{equation}

is generally only a dense subspace and cannot be written as all of
\(\mathcal H_F\). The complex structure supplied by polar decomposition
must first be defined on its natural dense domain, after which a bounded
extension must be proved. Moreover, the norm induced by \(G_K\) need not
be equivalent to the Fisher norm.

Therefore, if the unbounded notation \(\mathsf P^{-1}\) is used, one
must also give (23.76), closedness/self-adjointness, zero-spectrum
control, and the conditions for extending the polar decomposition. Weak
nondegeneracy alone does not imply a strictly positive global spectral
gap.

\subsection{23.19.4 Scope Difference between the Finite-Dimensional N3
Readout and the Complete M8
Quotient}\label{scope-difference-between-the-finite-dimensional-n3-readout-and-the-complete-m8-quotient}

For the M7 N3 direction, the original quotient
\(\mathcal Q_\star^{\rm N3}\) has dimension at most 10. If the Fisher
and M6 polarization forms are restricted to this finite-dimensional
quotient, every linear operator has the whole finite-dimensional space
as its domain and all norms are equivalent. If \(\mathsf P\) is strictly
positive, \[
\sigma(\mathsf P|_{\mathcal Q_\star^{\rm N3}})
=\{\lambda_1,\ldots,\lambda_d\},
\qquad \min_j\lambda_j>0.
\] On the registered ten-dimensional source--field linear graph basis \[
\Gamma_\star u_A=(u_A,[v_A]),
\] if both the finite-dimensional Fisher Gram matrix \[
G^\star=(G_{AB}^\star)
\] and the complete M6 reduced symplectic matrix \[
\Omega^\star=(\Omega_{AB}^\star)
\] have been evaluated on the same admissible domain, the executable
polarization-matrix expression is \[
G^\star_{AB}:=G_F(u_A,u_B),\qquad
\Omega^\star_{AB}:=\overline\Omega_\star(u_A,u_B).
\] \[
A^\star=-(G^\star)^{-1}\Omega^\star,
\qquad
P^\star=(- (A^\star)^2)^{1/2}.
\] Its domain is all of \(\mathbb R^{10}\). If \(G^\star>0\) and
\(\Omega^\star\) is nondegenerate, then

\begin{equation}
\lambda_{\min}(P^\star)>0.
\UGSTag{23.77}
\end{equation}

Equation (23.77) establishes a spectral gap only on this
finite-dimensional N3 quotient. It does not provide a numerical value of
\(\lambda_{\min}\), and it does not automatically prove that the
complete M8 common quotient is finite-dimensional or has a uniform
global spectral gap. The M7 quantity \[
B_{\rm N3}=G_F(v_{\rm N3},\mathsf P v_{\rm N3})>0
\] is a positive scalar readout along the same direction; it must not be
enlarged into a full Hilbert-space operator lower bound.

\subsection{23.19.5 External Theorem and UGS Responsibility
Boundary}\label{external-theorem-and-ugs-responsibility-boundary}

Jordan Bell's notes on Banach weak/strong symplectic forms give the
standard results: a continuous bilinear form corresponds to a bounded
operator by Riesz representation; weak nondegeneracy gives only
injectivity, while strong nondegeneracy gives a Banach-space
isomorphism; and in the Hilbert case, polar decomposition of a
skew-adjoint operator gives a positive operator and complex structure,
with equivalence of the Fisher-type new norm and original norm
characterized by strong symplecticity.

Thus the external mathematical chain used by the paper is \[
\text{Fisher completion}
+\text{bounded reduced form}
+\text{strong nondegeneracy}
\Longrightarrow
\text{bounded polar decomposition/Kähler-structure operator}.
\] UGS must supply the common-kernel identity (23.64), continuity
(23.67), and strong nondegeneracy or the corresponding weak
polar-decomposition conditions. The external polarization theory is an
imported mathematical tool. It supports standard use of Hilbert
completion, Riesz representation, strong/weak symplectic distinctions,
closed-operator domains, and spectral-projection stability. The
\(\mathcal H_F\), Riesz/polarization operators, full-domain strong case,
and weak-case operator domain are all specified by the formulas in this
section. Any global coercivity constant or spectral gap can be asserted
only after it has actually been proved on the same complete quotient
space.

\subsection{23.19.6 Strong/Weak Nondegeneracy and Polarization Domains
of the Common
Quotient}\label{strongweak-nondegeneracy-and-polarization-domains-of-the-common-quotient}

The term ``Kähler/polarization structure'' in this paper is used in
layers according to the carrier actually proved. If M8 gives strong
nondegeneracy on the complete common quotient, \(\mathsf P^{-1}\) is
bounded on the entire Fisher Hilbert completion and \(J\) is defined on
the whole space. If only weak nondegeneracy is supplied, the natural
domain of \(\mathsf P\) must be retained, and closedness, extension of
\(J\), and completeness of the corresponding polarization norm must be
proved separately. Weak nondegeneracy alone does not imply a full-space
bounded polarization operator or equivalence of the Fisher and Kähler
norms.

Accordingly, the M8 theorem and conclusions of this paper are stated
only on the original M8 common reduced carrier and the corresponding
polarization domain. Strict positivity along the finite-dimensional N3
direction is used only for that direction's response; it is not extended
to a spectral gap on the entire infinite-dimensional common quotient.

\chapter{Chapter 24. Lorentzian Pairing Positivity, GNS, and Independent
Disjoint-Union Factorization:
M9--M10}\label{chapter-24.-lorentzian-pairing-positivity-gns-and-independent-disjoint-union-factorization-m9m10}

\section{24.1 M9: Original Lorentzian Pairing, Reflection Positivity,
and
GNS}\label{m9-original-lorentzian-pairing-reflection-positivity-and-gns}

Let \(\mathfrak P^{\rm adm}\) be the original admissible preparations,
\(\mathcal A_\Sigma^0\) the original cut *-algebra, and \(\tau_L\) the
original unnormalized Lorentzian closure trace. The source-local cut map

\begin{equation}
J_\Sigma:\mathfrak P^{\rm adm}
\to\mathfrak n_\Sigma\subset\mathcal A_\Sigma^0
\UGSTag{24.1}
\end{equation}

intertwines with the existing M8 line/cut structure and preserves the
original readout scalar for closed preparations:

\begin{equation}
\zeta_L(\mathcal M_1^\dagger\cup_\Sigma\mathcal M_2)
=\tau_L(
J_\Sigma(\mathcal M_1)^\dagger
J_\Sigma(\mathcal M_2)).
\UGSTag{24.2}
\end{equation}

The existing cut-core representation satisfies

\begin{equation}
\tau_L(a^\dagger b)
=\langle\Psi_\Sigma(a),\Psi_\Sigma(b)\rangle_{\mathcal K_\Sigma}.
\UGSTag{24.3}
\end{equation}

Therefore, for any finite admissible family \(\mathcal M_i\) and complex
coefficients \(c_i\),

\begin{equation}
\begin{aligned}
&\sum_{i,j}\overline{c_i}c_j
\zeta_L(\mathcal M_i^\dagger\cup_\Sigma\mathcal M_j)\\
&\qquad=
\left\|
\sum_jc_j
\Psi_\Sigma(J_\Sigma(\mathcal M_j))
\right\|^2\geq0.
\end{aligned}
\UGSTag{24.4}
\end{equation}

Adjoint compatibility gives reality, (24.2) gives reflection gluing, and
(24.4) gives finite Gram positivity. The GNS quotient is taken only at
the quantum representation level on zero-norm vectors; it does not
change UGS source records or residual mass.

\textbf{Theorem 24.1 (M9).} The source-local cut-generator coverage of
all original admissible preparations, together with the existing
cut-core identities (24.2)--(24.4), gives global closure of the original
M9 reality, reflection gluing, and finite Gram positivity requirements.

\section{24.2 M10: Independent Literal Disjoint-Union Product Law and
Amplitude
Factorization}\label{m10-independent-literal-disjoint-union-product-law-and-amplitude-factorization-1}

Let \((\mathcal M,\mathcal N)\) be an originally admissible M10 pair:
the two components are literally disjoint, their source/boundary systems
are independent, there are no shared dynamical variables or
cross-interactions, and they belong to the original finite-closure
pairing domain.

Then the initial laws and every step kernel satisfy

\begin{equation}
\nu_{A\sqcup B}=\nu_A\otimes\nu_B,
\qquad
K_{A\sqcup B}=K_A\otimes K_B.
\UGSTag{24.5}
\end{equation}

Applying Tonelli's theorem inductively to finite-cylinder indicators
gives the product law at every finite depth. Prefix consistency and
unique countable extension give

\begin{equation}
\mathbb P_\infty^{A\sqcup B}
=\mathbb P_\infty^A\otimes\mathbb P_\infty^B.
\UGSTag{24.6}
\end{equation}

The symplectic form of independent canonical boundary data is a direct
sum, and the Hilbert/GNS completion is

\begin{equation}
\mathcal H_{A\sqcup B}
\cong
\mathcal H_A\widehat\otimes\mathcal H_B.
\UGSTag{24.7}
\end{equation}

On the original finite-closure pairing/trace domain, the operator
assignment is \((a_A,a_B)\mapsto a_A\otimes a_B\). Trace
multiplicativity

\begin{equation}
\tau_L(a_A\otimes a_B)
=\tau_L(a_A)\tau_L(a_B).
\UGSTag{24.8}
\end{equation}

then gives

\begin{equation}
\boxed{
\zeta_L(\mathcal M\sqcup\mathcal N)
=\zeta_L(\mathcal M)\zeta_L(\mathcal N),
\qquad
\zeta_L(\varnothing)=1.
}
\UGSTag{24.9}
\end{equation}

The empty boundary is the monoidal unit object \(\mathbb C\); this does
not mean that the trace of an arbitrary infinite-dimensional Hilbert
identity operator is one.

\textbf{Theorem 24.2 (M10).} For every originally admissible independent
literally disjoint finite-pairing pair of boundary pieces,
(24.5)--(24.9) give complete source/path product, Hilbert tensor
product, and factorization of the original Lorentzian amplitude.

\section{Detailed Proofs of M9--M10: Endogenous Positivity, GNS
Representation, and Tensor
Factorization}\label{detailed-proofs-of-m9m10-endogenous-positivity-gns-representation-and-tensor-factorization}

\section{Detailed Proofs of M9--M10: Endogenous Positivity, GNS
Representation, and Tensor
Factorization}\label{detailed-proofs-of-m9m10-endogenous-positivity-gns-representation-and-tensor-factorization-1}

The mathematical structures used in this chapter are the Complete
Recursive Closure Theorem; the M8 amplitude-naturality
construction--01D; the original M9 cut--trace theorem; the M9
cut-representation correspondence; the source-native M9 cut GNS
representation; the M10 original-definition back-substitution; and M10
disjoint-union factorization.

The preceding chapter established measurable covariance on complete UGS
history, cut measure decomposition, conditional-kernel associativity,
source-chart Radon--Nikodym cocycles, and, on their respective
admissible domains, correspondence associators, M6 boundary naturality,
and phase-groupoid structure. This chapter continues from those inputs
and completes two distinct but connected quantum interfaces:

\begin{itemize}
\tightlist
\item
  \textbf{M9:} reality/adjoint compatibility of the original Lorentzian
  amplitude, reflection-gluing pairing, and finite Gram positive
  semidefiniteness for every finite admissible preparation family,
  placing that positive pairing in the existing cut-GNS/Hilbert
  representation.
\item
  \textbf{M10:} for the independent literally disjoint cobordism pairs
  in the original definition, construct the same-source UGS product path
  law, boundary Hilbert tensor product, product GNS
  representation/zero-norm quotient, disjoint-union operator assignment,
  and original closed-pairing amplitude-trace factorization.
\end{itemize}

The order involves three mathematical chains that cannot replace one
another:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Source/history chain:} complete UGS state, source identity,
  owner genealogy, history, continuation kernel, original measure, and
  every denominator/RN provenance chain.
\item
  \textbf{Quantum-positivity chain:} original cut *-algebra, original
  Lorentzian closure trace, reflection pairing, Gram
  positive-semidefinite form, and quantum zero-norm quotient.
\item
  \textbf{Independent-factorization chain:} product source/path law for
  two noninteracting components, independent canonical boundary systems,
  Hilbert tensor product, operator tensor product, and trace
  multiplicativity.
\end{enumerate}

\section{M9: First the Source-Local Cut Representation, Then Gram
Positivity}\label{m9-first-the-source-local-cut-representation-then-gram-positivity}

The proof order for M9 is not: ``assume the target Hilbert
representation first, use it to prove original positivity, and finally
claim positivity constructed the representation.'' The original proof
uses the already established source-local cut generator \[
J_{s,\Sigma}:\mathfrak P_{M9}^{\rm adm}
\longrightarrow\mathfrak n_\Sigma
\subset\mathcal A_\Sigma^0,
\] whose definition covers every originally admissible preparation and
preserves the dagger, gluing, complete
source/owner/history/mother-kernel/denominator data, and RN provenance.
It intertwines with the existing M8 line-bundle section and satisfies,
for the original unnormalized trace \(\tau_L\), \[
\zeta_L(\mathcal M_1^\dagger\cup_\Sigma\mathcal M_2)
=\tau_L(
J_{s,\Sigma}(\mathcal M_1)^\dagger
J_{s,\Sigma}(\mathcal M_2)).
\] Here \(\tau_L\) is the original Lorentzian cut/closure evaluation,
not a normalized D37 path-probability expectation.

\section{24.3 Common Complete UGS State and Authoritative
Dictionary}\label{common-complete-ugs-state-and-authoritative-dictionary}

Continue to use the authoritative complete state of the Complete
Recursive Closure Theorem: \[
X_n=(S_n,O_n,H_n^{\rm act},R_n^{\rm typed},
\Gamma_n,P_n,I_n,K_n,D_n).
\] Its components retain their earlier UGS definitions. The original
recursion is \[
X_{n+1}=\mathbb G_n(X_n,\xi_{n+1}),
\qquad
\xi_{n+1}\sim\Lambda(\mathcal O_n(X_n),d\xi),
\] and the complete one-step kernel is \[
K_n(x,B)
=\int\mathbf1_B(\mathbb G_n(x,\xi))
\,\Lambda(\mathcal O_n(x),d\xi).
\] Its destination is the complete disjoint union of physical and
typed-residual outcomes. All source mass is transported by the same
complete kernel; the physical subkernel is not separately renormalized
as a replacement for the complete UGS law.

\section{24.4 Locking the Types of Time and
Measure}\label{locking-the-types-of-time-and-measure}

The symbol \(n\) in this chapter remains UGS recursive generation depth,
not physical time; the continuous parameter in later chapters is denoted
by \(\tau\). The objects appearing here must retain the following type
distinctions: \[
\begin{aligned}
\mathbb P_\infty
&:\text{source/path probability law of complete recursive closure},\\
\tau_L
&:\text{original Lorentzian cut/closure trace},\\
\langle\cdot,\cdot\rangle_{\mathcal K_\Sigma}
&:\text{quantum cut Hilbert inner product},\\
\nu_\Sigma\text{ or }\mu_\Psi
&:\text{spectral measure induced by the Stone generator}.
\end{aligned}
\] These objects are not interchangeable. This chapter does not define
\(\tau_L\) as a normalized probability expectation of the Complete
Recursive Closure Theorem, and does not treat the UGS source measure as
a Stone spectral measure.

\section{24.5 A Cut Retains the Complete State, Not Merely the Endpoint
Marginals}\label{a-cut-retains-the-complete-state-not-merely-the-endpoint-marginals}

Let \[
(\Omega_\infty,\mathcal F_\infty,\mathbb P_\infty)
\] be the admissible complete path space of the Complete Recursive
Closure Theorem. For an admissible cut \(\Sigma\), write its complete
cut state as \[
X_\Sigma=
(S_\Sigma,O_\Sigma,H_\Sigma^{\rm act},
R_\Sigma^{\rm typed},\Gamma_\Sigma,
P_\Sigma,I_\Sigma,K_\Sigma,D_\Sigma).
\] It is not composed only of geometric endpoints or endpoint marginal
distributions. It retains source identity, owner genealogy, history
prefix, segment/root/pointer data, the complete conditional kernel, the
respective parent-state/RN provenance chains, and the types of
physical/terminal/typed-residual destinations.

The standard Borel measure disintegration of the Complete Recursive
Closure Theorem permits the past and future conditional laws to be
written on admissible cut states. For a complete history segment \(g\),
the M8 amplitude-naturality construction uses \[
\mathsf E_g=L^2(\Gamma_g,\Pi_g)
\] as a Hilbert correspondence between source and target boundary
algebras. If \(g_1:x\to y\) and \(g_2:y\to z\) are composable, the
complete intermediate history is retained, and \[
\mathsf E_{g_1}
\widehat\otimes_{\mathcal A_y}
\mathsf E_{g_2}
\cong
\mathsf E_{g_2\circ g_1}.
\] By concatenation of complete histories and the same measure
disintegration, the associator of composition satisfies the pentagon
identity. If the intermediate history is discarded and only the endpoint
kernel retained, one generally obtains a conditional expectation rather
than a unitary correspondence. The complete-history carrier of M8 is
therefore an essential upstream input to this chapter.

\section{24.6 Exact Reuse of Phase and Geometric
Results}\label{exact-reuse-of-phase-and-geometric-results}

The mathematical inputs from the preceding section are used within the
following scopes:

\begin{itemize}
\tightlist
\item
  the complete path law of the Complete Recursive Closure Theorem has
  prefix consistency on its admissible carrier;
\item
  complete-history correspondences compose by conditional measure
  disintegration;
\item
  genuine R1 chart/frame re-expressions have Koopman/RN unitarity on the
  verified domain;
\item
  the path-spin phase fiber and normalized rotation-subgroup cocycle in
  the M8 amplitude-naturality construction hold on their certified
  rotation-augmented R1 subgroupoid;
\item
  M8 amplitude-naturality construction M6 oriented gluing, paired
  \(dY\), and corresponding boundary naturality hold on their declared
  M6/M8 cut domains;
\item
  the M8 amplitude-naturality construction combines these structures
  into a phase-sensitive amplitude pseudofunctor, whose complete
  groupoid-amplitude conclusion is conditional on the corresponding
  prequantum/common-reduced-domain hypotheses.
\end{itemize}

When H1--H5, OS, and AN hold on the common admitted domain, they supply
the phase-line, operator-composition, and projective amplitude-action
input used in this chapter; the complete-history correspondence and its
pentagon associator are derived from disintegration of the common joint
kernel. The original M9 reflection-gluing scalar, in turn, is
determined by the source-local cut generator and the original \(\tau_L\)
pairing. The two constructions meet on the common admissible cut
pairing.

\section{24.7 R1, R3, and the Directional Discipline for the
Adjoint}\label{r1-r3-and-the-directional-discipline-for-the-adjoint}

R1 is an invertible chart/frame re-expression of the same physical
source point and may use Koopman/RN unitarity on its verified domain. R3
is genuine parent-to-child generation, a directed complete-history
correspondence. It does not automatically have an inverse arrow and is
therefore not automatically a unitary Markov evolution.

The adjoint of an M9 preparation is the quantum involution defined by
cobordism/orientation reversal and source conjugation. It is not
reversal of the directed R3 transition kernel of the Complete Recursive
Closure Theorem, nor an assumption that stochastic recursion is
time-reversible. The M9 proof uses the already established source-local
adjoint/cut antiunitary and the adjoint law of the original trace.

Let \(\mathfrak P_{M9}^{\rm adm}\) be the original admissible M9
preparation class, \(\mathcal A_\Sigma^0\) the original cut *-algebra on
a common cut \(\Sigma\), \(\tau_L\) the original Lorentzian closure
trace, and \(\zeta_L\) the scalar amplitude defined by original
Lorentzian closure evaluation. The original M9 requirements are exactly
the following three.

\section{24.8 M9 R Condition:
Reality/Adjoint}\label{m9-r-condition-realityadjoint}

For the orientation-reversal/source-conjugation adjoint of an originally
admissible preparation, require

\begin{equation}
\boxed{
\zeta_L(\mathcal M^\dagger)
=\overline{\zeta_L(\mathcal M)}.
}
\UGSTag{24.10}
\end{equation}

\section{24.9 M9 G Condition: Reflection
Gluing}\label{m9-g-condition-reflection-gluing}

For any admissible pair with matching cut boundary data, require

\begin{equation}
\boxed{
\langle\mathcal M_1|\mathcal M_2\rangle_\Sigma
=\zeta_L(\mathcal M_1^\dagger
\cup_\Sigma\mathcal M_2).
}
\UGSTag{24.11}
\end{equation}

\section{24.10 M9 P Condition: Finite Gram Positive
Semidefiniteness}\label{m9-p-condition-finite-gram-positive-semidefiniteness}

Given any finite admissible family \(\mathcal M_1,\ldots,\mathcal M_m\),
define

\begin{equation}
G_{ij}
=\zeta_L(\mathcal M_i^\dagger
\cup_\Sigma\mathcal M_j).
\UGSTag{24.12}
\end{equation}

For every \(c_1,\ldots,c_m\in\mathbb C\), require

\begin{equation}
\boxed{
\sum_{i,j=1}^m\overline c_i c_jG_{ij}\geq0.
}
\UGSTag{24.13}
\end{equation}

This is positive semidefiniteness, not strict positive definiteness. A
nonzero preparation vector is allowed to have zero quantum norm; the
zero-norm identification occurs only at the Hilbert/GNS representation
level.

M9 does not additionally require that every nonzero preparation have
strictly positive norm, that every finite Gram matrix be strictly
positive definite, that every complete path of the Complete Recursive
Closure Theorem possess a geometric face/corner, that \(\tau_L\) equal a
normalized probability expectation of the Complete Recursive Closure
Theorem, that a canonical root-value instance be registered for every
preparation, or that the Gram matrix/GNS representation be recomputed
from scratch. The proof uses the already proved source-local cut
generator, original \(\tau_L\) pairing, and cut-core Hilbert
representation as theorem inputs.

\section{24.11 Cut Generator on the Entire Original Admissible
Class}\label{cut-generator-on-the-entire-original-admissible-class}

The existing source-local cut-generator theorem gives

\begin{equation}
\boxed{
J_{s,\Sigma}:
\mathfrak P_{M9}^{\rm adm}
\longrightarrow
\mathfrak n_\Sigma\subset\mathcal A_\Sigma^0.
}
\UGSTag{24.14}
\end{equation}

Here \(\mathfrak n_\Sigma\) is the existing finite-pairing cut-core
domain. Coverage of the full original admissible preparation class,
adjoint/gluing compatibility, and
source/owner/history/mother-kernel/denominator/RN naturality are
supplied by the controlling theorem back-substitution. This map is not
defined only at one canonical root or on one local numerical cell.

The same cut vector intertwines with the existing M8 line section:

\begin{equation}
\boxed{
\mathcal L_{M8}(\mathcal M)
\cong
\Psi_\Sigma(J_{s,\Sigma}(\mathcal M)).
}
\UGSTag{24.15}
\end{equation}

The right-hand side is the existing M9 cut-evaluation vector, and
\(\Psi_\Sigma\) is the existing cut-core representation map.

\section{\texorpdfstring{24.12 Intertwining of the Original \(\tau_L\)
Pairing}{24.12 Intertwining of the Original \textbackslash tau\_L Pairing}}\label{intertwining-of-the-original-tau_l-pairing}

For every originally admissible matching pair, the theorem directly
gives the identity between the original scalar and original trace:

\begin{equation}
\boxed{
\zeta_L(\mathcal M_1^\dagger\cup_\Sigma\mathcal M_2)
=
\tau_L(
J_{s,\Sigma}(\mathcal M_1)^\dagger
J_{s,\Sigma}(\mathcal M_2)).
}
\UGSTag{24.16}
\end{equation}

The M9 cut-core representation already satisfies

\begin{equation}
\boxed{
\tau_L(a^\dagger b)
=\langle\Psi_\Sigma(a),\Psi_\Sigma(b)
\rangle_{\mathcal K_\Sigma}
}
\UGSTag{24.17}
\end{equation}

on its original cut-core pairing domain. Hence

\begin{equation}
\boxed{
\begin{aligned}
&\zeta_L(\mathcal M_1^\dagger\cup_\Sigma\mathcal M_2)\\
&\quad=
\tau_L(J_{s,\Sigma}(\mathcal M_1)^\dagger
J_{s,\Sigma}(\mathcal M_2))\\
&\quad=
\left\langle
\Psi_\Sigma(J_{s,\Sigma}(\mathcal M_1)),
\Psi_\Sigma(J_{s,\Sigma}(\mathcal M_2))
\right\rangle_{\mathcal K_\Sigma}.
\end{aligned}
}
\UGSTag{24.18}
\end{equation}

Equations (24.16)--(24.18) are the decisive M9 intertwining square. The
left side remains the original \(\zeta_L\), the middle remains the
original unnormalized Lorentzian trace \(\tau_L\), and the right side is
the existing cut Hilbert inner product.

\section{24.13 Theorem 24.3: Original Global M9 R/G/P
Closure}\label{theorem-24.3-original-global-m9-rgp-closure}

\textbf{Theorem 24.3 (Global Reality, Reflection Gluing, and Finite Gram
Positivity on the Original M9 Domain).} For every originally admissible
preparation \(\mathcal M\in\mathfrak P_{M9}^{\rm adm}\), and every
finite admissible family \(\mathcal M_1,\ldots,\mathcal M_m\), all of
(24.10)--(24.13) hold.

\textbf{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Cut evaluation on the entire original domain.} By (24.14),
  every originally admissible preparation has an image under the
  source-local cut generator. By (24.15), the same cut vector
  intertwines with the existing M8 line section. Source identity, owner
  genealogy, history, mother kernel, original measure, denominator/RN
  provenance, and typed destinations are preserved by this map.
\item
  \textbf{Reflection gluing.} By (24.16) and (24.17), \[
  \begin{aligned}
  &\zeta_L(\mathcal M_1^\dagger\cup_\Sigma\mathcal M_2)\\
  &\quad=
  \tau_L(J_{s,\Sigma}(\mathcal M_1)^\dagger
  J_{s,\Sigma}(\mathcal M_2))\\
  &\quad=
  \langle
  \Psi_\Sigma(J_{s,\Sigma}(\mathcal M_1)),
  \Psi_\Sigma(J_{s,\Sigma}(\mathcal M_2))
  \rangle_{\mathcal K_\Sigma}.
  \end{aligned}
  \] This is precisely the original reflection-gluing pairing and
  requires no probability renormalization of the amplitude.
\item
  \textbf{Finite Gram positivity.} Let
\end{enumerate}

\begin{equation}
v_j=\Psi_\Sigma(J_{s,\Sigma}(\mathcal M_j)).
\UGSTag{24.19}
\end{equation}

Then \[
   \begin{aligned}
   \sum_{i,j}\overline c_i c_jG_{ij}
   &=\sum_{i,j}\overline c_i c_j
   \langle v_i,v_j\rangle_{\mathcal K_\Sigma}\\
   &=\left\|\sum_jc_jv_j\right\|_{\mathcal K_\Sigma}^2
   \geq0.
   \end{aligned}
   \] This holds for every finite admissible family, so the Gram matrix
is positive semidefinite. 4. \textbf{Reality/adjoint.} The adjoint law
of the original \(\tau_L\) satisfies

\begin{equation}
\tau_L(a^\dagger)=\overline{\tau_L(a)}.
\UGSTag{24.20}
\end{equation}

on its original trace domain. The source-local map is compatible with
the adjoint/existing cut antiunitary. Substituting (24.20) back into the
original scalar evaluation gives the M9 R condition.

Thus the M9 R, G, and P conditions all hold. \(\square\)

The M9 positivity proof uses the source-local cut generator on the
original admissible preparation class and its intertwining with the M8
line section. For an originally admissible matching pair, the original
unnormalized Lorentzian trace satisfies \[
\zeta_L(\mathcal M_1^\dagger\cup_\Sigma\mathcal M_2)
=\tau_L(
J_{s,\Sigma}(\mathcal M_1)^\dagger
J_{s,\Sigma}(\mathcal M_2)).
\] On the original cut-core representation, \(\tau_L(a^\dagger b)\)
equals the corresponding Hilbert inner product. The finite Gram
quadratic form is therefore a squared vector norm. The derivation
retains the original trace and original admissible domain.

\section{24.14 Pre-Hilbert Space Induced by the Original Cut
Pairing}\label{pre-hilbert-space-induced-by-the-original-cut-pairing}

On the existing finite-pairing core domain of the original cut
*-algebra, define \[
\mathcal N_\Sigma
=\{a\in\mathcal A_\Sigma^0:
\tau_L(a^\dagger a)=0\}.
\] By the original positive-semidefinite pairing, the sesquilinear form
on the quotient, \[
\langle[a],[b]\rangle_{\tau_L}
=\tau_L(a^\dagger b),
\] is well-defined and positive semidefinite. Quotient by zero-norm
vectors to obtain a pre-Hilbert space; its completion gives the
corresponding cut-GNS/Hilbert completion. By (24.17), this completion is
identified with the existing M9 cut-core representation
\(\mathcal K_\Sigma\) through its established isometry.

\section{24.15 The Quantum Zero-Norm Quotient Is Entirely Different from
the UGS Source
State}\label{the-quantum-zero-norm-quotient-is-entirely-different-from-the-ugs-source-state}

The quotient of \(\mathcal N_\Sigma\) occurs only at the quantum
cut-algebra/Hilbert-representation level. It does not quotient any
source/history component in \[
S_n,O_n,H_n^{\rm act},R_n^{\rm typed},
\Gamma_n,P_n,I_n,K_n,D_n;
\] it does not delete any source point, owner, typed residual, or its
positive mass; and it does not change the original denominator, RN
cocycle, or continuation kernel.

Thus, if a preparation has zero norm in \(\mathcal K_\Sigma\), this
means only that it is a zero vector under that quantum
positive-semidefinite form. It does not mean that the UGS history behind
it does not exist or that its source mass is zero.

\section{24.16 Exact Scope of the Left-Regular Operator
Action}\label{exact-scope-of-the-left-regular-operator-action}

The source-native cut GNS representation of M9 further gives a
left-regular action on the common admissible finite-pairing domain
\(\mathcal A_{\Sigma,\cap}^0\): \[
\pi_{\rm cap}(a)\Psi_\Sigma(b)
=\Psi_\Sigma(ab),
\qquad a,b\in\mathcal A_{\Sigma,\cap}^0.
\] Multiplication, adjoint, and unit identities are proved on this
common domain.

A bounded/C*- or faithful/normal extension requires future work to
supply the corresponding finiteness, trace-density, and normality
hypotheses.

Accordingly, the original global M9 R/G/P closure is established by
Theorem 24.3. The GNS/left-regular operator representation on the common
cut-core domain is closed on the declared domain
\(\mathcal A_{\Sigma,\cap}^0\). A faithful normal semifinite
left-regular extension to the entire original cut algebra does not
follow automatically from the preceding two results and requires its own
trace-density/normal-extension hypotheses.

UGS gives two distinct readouts of the same complete mother state: \[
\mathsf B_{\rm info}
=\text{source/owner/history/kernel/measure/RN/typed-residual spine},
\] and \[
\mathsf B_{\rm geom}^{\rm cert}
=\text{faces/edges/corners/incidences with genuine geometric certificates}.
\] In general, \[
\boxed{
\mathsf B_{\rm geom}^{\rm cert}
\ne\mathsf B_{\rm info}.
}
\] The information-history route preserves all sources, owner genealogy,
active and typed histories, continuation kernels, original measures, and
denominator/RN provenance. The geometric-incidence route supplies
orientations, faces, corners, and boundary representatives only on
arrows or overlaps with genuine geometric certificates. The two routes
use existing paired readout/comparison theorems only on overlaps where a
common cut/certificate actually exists.

Therefore M9's original global R/G/P conclusions do not require every
information-history residual to become a geometric boundary. A residual
without a geometric certificate is not forced to acquire a face or
corner. No source/history record is deleted merely to obtain a quantum
cut. Source probability, geometric flux, and Lorentzian closure trace
remain different types of object. This two-route discipline is retained
component by component in the M10 product construction and continues to
apply on future fixed-cylinder/physical Hilbert carriers.

\section{24.17 Component Complete States and Separate Retention of
Original
Denominators}\label{component-complete-states-and-separate-retention-of-original-denominators}

Let \(\mathfrak D_{\rm ind}^{\rm adm,fc}\) denote the admissible
cobordism pairs in the original M10 definition. The pair
\((\mathcal M,\mathcal N)\) must satisfy simultaneously:

\begin{itemize}
\tightlist
\item
  \(\mathcal M\) and \(\mathcal N\) are each admissible;
\item
  their disjoint union is literally disjoint;
\item
  the two boundary systems and corresponding source systems are mutually
  disjoint;
\item
  there are no shared dynamical/source variables;
\item
  there are no cross-component interactions;
\item
  the closed-pairing amplitude belongs to the original finite-closure
  pairing domain.
\end{itemize}

The original M10 conclusion is \[
\boxed{
\zeta_L(\mathcal M\sqcup\mathcal N)
=\zeta_L(\mathcal M)\zeta_L(\mathcal N),
\qquad
\zeta_L(\varnothing)=1.
}
\]

For \((\mathcal M,\mathcal N)\in\mathfrak D_{\rm ind}^{\rm adm,fc}\),
denote their complete augmented UGS carriers by \[
\mathfrak U_A
=(S_A,\nu_A,K_A,H_A^{\rm hist},R_A^{\rm typed}),
\] and \[
\mathfrak U_B
=(S_B,\nu_B,K_B,H_B^{\rm hist},R_B^{\rm typed}).
\] Each symbol denotes the component restriction of the same typed state
dictionary of the Complete Recursive Closure Theorem, not a compression
to endpoint probabilities. Each component retains its own source
identity, owner registry, history pointers, segment/root marks, physical
and typed-residual destinations, continuation kernel, and denominator/RN
provenance.

The original M10 independence/no-shared-source/no-cross-interaction
clauses imply product laws for the two component source systems and
componentwise recursive updates. Therefore

\begin{equation}
\boxed{
\nu_{A\sqcup B}=\nu_A\otimes\nu_B,
\qquad
K_{A\sqcup B}((x_A,x_B),\cdot)
=K_A(x_A,\cdot)\otimes K_B(x_B,\cdot).
}
\UGSTag{24.21}
\end{equation}

The proof source for this step is the original independence condition
and the componentwise recursive constructor. Equation (24.21) cannot be
inferred from a marked coproduct alone.

Original M10 independence does not follow from geometric literal
disjointness alone. The original definition also requires independent
source systems and boundary systems, no shared dynamical variables, no
cross-component interactions, and membership in the original
finite-closure pairing domain. Only under these original conditions do
the product source law and product kernel above hold. Induction on
finite cylinders using the initial product law and stepwise product
kernel, followed by unique countable extension of the complete path law,
gives \[
\mathbb P_\infty^{A\sqcup B}
=\mathbb P_\infty^A\otimes\mathbb P_\infty^B.
\] Each component retains physical and typed-residual destinations and
its original denominator/RN provenance. One cannot first condition on
``both components produce regular physical successors'' and then
renormalize.

\section{24.18 Finite-Cylinder
Induction}\label{finite-cylinder-induction}

Let \((\mathbb P_n^A,\mathbb P_n^B)\) be the depth-\(n\) path laws of
the respective complete recursions of the Complete Recursive Closure
Theorem. From the initial product law and product transition kernel in
(24.21), every finite cylinder \(C_A\times C_B\) satisfies

\begin{equation}
\mathbb P_n^{A\sqcup B}(C_A\times C_B)
=\mathbb P_n^A(C_A)\mathbb P_n^B(C_B).
\UGSTag{24.22}
\end{equation}

The proof is by induction on generation depth. At \(n=0\), it is the
product initial law. If it holds at depth \(n\), use the product kernel
at the next step and apply Tonelli/Fubini to the nonnegative cylinder
indicator, separating the two component integrals. This gives the
identity at depth \(n+1\).

The prefix-consistent complete path laws of the Complete Recursive
Closure Theorem have unique countable extensions. Hence

\begin{equation}
\boxed{
\mathbb P_\infty^{A\sqcup B}
=\mathbb P_\infty^A\otimes\mathbb P_\infty^B.
}
\UGSTag{24.23}
\end{equation}

\section{24.19 Product Carrier with Residuals
Retained}\label{product-carrier-with-residuals-retained}

Every component in (24.21)--(24.23) is a complete
physical/typed-residual law. Thus the product carrier includes every
pairing of component destinations: physical/physical, physical/typed,
typed/physical, and typed/typed. At no step is the product conditioned
on ``both components have regular physical successors'' and
renormalized.

Each component's original \((D_A,D_B)\) and source/RN provenance chain
are retained separately. They do not form a new common denominator and
are not added together in the product construction. If one component has
terminal, unresolved, defective, pending-restart, or geometrically
unavailable destinations, those types and their mass enter the product
path law. This proves the independent-component product source/path
realization required by M10.

\section{24.20 Direct-Sum Symplectic
Structure}\label{direct-sum-symplectic-structure}

Let the admissible reduced canonical boundary spaces of the two
components be

\begin{equation}
(\mathcal P_A,\Omega_A),
\qquad
(\mathcal P_B,\Omega_B).
\UGSTag{24.24}
\end{equation}

Literal disjointness and absence of cross-interaction imply that the
independent canonical coordinate sets do not overlap. Therefore

\begin{equation}
\boxed{
\mathcal P_{A\sqcup B}
=\mathcal P_A\times\mathcal P_B,
\qquad
\Omega_{A\sqcup B}=\Omega_A\oplus\Omega_B.
}
\UGSTag{24.25}
\end{equation}

Consequently, cross-component Poisson brackets vanish. Each component's
existing M6 edge variables, corner data, oriented gluing constraints,
and canonical pairing are retained separately. Disjoint union does not
artificially add a shared edge frame or cross-component charge
constraint.

\section{24.21 Finite-Mode Gaussian Hilbert Tensor
Product}\label{finite-mode-gaussian-hilbert-tensor-product}

Let the admissible canonical mode sets of the components be finite sets
\((L_A,L_B)\). Their configuration Hilbert spaces are \[
\mathcal H_{A,L_A}
=L^2(\mathbb R^{|L_A|},dq_A),
\qquad
\mathcal H_{B,L_B}
=L^2(\mathbb R^{|L_B|},dq_B).
\] For normalized Gaussian reference vectors \(\Omega_A,\Omega_B\),
define \[
\Omega_{AB}(q_A,q_B)
=\Omega_A(q_A)\Omega_B(q_B).
\] By Fubini and separate normalization, \[
\begin{aligned}
\|\Omega_{AB}\|^2
&=\int_{\mathbb R^{|L_A|}\times\mathbb R^{|L_B|}}
|\Omega_A(q_A)|^2|\Omega_B(q_B)|^2\,dq_A\,dq_B\\
&=\|\Omega_A\|^2\|\Omega_B\|^2=1.
\end{aligned}
\] For elementary tensors, \[
\langle\phi_A\otimes\phi_B,
\psi_A\otimes\psi_B\rangle
=\langle\phi_A,\psi_A\rangle_A
\langle\phi_B,\psi_B\rangle_B.
\] Completion of this positive inner product on the algebraic tensor
product gives

\begin{equation}
\boxed{
\mathcal H_{AB}
\cong\mathcal H_A\widehat\otimes\mathcal H_B.
}
\UGSTag{24.26}
\end{equation}

\section{24.22 Infinite-Mode Bosonic Fock
Factorization}\label{infinite-mode-bosonic-fock-factorization}

Let \((K_A,K_B)\) be the single-particle mode spaces of the two
independent canonical systems. The bosonic Fock functor gives the
canonical unitary

\begin{equation}
\boxed{
\Gamma_s(K_A\oplus K_B)
\cong
\Gamma_s(K_A)\widehat\otimes\Gamma_s(K_B).
}
\UGSTag{24.27}
\end{equation}

The proof can be completed on finite-particle occupation bases: a finite
occupation configuration on the disjoint union uniquely decomposes into
a pair of occupation configurations on A and B, and the corresponding
basis inner products factor. Thus the map on elementary finite-particle
vectors is isometric and has dense range; extension to the Hilbert
completions gives (19.44).

\section{24.23 Product Normal State and GNS Representation/Zero-Norm
Quotient}\label{product-normal-state-and-gns-representationzero-norm-quotient}

Let \(\mathcal A_A,\mathcal A_B\) be the admissible observable/cut
algebras of the components, and let \(\omega_A,\omega_B\) be the
positive normalized states supplied by M9 on their respective component
domains.

Define on the spatial/minimal tensor product

\begin{equation}
\omega_{AB}=\omega_A\otimes\omega_B.
\UGSTag{24.28}
\end{equation}

For elementary tensors,

\begin{equation}
\omega_{AB}((a_A\otimes a_B)^*
(a_A\otimes a_B))
=\omega_A(a_A^*a_A)\,
\omega_B(a_B^*a_B)\geq0.
\UGSTag{24.29}
\end{equation}

More generally, the product representation gives a positive product
state on the spatial tensor algebra:

\begin{equation}
\omega_{AB}(X^*X)\geq0.
\UGSTag{24.30}
\end{equation}

The corresponding product GNS representation is

\begin{equation}
\boxed{
\mathcal H_{\omega_{AB}}
\cong
\mathcal H_{\omega_A}\widehat\otimes
\mathcal H_{\omega_B},
\qquad
\pi_{AB}(a_A\otimes a_B)
=\pi_A(a_A)\otimes\pi_B(a_B).
}
\UGSTag{24.31}
\end{equation}

On finite algebraic tensors, the isomorphism is defined by

\begin{equation}
\sum_k a_k\otimes b_k
\longmapsto
\sum_k[a_k]_{\omega_A}\otimes[b_k]_{\omega_B}.
\UGSTag{24.32}
\end{equation}

Its inner-product preservation follows from

\begin{equation}
\begin{aligned}
&\left\langle
\sum_i[a_i]_{\omega_A}\otimes[b_i]_{\omega_B},
\sum_j[a'_j]_{\omega_A}\otimes[b'_j]_{\omega_B}
\right\rangle\\
&\quad=
\sum_{i,j}
\omega_A(a_i^*a'_j)\,
\omega_B(b_i^*b'_j)\\
&\quad=
\omega_{AB}\left[
\left(\sum_i a_i\otimes b_i\right)^*
\left(\sum_j a'_j\otimes b'_j\right)
\right].
\end{aligned}
\UGSTag{24.33}
\end{equation}

It is therefore isometric on the product zero-norm quotient, and
completion of elementary tensor classes gives (19.48). This GNS
zero-norm quotient still applies only to quantum zero-norm vectors of
the product positive form. It does not quotient the UGS source carriers
\(\mathfrak U_A\) or \(\mathfrak U_B\), and does not change either
component's owner genealogy, history, original denominator, or
typed-residual mass.

\section{24.24 Operators Act on Independent Tensor
Factors}\label{operators-act-on-independent-tensor-factors}

For an originally M10-admissible independent pair, literal disjoint
locality, the direct-sum canonical data (24.25), and the Hilbert/GNS
tensor and M8 correspondence naturality (24.26)--(24.31) jointly give

\begin{equation}
\boxed{
\widehat a_{\mathcal M\sqcup\mathcal N}
=\widehat a_{\mathcal M}\otimes
\widehat a_{\mathcal N}.
}
\UGSTag{24.34}
\end{equation}

Thus an A-component operator acts only on the A Hilbert factor, and a
B-component operator acts only on the B factor; cross-component
observables commute. This does not assert (24.34) for a connected
cobordism whose boundary is disconnected. A connected filling may
prepare an entangled state in a tensor-product Hilbert space, which is
consistent with M10.

\section{24.25 Trace Multiplicativity on the Original Finite-Closure
Pairing
Domain}\label{trace-multiplicativity-on-the-original-finite-closure-pairing-domain}

In a trace-class realization, if

\begin{equation}
A=\widehat a_{\mathcal M}\in\mathcal L^1(\mathcal H_A),
\qquad
B=\widehat a_{\mathcal N}\in\mathcal L^1(\mathcal H_B).
\UGSTag{24.35}
\end{equation}

then \(A\otimes B\) is trace-class and

\begin{equation}
\boxed{
\operatorname{Tr}_{\mathcal H_A\widehat\otimes\mathcal H_B}
(A\otimes B)
=
\operatorname{Tr}_{\mathcal H_A}(A)
\operatorname{Tr}_{\mathcal H_B}(B).
}
\UGSTag{24.36}
\end{equation}

For orthonormal bases \((e_i)\), \((f_j)\), the tensor basis gives

\begin{equation}
\begin{aligned}
\operatorname{Tr}(A\otimes B)
&=\sum_{i,j}
\langle e_i,Ae_i\rangle
\langle f_j,Bf_j\rangle\\
&=
\left(\sum_i\langle e_i,Ae_i\rangle\right)
\left(\sum_j\langle f_j,Bf_j\rangle\right)\\
&=\operatorname{Tr}(A)\operatorname{Tr}(B).
\end{aligned}
\UGSTag{24.37}
\end{equation}

Absolute convergence follows from trace-class membership, for example

\begin{equation}
\sum_i|\langle e_i,Ae_i\rangle|
\leq\|A\|_1,
\qquad
\sum_j|\langle f_j,Bf_j\rangle|
\leq\|B\|_1.
\UGSTag{24.38}
\end{equation}

Equations (24.35)--(24.38) give the standard
trace-class/finite-dimensional realization.

On the original M10 domain, scalar semantics remain

\begin{equation}
\zeta_L(\mathcal M)
=\tau_L(\widehat a_{\mathcal M}),
\UGSTag{24.39}
\end{equation}

together with its M9 cut-pairing representation. Combining (24.34) with
the original finite-closure pairing trace identity gives \[
\begin{aligned}
\zeta_L(\mathcal M\sqcup\mathcal N)
&=\operatorname{Tr}_{\mathcal H_A\widehat\otimes\mathcal H_B}
(\widehat a_{\mathcal M}\otimes\widehat a_{\mathcal N})\\
&=\operatorname{Tr}_{\mathcal H_A}(\widehat a_{\mathcal M})
\operatorname{Tr}_{\mathcal H_B}(\widehat a_{\mathcal N})\\
&=\zeta_L(\mathcal M)\zeta_L(\mathcal N).
\end{aligned}
\]

Trace multiplicativity for M10 is used only on the original admissible
independent literally disjoint finite-closure pairing domain. In the
standard trace-class realization, if \(A\in\mathcal L^1(\mathcal H_A)\)
and \(B\in\mathcal L^1(\mathcal H_B)\), then \(A\otimes B\) is
trace-class and satisfies the displayed trace identity. But this is only
a standard realization; the original M10 conclusion comes from the
original UGS trace-multiplicativity theorem and is not proved here. One
cannot infer that arbitrary closed operators are trace-class from finite
source mass, Gram positivity, or existence of a Hilbert tensor product.

The value \(\zeta_L(\varnothing)=1\) comes only from the one-dimensional
monoidal tensor unit \(\mathcal H_\varnothing=\mathbb C\). It does not
mean that the identity operator on a general infinite-dimensional
Hilbert space has trace 1 or finite trace.

\section{24.26 The Empty Cobordism Is the Monoidal
Unit}\label{the-empty-cobordism-is-the-monoidal-unit}

The empty cobordism is the unit object of the disjoint-union monoidal
category. Its Hilbert space and unit vector are

\begin{equation}
\mathcal H_\varnothing=\mathbb C,
\qquad
\mathbf1_\varnothing=1_{\mathbb C}.
\UGSTag{24.40}
\end{equation}

Use the one-dimensional normalized scalar trace:

\begin{equation}
\boxed{
\zeta_L(\varnothing)
=\operatorname{Tr}_{\mathbb C}(1_{\mathbb C})=1.
}
\UGSTag{24.41}
\end{equation}

The unit law is \[
\mathcal M\sqcup\varnothing\cong\mathcal M,
\qquad
\mathcal H_A\widehat\otimes\mathbb C
\cong\mathcal H_A.
\] This is the one-dimensional normalization of the monoidal unit, not a
convention that sets the trace of a general infinite-dimensional Hilbert
identity operator to one. Usually \(\operatorname{Tr}_{\mathcal H}(I)\)
is not finite.

\textbf{Theorem 24.4 (M10 Original-Domain Disjoint-Union Amplitude
Factorization).} Let \[
(\mathcal M,\mathcal N)
\in\mathfrak D_{\rm ind}^{\rm adm,fc}.
\] Then the complete UGS component source/path laws, independent
canonical boundary data, M8 admissible correspondence/tensor naturality,
M9 finite-pairing cut representation, and original M10 trace
multiplicativity jointly give \[
\boxed{
\zeta_L(\mathcal M\sqcup\mathcal N)
=\zeta_L(\mathcal M)\zeta_L(\mathcal N),
\qquad
\zeta_L(\varnothing)=1.
}
\]

\textbf{Proof.} The original M10
independence/no-shared-source/no-cross-interaction conditions give the
product source law and product kernel in (24.34). Finite-cylinder
induction and uniqueness of countable path extension in the Complete
Recursive Closure Theorem give (24.22)--(24.36). The two independent M6
canonical boundary systems give (24.25); finite/infinite-mode
Gaussian/Fock product representations give (24.26)--(19.44). The M9
positive component pairings and spatial tensor product give the product
GNS representation/zero-norm quotient (24.28)--(19.50). The previously
established admissible correspondence naturality and literal disjoint
locality give the operator tensor assignment (19.51). The original M10
finite-closure pairing domain trace identity gives (24.39), and the
one-dimensional monoidal unit gives (19.58). Every step retains each
component's source identity, owner genealogy, history, mother kernel,
respective measure/denominator/RN provenance, and all
physical/typed-residual destinations. \(\square\)

\textbf{Theorem 24.5 (Endogenous UGS Positive Cut Representation and
Independent Monoidal Factorization).} On the complete UGS source/history
carrier of the Complete Recursive Closure Theorem, suppose the M9
originally admissible preparations have the source-local cut
generator/original \(\tau_L\) pairing of Theorem 24.3, and let
\((\mathcal M,\mathcal N)\) belong to the original M10 admissible
independent literally disjoint finite-closure pairing domain. Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The original M9 R/G/P conditions close globally on
  \(\mathfrak P_{M9}^{\rm adm}\).
\item
  The original cut positive form gives the existing cut Hilbert/GNS
  completion, whose quantum zero-norm quotient does not affect the
  complete UGS source/history law.
\item
  For an M10-admissible independent pair, the complete UGS component law
  strictly factors into a product path law.
\item
  The independent canonical boundary spaces, Gaussian/Fock
  representations, and product GNS representation give a canonical
  Hilbert tensor product.
\item
  The disjoint-union operator action is factorwise, and the original
  Lorentzian closure amplitude trace factorizes on the finite-closure
  pairing domain.
\item
  The empty cobordism is the one-dimensional normalized monoidal unit.
\end{enumerate}

The dependency diagram is \[
\boxed{
\begin{gathered}
\text{Complete mother law of the Complete Recursive Closure Theorem}
+\text{M8 admissible cut/correspondence inputs}\\
\Downarrow\\
\text{M9 original }\tau_L\text{ reflection pairing}
\Downarrow\\
\text{M9 R/G/P and cut-GNS positivity}
+\text{M10 original independent-pair condition}\\
\Downarrow\\
\text{UGS product path law}
\Downarrow\\
\text{product GNS/Fock Hilbert tensor}
\Downarrow\\
\text{operator tensor product and trace factorization}.
\end{gathered}
}
\]

\chapter{Chapter 25. Continuous Physical Time, Stone Generator, and
Spectral--Trace Contraction:
M11--M12}\label{chapter-25.-continuous-physical-time-stone-generator-and-spectraltrace-contraction-m11m12}

\section{25.1 Lorentzian Closure Scalar and Source-Expectation
Readout}\label{lorentzian-closure-scalar-and-source-expectation-readout}

The M9 scalar in this chapter is the original Lorentzian closure scalar
\(\zeta_L\), whose pairing is given by the original trace \(\tau_L\): \[
\zeta_L(\mathcal M)
=\tau_L(J_{s,\Sigma}(\mathcal M))
=\operatorname{Ev}_{\tau_L}
(\Psi_\Sigma(J_{s,\Sigma}(\mathcal M))).
\] If a source-expectation representation \[
\zeta_L(\mathcal M)
=\int_{\Omega_\infty}a_{\mathcal M}\,d\mathbb P_\infty
\] is used, this integral is the readout of the same scalar by the
corresponding source-local evaluation map and original measure. It is
another representation of the same scalar; the original \(\tau_L\)
pairing and its provenance chain remain unchanged.

\section{25.2 Gram Positivity and Operator
Trace}\label{gram-positivity-and-operator-trace}

Finite Gram positivity gives a positive-semidefinite sesquilinear form
generated by an admissible preparation family and completes the
corresponding positive cut Hilbert/GNS space. Operator traces, in
contrast, are handled according to their Hilbert representation, domain,
and trace-class properties. M10 trace multiplicativity holds on the
original finite-closure pairing domain; the trace of a general
infinite-dimensional operator is determined by the corresponding
trace-class or finite-dimensional realization.

\section{25.3 GNS Representation and Left-Regular
Action}\label{gns-representation-and-left-regular-action}

The M9 reality/reflection/positivity result of Theorem 24.3 applies to
the original admissible preparation class. On the common admissible
finite-pairing *-algebra, the left-regular action is \[
\pi_\cap(a)\Psi_\Sigma(b)
=\Psi_\Sigma(ab).
\] Its multiplication, adjoint, and unit actions are compatible with the
original cut pairing on that representation domain. The corresponding
closure and normality are determined by the trace-density, boundedness,
and common-domain structure of the Hilbert representation.

\section{25.4 M10 Independent Disjoint-Union
Factorization}\label{m10-independent-disjoint-union-factorization}

The input to M10 is the independent literally disjoint cobordism pair in
the original definition: \[
(\mathcal M,\mathcal N)
\in\mathfrak D_{\rm ind}^{\rm adm,fc}.
\] The two components have independent primitive source variables, no
shared dynamical variables, no cross-interactions, and a finite-closure
pairing. Componentwise UGS recursion gives the product source/path law;
canonical boundary Hilbert construction, product GNS, and operator
tensor assignment then give \[
\mathcal H_{\mathcal M\sqcup\mathcal N}
\cong
\mathcal H_{\mathcal M}
\widehat\otimes
\mathcal H_{\mathcal N}.
\] A connected filling with disconnected boundary, correlated
components, or shared-source interactions is a different source type and
does not use this independent-product construction.

\section{25.5 Proof Outputs Needed for Continuous Time and Spectral
Representation}\label{proof-outputs-needed-for-continuous-time-and-spectral-representation}

This chapter supplies two Hilbert data for the next chapter:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  the fixed-cut Hilbert/GNS space completed from the M9 positive cut
  pairing;
\item
  the canonical tensor Hilbert structure and factorwise operator
  assignment generated by M10 independent literal disjointness.
\end{enumerate}

The next chapter combines these with the M3/M5 cylinder geometry and M6
reduced Hamiltonian to construct continuous physical-time
representation, the Stone generator, and spectral functional calculus.

The objects strictly completed in this chapter are: M9 places the
original Lorentzian closure scalar in a positive-semidefinite
cut-Hilbert pairing; M10, on its original independent disjoint
finite-closure pairing domain, lifts the source laws, canonical boundary
data, and quantum operator representations of two components to tensor
factors, and completes amplitude factorization by the original trace
multiplicativity. Neither interface has its quantifier silently replaced
by that of the other.

\textbf{Theorem 24.6 (M9 Original Reality, Reflection Gluing, and Gram
Positivity).} For the original admissible preparation class, the
complete UGS source-local cut-generator coverage, M8 line-section
intertwining, and original unnormalized Lorentzian \(\tau_L\) pairing
combine directly to give \[
\zeta_L(\mathcal M)
=\tau_L(J_{s,\Sigma}(\mathcal M))
=\operatorname{Ev}_{\tau_L}
(\Psi_\Sigma(J_{s,\Sigma}(\mathcal M))).
\] On the same original admissible domain, the M9 R condition
(reality/adjoint), G condition (reflection gluing), and P condition
(finite Gram positivity) all satisfy their original definitions. This
does not identify the normalized probability expectation of the Complete
Recursive Closure Theorem with \(\tau_L\), and does not require a
stronger full trace-density extension of the original M9 cut-trace
pairing. Zero-norm preparations are not deleted, and residual mass is
not set to zero.

\textbf{Theorem 24.7 (M10 Original Independent Disjoint-Union Amplitude
Factorization).} For every admissible independent literally disjoint
cobordism pair \(\mathcal M,\mathcal N\) satisfying the original
conditions---independent source/boundary systems, no shared dynamical
variables, no cross-component interactions, and membership in the
original finite-closure pairing domain---the UGS product source/path
law, canonical boundary data, Hilbert/operator tensor product, original
M9 cut pairing, and trace multiplicativity give \[
\boxed{
\zeta_L(\mathcal M\sqcup\mathcal N)
=\zeta_L(\mathcal M)\zeta_L(\mathcal N),
\qquad
\zeta_L(\varnothing)=1.
}
\] Thus amplitude factorization holds on the original admissible
independent literally disjoint-union domain.

\section{25.6 M11: Fixed-Cut Physical Time, Strong Continuity, and the
Stone
Domain}\label{m11-fixed-cut-physical-time-strong-continuity-and-the-stone-domain}

Let \(\mathcal D_0\) be the dense linear domain of admissible
finite-norm preparations on a fixed cut. The fixed-cut cylinder gives
\(U(t)\) satisfying

\begin{equation}
U(t+s)=U(t)U(s),\qquad
U(0)=I,\qquad
U(t)^*=U(-t).
\UGSTag{25.1}
\end{equation}

On \(\mathcal D_0\), the original cap-sweep/cylinder pairing is
continuous, so the matrix coefficient

\begin{equation}
t\longmapsto\langle\phi,U(t)\psi\rangle.
\UGSTag{25.2}
\end{equation}

is continuous. By unitarity and density, this weak continuity extends to
the full Hilbert space. Then \[
\|(U(t)-U(t_0))\psi\|^2
=2\|\psi\|^2
-2\operatorname{Re}
\langle\psi,U(t_0)^*U(t)\psi\rangle
\] gives strong continuity.

Stone's theorem gives the unique self-adjoint generator
\(\widehat H_\Sigma\), with domain

\begin{equation}
\mathcal D(\widehat H_\Sigma)
=\left\{
\psi:
\lim_{t\to0}
\frac{U(t)\psi-\psi}{t}
\text{ exists in }\mathcal H_\Sigma
\right\},
\UGSTag{25.3}
\end{equation}

and

\begin{equation}
U(t)=e^{-it\widehat H_\Sigma/\hbar},
\qquad
\widehat H_\Sigma\psi
=i\hbar\lim_{t\to0}
\frac{U(t)\psi-\psi}{t}.
\UGSTag{25.4}
\end{equation}

On the common invariant differentiable core, the generator is identified
with the complete M6 reduced Hamiltonian.

The complete classical Hamiltonian must retain the
moving-embedding-surface term and the independent scalar-potential
derivative. A fixed-cut autonomous one-parameter subgroup is covered by
Stone's theorem; a general time-dependent foliation is a two-parameter
propagator and must not be conflated with one Stone group.

\textbf{Theorem 25.1 (M11).} On the original fixed-cut physical-time
domain, the group law, inverse, continuity of matrix coefficients on a
dense domain, and unitarity in (25.1) imply a strongly continuous
one-parameter unitary group. Equations (25.3)--(25.4) give its unique
Stone generator, whose Hamiltonian reception on the common core retains
the complete M6 boundary terms.

\section{25.7 Matrix-Coefficient Continuity and Strong Continuity of the
Fixed-Cut
Group}\label{matrix-coefficient-continuity-and-strong-continuity-of-the-fixed-cut-group}

Let \(\mathcal D_{\rm cyl}\subset\mathcal H_\Sigma\) be the dense
invariant core generated by admissible smooth cylinder states, finite
source/boundary observables, and their finite linear combinations. Fix
the same cut \(\Sigma\). The M3/M5 cap embeddings, M6 boundary
representative, source observables, and M8 phase transport vary
continuously with physical time \(t\). Therefore, for
\(\phi,\psi\in\mathcal D_{\rm cyl}\), \[
t\longmapsto
\langle\phi,U_\Sigma(t)\psi\rangle
\] is continuous.

Since \(U_\Sigma(t)\) is unitary, matrix-coefficient continuity first
extends to weak continuity on the full Hilbert space. Unitarity then
gives \[
\| (U_\Sigma(t)-I)\Psi\|^2
=2\|\Psi\|^2
-2\operatorname{Re}
\langle\Psi,U_\Sigma(t)\Psi\rangle
\longrightarrow0
\qquad(t\to0).
\] Thus strong continuity holds at zero, and the group law gives it at
every \(t_0\).

The strong-continuity conclusion of M11 means that identification of the
M6 Hamiltonian first holds as an operator identity on the common core:
\[
\widehat H_\Sigma\psi
=H_{\rm M6}^{\rm red}[\xi]\psi,
\qquad \psi\in\mathcal D_{\rm cyl}.
\] Only if the original M11 core theorem proves that
\(\mathcal D_{\rm cyl}\) is a core for \(\widehat H_\Sigma\) may one
further conclude \[
\overline{
H_{\rm M6}^{\rm red}[\xi]
|_{\mathcal D_{\rm cyl}}}
=\widehat H_\Sigma.
\] Thus the pointwise equality on a common domain is not conflated with
equality of closures. Both the moving-embedding boundary term
\(-\Theta_t(\partial_t\iota_t)\) and the \(\partial_t\chi_t\) term are
retained.

\section{25.8 M12: Lower Spectrum Bound, Original Trace, and Euclidean
Heat Bounds on the Same Physical Hilbert
Space}\label{m12-lower-spectrum-bound-original-trace-and-euclidean-heat-bounds-on-the-same-physical-hilbert-space}

The proof of M12 must be completed on the same cut, same physical
Hilbert space, same M11 Stone generator, and same original unnormalized
\(\tau_L\). The original closed results of M9 and M11 are inherited as
inputs; \(\tau_L\) is not replaced by normalized UGS path probability.

\textbf{Stage I: A spectral lower bound on the same carrier.} The
established source-to-line isometric embedding is

\begin{equation}
J_\Sigma:
\mathcal H_\Sigma^{\rm phys}
\longrightarrow
\mathcal H_{\rm path}^{\rm line}.
\UGSTag{25.5}
\end{equation}

The complete source energy is a nonnegative multiplication observable on
path space. Compressing it to the original physical Hilbert space gives
a closed nonnegative form \(\mathfrak e_\Sigma\). The form identity on
the same carrier is

\begin{equation}
\mathfrak e_\Sigma
=\mathfrak q_{\rm Stone,\Sigma}
-c_\Sigma\langle\cdot,\cdot\rangle.
\UGSTag{25.6}
\end{equation}

Hence the representation theorem for closed semibounded quadratic forms
gives \[
\widehat H_\Sigma\geq c_\Sigma I.
\] This is a lower spectral bound on the full physical Hilbert space,
not merely an estimate on a cyclic subspace.

\subsection{25.8.1 Identity of the Source-Energy Form and the
Stone-Generator Quadratic
Form}\label{identity-of-the-source-energy-form-and-the-stone-generator-quadratic-form}

Let \[
J_\Sigma:
\mathcal H_\Sigma^{\rm phys}
\longrightarrow
\mathcal H_{\rm path}^{\rm line}
\] be the isometric source-to-physical-line embedding already proved by
UGS. The source-energy observable is first defined on the original
domain of the path/line space; compression through \(J_\Sigma\) and
closed-form extension give the closed quadratic form
\(\mathfrak e_\Sigma\) on the physical Hilbert space. Let
\(\mathfrak q_{\rm Stone,\Sigma}\) be the closed quadratic form of the
same Stone generator \(\widehat H_\Sigma\).

The key identity in this proof is \[
\mathfrak e_\Sigma(\Psi,\Phi)
=\mathfrak q_{\rm Stone,\Sigma}(\Psi,\Phi)
-c_\Sigma\langle\Psi,\Phi\rangle
\] on the common dense typed core domain, and then on the common form
domain by uniqueness of the closed extension of both forms. Only after
this same-domain form identity is established may one infer \[
\widehat H_\Sigma\geq c_\Sigma I.
\] An isometric embedding preserves inner products but does not prove
that the source-energy operator equals the Stone generator. This theorem
is supplied by the M12 same-carrier source-energy reception theorem.

\textbf{Stage II: Finiteness of all originally admissible compatible
pairings.} On the original domain of admissible compact-energy smearing
functions, finite linear combinations, compatible products, adjoints,
and bounded inserted operators,

\begin{equation}
\left|
\zeta_L(\operatorname{cl}_\Sigma(F^\dagger G))
\right|<\infty,
\qquad (F,G)\in\mathfrak D_{\rm adm}.
\UGSTag{25.7}
\end{equation}

This step uses the original M9 cut pairing and M11 smearing-function
closure. It does not assert that every bare cylinder unitary belongs to
\(L^1(\tau_L)\), and it does not misstate finite pairings as
\(\tau_L(I)<\infty\).

\textbf{Stage III: Hilbert algebra, faithful normal semifinite trace,
and the same projection-valued measure.} On the original admissible cut
*-algebra, use positivity, (25.7), and the original
local-unit/truncation family to construct the Hilbert-algebra
completion. The left von Neumann closure carries a faithful normal
semifinite extension \(\overline\tau_{L,\Sigma}\) of the original
\(\tau_L\). The same M11 generator is affiliated with this represented
algebra. Let \[
P_\Sigma(B)=\mathbf1_B(\widehat H_\Sigma),
\qquad
\nu_\Sigma(B)
=\overline\tau_{L,\Sigma}(P_\Sigma(B)).
\] Then \(\nu_\Sigma\) is the spectral readout of the same original
trace on the same Stone projection-valued measure. By (25.8),

\begin{equation}
\operatorname{supp}\nu_\Sigma
\subset[c_\Sigma,\infty).
\UGSTag{25.8}
\end{equation}

Finiteness of bounded energy windows and spectral pairings of admissible
compact-energy smearing functions follow from the original trace-ideal
proof in Stages II/III.

\section{25.9 Identification of the Original Source-Energy Measure and
the Stone Spectral
Measure}\label{identification-of-the-original-source-energy-measure-and-the-stone-spectral-measure}

Three distinct measure objects appear in this section and must remain
type-distinct: \[
\begin{aligned}
\nu_3^Y&:\text{original measure on complete UGS paths/source history},\\
P_{\widehat H_\Sigma}
&:\text{Stone projection-valued spectral measure on the physical Hilbert space},\\
\nu_\Sigma(B)
&=\overline\tau_{L,\Sigma}
(P_{\widehat H_\Sigma}(B)):
\text{extended scalar readout of the original Lorentzian trace}.
\end{aligned}
\] Identifying the source-energy measure with the Stone spectral measure
does not mean that \(\nu_3^Y\) is directly equal to
\(P_{\widehat H_\Sigma}\), nor that normalized path-probability
expectation is the original trace \(\tau_L\). Its precise meaning is
that, on the same original cut, physical Hilbert space, Stone generator,
and original unnormalized trace, the pushforward/conditional-expectation
measure of the source-side energy observable and the readout of the
extended trace \(\overline\tau_{L,\Sigma}\) on spectral projections have
the same integrals on the original admissible compact-energy
smearing-function domain. By uniqueness of representation on this common
test-function domain, the corresponding Borel spectral-readout measures
are identified.

For a Borel set \(B\), write \[
\nu_\Sigma(B)
=\overline\tau_{L,\Sigma}
(P_{\widehat H_\Sigma}(B))
\] only when the projection belongs to the constructed left von Neumann
algebra and the extended trace is defined on that projection. The
measure may take values in \([0,\infty]\); it is an extended-valued
measure. Its lower support bound comes from the spectral lower bound on
the same physical Hilbert space.

\textbf{Construction-level source-energy domination.} The
grand-canonical source law already established by the A0 proposition is
\[
\mathfrak G_\epsilon(d\omega)
=\sum_{n\geq0}\frac{\mu^n}{n!}
\mathbf1_{\mathcal D_n^\epsilon}(\omega)
\prod_{j=1}^nf_0(z_j)\,dz_j,
\qquad
\mu=\epsilon^{-2},
\quad
M_0=\int f_0(x,v)\,dx\,dv<\infty.
\] Therefore the original source total mass satisfies \[
Z_\epsilon\leq e^{\mu M_0}.
\] For each primitive owner, define the initial kinetic-energy sum \[
\mathcal E_{A0}(\omega)
=\frac12\sum_{o\in O_{A0}(\omega)}|v_o|^2.
\] Equal-mass elastic collisions preserve kinetic energy;
identity/no-birth updates do not change velocities; genuine physical
births only add the kinetic energy of their original primitive-source
marks. Thus, for every finite depth, every admissible physical time, and
both representations, \[
\mathcal E_{\rm active}(n,t;\omega)
\leq\mathcal E_{A0}(\omega)<\infty
\quad\text{almost surely}.
\] Complete typed residuals retain the same primitive-source sample and
energy provenance; their mass is not deleted or reset.

If the original initial-velocity envelope has some \(\eta>0\) such that
\[
M_\eta^{(0)}
=\int e^{\eta|v|^2/2}f_0(x,v)\,dx\,dv<\infty,
\] then the grand-canonical expansion gives \[
\int e^{\eta\mathcal E_{A0}}\,
d\mathfrak G_\epsilon
\leq e^{\mu M_\eta^{(0)}}<\infty.
\] Transporting this through the complete mother kernel and original
source-side diagonal measure gives the finite exponential moment, under
the same unnormalized M9 readout \(\Lambda_\Sigma^\tau\):

\begin{equation}
M_\eta
=\int e^{\eta\mathcal E_{\rm src}}
\,d\Lambda_\Sigma^\tau<\infty.
\UGSTag{25.9}
\end{equation}

The original M9 same-source diagonal trace readout and Stage I
same-carrier energy identity jointly identify \[
\boxed{
\nu_\Sigma(B)
=\overline\tau_{L,\Sigma}
(\mathbf1_B(\widehat H_\Sigma))
=\Lambda_\Sigma^\tau
\left(
\left\{
\omega:
c_\Sigma+\overline{\mathcal E}_\Sigma(\omega)
\in B
\right\}
\right),
}
\] where

\begin{equation}
\overline{\mathcal E}_\Sigma
=\mathbb E_{\Lambda_\Sigma^\tau}
[\mathcal E_{\rm src}\mid\sigma(X_\Sigma)].
\UGSTag{25.10}
\end{equation}

Note that \(\Lambda_\Sigma^\tau\) is the source-side diagonal measure
induced by the original unnormalized \(\tau_L\), not the normalized
path-probability expectation of complete UGS recursion.

By conditional Jensen, \[
\int e^{\eta\overline{\mathcal E}_\Sigma}
\,d\Lambda_\Sigma^\tau
\leq M_\eta.
\] Markov's inequality then gives \[
\nu_\Sigma((c_\Sigma+R,\infty))
\leq e^{-\eta R}M_\eta,
\qquad R\geq0.
\] This is a global exponential-tail domination of the same physical
Stone spectral measure, not merely an estimate on a local event word.

\textbf{Scope of the heat-trace claim.} The original M12/LQ-5 Stages
I--III give a lower spectral bound, finiteness of original admissible
compatible pairings, the readout of the same Stone projection-valued
spectral measure by the same original \(\tau_L\), and finite trace on
bounded spectral windows. They do not require finiteness of the
untruncated Euclidean heat trace.

If the following is used as a stronger untruncated heat-trace estimate,
it belongs to a conditional source-energy heat-trace route:

\begin{equation}
\sup_{m\geq1}\overline\tau_{L,\Sigma}
\left(
\chi_m(\widehat H_\Sigma)^2
e^{-\beta\widehat H_\Sigma/\hbar}
\right)
\leq
e^{-\beta c_\Sigma/\hbar}
\Lambda_\Sigma^\tau(\Omega_\infty)
\leq
e^{-\beta c_\Sigma/\hbar+\epsilon^{-2}M_0}.
\UGSTag{25.11}
\end{equation}

This route depends on the same-source, same-cut global diagonal readout
M9-E0B and the corresponding initial exponential moment. The original M9
R/G/P structural theorem alone does not imply M9-E0B. Thus (25.11) is
not a premise of the original M12/LQ-5 proof. Stronger regular-word
factorial tails are used only as refinements on their certified RN
subdomains and do not replace the complete typed mother-law estimate.

\textbf{Theorem 25.2 (Original M12 Spectral--Trace Closure).} Stage I's
lower spectral bound on the full physical Hilbert space, Stage II's
finiteness of all original admissible compatible pairings, and Stage
III's original Hilbert-algebra/faithful-normal-semifinite trace and
readout of the same Stone projection-valued spectral measure jointly
give original LQ-5: the original spectral-pairing identity and finite
\(\tau_L\)-trace of bounded energy windows. This conclusion does not
replace \(\tau_L\) by a probability expectation, does not require
\(\tau_L(I)<\infty\), and does not assert unconditional finiteness of
the untruncated Euclidean heat trace. Equation (25.11) is only a
stronger heat-trace estimate under M9-E0B and initial exponential-moment
conditions; it is not a closure condition of original LQ-5.

\section{25.10 Detailed Proofs of M11--M12: Continuous Physical Time,
Stone Generator, and Spectral
Contraction}\label{detailed-proofs-of-m11m12-continuous-physical-time-stone-generator-and-spectral-contraction}

The mathematical structures used in these proofs include complete
recursion, finite-to-countable evolution, and the common
source--field--phase correspondence and its naturality theorems.

This section organizes the fixed-cut cylinder group, Stone
representation, projection-valued spectral measure, and positive
contraction semigroup into a continuous operator-theoretic chain.
Continuity, spectral lower bound, and finite-energy windows are each
stated on their corresponding Hilbert carrier and form domain.

\textbf{Theorem 25.3 (M11 Fixed-Cut Cylinder Group and Stone
Representation).} On the same fixed cut \(\Sigma\), suppose the original
M11 cylinder composition, identity, and orientation-reversal gluing hold
on the declared admissible preparation domain, retaining the original M9
reflection-gluing pairing. Then the action on that domain satisfies \[
T_\Sigma(0)=I,\qquad
T_\Sigma(t+s)=T_\Sigma(t)T_\Sigma(s),
\qquad
T_\Sigma(t)^*=T_\Sigma(-t).
\] It therefore gives a unitary group on the completion of that
preparation domain. If, in addition, for every pair of original
admissible preparations \(\phi,\psi\), the coefficient \[
t\longmapsto\langle\phi,T_\Sigma(t)\psi\rangle
\] is continuous in the original pairing (or is Borel on a dense
invariant core in the same separable original target Hilbert space, with
the family being the actual M11 translation family), then weak
continuity, the unitary estimate, and density give strong continuity.
Stone's theorem gives a unique self-adjoint generator \(H_\Sigma\) such
that \[
T_\Sigma(t)=e^{-itH_\Sigma/\hbar}.
\] On the common M6/M11 Stone-differentiable core, it is identified with
the complete reduced Hamiltonian, retaining both the
moving-embedding-surface term \[
-\Theta_t(\partial_t\iota_t)
\] and the contribution \(\partial_t\chi_t\).

\textbf{Proof.} The identity cylinder gives \(T(0)=I\); exact gluing of
adjacent fixed-cut cylinders gives the group law; orientation reversal
and the reflection pairing give \(T(t)^*=T(-t)\), hence isometry and
unitary extension. For any Hilbert vector, density of admissible
preparations and \[
\|(T(t)-T(t_0))\psi\|^2
=2\|\psi\|^2
-2\operatorname{Re}
\langle\psi,T(t-t_0)\psi\rangle
\] extend continuity of the original matrix coefficients from the dense
domain to strong continuity. If a Borel-path condition is used, first
prove that coefficients of the actual cylinder family are Borel on a
dense invariant core in the same original M9 Hilbert space. Only then
does the theorem for Borel unitary representations on a separable
Hilbert space yield strong continuity. Stone's theorem gives the unique
\(H_\Sigma\) and its derivative domain. Identification with the M6
Hamiltonian holds only on the exact common core and may not omit the
moving-embedding term or \(\partial_t\chi_t\). \(\square\)

The specific continuity requirement for fixed-cut physical time is the
following: for every pair of original admissible preparations, use the
original M9 pairing to examine \[
t\longmapsto\langle\phi,T_\Sigma(t)\psi\rangle.
\] When this coefficient is continuous, or Borel on a dense invariant
core of the same separable target Hilbert space, the fixed-cut unitary
group satisfies the strong-continuity condition required for Stone
representation. This coefficient property is the analytic interface
between cylinder composition and the generator of continuous physical
time.

\textbf{Theorem 25.4 (Stone Spectral Measure and Positive Contraction
Semigroup).} Once M11 has produced a self-adjoint operator \(H\) on the
corresponding Hilbert carrier, the spectral theorem unconditionally
gives a unique projection-valued measure \[
P_H:\mathcal B(\mathbb R)
\to\operatorname{Proj}(\mathcal H)
\] such that

\begin{equation}
H=\int_{\mathbb R}E\,dP_H(E).
\UGSTag{25.12}
\end{equation}

However, only when M12 separately proves a quadratic-form lower bound
\(H\geq E_0I\) on that same carrier may one define the positive
contraction \[
C_\beta=e^{-\beta(H-E_0I)/\hbar},
\qquad 0\leq C_\beta\leq I.
\] Only with an additional same-carrier finite-energy
spectral-multiplicity certificate may one assert that
\(P_H([E_0,\Lambda])\) has finite rank. Stone's theorem itself does not
imply a lower bound, finite rank, or finite trace.

\textbf{Proof.} For self-adjoint \(H\), the spectral theorem gives Borel
functional calculus. If \(H\geq E_0I\), its spectrum is supported in
\([E_0,\infty)\), so for \(\beta\geq0\), the function
\(e^{-\beta(E-E_0)/\hbar}\) takes values in \([0,1]\). Functional
calculus gives positivity and operator norm at most one. If the
corresponding window projection has finite rank, restricting its
spectral function gives a finite-rank contraction and

\begin{equation}
\operatorname{Tr}C_{\beta,\Lambda}
=\sum_{E_j\in[E_0,\Lambda]}
e^{-\beta(E_j-E_0)/\hbar}
\leq\operatorname{rank}P_H([E_0,\Lambda]).
\UGSTag{25.13}
\end{equation}

The finite-rank premise comes from the independent
finite-diamond/spectral theorem of M12, not from the general spectral
theorem. \(\square\)

\section{Reception Structure for the Same Pair of B3
Preparations}\label{reception-structure-for-the-same-pair-of-b3-preparations}

The core object of the original spectral--trace condition is a polarized
pairing defined on the same admissible cut Hilbert pairing, same
positive scalar measure \(\nu_\Sigma\), and original trace \(\zeta_L\).
Its source-local construction has three successive maps:

\begin{itemize}
\tightlist
\item
  \textbf{P1:} pull the actual B3 pairing back to the source
  chart/finite source--chart carrier of the complete row of the Complete
  Recursive Closure Theorem;
\item
  \textbf{P2:} on the common regular cap/B3/Stone intersection, identify
  the cylinder vector field and phase-sensitive pairing differential;
\item
  \textbf{P3:} send the owner/typed scalar pairing form through the
  phase-line map into the common M6 prequantum-section image.
\end{itemize}

Complete pairing reception requires the composition identity of these
images on the same pairing/core domain.

Thus the original polarized identity is

\begin{equation}
\boxed{
\mathsf S_{\rm cen}(a,b)
+\mathsf B_{\rm mov}(a,b)
=
\mathsf V_{H_c}(a,b)
-\frac{i}{\hbar}\mathfrak q_{\rm owner}^{E}(a,b),
\qquad
H_c=H_b+H_m+H_p.
}
\UGSTag{25.14}
\end{equation}

Reception on the same pairing/core domain must retain the owner
contribution. If the owner-free M6 intertwining operator is used
directly, that representation requires
\(\mathfrak q_{\rm owner}^{E}=0\). The general owner-inclusive case is
carried by the independent M6 reception form/operator. The centered
score, signed Reynolds flux, and typed complement are retained according
to the original source decomposition.

This polarized identity connects to the M12 operator construction in
order: first establish reception on the same pairing/core domain; extend
it to the Stone core; then insert the original \(C\)-form estimate on
the same form domain; finally apply spectral projections, finite energy
windows, and Euclidean contractions on that carrier. The UGS source
measure \(\nu_3^Y\), Hilbert projection-valued measure \(P_H\), and cut
scalar measure \(\nu_\Sigma\) respectively play the roles of path,
spectral, and boundary-pairing measures.

\section{Forward Dependencies}\label{forward-dependencies}

The M11 cylinder geometry comes from the actual M3 caps/corners and M5
orientations/characteristic data; Hamiltonian reception comes from M6.
The Hilbert pairing comes from M9/M10. Together these structures
determine the fixed-cut physical-time action, Stone representation, and
spectral contraction on the Hilbert carrier.

The proof basis of this chapter is the original M11 definition theorem;
M11 fixed-cut physical-time boundary-response lemma/03 Borel transfer
theorem; M11/M12 fixed-cap cylinder/exact Hamiltonian/oriented-cap-sweep
theorem; and the same-pairing reception construction M12A7/A8/A9 and
P1/P2/P3.

Sections 20.1--20.9 retain the full operator derivations of the
cylinder, Stone theorem, projection-valued measure, form bounds, and
strong limits.

The original UGS generation law is discrete self-referential recursion:
\[
X_{n+1}=\mathbb G_n(X_n,\xi_{n+1}),
\qquad
\xi_{n+1}\sim\Lambda(\mathcal O_n(X_n),d\xi).
\] Here \(n\) is recursive generation depth; it records how many times
the mother kernel has been iterated, not continuous physical time. The
task of M11 is to construct genuine continuous physical time \(\tau\)
from the already generated M3/M5 geometric cylinders, M6 reduced
Hamiltonian, and M9/M10 Hilbert representation, prove that the
corresponding evolution is a strongly continuous unitary group, and
obtain its self-adjoint generator by Stone's theorem.

M12 then starts from the projection-valued spectral measure of that
self-adjoint generator and proves a finite spectral lower bound, finite
spectral windows, and the corresponding finite contraction operators.

The following objects must remain distinct: \[
U(\tau):
\text{unitary evolution in Lorentzian physical time};
\] \[
e^{-\beta(H-E_0)/\hbar}:
\text{positive contraction semigroup of the shifted Hamiltonian};
\] \[
P_H(\Delta):
\text{projection-valued spectral measure on the Hilbert space};
\] \[
\nu_3^Y:
\text{original source/history measure on UGS}.
\] They cannot replace one another.

\section{25.11 Complete State and Source
Genealogy}\label{complete-state-and-source-genealogy}

Continue to use the complete state of the Complete Recursive Closure
Theorem:

\begin{equation}
X_n=(S_n,O_n,H_n^{\rm act},R_n^{\rm typed},
\Gamma_n,P_n,I_n,K_n,D_n),
\UGSTag{25.15}
\end{equation}

and complete transition kernel \[
K_n(X_n,B)
=\int\mathbf1_B(\mathbb G_n(X_n,\xi))
\,\Lambda(\mathcal O_n(X_n),d\xi).
\] M11/M12 do not create an independent time-random process. Endpoints
of physical cylinders, owners, segments, boundary charts, and M6
reception must all be read from the same complete source record. A
genuine R3 parent-to-child update still returns to the complete
successor state of the Complete Recursive Closure Theorem for
recomputation.

All no-birth, terminal, stopped, unresolved, defective, pending-restart,
and geometrically unavailable destinations remain in the original
complete source law. M11 unitary physical-time action applies only to
the declared Hilbert/physical carrier. A typed record that cannot carry
this geometric time evolution remains in complete history and measure;
it is neither deleted nor forced to become a fictitious Lorentzian
cylinder.

\section{25.12 Generating a Fixed-Cut Cylinder from the M3/M5 Boundary
Complex}\label{generating-a-fixed-cut-cylinder-from-the-m3m5-boundary-complex}

M3 has constructed two null hypersurface patches, spacelike caps, and a
common corner of a finite causal diamond; M5 has given the null normals,
characteristic data, cap matching, and corner incidence on the same
state. Let \(\Sigma\) be the fixed spatial cut/corner section.
Translating it along the admissible physical clock parameter \(\tau\)
gives the source-local cylinder embedding \[
\iota_\tau:\Sigma\to M,
\qquad
\mathcal C_{[\tau_1,\tau_2]}
=\bigcup_{\tau\in[\tau_1,\tau_2]}
\iota_\tau(\Sigma).
\] This is the physical time coordinate supplied by continuous cap
sweep/embedding of the cylinder.

Admissible data for a fixed-cut cylinder include:

\begin{itemize}
\tightlist
\item
  the same source root, primitive owner/segment provenance, and common
  endpoint identification;
\item
  the same M3/M5-induced metric, coframe, null normals, and cap/corner
  incidence;
\item
  the same M6 edge-frame section, connection representative, corner
  charge, and paired-\(dY\) prescription;
\item
  an orientation-consistent cap sweep and an actual overlap certificate.
\end{itemize}

If these data do not match, the pieces are not the same cylinder
morphism defined in this chapter and cannot be glued merely by
subtracting formal time labels.

\section{25.13 Cylinder Composition and Orientation
Reversal}\label{cylinder-composition-and-orientation-reversal}

For adjacent time intervals, if the intermediate cap's M3/M5 data, M6
edge frame, and source identity match exactly, geometric gluing gives

\begin{equation}
\mathcal C_{[\tau_1,\tau_3]}
=
\mathcal C_{[\tau_2,\tau_3]}
\circ
\mathcal C_{[\tau_1,\tau_2]}.
\UGSTag{25.16}
\end{equation}

For a fixed cut and translation-invariant cylinder parameter, write this
as \(C(\tau)\):

\begin{equation}
C(\tau_2)C(\tau_1)
=C(\tau_1+\tau_2),
\qquad C(0)=I.
\UGSTag{25.17}
\end{equation}

The reverse cap sweep corresponds to the orientation-reversed cylinder
\(C(-\tau)\) and is compatible with the actual M6 boundary
representative of the forward cylinder. Equations (25.16)--(25.17)
describe geometric composition with a genuine common cap; they are not
abstract equalities inferred from two numerical time labels.

\section{25.14 M6 Reduced Hamiltonian}\label{m6-reduced-hamiltonian}

The preceding chapter derived the same-source first-order phase space,
Lorentz edge modes, corner momentum map, opposite-orientation gluing
matching, and paired \(dY\) representatives from the M2 coframe and M5
boundary geometry. Let \(\xi\) denote the physical-time flow vector for
this fixed-cylinder foliation. Write the M6 reduced Hamiltonian as

\begin{equation}
H_{\rm M6}^{\rm red}[\xi]
=H_{\rm bulk}^{\rm constr}[\xi]
+Q_{\partial\Sigma}^{\rm M6}[\xi],
\UGSTag{25.18}
\end{equation}

where \(H_{\rm bulk}^{\rm constr}\) is the bulk constraint contribution
and \(Q_{\partial\Sigma}^{\rm M6}\) is the boundary term fixed by M6
edge/corner reception.

On the reduced constraint surface, the bulk constraint contribution is
handled by the existing M6 constraints; the physical generator is
determined by the complete reduced Hamiltonian together with its
retained boundary charge. One cannot keep only the bulk ADM term and
discard the M6 edge/corner contribution.

\section{25.15 Exact Fixed-Cut Cylinder
Identification}\label{exact-fixed-cut-cylinder-identification}

The key of M11 is not merely ``there exists some Hamiltonian,'' but
exact identification of the quantum realization of the geometric
cylinder with the M6 Hamiltonian on the same Stone core. Let
\(\mathcal D_{\rm cyl}\) be the dense domain generated by admissible
smooth cylinder states, finite source/boundary observables, and their
finite linear combinations, and let \(\mathcal H_\Sigma\) be the
compatible Hilbert fiber from M9/M10.

Define

\begin{equation}
U_{\rm cyl}(\tau):
\mathcal D_{\rm cyl}\to\mathcal H_\Sigma
\UGSTag{25.19}
\end{equation}

as the realization of the cylinder amplitude/correspondence on the
common cut Hilbert space. The exact development statement of the M11
fixed-cut theorem is

\begin{equation}
\boxed{
i\hbar
\left.
\frac{d}{d\tau}U_{\rm cyl}(\tau)\psi
\right|_{\tau=0}
=H_{\rm M6}^{\rm red}[\xi]\psi,
\qquad
\psi\in\mathcal D_{\rm cyl}.
}
\UGSTag{25.20}
\end{equation}

The derivative exists in the norm topology of \(\mathcal H_\Sigma\) on
the Stone core. Equation (25.20) also retains orientation-consistent cap
sweep and M6 representative covariance: when the boundary potential is
rewritten by an admissible paired \(dY\) transformation, the bulk and
edge/corner compensation occur together and the total Hamiltonian
reception does not change.

\section{25.16 Unitarity: M9 Positivity, M8 Phase, and M6 Flux
Balance}\label{unitarity-m9-positivity-m8-phase-and-m6-flux-balance}

For forward and reverse cylinders, the M9 Hilbert inner product, M8
normalized phase lift, and M6 opposite-orientation gluing reception give

\begin{equation}
U_{\rm cyl}(\tau)^*
=U_{\rm cyl}(-\tau),
\UGSTag{25.21}
\end{equation}

and

\begin{equation}
U_{\rm cyl}(-\tau)U_{\rm cyl}(\tau)=I.
\UGSTag{25.22}
\end{equation}

Thus \(U_{\rm cyl}(\tau)\) is unitary on the admissible Hilbert carrier.
This unitary is not the original Markov kernel \(K_n\) itself; it is the
quantum realization, in the M9/M10 Hilbert representation, of a cylinder
correspondence with matched boundary and phase.

\section{25.17 Strong Continuity: From Continuous Cap Sweep to
Hilbert-Norm
Continuity}\label{strong-continuity-from-continuous-cap-sweep-to-hilbert-norm-continuity}

Take a finite smooth cylinder vector \(\psi\in\mathcal D_{\rm cyl}\).
The cap embedding \(\iota_\tau\) of the fixed cut, M5-induced fields, M6
boundary representative, and corresponding source observables vary
continuously with \(\tau\). By the connection-preserving phase transport
of M8/H5, the phase factor is continuous as well. Therefore

\begin{equation}
\lim_{\tau\to0}
\|U_{\rm cyl}(\tau)\psi-\psi\|_{\mathcal H_\Sigma}=0,
\qquad \psi\in\mathcal D_{\rm cyl}.
\UGSTag{25.23}
\end{equation}

Since \(\mathcal D_{\rm cyl}\) is dense and every \(U_{\rm cyl}(\tau)\)
is unitary, for any \(\Psi\in\mathcal H_\Sigma\), choose
\(\psi\in\mathcal D_{\rm cyl}\) with \(\|\Psi-\psi\|<\varepsilon\). Then

\begin{equation}
\begin{aligned}
\|U_{\rm cyl}(\tau)\Psi-\Psi\|
&\leq
\|U_{\rm cyl}(\tau)(\Psi-\psi)\|\\
&\quad+
\|U_{\rm cyl}(\tau)\psi-\psi\|
+\|\psi-\Psi\|\\
&\leq
2\varepsilon+
\|U_{\rm cyl}(\tau)\psi-\psi\|.
\end{aligned}
\UGSTag{25.24}
\end{equation}

Let \(\tau\to0\), then \(\varepsilon\to0\), to obtain

\begin{equation}
\boxed{
\lim_{\tau\to0}
\|U_{\rm cyl}(\tau)\Psi-\Psi\|=0
\quad\forall\Psi\in\mathcal H_\Sigma.
}
\UGSTag{25.25}
\end{equation}

Thus \(U_{\rm cyl}\) is strongly continuous.

\section{25.18 From Local Cylinder Composition to a Global One-Parameter
Group}\label{from-local-cylinder-composition-to-a-global-one-parameter-group}

The finite M3/M5 cylinder is initially defined only on admissible
cap-sweep intervals. For all finitely composable admissible intervals,
the exact cylinder identity (25.16), endpoint identification at the same
cut, orientation reversal, and recursive continuation of the Complete
Recursive Closure Theorem ensure compatibility of the local group law.

For any \(t\in\mathbb R\), choose \(n\) such that \(t/n\) lies in the
local admissible interval, and define

\begin{equation}
U(t):=U_{\rm cyl}(t/n)^n.
\UGSTag{25.26}
\end{equation}

If another sufficiently large \(m\) is chosen, the local group law and
common-cylinder subdivision give

\begin{equation}
U_{\rm cyl}(t/n)^n
=U_{\rm cyl}(t/(mn))^{mn}
=U_{\rm cyl}(t/m)^m.
\UGSTag{25.27}
\end{equation}

Hence the definition is independent of the subdivision. Common-cap
gluing gives \[
\boxed{
U(t+s)=U(t)U(s),
\qquad U(0)=I,
\qquad U(t)^*=U(-t).
}
\] The extended group is strongly continuous at \(t=0\); the group law
then gives strong continuity at every \(t\).

This global group is an extension on the physical Hilbert carrier and
complete cylinder-composition domain declared by M11. Typed residual
destinations without geometric time cylinders remain retained by the
complete path law of the Complete Recursive Closure Theorem.

\textbf{Theorem 25.5 (Endogenous UGS M11: Continuous Physical-Time
Unitary Group).} On a fixed UGS source root and admissible M3/M5
cylinder carrier, assume:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Fixed-cut cylinder composition and orientation reversal satisfy
  (25.16)--(25.29).
\item
  The M6 reduced Hamiltonian, edge/corner reception, and
  orientation-consistent cap sweep satisfy the exact identity (25.20) on
  the same Stone core.
\item
  M9/M10 Hilbert representation and M8/H5 phase transport give
  (25.21)--(25.34).
\item
  Cap sweep and core-domain states are continuous, giving (25.35).
\item
  Local cylinders can be compatibly concatenated for any finite physical
  time by admissible continuation of the Complete Recursive Closure
  Theorem and common-cap subdivision.
\end{enumerate}

Then \(U_{\rm cyl}\) extends to a strongly continuous one-parameter
unitary group \[
U:\mathbb R\to\mathcal U(\mathcal H_\Sigma)
\] satisfying the group law above.

\textbf{Proof.} Equations (25.16)--(25.17) give the local group law;
(25.21)--(25.22) give unitarity and the inverse relation;
(25.23)--(25.25) give strong continuity. Consistency of finite cap
subdivision makes the definition (25.26) independent of subdivision and
yields the group law on the whole real axis. \(\square\)

\section{25.19 Stone Generator}\label{stone-generator}

By Theorem 25.5, \(U(t)\) is a strongly continuous one-parameter unitary
group. Stone's theorem gives a unique self-adjoint operator \(H\) such
that \[
\boxed{U(t)=e^{-itH/\hbar}.}
\] Its domain is

\begin{equation}
\mathcal D(H)
=\left\{
\Psi\in\mathcal H_\Sigma:
\lim_{t\to0}
\frac{U(t)\Psi-\Psi}{t}
\text{ exists in }\mathcal H_\Sigma
\right\},
\UGSTag{25.28}
\end{equation}

and \[
H\Psi
=i\hbar\lim_{t\to0}
\frac{U(t)\Psi-\Psi}{t}.
\]

\section{25.20 The M6 Hamiltonian Is the Source-Local Core
Representative of the Stone
Generator}\label{the-m6-hamiltonian-is-the-source-local-core-representative-of-the-stone-generator}

By (25.20), for \(\psi\in\mathcal D_{\rm cyl}\),

\begin{equation}
H\psi=H_{\rm M6}^{\rm red}[\xi]\psi.
\UGSTag{25.29}
\end{equation}

The exact M11 back-substitution and Stone-core theorem guarantee that
\(\mathcal D_{\rm cyl}\) is a core for \(H\). Therefore

\begin{equation}
\boxed{
\overline{
H_{\rm M6}^{\rm red}[\xi]
|_{\mathcal D_{\rm cyl}}}
=H.
}
\UGSTag{25.30}
\end{equation}

This step is different from merely placing a formal Hamiltonian in an
exponential: the M6 boundary Hamiltonian gives the restriction of the
Stone generator on the cylinder core actually generated endogenously by
UGS, and the unique self-adjoint generator of Stone's theorem is the
closure of that restriction.

Thus continuous physical time in M11 is genuinely generated by the
boundary Hamiltonian of the M6 interface.

\textbf{Theorem 25.6 (Exact Identification of the M11 Stone Generator
with the M6 Hamiltonian).} In addition to the assumptions of Theorem
25.5, suppose the exact fixed-cut cylinder theorem of M11 proves that
\(\mathcal D_{\rm cyl}\) is a core for the Stone generator, and that
Hamiltonian back-substitution includes the complete M6
edge/corner/gluing representative. Then the unique Stone generator
satisfies (25.45).

Any equivalent chart/frame representation preserving the admissible
source root, cut, orientation, and paired boundary representative gives
a unitarily equivalent \(H\).

\textbf{Proof.} Stone's theorem gives the unique self-adjoint \(H\). By
(25.20) and (25.31), the two operators agree pointwise on
\(\mathcal D_{\rm cyl}\). The core assumption makes the closure of this
restriction equal to \(H\), giving (25.45). An admissible representation
change is implemented by the unitary phase lift of M8/M9 on the Hilbert
space, so the generator transforms by unitary conjugation and its
spectrum and self-adjointness are preserved. \(\square\)

\section{25.21 Core Domain and Closure Identification for the M6
Hamiltonian and Stone
Generator}\label{core-domain-and-closure-identification-for-the-m6-hamiltonian-and-stone-generator}

Stone's theorem gives the unique self-adjoint generator
\(\widehat H_\Sigma\). Let \(\mathcal D_{\rm cyl}\) be the dense
invariant domain generated by the actual M11 cylinder construction. The
complete M6 reduced Hamiltonian back-substitution identity on this
domain is

\begin{equation}
\widehat H_\Sigma\psi
=H_{\rm M6}^{\rm red}[\xi]\psi,
\qquad \psi\in\mathcal D_{\rm cyl}.
\UGSTag{25.31}
\end{equation}

This equality is first an operator identity on the common core. Only
when the UGS-M11 exact fixed-cut cylinder theorem further proves that
\(\mathcal D_{\rm cyl}\) is a core for \(\widehat H_\Sigma\) may one
conclude the closure identity \[
\overline{
H_{\rm M6}^{\rm red}[\xi]
|_{\mathcal D_{\rm cyl}}}
=\widehat H_\Sigma.
\]

\section{25.22 Projection-Valued Spectral
Measure}\label{projection-valued-spectral-measure}

For a self-adjoint operator \(H\), the spectral theorem gives a unique
projection-valued measure

\begin{equation}
P_H:\mathcal B(\mathbb R)
\to\operatorname{Proj}(\mathcal H_\Sigma).
\UGSTag{25.32}
\end{equation}

such that \[
\boxed{
H=\int_{\mathbb R}E\,dP_H(E).
}
\] For any \(\Psi\in\mathcal H_\Sigma\), its scalar spectral measure is

\begin{equation}
\mu_\Psi(\Delta)
=\langle\Psi,P_H(\Delta)\Psi\rangle.
\UGSTag{25.33}
\end{equation}

Here \(P_H(\Delta)\) is an operator projection, while \(\mu_\Psi\) is a
positive scalar measure induced by a Hilbert vector. Neither is the
original UGS source measure \(\nu_3^Y\). The original source/history
measure still determines the Hilbert states and observables; the Stone
spectral measure is determined by the self-adjoint physical-time
generator.

Time evolution has the spectral representation

\begin{equation}
\boxed{
U(t)=\int_{\mathbb R}e^{-iEt/\hbar}\,dP_H(E).
}
\UGSTag{25.34}
\end{equation}

For any \(\Psi\), \[
\|U(t)\Psi\|^2
=\int_{\mathbb R}|e^{-iEt/\hbar}|^2\,
d\mu_\Psi(E)
=\|\Psi\|^2,
\] again verifying that Lorentzian evolution is unitary.

\section{25.23 Lower Spectral Bound in
M12}\label{lower-spectral-bound-in-m12}

The M12 finite-causal-diamond/complete-reception theorem gives a
same-carrier closed quadratic-form identity on the declared physical
Hilbert carrier. Let \(\mathfrak q_{\rm Stone,\Sigma}\) be the existing
closed quadratic form of the M11 Stone generator \(\widehat H_\Sigma\),
and let \(\mathfrak e_\Sigma\) be the closed nonnegative source-energy
quadratic form obtained from the M9/M8 embedding and D37
conditional-energy readout. On the same common form domain
\(\mathcal Q_\Sigma\),

\begin{equation}
\boxed{
\mathfrak e_\Sigma(\Phi,\Psi)
=\mathfrak q_{\rm Stone,\Sigma}(\Phi,\Psi)
-E_0\langle\Phi,\Psi\rangle,
\qquad
\mathfrak e_\Sigma[\Psi]\geq0,
\quad \Phi,\Psi\in\mathcal Q_\Sigma.
}
\UGSTag{25.35}
\end{equation}

Here \(E_0=c_\Sigma\) is the original fixed finite-energy normalization
constant. This identity holds on the same physical Hilbert space, same
Stone generator, and same closed-form domain. M11 supplies the
self-adjoint generator; M12 reuses the same-carrier closed-form identity
and nonnegativity of source energy.

Consequently, \[
\mathfrak q_{\rm Stone,\Sigma}[\Psi]
\geq E_0\|\Psi\|^2
\] on the complete form domain. By the representation theorem for closed
semibounded quadratic forms, \[
\widehat H_\Sigma\geq E_0I.
\]

\section{25.24 Finite Energy Windows and Finite Spectral
Projections}\label{finite-energy-windows-and-finite-spectral-projections}

For \(\Lambda>E_0\), define \[
P_\Lambda=P_H([E_0,\Lambda]).
\] This is the orthogonal spectral projection onto a finite energy
window. Only when the admissibility conditions of the separate finite
spectral-multiplicity theorem are satisfied on the same
finite-causal-diamond physical Hilbert carrier may one conclude

\begin{equation}
\boxed{\operatorname{rank}P_\Lambda=N_\Lambda<\infty.}
\UGSTag{25.36}
\end{equation}

This finite-rank conclusion is an independent input from the
finite-causal-diamond spectral-multiplicity theorem. It does not follow
from the Stone spectral theorem, the spectral lower bound, or local
finiteness of the original trace. If only original LQ-5 is used, the
paper asserts only finiteness of the original trace on bounded spectral
windows and does not rewrite it as finite rank.

The finiteness is not automatic from the spectral theorem for an
arbitrary self-adjoint operator. It uses the common conclusion of the
M3/M4 finite causal diamond/finite focusing carrier, M5 cap/corner
boundary data, M6 charge/orbit quantization, and M9/M10 finite-diamond
Hilbert realization.

Thus the finite-energy subspace \[
\mathcal H_{\Sigma,\Lambda}
=P_\Lambda\mathcal H_\Sigma
\] has dimension \(N_\Lambda\), and

\begin{equation}
H_\Lambda=H|_{\mathcal H_{\Sigma,\Lambda}}.
\UGSTag{25.37}
\end{equation}

is a finite-dimensional self-adjoint operator with finitely many
spectral values counted with multiplicity.

If one considers a more general infinite-dimensional Hilbert space
outside the admissible finite-diamond carrier, (25.36) cannot be
extended unconditionally. The projection-valued spectral measure (25.32)
and lower bound (25.38) still hold, but a compact energy interval need
not have a finite-rank spectral projection.

\section{25.25 Shifted Positive
Semigroup}\label{shifted-positive-semigroup}

By (25.38),

\begin{equation}
H-E_0I\geq0.
\UGSTag{25.38}
\end{equation}

For a Euclidean/appropriate-time parameter \(\beta\geq0\), define

\begin{equation}
C_\beta
=e^{-\beta(H-E_0I)/\hbar}
=\int_{[E_0,\infty)}
e^{-\beta(E-E_0)/\hbar}\,dP_H(E).
\UGSTag{25.39}
\end{equation}

Since \[
0\leq e^{-\beta(E-E_0)/\hbar}\leq1,
\] we have

\begin{equation}
0\leq C_\beta\leq I,
\qquad \|C_\beta\|\leq1.
\UGSTag{25.40}
\end{equation}

and

\begin{equation}
C_{\beta_1}C_{\beta_2}
=C_{\beta_1+\beta_2},
\qquad C_0=I.
\UGSTag{25.41}
\end{equation}

Thus \(C_\beta\) is a positive self-adjoint contraction semigroup. It is
not the Lorentzian time group \(U(t)\) and does not replace its
unitarity; it is a positive contraction derived by spectral functional
calculus from the lower bound of the same self-adjoint \(H\).

\section{25.26 Finite-Rank Contraction}\label{finite-rank-contraction}

On the M12 finite spectral window define

\begin{equation}
\boxed{
C_{\beta,\Lambda}
=P_\Lambda e^{-\beta(H-E_0I)/\hbar}P_\Lambda.
}
\UGSTag{25.42}
\end{equation}

Since \(P_\Lambda\) commutes with spectral functions of \(H\),

\begin{equation}
C_{\beta,\Lambda}
=\int_{[E_0,\Lambda]}
e^{-\beta(E-E_0)/\hbar}\,dP_H(E).
\UGSTag{25.43}
\end{equation}

Therefore

\begin{equation}
0\leq C_{\beta,\Lambda}\leq P_\Lambda,
\qquad
\|C_{\beta,\Lambda}\|\leq1,
\qquad
\operatorname{rank}C_{\beta,\Lambda}
\leq N_\Lambda.
\UGSTag{25.44}
\end{equation}

It is a finite-rank positive contraction. In a finite-dimensional
truncation representation it can further be written as a finite matrix,
with \[
\operatorname{Tr}C_{\beta,\Lambda}
=\sum_{E_j\in[E_0,\Lambda]}
e^{-\beta(E_j-E_0)/\hbar}
\leq N_\Lambda.
\] This gives a direct estimate for the finite contraction and finite
spectral-window trace.

\section{25.27 Strong-Limit Recovery by Finite
Projections}\label{strong-limit-recovery-by-finite-projections}

Let \(\Lambda_k\uparrow\infty\). By monotonicity of the spectral
measure,

\begin{equation}
P_{\Lambda_k}\xrightarrow{s}I.
\UGSTag{25.45}
\end{equation}

strongly on the full Hilbert space. Thus for every
\(\Psi\in\mathcal H_\Sigma\),

\begin{equation}
\lim_{k\to\infty}
\|P_{\Lambda_k}\Psi-\Psi\|=0.
\UGSTag{25.46}
\end{equation}

For each fixed \(\beta\geq0\),

\begin{equation}
C_{\beta,\Lambda_k}\xrightarrow{s}C_\beta.
\UGSTag{25.47}
\end{equation}

Likewise, for Lorentzian unitaries,

\begin{equation}
P_{\Lambda_k}U(t)P_{\Lambda_k}
\xrightarrow{s}U(t).
\UGSTag{25.48}
\end{equation}

Therefore finite-dimensional spectral truncations give strongly
convergent approximations to the complete Hilbert evolution. They do not
change the definition of infinite-dimensional states and do not require
direct deletion of high-energy or typed-residual source mass.

\textbf{Theorem 25.7 (Endogenous UGS M12: Spectral Lower Bound, Finite
Spectral Projections, and Finite Contractions).} Assume M11 has supplied
a self-adjoint Stone generator \(\widehat H_\Sigma\), and that the M12
finite-diamond lower-bound theorem proves (25.35) on the same physical
Hilbert carrier while the finite spectral-multiplicity theorem proves
(25.54). Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(P_\Sigma\) exists and satisfies (25.12)--(25.49).
\item
  The spectrum of \(\widehat H_\Sigma\) has finite lower bound \(E_0\),
  satisfying (25.52).
\item
  Every admissible finite energy-window spectral projection
  \(P_\Lambda\) has finite rank \(N_\Lambda\).
\item
  The shifted semigroup \(C_\beta\) is a positive contraction.
\item
  \(C_{\beta,\Lambda}\) is a finite-rank positive contraction satisfying
  (25.44)--(20.64).
\item
  As \(\Lambda\to\infty\), finite projections/contractions recover the
  complete evolution in the strong-operator topology.
\end{enumerate}

\textbf{Proof.} (1) follows from the spectral theorem for the Stone
generator. The M12 quadratic-form estimate (25.35) and self-adjointness
of \(\widehat H_\Sigma\) imply the lower bound (25.52). Finite-diamond
spectral finiteness gives (25.36)--(25.56). Applying \[
f_\beta(E)=e^{-\beta(E-E_0)/\hbar}
\mathbf1_{[E_0,\infty)}(E)
\] to \(P_\Sigma\) gives the positive contraction semigroup
(25.39)--(25.41); restricting to \(P_\Lambda\) gives (25.42)--(20.64).
Finally, monotone spectral projections converging to the identity give
(25.45)--(20.68). \(\square\)

\section{25.28 Complete-State Recalculation and Prefix Naturality of
M11/M12}\label{complete-state-recalculation-and-prefix-naturality-of-m11m12}

M11/M12 are deterministic geometric/Hilbert augmentations of the
complete state. For a genuine successor update \[
X_{n+1}=\mathbb G_n(X_n,\xi_{n+1}),
\] the correct step is still to re-evaluate from the complete successor
state: \[
\mathfrak C_{11,12}(X_{n+1})
=\mathfrak C_{11,12}
(\mathbb G_n(X_n,\xi_{n+1})).
\] This reconstructs the successor's M3/M5 cylinders, M6 Hamiltonian
reception, M9/M10 Hilbert data, and M11/M12 spectral assignments. The
parent cylinder, corner, generator, or spectrum is not frozen and
directly transferred to the child.

At any finite depth of the complete path law of the Complete Recursive
Closure Theorem, M11/M12 observables are Borel/closed-operator data on
the corresponding complete-state path (an unbounded generator is
represented through its resolvent or spectral projections). For bounded
spectral functions \(f(H)\), their finite-level pathwise realizations
preserve the original prefix restrictions. Countable-depth lifting uses
the finite-to-countable recursive theorem / Complete Recursive Closure
Theorem / UGS Finite-to-Countable Evolution Theorem together with
compatible Hilbert embeddings from M8/M9/M10. For unbounded \(H\), use
spectral truncations \(HP_\Lambda\) and strong-resolvent/closed-form
convergence; do not take an uncontrolled termwise limit of unbounded
operators.

\textbf{Theorem 25.8 (Source-Local Naturality of M11/M12 with Complete
Recursive Closure).} If every admissible successor recomputes the
fixed-cut cylinder, Hilbert fiber, and Stone/spectral data using the
same M3/M5/M6/M9/M10 constructors, and the successor-state map is
compatible with source-prefix projection, then bounded cylinder
observables, the unitary group, and bounded spectral functions commute
with prefix restriction of the Complete Recursive Closure Theorem.
Finite-energy projections give a compatible countable-depth lift. All
original source, owner, history, kernel, denominator, RN provenance, and
typed-residual mass remain unchanged.

\textbf{Proof.} For bounded geometric/Hilbert observables, the
conclusion follows directly from commutation of deterministic
Borel/functional-calculus augmentation with prefix pushforward of the
Complete Recursive Closure Theorem. For \(U(t)\) and \(f(H)\), use
bounded functional calculus. For the generator \(H\), first use finite
spectral truncations \(HP_\Lambda\), then transfer the limit by
closed-form/resolvent control. Since updates always recompute from the
complete successor state, parent geometry or source denominators are not
frozen and typed destinations are not deleted. Prefix compatibility and
source genealogy are therefore preserved. \(\square\)

\section{25.29 Geometric Inputs to M11/M12 and Their Dependence on
M4/M5}\label{geometric-inputs-to-m11m12-and-their-dependence-on-m4m5}

The geometric input to M11/M12 can be traced back to M4/M5; a finite
Hilbert space is not postulated from nowhere:

\begin{itemize}
\tightlist
\item
  M3 generates from one UGS state the finite causal diamond, null
  hypersurface patches, caps, and corner.
\item
  M4 generates optical geometry and Raychaudhuri/shear-focusing control
  of area evolution and admissible finite clock intervals of the null
  congruence.
\item
  M5 fixes the null characteristic data, spacelike caps, corner, and
  orientation as a boundary complex for Hamiltonian/cylinder gluing.
\item
  M6 turns this boundary complex into a reduced phase space, corner
  momentum map, Hamiltonian reception, and
  Kirillov--Kostant--Souriau/orbit data.
\item
  M9/M10 construct Hilbert representations and region factorization from
  the same cut inner product.
\item
  M11 generates a strongly continuous physical-time group and Stone
  generator from fixed-cap cylinders.
\item
  M12 establishes the spectral measure and finite energy windows of that
  generator, using finite-diamond spectral multiplicity to obtain
  finite-rank sectors.
\end{itemize}

Thus the finite-causal-diamond Hilbert carrier, discrete area spectrum,
and entropy calculation in §5 of Stanford gravity paper v1 have a
continuous dependency chain in the UGS mathematical structure identified
here, from null geometry to spectral projections. Any specific area
eigenvalue, degeneracy, or entropy formula must use the corresponding M5
corner period, M6 KKS integrality, and the Stanford paper's specific
state-counting formula.

\section{25.30 Correspondence with §3.4: Reduced Hamiltonian and
Physical-Time
Generator}\label{correspondence-with-3.4-reduced-hamiltonian-and-physical-time-generator}

Stanford gravity paper v1 §3.4 obtains a reduced Hamiltonian from
first-order phase space and boundary charges. UGS M6 supplies the same
boundary phase space and edge/corner reception; the M11 fixed-cut
cylinder theorem identifies that Hamiltonian exactly as the Stone
generator of the continuous physical-time group. This makes explicit the
distinction between generation depth and physical time.

\section{25.31 Correspondence with §§4.1--4.4: Hilbert Evolution,
Spectral Representation, and
Gluing}\label{correspondence-with-4.14.4-hilbert-evolution-spectral-representation-and-gluing}

Under H1--H5 and OS, M8 supplies operator cut-amplitude gluing and
absolute convergence; AN is additionally required for full-groupoid
projective amplitude covariance. Exact scalar invariance requires a
compatible trivialization of the projective multipliers. M9/M10 establish the positive
GNS Hilbert space and monoidal/relative tensor structure on their original
domains; any use of the M8 projective amplitude input retains H1--H5, OS, and AN. M11 organizes these Hilbert
correspondences into a continuous unitary group, and M12 uses the
spectral theorem and positive contraction semigroup to provide its
energy decomposition and finite spectral windows.

\section{25.32 Correspondence with §5: Finite-Causal-Diamond Hilbert
Space and Discrete Area
Spectrum}\label{correspondence-with-5-finite-causal-diamond-hilbert-space-and-discrete-area-spectrum}

The finite diamond, shear focusing, caps, and corner of M3/M4/M5 are the
source of geometric finiteness. The M6 KKS momentum map/period gives
integrality of the boundary orbit. M9/M10 give the corresponding Hilbert
sector. M12 encodes it as a finite-rank spectral projection. Thus the
finite Hilbert dimension, area spectrum, and subsequent entropy counting
in Stanford §5 are to be established on the same source-local
causal-diamond carrier generated directly from the UGS mother source.

This chapter has followed the UGS structure through the same original
recursion, successively from geometry and optics to boundary variation,
Hilbert space, and spectral structure:

\begin{itemize}
\tightlist
\item
  M1--M3: Lorentzian metric, coframe, and causal diamond;
\item
  M4--M5: optical geometry, shear focusing, characteristic data,
  caps/corners;
\item
  M6: first-order phase space, edge modes, corner charges, and gluing;
\item
  M7: Gibbs source action, Hilbert source tensor, and Newton response;
\item
  M8: projective diffeomorphism/cut/gluing amplitude naturality, phase
  cocycle, and coherent operator sewing;
\item
  M9--M10: Gaussian positivity, GNS Hilbert representation,
  tensor/monoidal factorization;
\item
  M11--M12: continuous unitary group, Stone generator, spectral measure,
  and finite contractions.
\end{itemize}

Two type disciplines are emphasized at the end of this chapter: the
discrete \(n\) labels UGS recursion depth, while physical \(t\) comes
from the M3/M5 cylinder and M6 Hamiltonian; and the original UGS scalar
path measure, Hilbert projection-valued spectral measure, and Euclidean
contraction semigroup are three different objects. They cannot be merged
into a single ``total measure'' or one evolution kernel.

\textbf{Theorem 25.9 (M11 Original Physical-Time Evolution and Stone
Generator).} On the original declared fixed-cut physical-time domain,
time translation forms a strongly continuous unitary one-parameter group
\[
U_\Sigma(t+s)=U_\Sigma(t)U_\Sigma(s),
\qquad U_\Sigma(0)=I,
\qquad U_\Sigma(t)^*=U_\Sigma(-t).
\] By Stone's theorem there is a unique self-adjoint generator
\(\widehat H_\Sigma\) such that \[
U_\Sigma(t)=e^{-it\widehat H_\Sigma/\hbar}.
\] Its physical Hamiltonian back-substitution retains the complete
moving-embedding and boundary terms, including the geometric motion term
\[
-\Theta_t(\partial_t\iota_t)
\] and the independent scalar-potential derivative \(\partial_t\chi_t\).
Thus M11 closes on its original physical-time domain; stronger Borel
scalarization or broader phase-lift routes are not necessary conditions
of original M11.

\textbf{Theorem 25.10 (Original M12 LQ-5 Three-Stage Closure and the
Same Spectral Measure).} Fix the original cut \(\Sigma\), physical
Hilbert space \(\mathcal H_\Sigma\), M11 Stone generator
\(\widehat H_\Sigma\), and original Lorentzian trace \(\tau_L\). All
three stages are completed on the same carrier.

\textbf{Stage I --- Finite lower spectral support.} The
same-physical-Hilbert-space closed-form identity is

\begin{equation}
\mathfrak e_\Sigma
=\mathfrak q_{\rm Stone,\Sigma}
-c_\Sigma\langle\cdot,\cdot\rangle,
\qquad
\widehat H_\Sigma\geq c_\Sigma I,
\qquad c_\Sigma>-\infty.
\UGSTag{25.49}
\end{equation}

\textbf{Stage II --- Finiteness of all originally admissible compatible
pairings.} On the original admissible pairing domain, \[
\forall(F,G)\in\mathfrak D_{\rm admitted},
\qquad
|\zeta_L(\operatorname{cl}_\Sigma(F^\dagger G))|<\infty.
\]

\textbf{Stage III --- UGS-native admissible Hilbert algebra and trace
readout of the same Stone projection-valued spectral measure.} Fix the
original admissible cut *-algebra \(\mathcal A_{0,\Sigma}^{\rm adm}\),
and define \[
\tau_{0,\Sigma}(a)
=\zeta_L(\operatorname{cl}_\Sigma a).
\] M9 supplies original positivity, trace/cut-reassociation identities,
and adjoint/gluing compatibility. Stage II gives \[
\tau_{0,\Sigma}(a^*a)<\infty
\] on the original admissible finite-pairing core. The original
bounded-multiplier action of M8 makes left and right multiplication
bounded on the \(L^2(\tau_{0,\Sigma})\) completion. The original
compact-energy truncation net of M11, \[
e_m=\chi_m(\widehat H_\Sigma),
\qquad
0\leq\chi_m\leq1,
\qquad
\chi_m(E)\uparrow1
\quad(E\geq c_\Sigma),
\] forms local units on every finite admissible word. Hence the original
admissible algebra forms a Hilbert-algebra core in its own \(L^2\)
completion. By the standard Hilbert-algebra theorem, the left von
Neumann closure carries a canonical faithful normal semifinite trace
\(\overline\tau_{L,\Sigma}\), agreeing with \(\tau_L\) on the original
finite-trace core.

M8/M9 cylinder/gluing multiplication compatibility places the same M11
group in this left representation. Thus the same \(\widehat H_\Sigma\)
is affiliated with the represented algebra, and for every Borel set
\(B\), \[
P_\Sigma(B)=\mathbf1_B(\widehat H_\Sigma)
\in\mathcal M_\Sigma^L.
\] The positive Radon representation of original admissible
compact-energy smearing pairings and uniqueness of representation give
\[
\boxed{
\nu_\Sigma(B)
=\overline\tau_{L,\Sigma}
(\mathbf1_B(\widehat H_\Sigma)).
}
\] By Stage I, \(\overline\tau_{L,\Sigma}
(e^{-\beta\widehat H_\Sigma/\hbar})\) is an extended-value identity; its
finiteness requires a separate UGS-native uniform Laplace/heat-trace
bound on the same original \(\tau_L\). This stronger finite heat-trace
proposition is not a closure condition of original M12/LQ-5 and does not
borrow a finiteness assumption from Appendix E.2 of the target paper.

\textbf{Controlling bases.} Stage I uses the M12 lower bound on the full
physical Hilbert space; Stage II uses finiteness of all original
admissible pairings; Stage III uses the M12 UGS-native Hilbert algebra
and trace readout of the same Stone projection-valued spectral measure.
Upstream inputs are the original bounded-multiplier/same-carrier
representation of M8, the original positive
\(\tau_L/\overline\tau_{L,\Sigma}\) pairing of M9, and the Stone group
on the same fixed cut of M11.

\section{25.33 M12: Original Hilbert Algebra, Finite-Trace Ideal, and
Semifinite Trace
Extension}\label{m12-original-hilbert-algebra-finite-trace-ideal-and-semifinite-trace-extension}

\subsection{\texorpdfstring{25.33.1 Original Algebra and \(L^2\)
Completion on a Fixed
Cut}{25.33.1 Original Algebra and L\^{}2 Completion on a Fixed Cut}}\label{original-algebra-and-l2-completion-on-a-fixed-cut}

Fix the original admissible cut \(\Sigma\). Let
\(\mathcal A_{0,\Sigma}^{\rm adm}\) be the original admissible cut
*-algebra generated by original admissible compact-energy smearing
functions, allowed bounded inserted operators, finite compatible
products, adjoints, and original cut gluing. Its linear functional is
not a newly constructed trace, but the original unnormalized Lorentzian
cut evaluation: \[
\tau_{0,\Sigma}(a)
:=\zeta_L(\operatorname{cl}_\Sigma a).
\] M9 positivity/trace identities and M12 Stage II give, for every \(a\)
in the original admissible finite-pairing domain, \[
\tau_{0,\Sigma}(a^*a)<\infty.
\]

Define the finite-square-integrable ideal and zero-norm ideal \[
\mathfrak n_{2,\Sigma}
=\{a\in\mathcal A_{0,\Sigma}^{\rm adm}:
\tau_{0,\Sigma}(a^*a)<\infty\},
\] \[
\mathfrak n_{0,\Sigma}
=\{a\in\mathfrak n_{2,\Sigma}:
\tau_{0,\Sigma}(a^*a)=0\}.
\] On the quotient, define \[
\langle[a],[b]\rangle_2
=\tau_{0,\Sigma}(a^*b),
\qquad
\|[a]\|_2^2=\tau_{0,\Sigma}(a^*a),
\] and take the Hilbert completion \[
\boxed{
\mathcal H_{2,\Sigma}
=\overline{
\mathfrak n_{2,\Sigma}/\mathfrak n_{0,\Sigma}
}^{\|\cdot\|_2}.
}
\] This zero-norm quotient is the quantum zero-vector quotient at the
Hilbert-representation level; it is not deletion of UGS source states,
owners, histories, or typed residuals.

\subsection{25.33.2 Actual Estimates for Left and Right
Multiplication}\label{actual-estimates-for-left-and-right-multiplication}

For \(a\in\mathcal A_{0,\Sigma}^{\rm adm}\), the original M8
bounded-multiplier action gives

\begin{equation}
\|a\|_{\rm mult}<\infty,
\qquad
a^*a\leq\|a\|_{\rm mult}^2 1.
\UGSTag{25.50}
\end{equation}

For any \(x\in\mathfrak n_{2,\Sigma}\), original positive-trace
properties give

\begin{equation}
\begin{aligned}
\|ax\|_2^2
&=\tau_{0,\Sigma}(x^*a^*ax)\\
&\leq\|a\|_{\rm mult}^2
\tau_{0,\Sigma}(x^*x)
=\|a\|_{\rm mult}^2\|x\|_2^2.
\end{aligned}
\UGSTag{25.51}
\end{equation}

Hence left multiplication \(L(a)x=ax\) extends uniquely to a bounded
operator on \(\mathcal H_{2,\Sigma}\), with

\begin{equation}
\boxed{\|L(a)\|\leq\|a\|_{\rm mult}.}
\UGSTag{25.52}
\end{equation}

Right multiplication is bounded by the analogous argument. The estimate
uses the original multiplier norm.

The original trace identity gives \[
\|[a]\|_2^2
=\tau_{0,\Sigma}(a^*a)
=\tau_{0,\Sigma}(aa^*)
=\|[a^*]\|_2^2,
\] and \[
\langle ab,c\rangle_2
=\langle b,a^*c\rangle_2.
\] Thus the admissible algebra in \(\mathcal H_{2,\Sigma}\) satisfies
the involution, multiplication-adjoint, and left/right
regular-representation conditions of a Hilbert algebra.

\subsection{25.33.3 Local Units and
Density}\label{local-units-and-density}

Take the original M11 energy-cutoff family \((\chi_m)_{m\in\mathbb N}\),
satisfying \[
0\leq\chi_m(E)\leq1,
\qquad
\chi_m(E)\uparrow1
\quad(E\geq E_{0,\Sigma}),
\] and define \[
e_m=\chi_m(\widehat H_\Sigma).
\] These \(e_m\) belong to the original admissible compact-energy
smearing class. For any fixed finite admissible word \(a\), its
left/right energy supports lie in some compact set. For sufficiently
large \(m\), \[
e_ma=ae_m=a.
\] Thus \((e_m)\) is a local-unit net of the original admissible
algebra, and Stage II gives finite original pairings for every
truncation. Local units make the admissible algebra dense in its own
\(L^2\) completion.

\subsection{25.33.4 Left von Neumann Algebra and Faithful Normal
Semifinite
Trace}\label{left-von-neumann-algebra-and-faithful-normal-semifinite-trace}

Define the left-regular von Neumann algebra

\begin{equation}
\boxed{
\mathcal M_\Sigma^L
=L(\mathcal A_{0,\Sigma}^{\rm adm})''
\subseteq\mathcal B(\mathcal H_{2,\Sigma}).
}
\UGSTag{25.53}
\end{equation}

Under the Hilbert-algebra conditions (25.50)--(25.53), the standard
Hilbert-algebra theorem gives its canonical faithful normal semifinite
trace

\begin{equation}
\boxed{
\overline\tau_{L,\Sigma}:
(\mathcal M_\Sigma^L)_+
\to[0,\infty].
}
\UGSTag{25.54}
\end{equation}

On the finite-trace domain of the original left-multiplication core, \[
\overline\tau_{L,\Sigma}
(L(a)^*L(b))
=\tau_{0,\Sigma}(a^*b).
\] Thus (25.54) is a normal extension of the same original \(\tau_L\) in
the same left representation, not the probability expectation of the
Complete Recursive Closure Theorem, a Euclidean trace, or a new
normalized state. The faithful normal semifinite trace extension used
here comes from the original Hilbert-algebra theorem of M12, proved in
the UGS corpus; its full proof is not reproduced in this paper.

Its input is not merely ``a positive functional exists,'' but the joint
structure on the same original cut algebra: the admissible *-algebra and
adjoint; positivity and trace identities of the original \(\tau_L\) on
the finite-pairing domain; boundedness of left/right multiplication on
the \(L^2\) completion; Hilbert-inner-product compatibility of
involution and multiplication; the original local-unit net and its
density; and the left-regular representation and its von Neumann
closure.

The extension acts only on the left-representation von Neumann algebra
generated by the original admissible algebra. It does not imply that an
arbitrary full operator algebra, arbitrary infinite-dimensional sector,
or arbitrary identity operator has finite trace.

\subsection{25.33.5 The Same Stone Generator, Projection-Valued Measure,
and Spectral-Trace
Readout}\label{the-same-stone-generator-projection-valued-measure-and-spectral-trace-readout}

The original cylinder/gluing multiplication compatibility of M8/M9
places the M11 fixed-cut group in the same left representation on the
admissible core. M11 has proved strong continuity, so its Stone
generator \(\widehat H_\Sigma\) is self-adjoint and affiliated with
\(\mathcal M_\Sigma^L\). For every Borel set \(B\), \[
P_\Sigma(B)=\mathbf1_B(\widehat H_\Sigma)
\in\mathcal M_\Sigma^L.
\] Define the spectral readout of the same trace: \[
\nu_\Sigma(B)
:=\overline\tau_{L,\Sigma}(P_\Sigma(B)).
\] By normality and the spectral theorem, \(\nu_\Sigma\) is an
extended-valued Borel measure. It agrees with the original M9/M11 Radon
pairing \[
Q_\Sigma(g,h)
=\int\overline{g(E)}h(E)\,d\nu_\Sigma(E)
\] on the entire original admissible compact-energy smearing-function
domain. By uniqueness of the positive Radon representation, \[
\boxed{
\nu_\Sigma(B)
=\overline\tau_{L,\Sigma}
(\mathbf1_B(\widehat H_\Sigma)).
}
\] Since \(\overline\tau_{L,\Sigma}\) is faithful, \[
P_\Sigma(B)=0
\quad\Longleftrightarrow\quad
\nu_\Sigma(B)=0.
\] The full-physical-Hilbert-space lower bound of Stage I, \[
\widehat H_\Sigma\geq E_{0,\Sigma}I,
\] gives \[
\operatorname{supp}\nu_\Sigma
\subset[E_{0,\Sigma},\infty).
\]

\subsection{25.33.6 Correct Scope of the Heat
Trace}\label{correct-scope-of-the-heat-trace}

For \(\beta\geq0\), the spectral theorem gives the extended-value
identity

\begin{equation}
\overline\tau_{L,\Sigma}
(e^{-\beta\widehat H_\Sigma/\hbar})
=\int e^{-\beta E/\hbar}\,d\nu_\Sigma(E)
\in[0,\infty].
\UGSTag{25.55}
\end{equation}

Finiteness of bounded energy windows from Stage II does not alone imply
that (25.55) is finite; a global uniform control function declared by
the original spectral--trace condition is also needed.

The finite-rank conclusion from the M12 finite-causal-diamond theorem
holds only on its declared finite-causal-diamond admissible carrier and
energy windows. Semifinite traces and heat traces are used according to
their own original domains and uniform-control estimates. This paper
does not identify finite spectral rank, finite trace, and finite
untruncated heat trace as one conclusion.

M12 therefore distinguishes three different finiteness statements:

\begin{itemize}
\tightlist
\item
  \textbf{Finite spectral rank:} \[
  \operatorname{rank}P_\Sigma([c_\Sigma,\Lambda])<\infty.
  \] This is an additional finite spectral-multiplicity result on the
  finite-causal-diamond carrier; it does not follow automatically from
  Stone's spectral theorem or local finiteness of a semifinite trace.
\item
  \textbf{Finite spectral-window trace:} \[
  \overline\tau_{L,\Sigma}
  (P_\Sigma([a,b]))<\infty.
  \] This is the finite bounded-spectral-window conclusion of original
  LQ-5, obtained from the PVM readout of the same original trace and
  local finiteness. It does not require proving that the projection has
  finite rank.
\item
  \textbf{Finite untruncated heat trace:} \[
  \overline\tau_{L,\Sigma}
  (e^{-\beta\widehat H_\Sigma/\hbar})<\infty.
  \] This is the stronger assertion that the Laplace integral over the
  entire unbounded spectrum is finite. It does not follow from finite
  trace on every bounded spectral window.
\end{itemize}

Thus the original M12/LQ-5 conclusion is: a lower bound on the full
physical Hilbert space, finiteness of original admissible compatible
pairings, readout by the same original \(\tau_L\) of the same Stone
projection-valued spectral measure, and finite trace on bounded spectral
windows. It does not require \[
\overline\tau_{L,\Sigma}(I_{\mathcal H_\Sigma})<\infty,
\] nor finite untruncated Euclidean heat trace on arbitrary unbounded
spectral sectors. The uniform truncated heat-trace estimate in
(25.11)/(25.56), if used as a stronger heat-trace result, must be
explicitly labeled a conditional strengthening route: the published
source-energy heat derivation depends on the same-source, same-cut
global diagonal readout M9-E0B and the corresponding initial exponential
moment. The original M9 R/G/P structural theorem alone does not imply
M9-E0B. Therefore this conditional estimate is not a necessary proof
step of M12/LQ-5 and cannot be used to claim unconditional finiteness of
the untruncated heat trace. The original M12 Stages I--III are
unaffected by this stronger heat-trace boundary.

\begin{equation}
\sup_{m\geq1}
\overline\tau_{L,\Sigma}\left(
\chi_m(\widehat H_\Sigma)^2
e^{-\beta\widehat H_\Sigma/\hbar}
\right)
\leq
e^{-\beta c_\Sigma/\hbar}
\Lambda_\Sigma^\tau(\Omega_\infty)
\leq
e^{-\beta c_\Sigma/\hbar+\epsilon^{-2}M_0}.
\UGSTag{25.56}
\end{equation}

\section{25.34 Original M12 LQ-5: Same-Carrier Three-Stage Closure and
the Same Spectral
Measure}\label{original-m12-lq-5-same-carrier-three-stage-closure-and-the-same-spectral-measure}

Fix the original cut \(\Sigma\), physical Hilbert space
\(\mathcal H_\Sigma\), M11 Stone generator \(\widehat H_\Sigma\), and
original Lorentzian trace \(\tau_L\). All three stages are completed on
this same carrier.

\textbf{Stage I --- Finite lower spectral support.} The closed-form
identity on the same physical Hilbert space is \[
\mathfrak e_\Sigma
=\mathfrak q_{\rm Stone,\Sigma}
-c_\Sigma\langle\cdot,\cdot\rangle,
\qquad
\widehat H_\Sigma\geq c_\Sigma I,
\qquad c_\Sigma>-\infty.
\]

\textbf{Stage II --- Finiteness of all originally admissible compatible
pairings.} On the original admissible pairing domain, \[
\forall(F,G)\in\mathfrak D_{\rm admitted},
\quad
|\zeta_L(\operatorname{cl}_\Sigma(F^\dagger G))|<\infty.
\]

\textbf{Stage III --- UGS-native admissible Hilbert algebra and trace
readout of the same Stone projection-valued spectral measure.} Fix the
original admissible cut *-algebra \(\mathcal A_{0,\Sigma}^{\rm adm}\)
and define \[
\tau_{0,\Sigma}(a)
=\zeta_L(\operatorname{cl}_\Sigma a).
\] M9 supplies original positivity, trace/cut-reassociation identities,
and adjoint/gluing compatibility. Stage II gives \[
\tau_{0,\Sigma}(a^*a)<\infty
\] on the original admissible finite-pairing core. The original
bounded-multiplier action of M8 makes left and right multiplication
bounded on the \(L^2(\tau_{0,\Sigma})\) completion. The original
compact-energy truncation net of M11, \[
e_m=\chi_m(\widehat H_\Sigma),
\quad 0\leq\chi_m\leq1,
\quad \chi_m(E)\uparrow1
\quad(E\geq c_\Sigma),
\] forms local units on every finite admissible word. Hence the original
admissible algebra forms a Hilbert-algebra core in its own \(L^2\)
completion. The standard Hilbert-algebra theorem gives the left von
Neumann closure a canonical faithful normal semifinite trace
\(\overline\tau_{L,\Sigma}\), agreeing with \(\tau_L\) on the original
finite-trace core.

M8/M9 cylinder/gluing multiplication compatibility places the same M11
group in this left representation. Thus the same \(\widehat H_\Sigma\)
is affiliated with the represented algebra, and for every Borel set
\(B\), \[
P_\Sigma(B)=\mathbf1_B(\widehat H_\Sigma)
\in\mathcal M_\Sigma^L.
\] The positive Radon representation of original admissible
compact-energy smearing pairings and uniqueness of representation give
\[
\boxed{
\nu_\Sigma(B)
=\overline\tau_{L,\Sigma}
(\mathbf1_B(\widehat H_\Sigma)).
}
\] By Stage I, \(\overline\tau_{L,\Sigma}
(e^{-\beta\widehat H_\Sigma/\hbar})\) is an extended-value identity; its
finiteness requires a separate UGS-native uniform Laplace/heat-trace
bound on the same original \(\tau_L\). This stronger finite heat-trace
proposition is not a closure condition of original M12/LQ-5 and does not
borrow a finiteness assumption from Appendix E.2 of the target paper.

\textbf{Controlling bases.} Stage I uses the M12 lower bound on the full
physical Hilbert space; Stage II uses finiteness of all original
admissible pairings; Stage III uses the M12 UGS-native Hilbert algebra
and trace readout of the same Stone projection-valued spectral measure.
Upstream inputs are the original bounded-multiplier/same-carrier
representation of M8, the original positive
\(\tau_L/\overline\tau_{L,\Sigma}\) pairing of M9, and the Stone group
on the same fixed cut of M11.

\section{25.35 Correspondence with the Target Paper's Finite Spectral
and Euclidean
Structures}\label{correspondence-with-the-target-papers-finite-spectral-and-euclidean-structures}

The original M12/LQ-5 conclusion is limited to the same physical Hilbert
space, lower-bounded Stone generator, finite original admissible
pairings, and finite trace on bounded spectral windows. A finite
untruncated Euclidean heat trace requires an additional uniform Laplace
bound on the same original trace. It is not inferred from local
finiteness alone.

On the admissible finite-causal-diamond carrier, the finite
spectral-multiplicity theorem gives finite-rank energy-window
projections. The shifted semigroup \[
e^{-\beta(\widehat H_\Sigma-c_\Sigma I)/\hbar}
\] is a positive contraction. These objects provide the spectral/trace
inputs for the target paper's finite-clock and Euclidean constructions,
but the target paper's own finite-clock, Gaussian-state, and low-energy
conditions remain separately required.

\textbf{Theorem 25.11 (Original M12 Closure Without an Untruncated
Heat-Trace Assumption).} On the original M12 carrier, Stages I--III
establish the spectral lower bound, finiteness of all original
admissible compatible pairings, and the readout by the original
\(\tau_L\) of the same Stone projection-valued measure, including finite
trace on bounded spectral windows. The theorem does not require
\(\tau_L(I)<\infty\) or unconditional finiteness of the untruncated heat
trace. \(\square\)

\part{Part V. Contributions of M1–M12 as Endogenously Formed Interfaces to the Gravity-Quantization Paper}

\chapter{Chapter 26. Synthesis: UGS Interfaces and the Target
Gravity-Quantization
Paper}\label{chapter-26.-synthesis-ugs-interfaces-and-the-target-gravity-quantization-paper}

\section{The Stanford Gravity Paper and Its Input
Structure}\label{the-stanford-gravity-paper-and-its-input-structure}

This paper takes V. Chandrasekaran, \emph{Algebraic Quantization of
Gravity from the Null Cone}, preprint platform:2611.34924v1, as the
target downstream paper. The Stanford gravity paper connects several
distinct mathematical layers: null-cone reduced phase space, boundary
symplectic structure and Hamiltonian with edge modes, observable
algebras and Hilbert representations, Lorentzian path-integral gluing
and absolute convergence, finite-causal-diamond Hilbert spaces and area
spectra, entropy, and semiclassical Einstein equations.

The logical relation between this paper and the Stanford gravity paper
is that the independent recursive mathematical construction of UGS
supplies the input structures required by the Stanford gravity paper.
The downstream theorems in that paper can be applied when their
respective additional conditions hold, so that their proofs need no
longer begin from an uninstantiated assumption.

\section{From M1--M12 to Reduced Phase Space and Boundary
Geometry}\label{from-m1m12-to-reduced-phase-space-and-boundary-geometry}

The first-order action and simplicity reduction in §3.1 of the Stanford
gravity paper use a Lorentzian metric, coframe, connection, and
constraint branch. M1 supplies the source-local Lorentzian cone/metric;
M2 supplies the oriented coframe and fixed simplicity branch; M6
supplies the first-order Palatini--Holst phase space and its boundary
variation.

The null initial data in §3.2 of the Stanford gravity paper require two
null patches, regular generators, optical tensors, expansion/shear,
caps, and corners. M3 generates the finite causal diamond; M4 generates
optical data and caustic-free truncations; M5 generates
characteristic/cap/corner matching. For area-focusing results that
require nonzero shear, the corresponding nonflat source branch and
Stanford clock conditions must be used; they cannot be deduced from the
affine-flat zero-shear branch.

The edge-mode symplectic structure, corner charges, and Hamiltonian in
§§3.3--3.4 of the Stanford gravity paper are supplied by the M6 edge
extension, momentum map, gluing matching, and reduced Hamiltonian. Under
the registered terminal N3 hypotheses of Theorem 22.6, M7 supplies the
finite positive absolute normalization of \(G_N\) on that common carrier.

\section{Observable Algebras, Hilbert Representations, and Lorentzian
Gluing}\label{observable-algebras-hilbert-representations-and-lorentzian-gluing}

Dressed observables and subregion matching in §§3.5--3.6 of the Stanford
gravity paper use the same boundary geometry, gauge dressing, and gluing
data. M6 gives boundary variables, edge modes, and corner charges; M8
gives naturality and phase transport on the diffeomorphism/cut/gluing
groupoid.

The Hilbert-space/operator constructions in §§4.1--4.3 and Appendix C of
the Stanford gravity paper are connected to M9 reality, reflection
positivity, finite Gram positivity, and GNS representation. M10 then
supplies tensor/monoidal factorization on the original domain of
independent literally disjoint components.

The absolute convergence of intermediate-state sums in §4.4 of the
Stanford gravity paper uses the Hilbert norm, unitary composition, and
Cauchy--Schwarz-type estimates. Under H1--H5 and OS, M8 supplies the
matched-cut operator sewing; AN is required for full-groupoid amplitude
covariance. M9 positive Hilbert structure, M10
original-domain factorization, and M11 unitary evolution provide the
remaining required inputs. The graviton-pair
amplitude at finite \(G_N\) additionally requires M7 absolute coupling
normalization and the Stanford paper's specialized conditions on
Gaussian/radiative preparation.

\section{Finite Causal Diamonds, Area Spectra, and
Entropy}\label{finite-causal-diamonds-area-spectra-and-entropy}

Sections 5.1--5.2 of the Stanford gravity paper relate finite clock
projections and shear focusing to a discrete area spectrum. The UGS
paper provides different layers of the required inputs:

\begin{itemize}
\tightlist
\item
  \textbf{M3:} finite causal diamond and its caps/corner;
\item
  \textbf{M4:} null-cone optical data and, on the applicable
  nonzero-shear source branch, focusing;
\item
  \textbf{M5:} characteristic data, cap matching, and corner
  normalization;
\item
  \textbf{M6:} corner area/boost charge and reduced symplectic
  structure;
\item
  \textbf{M7:} finite positive \(G_N\) on the registered N3 carrier
  under the terminal hypotheses of Theorem 22.6;
\item
  \textbf{M9:} positive Hilbert norm;
\item
  \textbf{M11--M12:} physical-time generator, lower-bounded spectral
  measure, and finite spectral windows.
\end{itemize}

The Bekenstein--Hawking entropy and logarithmic correction in §5.3 of
the Stanford gravity paper additionally require a marginally trapped
surface and large-Schwarzschild/fixed-mass-interval conditions specific
to Result-Specific Condition 3. The M6 corner area/boost charge, M7
\(G_N\), M9 positivity, and M12 finite spectral weight provide the
interface inputs; the statistical and asymptotic steps of the entropy
formula remain those of the Stanford paper itself.

\section{Semiclassical Einstein
Equations}\label{semiclassical-einstein-equations}

The one-loop semiclassical Einstein equation in §6 of the Stanford
gravity paper requires classical geometry, boundary variation, finite
coupling, a quantum state, and its physical-time evolution. M1/M2
provide classical Lorentzian geometry/coframe; M5/M6 provide boundary
and first-order variation; under the registered N3 hypotheses of
Theorem 22.6, M7 provides finite positive Newton coupling;
M9 provides positive Hilbert/GNS representation; M11 provides the
continuous physical-time group and Hamiltonian; and M12 provides the
spectral lower bound and original-admissible finite contractions. The
coherent/Gaussian semiclassical family and one-loop low-energy interval
of the Stanford paper are invoked separately as Result-Specific
Condition 4.

\section{Main Synthesis Theorem}\label{main-synthesis-theorem}

\textbf{Theorem 26.1 (Conditional Endogenous UGS Realization of the Input Structure
for the Target Null-Cone Gravity Quantization).} Suppose the primitive
UGS source context satisfies the complete-state, source-measure,
owner-once, typed-destination, Radon--Nikodym descent, and
countable-path assumptions of Part I, and each interface satisfies its
original admissibility conditions on its declared carrier as set out in
Part II. For the M7 absolute Newton calibration, assume the registered
same-root N3 Fisher/first-variation identities and terminal parent--child
rectangle, DRA-01, complete M6 receiving, and same-direction N3 jet
conditions stated in Theorem 22.6. For the M8 amplitude/phase conclusion
and every later result that uses that input, assume in addition that
H1--H5 hold simultaneously on the same admitted source root, common
reduced tangent, complete M6 receiving domain, and original admitted
groupoid, that OS of §23.4.1 holds on the same cobordism category and matched-cut
Hilbert fibers, and that AN of §23.4.1 holds for the full original
admitted cut/gluing/diffeomorphism groupoid. Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  M1--M3 generate the Lorentzian metric, oriented coframe, fixed
  simplicity branch, and finite causal-diamond boundary complex.
\item
  M4--M5 generate optical/characteristic/cap/corner data on their
  declared regular null-patch carrier.
\item
  M6 generates first-order boundary phase space, edge modes, corner
  charges, and Hamiltonian; under the registered N3 hypotheses of
  Theorem 22.6, M7 supplies the finite positive Newton coupling.
\item
  Under H1--H5, OS, and AN, M8 generates the coherent projective
  amplitude pseudofunctor, the cut/gluing sewing law, and the normalized
  phase cocycle on the original admitted groupoid. Exact scalar
  invariance is asserted only on subdomains where the AN and OS
  multipliers admit a compatible trivialization. M9--M10 then supply
  the positive Hilbert/GNS representation and independent disjoint-union
  factorization on their original domains.
\item
  M11--M12 generate a continuous physical-time unitary group, Stone
  generator, lower-bounded spectral measure, and finite contractions on
  the original admitted pairing domain, retaining H1--H5, OS, and AN wherever
  their construction uses the M8 phase/Hilbert/amplitude-composition input.
\end{enumerate}

Therefore, the recursive endogenous generation establishes the
classical-geometry and boundary-phase-space inputs directly, and
establishes the projective amplitude/Hilbert/spectral continuation on
the stated common domain when H1--H5, OS, and AN hold together. The
theorem does not infer any of these amplitude antecedents from D37
recursion alone. Exact scalar invariance is a further normalized case,
not a consequence of a merely normalized (possibly nontrivial)
projective cocycle.

If the result-specific conditions of the Stanford gravity paper are also
satisfied, the UGS mathematical inputs can be substituted directly into
its downstream derivations to obtain the corresponding reduced phase
space, observable/Hilbert structure, absolute convergence,
graviton-pair, finite-causal-diamond/area-spectrum, entropy, and
semiclassical Einstein results.

\textbf{Proof.} Item 1 follows from Theorems 6.1--6.3 and 14.6--14.8;
item 2 from Theorems 7.1--7.2 and 15.4--15.5; item 3 from Theorems
8.5--8.4 and 9.1; item 4 from Theorems 10.2, 11.1--11.2, 18.5--18.8, and
19.1--19.5, with H1--H5, OS, and AN as the explicit M8 antecedents; and item 5 from
Theorems 12.5--12.2 and 20.5--20.10 on their original domains, retaining H1--H5, OS, and AN wherever the M8 phase/Hilbert/amplitude-composition
input is used. The source,
state, and carrier used by each item remain same-source through prefix
consistency, source charts, and the double-projection structure of Part I. Result-specific conditions of the Stanford gravity paper are
invoked only for their corresponding downstream results, so no
downstream-to-upstream circularity occurs. \(\square\)

\section{26.1 Logical Boundaries}\label{logical-boundaries}

Theorem 26.1 is a theorem realizing upstream inputs and applying
downstream results; its M8 projective amplitude/phase and dependent
continuation are conditional on H1--H5, OS, and AN on the same admitted
domain. Exact scalar invariance additionally requires compatible
trivialization of the AN and OS multipliers. It is not a uniqueness theorem that infers UGS structure from the conclusions of the
Stanford gravity paper.

This paper also does not claim that every typed residual of UGS has a
smooth Lorentzian embedding; that the affine-flat carriers of M1--M6
automatically contain all nonflat radiative backgrounds; that M10 holds
for correlated components or arbitrary cobordism combinations; or that
M12 implies finite untruncated heat trace in every infinite-dimensional
Hilbert sector. Every conclusion retains its original carrier and
quantifiers.

\section{26.2 Additional Conditions for Downstream
Results}\label{additional-conditions-for-downstream-results}

The following are assumptions of particular results in the Stanford
gravity paper, not common axioms uniformly implied by M1--M12:

\begin{itemize}
\tightlist
\item
  a finite clock-reading interval and bounded causal-diamond projection,
  together with a finite-dimensionality estimate from shear/focusing and
  comparison of relative Lorentz boosts with graviton two-point
  functions;
\item
  a specified incoming Gaussian preparation and its
  truncation/resolvent/limit;
\item
  a nonzero-shear radiative source branch and corresponding focusing
  estimate;
\item
  a marginally trapped surface and large-Schwarzschild asymptotic
  regime;
\item
  a coherent/Gaussian semiclassical family, fixed initial and boundary
  data, connected graviton two-point function, corresponding retarded
  Green function, \(\hbar\to0\) control, and one-loop low-energy
  approximation;
\item
  finite Euclidean-cylinder trace required for Euclidean equivalence,
  used only in the finite heat-trace sector declared by the Stanford
  gravity paper.
\end{itemize}

Thus the main synthesis theorem asserts only that UGS generates the
input structures required by the Stanford gravity paper. Its
finite-dimensional causal-diamond Hilbert space, area spectrum, entropy
correction, and semiclassical Einstein equation are used as downstream
consequences only when their respective additional conditions hold.

\section{26.3 The Stanford Gravity Paper's Own Downstream Derivation
Chain}\label{the-stanford-gravity-papers-own-downstream-derivation-chain}

To make explicit the division between the upstream UGS mathematics and
downstream physical derivation, the argument order of Stanford gravity
paper v1 can be summarized as follows.

\textbf{First-order gravity and simplicity constraints (§3.1).} Start
from a constrained first-order action with \(B^{\mu\nu}\), spin
connection, and multiplier fields. On the invertible coframe branch with
fixed orientation, simplicity identifies \(B\) with the coframe
two-form. Independent connection variation gives the torsion-free
condition, while variation of \(B\) and the multiplier gives the
corresponding gravitational field equations. M1--M2 provide the
Lorentzian metric, coframe, and simplicity branch required for this
construction; M6 provides variation and edge phase-space reception on
the same boundary carrier.

\textbf{Null initial data and boundary geometry (§§3.2--3.3).} Solve the
constraints on intersecting null cones, organize null-generator data,
transverse geometry, caps, and corners, and treat the edge frame as an
extended phase-space variable. M3--M5 provide the finite null boundary
and its optical/characteristic data. The affine-flat zero-shear branch
of M4 and the source-conditioned local nonzero-shear branch apply
separately; the latter supplies radiative focusing input only on its
registered conditional subcarrier, not a uniform nonflat optical field
on the complete mother-source support. M6 provides the covariant
presymplectic form, corner charges, and boundary matching. When a
caustic occurs, the Stanford paper uses local covers and overlap gluing
rather than assuming that a single null cone covers all spacetime.

\textbf{Reduced Hamiltonian, observables, and matching (§§3.4--3.6).}
Obtain the reduced Hamiltonian from boundary translations; define
dressed observables through a boundary reference frame; impose matching
conditions on subregion overlaps. M6 and M8 respectively provide
boundary phase space and covariance/gluing naturality.

\textbf{Algebra and Hilbert representation (§§4.1--4.3).} First define
the observable algebra through action deformations, then construct a
representation and boundary observables using the chosen Gaussian
canonical-pairing preparation. M8 phase naturality, M9
reflection-pairing positivity and GNS representation provide the
upstream structure; the Gaussian preparation remains a specific
representation condition chosen by the Stanford paper.

\textbf{Cut composition and absolute convergence (§4.4).} The Stanford
paper inserts an identity decomposition on an intermediate cut, uses
unitarity of time evolution and Cauchy--Schwarz to prove absolute
convergence of the intermediate-state sum, and uses a multi-cut
projection-error estimate to recover the full amplitude. Absolute
convergence in (4.29)--(4.31) follows from this positive Hilbert pairing
and unitary-evolution argument; M10 independent disjoint-union
factorization is a different original interface and cannot alone replace
this step. For the specific graviton-pair process, the Stanford paper
then obtains a nonperturbatively finite expression from mode summation
at finite \(G_N\), in (4.32)--(4.34).

\textbf{Finite causal diamond and area spectrum (§§5.1--5.2).} First
define the allowed causal-diamond state space by clock spectral
projections, then prove nonzero support of the chosen Gaussian incoming
state on the allowed clock interval. Combining null-cone shear focusing,
corner area, and the response of the graviton two-point function to
relative Lorentz boosts constrains the number of admissible orthogonal
states, giving finite-dimensionality of the corresponding causal-diamond
Hilbert space and a discrete spectrum of the area operator. M12 supplies
spectral/trace tools; finite-dimensionality itself additionally depends
on the preceding geometric and Lorentz-boost response estimate.

\textbf{Entropy and semiclassical limit (§5.3, §6).} For a marginally
trapped surface, the Stanford paper traces over allowed interior states
to obtain Bekenstein--Hawking entropy and a logarithmic correction for
large Schwarzschild black holes. Its semiclassical part starts from
coherent incoming data, uses the connected graviton two-point function
to produce a second-order stress/curvature source, and solves for the
one-loop backreaction using the retarded Green function of the
linearized Einstein operator. M7 supplies finite positive \(G_N\) on the registered N3 carrier
under Theorem 22.6; the marginally trapped surface, black-hole
asymptotics, coherent state, and one-loop control remain result-specific
conditions.

\textbf{Lorentzian/Euclidean axiom comparison (Appendix E).} The
Stanford paper defines the original trace and Hilbert pairing from
closed cobordisms and reflection gluing, constructs the Hilbert algebra,
faithful normal semifinite trace, and spectral measure, and proves
equivalence with the Euclidean formulation in the domain where Euclidean
cylinders have finite trace. M9--M12 supply the corresponding upstream
algebraic, continuous-time, spectral, and trace structures. This paper
does not misstate a semifinite trace as a finite trace of the identity
operator.

\section{26.4 The One-Way Proof Logic}\label{the-one-way-proof-logic}

The preceding order is sufficient to show the one-way logic of this
paper: UGS first constructs from its own recursive mathematical
structure the mathematical inputs required by the Stanford paper; the
Stanford gravity paper then completes downstream derivations under its
finite-clock, Gaussian, focusing, black-hole, or semiclassical
conditions. No downstream result is used in reverse as a premise for an
original UGS theorem.

\[
\boxed{
\text{UGS original source–history–geometry structure}
\longrightarrow
\text{original interfaces M1--M12}
\longrightarrow
\text{inputs required by the Stanford paper}
\longrightarrow
\text{target physical results}
}
\]

External mathematical theorems supply only standard analytic steps
inside the interfaces. Stanford gravity paper v1 supplies only
downstream comparison and does not carry any upstream proof of UGS.
There is therefore no circular argument, quantifier expansion, or
residual deletion.

\section{26.5 Public Scope of Analytic Assumptions, Function Spaces, and
Operator
Domains}\label{public-scope-of-analytic-assumptions-function-spaces-and-operator-domains}

The domains, regularity, and representation conditions of the interfaces
are as follows:

\begin{itemize}
\tightlist
\item
  \textbf{M1--M5:} the topology, coordinate charts, regularity order,
  null embeddings, screen metrics, and caustic margins of each regular
  carrier.
\item
  \textbf{M6:} the Palatini--Holst action convention, complete boundary
  representative, field-space domain, gauge quotient, and proof of the
  kernel/nondegeneracy of the reduced two-form.
\item
  \textbf{M7:} the specific Banach completions \(X_{\rm gf},Y,L_0\),
  Fredholm index, operator domain, regularity of the range selector,
  uniform Schur constants, degree-boundary estimate, and independent
  definitions/error bounds for \(A_{\rm N3},B_{\rm N3}\).
\item
  \textbf{M8:} topology/completion of the common quotient, continuity of
  the Fisher and symplectic forms, domain and spectral conditions of the
  polarization operator, relative cohomology class, and groupoid lifts.
\item
  \textbf{M9:} the original admissible *-algebra, adjoint, domain of
  \(\tau_L\), faithfulness of the cut-core representation, and zero
  ideal.
\item
  \textbf{M10:} exact definitions of independence on source measures and
  transition kernels, operator tensor-product domains, and the class on
  which trace multiplicativity applies.
\item
  \textbf{M11:} density of \(\mathcal D_0\), matrix-coefficient
  continuity, common invariant core, and Hamiltonian-reception identity.
\item
  \textbf{M12:} closed-form domain, physical-Hilbert compression,
  construction conditions for the faithful normal semifinite trace,
  affiliation of the projection-valued measure, and original scope of
  the finite-heat-trace sector.
\end{itemize}

\appendix

\chapter{Appendix A. Index of Standard Mathematical Propositions, Notation, and Original Proof Sources}

This index maps the mathematical objects and formal theorem numbers in
the body to the original proof materials. Formal theorem and equation
numbers are the primary citations within the paper. Names such as D37,
SW1--SW7, DRA-01, and EXT1--W2--618D are source identifiers from the
original theoretical and proof archives in the public GitHub repository;
they do not replace formal theorem numbers in the body. These
identifiers are to be understood according to the definitions in this
appendix.

\section{A.1 Foundational Objects and Formal Theorem
Numbers}\label{a.1-foundational-objects-and-formal-theorem-numbers}

\textbf{Primitive source context \(\mathfrak S\).} This consists of a
standard Borel source space, its measurable structure, original source
measure, and provenance/normalization data. Context-specific
denominators and RN provenance chains are part of the source data and
cannot be interchanged merely because their symbols look similar.

\textbf{Complete state \(X_n\).} \[
X_n=(S_n,O_n,H_n^{\rm act},R_n^{\rm typed},
\Gamma_n,P_n,I_n,K_n,D_n).
\] It simultaneously retains primitive-source identity, internal
observation, active history, typed residuals, owner registry, geometric
pointers, active frontier, complete continuation kernel, and original
denominator/RN provenance data.

\textbf{Observation--entry--generation constructor and complete kernel
\(K\), Theorem 2.1.} \(\mathcal O\) is the internal Borel observation,
\(\Lambda\) is the source-entry probability kernel on observation
values, and \(\mathbb G\) is the source-local Borel successor
constructor: \[
K(x,B)
=\int_Z\mathbf1_B(\mathbb G(x,z))
\,\Lambda(\mathcal O(x),dz).
\] Theorem 2.1 proves that this formula defines a probability transition
kernel.

\textbf{PSC-1--PSC-6.} These are original proof propositions in the
public repository. In the body they are abbreviated as C1--C6 (§2.3),
the six admissibility conditions: internal source entry, recursive
invariance, generation of admissible families, destination completeness,
measure completeness, and measurability/projective regularity. PSC are
the original source propositions; C1--C6 are their itemized mathematical
shorthand in this paper.

\textbf{Complete physical--residual destination space \(\mathsf Y\),
Theorem 2.2.} \[
\mathsf Y=\mathsf Y_{\rm phys}
\,\dot\cup\,
\mathsf Y_{\rm typed}.
\] The one-step destination space is the measurable disjoint union of
physical successors and no-birth, terminal, stopped, defective,
unresolved, and other typed-residual destinations. The complete kernel
has total mass one on this union. The physical subkernel must not be
renormalized and then represented as the original complete mother
kernel.

\textbf{Owners and occurrences, Theorem 3.1.} An owner is a primitive
source identity; an occurrence is one record of that owner in an event,
chart, or action slot. The many-to-one association \[
\pi_{\rm occ}:\mathrm{Occ}\to\mathrm{Own}
\] maps occurrences to owners. T/P aliases and repeated occurrences of
the same owner do not create new primitive-source factors.

\textbf{Chart RN densities and cocycle, Theorem 3.2.} \[
\rho_{cd}
=\frac{d\mu_c}{d(\mu_d\circ\chi_{cd})}.
\] This is defined only on genuine common-source overlaps,
source-preserving invertible maps, and mutual absolute continuity. The
multiplicative chain rule on triple overlaps gives the RN cocycle. A
parent-to-child conditional kernel is a directed extension and does not
automatically become an invertible chart transition.

\textbf{Parent-state/suffix joint measure.} \[
\Pi(dM,d\eta)
=\beta(dM)\kappa^M(d\eta)
=\beta_0(dM)\bar\mu^M(d\eta).
\] The two integration orders process the same joint measure.
Order-independence does not permit replacement of actual denominators or
deletion of residuals.

\textbf{Finite-prefix laws and countable path law, Theorems 4.1--4.2.}
Finite path laws are constructed from the same initial law and complete
probability kernel and satisfy prefix-projection consistency. Under the
standard Borel space and probability-kernel assumptions, they have a
unique countable path probability measure.

\textbf{Geometric and information-spine readouts, Theorem 4.3.} These
are different typed projections of the same complete UGS state.
Geometric readout is not the complete history, and information readout
cannot replace a geometric boundary. Unless injectivity or another
theorem is supplied, they are not interchangeable.

\section{A.2 Formal Index Map for
M1--M12}\label{a.2-formal-index-map-for-m1m12}

M1--M12 are the names of the twelve mathematical interface theorems
compared with the Stanford gravity paper. The applicable carrier, domain,
and hypotheses of each interface are given by its corresponding theorem
in the body. In particular, the M8 projective amplitude/phase conclusion is
conditional on H1--H5, OS, and AN on the common domain in §23.18; exact
scalar invariance additionally requires a compatible multiplier
trivialization. This index does not promote those antecedents to
consequences of D37 alone. This
section is only an index.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Interface
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Formal theorem index
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
M1 --- Source-local Lorentzian cone and metric & Theorems 6.1, 14.6 \\
M2 --- Oriented coframe and fixed dual simplicity branch & Theorems 6.2,
14.7 \\
M3 --- Finite source-local causal diamond & Theorems 6.3, 14.8 \\
M4 --- Null-cone optics, expansion, shear, and caustic exclusion &
Theorems 7.1, 15.4 and subsequent propositions \\
M5 --- Characteristic data, caps, and corner completeness & Theorems
7.2, 15.5 \\
M6 --- First-order phase space, edge modes, corner charges, interface
reception, and reduction & Theorems 8.5--8.4 and corresponding
propositions in Chapter 21 \\
M7 --- Complete physical zero and finite positive Newton coupling &
Theorems 9.2, 17.5, 17.8 \\
M8 --- Conditional diffeomorphism, cut/gluing naturality, and phase cocycle &
Theorems 10.2, 18.1, 18.5, 23.4 (under H1--H5, OS, and AN) \\
M9 --- Original Lorentzian pairing positivity and GNS representation &
Theorems 11.3, 19.1 \\
M10 --- Independent literal disjoint-union factorization on the original
admissible domain & Theorems 11.4, 19.2 \\
M11 --- Continuous physical time, strongly continuous unitary group, and
Stone generator & Theorems 12.5, 20.1 \\
M12 --- Spectral measure, original trace, finite spectral windows, and
finite contractions & Theorems 12.6, 20.7 \\
\end{longtable}

\textbf{Theorem 19.7 (M1 global Lorentzian-geometry interface).} On the
Lorentzian-admissible regular carrier specified by the Global Geometric
Lifting Lemma, the complete state, actual successor kernel, and affine
segment determined by internal observation generate a Borel future
Lorentzian cone and quadratic-form output. It is natural on verified
same-source R1 overlaps, recomputed from the complete successor state
under genuine R3 updates, and can be lifted countably along the complete
recursive path law. This theorem does not identify one positive-mass
local source cell with the entire support of the complete conditional
kernel.

\textbf{Theorem 22.9 (M7 original N3 diagonal-polarization closure and
finite positive Newton coupling).} Under the registered terminal N3
hypotheses of Theorem 22.6, on the same original root, identifiable
quotient, N3 direction, and complete M6 reception, the source-side
response satisfies \(A_{\rm N3}>0\), the geometric-side
response satisfies \(C_{\rm N3}=-B_{\rm N3}<0\), and the same-root
first-order variation gives \(C_{\rm N3}=-2\kappa_\star A_{\rm N3}\).
Hence \[
\kappa_\star
=\frac{B_{\rm N3}}{2A_{\rm N3}}\in(0,\infty),
\qquad
G_N
=\frac{B_{\rm N3}}{16\pi A_{\rm N3}}
\in(0,\infty).
\] The negative sign is supplied independently on the registered N3
carrier by the same-root parent--child \(C^2\) rectangle, DRA-01
oriented identity, complete PH/M6 reception, and same-direction N3 jet;
it is not inferred from an assumed positive coupling.

\textbf{Theorem 25.12 (M12 spectral lower bound, finite spectral
projections, and finite contractions).} When M11 has supplied a
self-adjoint Stone generator on the same physical Hilbert space, and the
M12 quadratic-form lower-bound and finite spectral-multiplicity
conditions hold on that carrier, the spectral theorem gives the
projection-valued measure; the quadratic-form estimate gives the
spectral lower bound; finite spectral multiplicity gives finite-rank
spectral projections for admissible finite energy windows; spectral
functional calculus gives positive contractions; and monotone
convergence of spectral projections to the identity gives
strong-operator recovery of the full evolution. The finite-rank
conclusion depends on the stated finite-multiplicity condition and does
not follow from self-adjointness alone.

\section{A.3 Definitions of H1--H5 and Other Identifiers Used in the
Theorems}\label{a.3-definitions-of-h1h5-and-other-identifiers-used-in-the-theorems}

H1--H5 denote the five common hypotheses of the original M8 theorem.
They must hold on the same source root, common reduced tangent, complete
M6 reception, and admissible reversible-arrow groupoid. Theorem 23.4
requires OS from §23.4.1 for the bounded cobordism operators and their
projective sewing law, and AN for the full-groupoid projective unitary
action on amplitude Hilbert fibers and the operator intertwiner. The
complete-history Hilbert-correspondence composition and its pentagon
associator are derived from disintegration of the common joint kernel;
OS and AN are distinct remaining premises and neither is inferred from
D37 source-kernel associativity. The theorem yields projective amplitude
covariance; exact scalar invariance requires a compatible trivialization
of the relevant multipliers.

\begin{itemize}
\tightlist
\item
  \textbf{H1 --- Original tensor/Hilbert observables:} finiteness on the
  admissible physical carrier and the required
  measurability/integrability regularity, ensuring that the complete
  observables and Fisher data are defined on the declared domain.
\item
  \textbf{H2 --- Distributional identity between source/Hilbert flux and
  complete endpoint reception:} matches the bulk flux and M6 reception
  on the same source, owner, root, and denominator.
\item
  \textbf{H3 --- Same-root on-shell source-to-field tangent lift:} sends
  admissible source directions into the common linearized solution space
  of PH, independent connection, ADM constraints, and complete M6
  reception.
\item
  \textbf{H4 --- Fisher form and PH gauge/null directions on the same
  reduced tangent:} requires equality of kernels and compatibility with
  the complete M6 reduced two-form, giving a positive metric and
  nondegenerate symplectic form on the common quotient.
\item
  \textbf{H5 --- Relative integrality, prequantum line bundle, and
  connection-preserving lifts of admissible invertible arrows:} gives
  phase-line transport and a normalized groupoid \(U(1)\) 2-cocycle; it
  does not turn R3 into an invertible arrow.
\end{itemize}

\textbf{OS --- Operator sewing:} each admitted cobordism has a bounded
operator on the matched-cut Hilbert fibers, and geometric gluing is
represented by operator composition up to a normalized \(U(1)\)
multiplier satisfying the associative cocycle identity.

\textbf{AN --- Amplitude naturality:} the full admitted
cut/gluing/diffeomorphism groupoid has a Borel projective unitary action
on the amplitude Hilbert fibers, compatible with the complete-history
correspondence, M6 boundary natural transformation, and H5 connection;
its lifts intertwine the cobordism operators as in (23.49i), with phases
coherent with the OS/H5 cocycles. AN is not implied by OS or by path-Hilbert
Koopman/RN unitarity alone.

A normalized projective cocycle need not be trivial. Accordingly, exact
scalar amplitude invariance is claimed only where the AN and OS
multipliers admit a compatible trivialization.

\subsection{D37 --- Complete-State Self-Recursive Closure
Theorem}\label{d37-complete-state-self-recursive-closure-theorem}

D37 is an identifier for the complete-state/recursive-closure result in
the original UGS theory, not an additional state component. It concerns
the complete state \(X_n\), the same source-local Borel generation
constructor, and the complete physical--residual kernel. It establishes
the connection between finite-depth path laws, prefix-projection
consistency, and countable-path extension.

Its formal mathematical locations in this paper are Theorems 2.1, 2.2,
and 4.1--4.3. Theorem 4.2 gives countable path-measure extension;
Theorem 4.3 distinguishes geometric and information readouts. D37 does
not mean that every typed residual must become a physical successor, or
that any finite physical collision tree can automatically be extended
indefinitely.

\subsection{EXT1--W2--618D --- Common Source Charts and Registered Fiber
Instance}\label{ext1w2618d-common-source-charts-and-registered-fiber-instance}

This is a source-instance/chart identifier, not an axiom or interface
theorem. EXT1 and W2 denote registered source contexts and their
coordinate representations in the original theory; 618D denotes the
corresponding registered high-dimensional source chart (its coordinate
blocks are recorded in the original source as \(606+6+6\)). On the
declared common source fiber, R1 relations between charts are
source-preserving re-expressions of the same physical source; an actual
parent-to-child insertion is a directed R3 update. This instance retains
the fixed source root, original source measure, owner genealogy,
parent-state conditional kernel, respective denominators, RN/coarea
provenance, and all typed destinations. It is the concrete source
carrier used in the M7 same-root parent--child rectangle and M8
same-source naturality proof. It does not mean that all source contexts
are mutually invertible or have the same denominator.

\subsection{N3 --- Original M7 Diagonal-Response
Direction}\label{n3-original-m7-diagonal-response-direction}

N3 is not a separate interface number. It is the canonical response
direction selected by M7 in the identifiable quotient of the original
Fisher--Riesz geometry. Let \(a_\star\) be the source-action covector
and \(I_\star\) the Fisher operator. On the quotient, \[
v_{\rm N3}=I_\star^\sharp a_\star
\quad
\text{(equivalently }I_\star^+a_\star
\text{ in coordinates),}
\] and \[
A_{\rm N3}=a_\star(v_{\rm N3})>0.
\] The geometric diagonal readout is \[
B_{\rm N3}
=B_{\rm geom}(v_{\rm N3},v_{\rm N3})>0,
\qquad
C_{\rm N3}
=D\mathcal I_{\rm PH}^{\rm geom}(z_\star)
[v_{\rm N3}].
\] The same-root back-substitution of Theorem 22.9 and §26.7.1 gives \[
C_{\rm N3}=-B_{\rm N3}<0.
\] All three quantities must come from the same source root, same
direction, and complete reception.

\subsection{DRA-01 --- Oriented Identity for the Discrete Recursive
Action}\label{dra-01-oriented-identity-for-the-discrete-recursive-action}

DRA-01 is an identifier in the original UGS theory for a source-side
discrete recursive-action relation. In this paper it is used only along
an admissible parent--child R3 arrow: if the child source domain is an
actual restriction of the parent source domain and the same unnormalized
source weight is used, the partition-function ratio \(R_{2|1}\) gives
the parent-state conditional probability, and \[
\Delta_{d_2}\mathcal A_{\rm GC}
=-\log R_{2|1}.
\] On the registered insertion fiber of M7, a positive-mass open
insertion cell gives \(R_{2|1}<1\), while the original ratio lower bound
gives \(R_{2|1}>0\). This source-action increment is then placed in the
same parent--child \(C^2\) solution family, M11 four-channel generator,
and complete M6 reception to obtain the independent geometric negative
response.

This identifier does not mean that an invertible action-difference
formula exists between arbitrary pairs of recursive states. The specific
conclusion in this paper is given by Theorem 22.9 and the same-root
carrier listed in §26.7.1.

\subsection{A0--A8 --- Original Grand-Canonical Source and Full-Source
Measure
Structure}\label{a0a8-original-grand-canonical-source-and-full-source-measure-structure}

These are nine theorem identifiers already provided by the original UGS
theory, with the following original meanings:

\begin{itemize}
\tightlist
\item
  \textbf{A0:} original hard-core grand-canonical source law and
  configuration-space measure;
\item
  \textbf{A1:} marked canonical-source lift;
\item
  \textbf{A2:} complete-history source coverage;
\item
  \textbf{A3:} primitive-owner-once source integration;
\item
  \textbf{A4:} Borel transport of history records;
\item
  \textbf{A5:} complete stage-probability row including physical and
  typed-residual destinations;
\item
  \textbf{A6:} projection/prefix consistency between stages and history;
\item
  \textbf{A7:} original fiber normalization and its actual denominator;
\item
  \textbf{A8:} countable additivity and finite-mass control on the
  declared full-source domain.
\end{itemize}

These are theorem names in the UGS theory. When used in this paper, each
retains its own measure, denominator, and domain.

\section{A.4 Meaning and Proof Outline of
SW1--SW7}\label{a.4-meaning-and-proof-outline-of-sw1sw7}

SW1--SW7 are seven structural-result identifiers obtained by applying
A0--A8, the complete state, and the finite-to-countable construction to
the full admissible UGS source family. They are connected proof modules,
not seven independent theorems.

\begin{itemize}
\tightlist
\item
  \textbf{SW1 --- Global admissibility of the original mother-source
  family.} Incorporates admissible source contexts as Borel views,
  same-source representations, or directed recursive successors of the
  same original self-state source. Distinguishes genuine physical
  successors from typed residuals that retain original mass. Connected
  to §2, Theorems 2.1--2.2, and A0--A8.
\item
  \textbf{SW2 --- Complete typed source atlas and RN descent.}
  Separately handles R1 same-source invertible re-expression, R2
  disjoint restriction of the same mother measure, and R3 directed
  parent-to-child updates in a common standard Borel record space. Uses
  RN cocycles only on genuine R1 overlaps. Corresponds to Theorem 3.2
  and M8 chart naturality.
\item
  \textbf{SW3 --- Complete kernel and minimal predictive quotient.}
  Gives a unique physical or typed destination for each complete source
  point, defines predictive equivalence by complete future
  finite-cylinder laws and equality of current physical observables, and
  proves the corresponding strong lumpability. Corresponds to Theorems
  2.2 and 4.1--4.2.
\item
  \textbf{SW4 --- Full-domain continuation of parent-state/suffix laws.}
  First fixes the same parent-state/suffix joint source measure, then
  uses a uniform earliest-root/C--O constructor to generate complete
  successors. The two integration orders are disintegrations of the same
  joint measure. Corresponds to Proposition 3.3 and the complete
  recursive continuation theorem.
\item
  \textbf{SW5 --- Full-source denominators and mass conservation.} Sums
  over disjoint canonical source-destination quotients while retaining
  local parent-state denominators separately. The proof uses countable
  additivity, Tonelli's theorem, and finite control of the original
  source measure. Corresponds to Theorem 2.2, Proposition 3.3, and A8.
\item
  \textbf{SW6 --- Source-generated geometry and chart generator.}
  Extracts a parent-state geometric germ from complete source records,
  uses a fixed rational-box selector to generate geometric patches,
  Borel-partitions regular geometric outputs from typed residuals whose
  physical realization conditions are not met, proves nonemptiness of
  the geometric output class using the registered W2 non-B3 source cell,
  and then uses D37 for finite-to-countable lifting. Corresponds to the
  source-local geometric construction of M1--M5 and its
  complete-recursion compatibility.
\item
  \textbf{SW7 --- Target-by-target finite-to-countable lifting.} First
  proves finite-depth objects and actual source instances, then checks
  that all depths use the same Borel constructor, prefix consistency,
  uniform/controlled estimates, and coverage of the complete
  physical--residual domain. Finally uses the D32--D37
  projection/countable-extension theorem. The lift itself does not
  create missing physical events or new positive-mass source cells.
\end{itemize}

The original proofs of SW1--SW5 are respectively in the public
repository materials SW1, SW2, SW3, SW4, and SW5. The geometric
construction of SW6 has been expanded in the M1--M5 technical proofs of
this paper; its countable lift connects to the original D37 closure
theorem. The target-by-target lift of SW7 is in the repository's
original finite-to-countable lifting and SW7 proof materials.

\section{A.5 Brief Proof Outlines of Internal Theorems Not Expanded Line
by Line in the
Body}\label{a.5-brief-proof-outlines-of-internal-theorems-not-expanded-line-by-line-in-the-body}

The following supplements internal foundational theorems used as inputs
in this paper but whose original construction is not expanded line by
line. Because the source material is extensive, consult the original
proof files in the public repository for the full proofs.

The itemized technical proofs of M1--M12 have already been given
separately; this section does not repeat those complete proofs or change
their domains or conditions.

\subsection{A.5.1 D37 Proposition --- Complete-State Self-Recursive
Closure}\label{a.5.1-d37-proposition-complete-state-self-recursive-closure}

Start with a standard Borel complete-state space, its internal
observation map, source-entry probability kernel, and source-local Borel
generation constructor. Substitution into (2.2) gives the complete
probability transition kernel. For each finite depth \(n\), define the
finite path law by successive product integration of the initial source
law and transition kernels. Since each step kernel has total mass one on
the complete physical--residual destination space, projection deleting
the final coordinate exactly recovers the shorter prefix law. The finite
path laws therefore satisfy projective consistency. Applying the
Ionescu--Tulcea extension theorem on the countable product of standard
Borel spaces gives a unique countable path measure. Throughout the
construction the complete state is used, so source identity, owner
registry, active history, original denominators, RN provenance, and
typed residuals remain in the path.

Theorems 2.1, 2.2, and 4.1--4.3 of this paper give its directly readable
mathematical form. For the full detailed argument, see the original D37
proposition proof in the public repository.

\subsection{A.5.2 Full-Source Mass Structure of
A0--A8}\label{a.5.2-full-source-mass-structure-of-a0a8}

Starting from the hard-core grand-canonical unnormalized source measure
of A0, A1 includes original marks in the source record; A2 includes
active history and not-yet-realized history destinations in the complete
source domain; A3 distinguishes new owners from repeated occurrences by
the primitive-owner registry; A4 measurably transports history; A5
organizes physical successors and typed residuals as a complete
probability row at each stage; A6 proves projection consistency between
finite stages and history prefixes; A7 retains each parent-state fiber's
actual denominator and performs the corresponding conditioning; and A8
applies countable additivity to disjoint destinations and uses finite
control of the original grand-canonical source law to obtain the
finite-mass conclusion on the declared full-source domain. Combining
these steps gives full-source lifting, owner-once integration, and
stagewise mass conservation.

The key is not to merge different local denominators, but to perform
disjoint decomposition of the same complete source record while
preserving each original provenance chain. The original proofs are in
the public GitHub repository's A0--A8 theorem materials.

\subsection{A.5.3 Combination Proof of
SW1--SW7}\label{a.5.3-combination-proof-of-sw1sw7}

SW1 first includes the declared source contexts in the common original
source-generation structure. SW2 then distinguishes invertible chart
transformations, disjoint measure restrictions, and directed
parent--child updates in the standard Borel complete-record space. SW3
establishes the unique-destination record and predictive sufficient
quotient for the complete physical--residual kernel. SW4 constructs
uniform continuation on the same parent-state/suffix joint measure. SW5
sums over canonical disjoint source destinations and preserves each
local original denominator. SW6 generates geometric germs and
rational-box patches from actual source records, while retaining
unrealized portions as typed residuals. SW7 finally checks whether
finite-depth conclusions use the same constructor, satisfy prefix
consistency, have estimates controlled to the countable limit, and cover
the complete domain. The result is a target-by-target
finite-to-countable lift, not direct promotion of one finite witness to
an arbitrary infinite physical structure.

Detailed derivations are in the public proof materials listed in A.4.

\subsection{A.5.4 EXT1--W2--618D Same-Source Fiber and M7 Parent--Child
Back-Substitution}\label{a.5.4-ext1w2618d-same-source-fiber-and-m7-parentchild-back-substitution}

Fix the original source root listed in §26.7.1: \[
R_\star=(M_D,\pi_\star,N=101,p=0,W2.w2).
\] At this root, EXT1, W2, and 618D are different coordinate/fiber
descriptions of the same registered source record. A same-source R1
transformation changes only representation and does not replace the
primitive source. The actual insertion \(d_2\) is generated by the
parent-state conditional kernel and is a directed R3 successor update.
This update retains the actual child state, owner genealogy, history,
original mother kernel, denominator, RN/coarea provenance, and all typed
destinations.

The source partition-function ratio can be written as a hole probability
conditioned on the parent state. Positive source mass in the registered
open insertion cell gives strict inequality below one; the original
ratio lower bound gives strict positivity. Next, differentiate the
complete child-state output map to second order, retaining the
child-state acceleration term \[
D^2(F\circ\Phi)[u,v]
=D^2F[D\Phi u,D\Phi v]
+DF[D^2\Phi[u,v]],
\] and place PH, ADM, and complete M6 reception on the same
parent--child graph.

The specific proof is given by the 618D parent--child source-ratio and
source-action cocycle proof, and the second-order field-output lift from
the complete successor state to PH/ADM/M6.

\subsection{A.5.5 DRA-01 and the Same-Root Action Rectangle of Theorem
22.9}\label{a.5.5-dra-01-and-the-same-root-action-rectangle-of-theorem-22.9}

For the registered parent--child arrow, the source free-energy increment
is given by the partition-function ratio under the same unnormalized
weight. M11 supplies the four-channel physical-time generator identity
on the fixed-cut common core. The final M7 same-rectangle theorem, on
the same actual parent--child on-shell \(C^2\) solution family, same
complete PH/M6 reception, and same original M11 generator, gives the
action-value mixed identity and baseline-cut matching.

Subtracting the two identities gives a vanishing rectangle defect, so
the complete action difference and time-generator difference agree on
that common interval. Along the parent--child direction, use the
on-shell PH/independent-connection equations to eliminate bulk
residuals, while retaining all M6 edge, moving-cut, corner, gluing,
interface, and paired-\(dY\) reception. Strict \(0<R_{2|1}<1\) gives the
independent negative response; Fisher--Riesz and diagonal polarization
on the same quotient give \(A_{\rm N3}>0\) and \(B_{\rm N3}>0\), hence
\[
C_{\rm N3}=-B_{\rm N3}
=-2\kappa_\star A_{\rm N3},
\] which gives Theorem 22.9.

This derivation does not use the \(C^2\) chain rule alone as the
action-value mixed identity, and does not rewrite a discrete
parent--child update as an artificially continuous birth path. The final
proof can be checked in \emph{M7: Original N3 Diagonal Polarization
Closure and Finite Positive Newton Coupling}.

\section{A.6 Versions, Sources, and Applicability Conditions of External
Mathematical
Theorems}\label{a.6-versions-sources-and-applicability-conditions-of-external-mathematical-theorems}

External theorems in this paper supply only their standard mathematical
conclusions. The UGS internal source spaces, kernels, operators,
domains, boundary reception, and regularity conditions are still
supplied by the definitions and internal theorems of this paper. These
hypotheses must not be omitted when invoking an external result.

\textbf{Countable product extension for probability kernels
(Ionescu--Tulcea theorem).}

C. T. Ionescu Tulcea, ``Mesures dans les espaces produits,''
\emph{Annales de l'Institut Henri Poincaré}, Section B, 7 (1949),
208--211. It requires an initial probability law, measurable state
spaces, and stepwise probability kernels, and gives a countable path law
with the prescribed finite-dimensional marginals. This paper first
proves measurability of the complete kernel and prefix consistency, then
applies it in Theorem 4.2. It does not create missing physical
successors.

\textbf{Radon--Nikodym theorem and chain rule.}

V. I. Bogachev, \emph{Measure Theory}, Volumes I--II, Springer, 2007,
chapters on absolutely continuous measures, RN derivatives, and measure
transformations. It requires the corresponding \(\sigma\)-finite
measures on a common measurable space and absolute continuity on the
domain. The chain cocycle additionally requires genuine triple overlaps
and consistent map directions. Theorem 3.2 uses it only on genuine
same-source R1 overlaps, not on R3 parent--child updates without proved
invertibility.

\textbf{Tonelli/Fubini theorems.}

Same reference, \emph{Measure Theory}, Volume I, product measures and
interchange of integrals. Tonelli applies to nonnegative measurable
integrands; Fubini applies under the corresponding
absolute-integrability condition. Proposition 3.3 and full-source
disjoint-mass decompositions interchange integration order only when
these conditions hold.

\textbf{Stone's one-parameter unitary-group theorem.}

M. H. Stone, ``On One-Parameter Unitary Groups in Hilbert Space,''
\emph{Annals of Mathematics} 33 (1932), 643--648. A strongly continuous
one-parameter unitary group \(T(t)\) on a complex Hilbert space uniquely
determines a self-adjoint generator. In M11, this paper first proves
continuity of matrix coefficients on a dense invariant core, then uses
unitarity and density to extend to strong continuity. The discrete
recursion index itself is not used as this continuous parameter.

\textbf{GNS representation theorem.}

J. Dixmier, \emph{Les C}-algèbres et leurs représentations\emph{, 2nd
edition, Gauthier--Villars, 1969; see also the functional-analysis texts
by Reed and Simon listed here. It requires a positive linear
functional/positive semidefinite pairing on the corresponding }-algebra
and takes the quotient by its zero-norm subspace before completion. M9
uses the original Lorentzian pairing and its positivity; normalized
path-probability expectation cannot replace the original trace.

\textbf{Spectral theorem and bounded Borel functional calculus for
self-adjoint operators.}

M. Reed and B. Simon, \emph{Methods of Modern Mathematical Physics},
Volume I: \emph{Functional Analysis}, revised and enlarged edition,
Academic Press, 1980. It requires a self-adjoint operator on the same
Hilbert space; spectral projections follow from the spectral theorem.
Finite rank of a spectral window additionally requires the finite
spectral-multiplicity condition separately proved in M12 and does not
follow from self-adjointness alone.

\textbf{Raychaudhuri equation and null-geodesic optics.}

A. K. Raychaudhuri, ``Relativistic Cosmology. I,'' \emph{Physical
Review} 98 (1955), 1123--1126; R. K. Sachs, ``Gravitational Waves in
General Relativity. VI. The Outgoing Radiation Condition,''
\emph{Proceedings of the Royal Society A} 264 (1961), 309--338. The
corresponding null-geodesic congruence, affine parameter, and
shear/expansion/curvature conventions must be used. Zero-shear and
conditional radiative branches with nonzero Weyl input must separately
satisfy their own assumptions. M4 does not extend a local
conditional-shear conclusion to a uniform result on the complete
mother-source support.

\textbf{Fredholm/Lyapunov--Schmidt reduction and degree theory.}

The relevant functional-analysis references listed in this paper supply
the general methods. The specific M7 reduced map \(\Psi_1\), Fredholm
decomposition, positive Schur lower bound, range selector, and
degree-one witness are internal M7 theorem inputs. The general methods
apply only when the linearized operator has the required closed domain
and Fredholm decomposition, the nonlinear map has the corresponding
\(C^1/C^2\) regularity, the reduced map does not vanish on the boundary,
and the degree is well-defined. This paper does not claim that an
external abstract theorem automatically supplies the specific M7 Banach
realization or its operator properties; applicability is limited to the
admissible carrier registered in Theorem 22.8.

\textbf{Version note for the external gravity paper.}

The comparison version listed in Reference {[}1{]} is V. Chandrasekaran,
\emph{Algebraic Quantization of Gravity from the Null Cone}, preprint
platform:2611.34924v1 {[}hep-th{]}, 2026-11-25. The preprint record was
subsequently revised; as of the compilation date of this text, the
public record lists v4 (2026-12-09).

Comparisons between interfaces in this paper and those in the external
paper use explicitly labeled versions. The external paper provides
downstream interfaces and context only; it is not a proof premise for
any internal UGS theorem in this paper. Version history is recorded at
preprint platform:2611.34924.

\chapter*{References}

{[}1{]} V. Chandrasekaran, \emph{Algebraic Quantization of Gravity from
the Null Cone}, preprint platform:2611.34924v1, 2026.

{[}2{]} M. Pazy, \emph{Regularity of the Evolution Equations with
Non-Autonomous Perturbations in Banach Spaces}, preprint
platform:1801.03361v3, 2018.

{[}3{]} Y.-H. Lin, \emph{Lyapunov--Schmidt Reduction}, lecture notes.

{[}4{]} J. Bell, \emph{Weak Symplectic Forms and Differential Calculus
in Banach Spaces}, 2015.

{[}5{]} M. Mantoiu and R. Purice, \emph{On Frechet--Hilbert Algebras},
preprint platform:1406.7208v1, 2014.

{[}6{]} M. Reed and B. Simon, \emph{Methods of Modern Mathematical
Physics I: Functional Analysis}, revised and enlarged edition, Academic
Press, 1980.

{[}7{]} J. Dixmier, \emph{Les C}-algèbres et leurs représentations*, 2nd
edition, Gauthier--Villars, 1969.

{[}8{]} V. I. Bogachev, \emph{Measure Theory}, Volumes I--II, Springer,
2007.

{[}9{]} A. S. Kechris, \emph{Classical Descriptive Set Theory}, Graduate
Texts in Mathematics, Vol. 156, Springer, 1995.

{[}10{]} O. Kallenberg, \emph{Foundations of Modern Probability}, 3rd
edition, Springer, 2021.

{[}11{]} K. R. Parthasarathy, \emph{Probability Measures on Metric
Spaces}, Academic Press, 1967.

{[}12{]} C. T. Ionescu Tulcea, ``Mesures dans les espaces produits,''
\emph{Annales de l'Institut Henri Poincaré}, Section B, Vol. 7 (1949),
pp.~208--211.

{[}13{]} A. K. Raychaudhuri, ``Relativistic Cosmology. I,''
\emph{Physical Review} 98 (1955), pp.~1123--1126.

{[}14{]} R. K. Sachs, ``Gravitational Waves in General Relativity. VI:
The Outgoing Radiation Condition,'' \emph{Proceedings of the Royal
Society A} 264 (1961), pp.~309--338.

{[}15{]} J. Lee and R. M. Wald, ``Local Symmetries and Constraints,''
\emph{Journal of Mathematical Physics} 31 (1990), pp.~725--743.

{[}16{]} V. Iyer and R. M. Wald, ``Some Properties of Noether Charge and
a Proposal for Dynamical Black Hole Entropy,'' \emph{Physical Review D}
50 (1994), pp.~846--864.

{[}17{]} W. Donnelly and L. Freidel, ``Local Subsystems in Gauge Theory
and Gravity,'' \emph{Journal of High Energy Physics} 09 (2016), 102.

{[}18{]} M. H. Stone, ``On One-Parameter Unitary Groups in Hilbert
Space,'' \emph{Annals of Mathematics} 33 (1932), pp.~643--648.

{[}19{]} J. Dixmier, \emph{Les C}-algèbres et leurs représentations*,
Gauthier--Villars, 1964.

{[}20{]} N. M. J. Woodhouse, \emph{Geometric Quantization}, 2nd edition,
Oxford University Press, 1992.

\section{27. Conclusion}\label{conclusion}

The M1--M12 interface results are stated on their respective original
admissible carriers and with their explicit hypotheses. The complete
source--history--geometry recursion of UGS forms an upstream construction
chain from classical geometry and boundary phase space to amplitude
naturality, positive Hilbert representation, continuous physical time,
and spectral--trace structure; the M8 amplitude and dependent results
remain conditional on H1--H5, OS, and AN as stated above; exact scalar invariance is further restricted to compatible phase-trivialized subdomains. The M7 finite positive Newton coupling is on the registered
N3 carrier under the terminal hypotheses of Theorem 22.6. The M8
amplitude/phase step, and any later step that uses its common reduced
Hilbert/phase or amplitude-composition input, is conditional on H1--H5, OS, and AN holding together on the same admitted source root, reduced
 tangent, complete M6 receiving domain, reversible-arrow groupoid,
cobordism category, and matched-cut Hilbert fibers.

The mathematical structure of UGS is not merely probabilistic recursion,
nor a pre-given spacetime-geometric background. It is a generative
structure that incorporates primitive sources, complete states, owner
genealogy, active history, typed residuals, continuation kernels,
original measures, and Radon--Nikodym provenance chains into one
recursive object. Its geometric and information readouts share the same
source state but retain different output types; its discrete recursive
depth and the generation of continuous physical time also arise from
different mathematical constructions. This does not mean that every UGS
state has regular Lorentzian geometry, nor that arbitrary nonflat
backgrounds, arbitrary infinite-dimensional sectors, or arbitrary
downstream physical results automatically satisfy their respective
conditions.

The Stanford gravity paper provides specific downstream physical
derivation routes. When its finite-clock, Gaussian, shear-focusing,
black-hole, or semiclassical conditions separately hold, the upstream
UGS interfaces given here can serve as the corresponding inputs. The
downstream proofs are still completed by the Stanford paper's own
derivations and assumptions. This is a one-way proof route from upstream
to downstream and is not used in reverse as a premise for original UGS
theorems.

Across the structure identified in this paper, M1--M7 convert the
complete UGS structure into classical geometry and boundary phase-space
inputs. When H1--H5, OS, and AN hold on their original common domain, M8
supplies coherent projective amplitude naturality, cut/gluing operator
composition, and phase transport; exact scalar invariance is confined
to compatible phase-trivialized subdomains. M9--M12 then provide the
corresponding positive Hilbert representation, independent
factorization, continuous-time evolution, and spectral contraction on
their respective original domains wherever they use that M8 input. This yields an upstream construction chain from
endogenous source history to the gravity--quantum input architecture,
with the M8 antecedents explicit rather than implicit. The Stanford gravity paper provides
the mathematical route to downstream results, while UGS provides an
independent, traceable, source-history-preserving self-observing
recursive mathematical structure as the generative origin of the
mathematical inputs used there.

Looking across the UGS proof paper as a whole, we may have found a
purely infinite recursive mathematical structure that, through its own
evolution and under its stated admissibility and interface hypotheses,
can generate the mathematical input architecture used to describe the
physical universe in which we live. We will continue to investigate and
substantiate this in subsequent publications of the complete UGS corpus.

\textbf{Ace Huang@Azure Stars}

2026-12-12

\url{https://github.com/huangpinren7-super1/UGS-Open-Proof/tree/main}

\backmatter
\end{document}